\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{bookmarksdepth=1,
  pdfauthor={Jie Fu, Shihao Wang, Zhiwei Zheng},
  pdftitle={Second Betti Numbers and Deformation Types of Hyperkahler Manifolds}}
\newcommand{\paperpart}[1]{%
  \addtocontents{toc}{\protect\contentsgroup{#1}}%
  \AddToHookNext{cmd/@sect/before}{\pdfbookmark[0]{#1}{group.\thesection}}}
\newcommand{\contentsgroup}[1]{\par\addvspace{.24\baselineskip}\noindent\textbf{#1}\par\nobreak\vspace{2pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\V}{\mathbb V}
\newcommand{\W}{\mathbb W}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\IH}{IH}
\DeclareMathOperator{\IC}{IC}
\DeclareMathOperator{\Sp}{Sp}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\NS}{NS}

\title{Second Betti Numbers and Deformation Types of Hyperk\"ahler Manifolds}

\author{Jie Fu}
\address{Jie Fu, Qiuzhen College, Tsinghua University, Beijing, China}
\email{fu-j21@mails.tsinghua.edu.cn}
\author{Shihao Wang}
\address{Shihao Wang, Qiuzhen College, Tsinghua University, Beijing, China}
\email{wangshihao25@mails.tsinghua.edu.cn}
\author{Zhiwei Zheng}
\address{Zhiwei Zheng, Yau Mathematical Sciences Center, Tsinghua University, Beijing, China}
\email{zhengzhiwei@mail.tsinghua.edu.cn}
\date{}
\begin{document}
\begin{abstract}
Assuming the correctness of Proposition~7.6 of OpenAI's \emph{Projective-space bases of Lagrangian fibrations}~\cite{OpenAI}, we prove that every smooth compact irreducible hyperk\"ahler manifold \(X\) of complex dimension \(2n\ge8\) with \(b_2(X)\ge22\) is of \(K3^{[n]}\)-type or of \(\mathrm{OG10}\)-type. For \(n\) sufficiently large, we also prove that \(b_2(X)\ge5\) implies that \(X\) is of \(K3^{[n]}\)-type or of generalized Kummer type.
\end{abstract}
\maketitle
\vspace{-2.35\baselineskip}
{\small\linespread{0.91}\selectfont\tableofcontents}\clearpage
\medskip
\makeatletter
\renewcommand*{\toclevel@section}{0}
\makeatother

\section{Introduction}

A compact K\"ahler manifold \(X\) is called a \emph{smooth compact irreducible hyperk\"ahler manifold} (or IHS manifold for short) if it is simply connected and \(H^0(X,\Omega_X^2)\) is spanned by an everywhere nondegenerate holomorphic two-form. We write \(b_j(X)=\dim_\Q H^j(X,\Q)\). In complex dimension two, every IHS manifold is a K3 surface and has \(b_2=22\).

In each complex dimension \(2n\ge4\), Beauville~\cite{Beauville83} constructed two deformation types of IHS manifolds, represented by the Hilbert scheme \(S^{[n]}\) of \(n\) points on a K3 surface \(S\), with \(b_2=23\), and the generalized Kummer variety \(\mathrm{Kum}_n\), with \(b_2=7\). An IHS manifold deformation equivalent to \(S^{[n]}\) is said to be of \(K3^{[n]}\)-type. O'Grady's examples in dimensions six and ten have \(b_2=8\) and \(24\), respectively~\cite[\S3]{GKLR}, \cite[Theorem~1.0.1]{Rapagnetta}.

In dimension four, Guan~\cite[Main Theorem]{Guan} proved that \(b_2(X)\le23\). Fu, Wang and Zheng~\cite[Theorem~1.1]{FWZFourfold} showed that equality holds if and only if \(X\) is of \(K3^{[2]}\)-type. Buer Baji~\cite[Theorem~1.1]{BajiI} proved that every IHS fourfold with \(b_2(X)\ge5\) is of \(K3^{[2]}\)-type or of generalized Kummer type. The inequality \(b_2(X)\ge5+b_3(X)/4\) in~\cite[Theorem~1.1]{BajiII} completes the classification in dimension four.

In dimension six, Fu, Wang, Wang and Zheng~\cite[Theorem~1.1]{FWWZ} proved the sharp bound \(b_2(X)\le23\). Assuming~\cite[Proposition~7.6]{OpenAI}, Fu, Wang and Zheng~\cite[Theorem~1.1]{FWZSixfold} showed that equality holds if and only if \(X\) is of \(K3^{[3]}\)-type.

Under the same assumption, Fu, Wang and Zheng~\cite[Theorem~1.1]{FWZ} proved the linear bound
\[
  b_2(X)\le 8n+13\qquad\text{for }\dim X=2n\ge10.
\]
For \(2n\ge20\), the bound improves to \(b_2(X)\le23\), with equality if and only if \(X\) is of \(K3^{[n]}\)-type~\cite[Corollary~1.2]{HD}.

We ask whether \(b_2(X)=23\) characterizes \(K3^{[n]}\)-type for \(8\le2n\le18\) and whether only Beauville's two deformation types occur for large \(n\) and \(b_2(X)\ge5\).

\begin{theorem}\label{thm:main}
Assume that \cite[Proposition~7.6]{OpenAI} holds. Then every IHS manifold \(X\) of dimension \(2n\ge8\) with \(b_2(X)\ge22\) is of \(K3^{[n]}\)-type or of \(\mathrm{OG10}\)-type.
\end{theorem}

\begin{theorem}\label{thm:classification}
Assume that \cite[Proposition~7.6]{OpenAI} holds. For all sufficiently large \(n\), every IHS manifold \(X\) of dimension \(2n\) with \(b_2(X)\ge5\) is of \(K3^{[n]}\)-type or of generalized Kummer type.
\end{theorem}

By a Lagrangian fibration we mean a holomorphic surjection with connected fibres onto a normal space, the general fibre being Lagrangian.

Every IHS manifold \(X\) with \(b_2(X)\ge5\) admits a projective deformation carrying a Lagrangian fibration by~\cite[proof of Corollary~1.3]{EM} and~\cite[Corollary~A.3]{EFGMS}. Under the assumption of the two theorems, the base of every such fibration has at worst quotient singularities and is therefore isomorphic to \(\PP^n\) by~\cite[Theorem~1.2]{Liu}. For the smoothness argument in~\cite[Proposition~11.1]{OpenAI}, see also~\cite[Theorem~1.1]{KimOpenAI}.

For \(n\ge10\) we may start with any such fibration. For \(4\le n\le9\) we choose a fibration associated with a prescribed isotropic line in \(H^2(X,\Q)\) to control the divisibility of the pullback of the hyperplane class. In either case we deform \(f\colon X\to\PP^n\) so that \(X\) is projective of Picard number two.

Following~\cite{FWZ,FWZFourfold,HD}, we study the parabolic cohomology of a general line in \(\PP^n\). We use this cohomology to construct evaluation maps from a finite cover of the space of lines through a general point \(x\) to the abelian variety acting by translations on \(X_x\).

Suppose the discriminant has a component of degree at least two. For \(n\ge10\), we show as in~\cite[Proposition~4.10]{HD} that one of these maps has a curve as its image. For \(6\le n\le9\) and \(b_2(X)\ge22\), the integral parabolic pairing and the Riemann--Roch polynomial of \(X\) exclude the remaining exceptional root systems and give the same conclusion.

In dimensions eight and ten we first prove that the smooth fibres admit a principal polarization. In dimension eight we exclude \(b_2=22\) by studying Jacobians of curves of genus four. In the exceptional case in dimension ten, the cubic tangent cones to the theta divisors determine a cubic fourfold whose intermediate Jacobian fibration gives the \(\mathrm{OG10}\)-type.

The tangent directions to the curves obtained by evaluation determine a surface \(Y\subset(\PP^n)^\vee\). We construct a finite cover \(S_0\to Y\) of degree one or two for \(n\ge5\). In degree one, \(S_0\) is birational to a K3 surface or an abelian surface. We recover the generic fibre of \(f\) as a torsor under the Jacobian of the generic curve in the K3 case and under the kernel of the natural homomorphism from the Jacobian to the surface in the abelian case.

In degree two the abelian variety acting by translations on the generic fibre is isogenous to a quotient of a Prym variety. We exclude this case by comparing integral vanishing cycles. For \(n\) sufficiently large we construct a pencil of bounded degree on the quotient surface and study degenerations in which a fibre of the pencil splits off.

In both degrees we use torsion translations fixed by monodromy to study the curves contracted by the linear system on a K3 surface. These translations extend to symplectic automorphisms of \(X\). Applying the Fujiki relation on a terminal model of the quotient, we show that the subgroups associated with at most \(n\) distinct discriminant divisors generate their direct sum (Proposition~\ref{tr:independent}).

\medskip
\noindent\textbf{Structure of the paper.}
Sections~\ref{sec:model}--\ref{sec:reconstruction} construct the evaluation maps and the surface \(Y\) with its cover. Sections~\ref{sec:b22-vertices}--\ref{sec:arith-exceptional} study the integral parabolic pairing and exclude the exceptional root systems for \(6\le n\le9\) and \(b_2\ge22\).

Sections~\ref{sec:double}--\ref{prym:section} prove Theorem~\ref{thm:main} for \(n\ge6\) and \(b_2\ge23\). Sections~\ref{sec:polarization}--\ref{sec:low-jacobians} treat dimensions eight and ten. Sections~\ref{com:section}--\ref{kum:main} determine the deformation type in degree one, and Section~\ref{b22:ruled} completes the proof of Theorem~\ref{thm:main} by excluding \(b_2=22\) for \(n\ge6\).

Sections~\ref{sec:arrangement}--\ref{pen:section} exclude discriminants supported on hyperplanes and construct a pencil on the quotient surface in degree two for \(n\) sufficiently large. Sections~\ref{scr:main} and~\ref{ell:section} treat pencils of rational curves and of curves of genus one, respectively, and complete the proof of Theorem~\ref{thm:classification}.

\medskip
\noindent\textbf{Use of AI tools.}
This paper is primarily developed by GPT.

\makeatletter
\renewcommand*{\toclevel@section}{1}
\makeatother
\paperpart{I. Reconstruction of the surface}

\section{Lagrangian Fibrations and Evaluation Maps}\label{sec:model}

\subsection{Projective deformations}

Write \(b_2=b_2(X)\). Let \(q_X\) denote the primitive integral Beauville--Bogomolov--Fujiki (BBF) form on \(H^2(X,\Z)\), and write \(q_X(u)=q_X(u,u)\). In Sections~\ref{sec:model}--\ref{sec:reconstruction} we adapt the construction of~\cite[\S\S2--5]{HD}, originally given for \(n\ge6\) and \(b_2\ge7\), to the two ranges
\[
 4\le n\le9,\quad b_2\ge22,\qquad\text{or}\qquad n\ge10,\quad b_2\ge5 .
\]
For \(n\ge10\) we choose a Lagrangian fibration over \(\PP^n\) on a projective deformation of \(X\) as in the introduction. For \(4\le n\le9\) we first choose an isotropic class.

\begin{lemma}\label{lem:arith-choice}
Suppose \(4\le n\le9\), \(b_2\ge22\), and the bases of Lagrangian fibrations on projective deformations of \(X\) have at worst quotient singularities. There is a projective deformation with a Lagrangian fibration over \(\PP^n\) such that the pullback \(\ell\) of the hyperplane class is primitive. Write
\[
 d=\operatorname{div}_{q_X}(\ell),\qquad
 q_\ell=q_X|_{\ell^\perp/\Z\ell}.
\]
Then the following hold.
\begin{enumerate}
\item At least \(b_2-6\) invariant factors of \(q_\ell\) are divisible by \(d\).
\item For every prime \(p\mid d\), no isotropic vector in \(H^2(X,\Z_p)\) pairs to a unit with any vector in this lattice.
\end{enumerate}
\end{lemma}

\begin{proof}
For \(p\mid\det q_X\), let \(a_p\) be the valuation of the fifth Smith invariant factor of \(q_X\). In a Jordan decomposition over \(\Z_p\), the summands with scale \(p^j\Z_p\), \(j\le a_p\), have total rank at least five. Their orthogonal sum is isotropic over \(\Q_p\). A primitive vector on such a line pairs to a unit times \(p^j\) for some \(j\le a_p\), since its projection to at least one Jordan summand is primitive. Whenever possible, choose an isotropic line in the whole lattice for which this valuation is zero.

These conditions are open on the projective quadric \(q_X=0\) over \(\Q_p\). By Meyer's theorem the quadric has a rational point. Projection from this point gives weak approximation, so we can choose a single rational line satisfying the conditions at all \(p\mid\det q_X\). Take a primitive integral generator \(\ell\). At every other prime its divisibility is a unit.

For \(p\mid d\), at most four invariant factors of \(q_X\) have valuation less than \(v_p(d)\). Extend a basis of \(\ell^\perp\) starting with \(\ell\) to a basis of \(H^2(X,\Z)\). A Gram matrix of \(q_\ell\) is then a submatrix of the Gram matrix of \(q_X\). Modulo \(p^{v_p(d)}\) it therefore factors through a free module of rank at most four. This proves (1), and (2) follows from the choice of the local lines.

Deform to a very general period in \(\ell^\perp\) as in \cite[proof of Proposition~2.1]{FWZ}. Then \(\ell\) generates the Picard group and is nef after a change of sign. A positive multiple defines a Lagrangian fibration by \cite[Theorem~1.2]{EM}. Deform the fibration to a projective member preserving \(\Q\ell\), as in~\cite[Corollary~1.3]{Mat16} and~\cite[the paragraph following Lemma~3.3]{Liu}. The base is \(\PP^n\) by hypothesis and \cite[Theorem~1.2]{Liu}. By~\cite[Remark~3.5]{KOS} the hyperplane class pulls back to a primitive class, hence to \(\ell\).
\end{proof}

\begin{lemma}\label{lem:projective-model}
The Lagrangian fibration \(f\colon X\to B=\PP^n\) admits a family of projective deformations \(f_t\colon X_t\to B\). The periods of the \(X_t\) form an open subset of the locus where the pullback of the hyperplane class and a fixed ample class remain of type \((1,1)\). For very general \(t\), we have \(\rho(X_t)=2\).
\end{lemma}

\begin{proof}
As in \cite[Lemma~2.1]{HD}, choose an ample class \(H_X\) on a projective deformation of \(f\) and preserve both \(H_X\) and \(L_X=f^*c_1(\mathcal O_B(1))\). Since \(q_X(H_X,L_X)>0\) and \(q_X(L_X)=0\), the plane they span is nondegenerate. By local Torelli the periods fill an open subset of the period domain of \(\langle H_X,L_X\rangle^\perp\). Thus \(\NS(X_t)_\Q=\Q H_X\oplus\Q L_X\) for very general \(t\).
\end{proof}

Write \(X\) for a very general member with \(\rho(X)=2\) and fix a holomorphic symplectic form \(\sigma\) on \(X\). The fibration is equidimensional and flat \cite[Theorem~1 and Corollary~1]{Mat00}.

\subsection{Monodromy}

Let \(T=\NS(X)_\Q^\perp\subset H^2(X,\Q)\), where orthogonality is taken with respect to \(q_X\). For a very general period in the domain of Lemma~\ref{lem:projective-model}, the Hodge group of \(T\) is \(\operatorname{SO}(T)\), as in the proof of \cite[Theorem~6.2]{KimLazaMartin}. In particular,
\[
 \operatorname{End}_{\mathrm{HS}}(T)=\Q,\qquad \dim T=b_2-2\ge3 .
\]

Let \(U\subset B\) be the open set over which \(f\) is smooth, \(f_U\colon f^{-1}(U)\to U\) its restriction, and \(A\to U\) the abelian scheme of translations of \(f_U\). Write \(\V=R^1(f_U)_*\Q\). Since translations act trivially on first cohomology, \(\V\) is also the variation with fibres \(H^1(A_x,\Q)\).

Let \(L\subset B\) be a general line and \(j\colon L^\circ=L\cap U\hookrightarrow L\) the inclusion. For \(s\in L\setminus U\), write \(T_s\) for the local monodromy of \(\V|_{L^\circ}\) around \(s\).

\begin{lemma}\label{lem:local-monodromy}
The fibration \(f\) has maximal variation, i.e., its period map is generically finite onto its image. For \(s\in L\setminus U\), the singular fibre \(X_s\) is reduced. In type \(\mathrm I\) the local monodromy \(T_s\) is unipotent, and in types \(\mathrm{II}\), \(\mathrm{III}\) and \(\mathrm{IV}\) it has finite order. The possibilities are
\[
 \begin{array}{c|cccc}
 \text{Fibre type}&\mathrm I&\mathrm {II}&\mathrm {III}&\mathrm {IV}\\ \hline
 \operatorname{ord}(T_s)&\infty&6&4&3\\
 \rk(T_s-1)&1&2&2&2\\
 \text{Eigenvalues different from }1&\varnothing&e^{\pm\pi i/3}&e^{\pm\pi i/2}&e^{\pm2\pi i/3}
 \end{array}
\]
In particular, \(-1\) is not an eigenvalue of \(T_s\).
\end{lemma}

\begin{proof}
Since \(X\) is projective and \(\rho(X)=2\), the singular fibres over \(L\) are reduced by \cite[Corollary~1.2]{KOS}. The local monodromy is computed in \cite[\S2.2]{FWZ} from the transverse models of \cite[Theorems~5.1.1, 5.2.1, Propositions~6.2.1(1), 6.2.2 and Table~5]{Kim}.

If \(f\) were isotrivial, \(\operatorname{End}_{\mathrm{HS}}(T)=\Q\) would imply \(\dim T\in\{3,4\}\) by \cite[Lemma~6.3]{KimLazaMartin}. Thus \(b_2\le6\) and \(n\ge10\).

In this case the monodromy on \(H^{1,0}(A_x)\) is finite. Via the polarization its invariant endomorphisms identify with the invariant \((1,1)\)-classes, a one-dimensional space by \cite[Propositions~2.8 and~2.10]{KimLazaMartin}. The representation is therefore irreducible. Type \(\mathrm I\) is impossible for finite monodromy. In the other three types the two nontrivial eigenvalues are complex conjugates, one on each Hodge summand. By Zariski--Lefschetz the group is generated by reflections of orders \(3,4,6\) \cite{Chen}.

In rank \(n\ge10\) the Shephard--Todd classification \cite{ST} leaves only the symmetric and imprimitive groups. The former have only reflections of order two. In the latter every reflection of order greater than two is diagonal in the monomial basis, contrary to irreducibility. Thus \(f\) is non-isotrivial and has maximal variation by \cite[Theorem~1]{Bakker}.
\end{proof}

\begin{lemma}\label{lem:monodromy}
The connected algebraic monodromy group of \(\V\) is \(\Sp_{2n}\). For very general \(x\in U\), the Mumford--Tate group of \(H^1(A_x,\Q)\) is \(\operatorname{GSp}_{2n}\).
\end{lemma}

\begin{proof}
Let \(M\) be the Zariski closure of the monodromy on \(V=\V_{x,\C}\). As in \cite[proof of Proposition~2.4]{HD}, maximal variation and \(H^0(B,\operatorname{End}T_B)=\C\) give irreducibility under \(M\). The proof of irreducibility under \(M^\circ\) applies since the meridians have the ranks and eigenvalues in Lemma~\ref{lem:local-monodromy} and \(\sqrt{2n}>2\).

Some meridian acts nontrivially, since otherwise the period map would lift on a general line to a bounded domain and be constant. Since \(\dim V=2n\ge8\), \cite[Lemma~2.3]{HD} gives \(M^\circ=\Sp(V)\). The generic Mumford--Tate group contains \(M^\circ\) and the homotheties and preserves the polarization up to scale.
\end{proof}

\subsection{Parabolic cohomology}

We use the perverse normalization of the Hodge module \(\IC_B^H(\V)\), so \(\IH^i(B,\V)=\mathbb H^{i-n}(B,\IC_B^H(\V))\).

Let \(G=\Gr(2,n+1)\) be the Grassmannian of lines in \(B\), and let \(B\xleftarrow{p}I\xrightarrow{q}G\) be the incidence of points and lines. The parabolic cohomology groups \(H^1(L,j_*\V)\) form a polarized variation of weight two on the open set of general lines. Following \cite[\S2.2]{FWZ}, we write
\[
 \kappa_L=\sum_{s\in L\setminus U}\rk(T_s-1)
\]
for the ramification of \(\V\) along \(L\).

\begin{proposition}\label{prop:line-cohomology}\label{lem:transcendental-cohomology}
\begin{enumerate}
\item We have \(T\simeq\IH^1(B,\V)\). Restriction to \(L\) gives an orthogonal decomposition
\[
 H^1(L,j_*\V)=T\oplus W_L,
\]
where \(T\) is the constant part and \(W_L\) has Hodge type \((1,1)\). The local system \(\W\) with fibre \(W_L\) has finite monodromy.
\item For \(k=\dim W_L\), we have
\begin{equation}\label{eq:budget}
 b_2-2+k=\dim H^1(L,j_*\V)=\kappa_L-4n,\qquad b_2+k\le8n+13.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Zariski--Lefschetz and Lemma~\ref{lem:monodromy} give \(H^0(L,j_*\V)=H^2(L,j_*\V)=0\). Since \(T\) is simple and \(\rho(X)=2\), the proofs of \cite[Lemma~2.5 and Proposition~2.6]{HD} give (1). Since \((j_*\V)_s=\ker(T_s-1)\), the Euler characteristic is \(\chi(L,j_*\V)=4n-\kappa_L\).

Since \(f\) has maximal variation and \(A_x\) is simple for very general \(x\), we have \(\kappa_L\le12n+11\) for very general \(L\) by \cite[(4.4) and the inequality following it]{FWZ}. The integer \(\kappa_L\) is constant on the open set of general lines.
\end{proof}

The following inequality also holds for lines through a prescribed point of the discriminant.

\begin{lemma}\label{lem:special-line}
For each \(s\in B\), the restriction of \(T\) to \(f^{-1}(O)\) is zero for some neighbourhood \(O\) of \(s\). Let \(L'\) join \(s\) to a very general \(x\in U\), and write \(j'\colon L'_U=L'\cap U\hookrightarrow L'\). Then
\[
 T\hookrightarrow H^1(L',j'_*\V),\qquad
 \sum_{z\in L'\setminus U}\rk(T_z-1)\ge4n+b_2-2 .
\]
\end{lemma}

\begin{proof}
For each \(s\in B\), the pullback of \(\sigma\) to a resolution of each component of \(X_s\) vanishes by \cite[Theorem~1]{Mat00}. By simplicity, \(T\) restricts to zero on the disjoint union of these resolutions, hence on \(X_s\) by \cite[Proposition~8.2.7]{DeligneIII}. Proper base change identifies \(H^2(X_s,\Q)\) with the direct limit of \(H^2(f^{-1}(O),\Q)\) over analytic neighbourhoods \(O\) of \(s\). Taking a basis of \(T\), we can choose one such \(O\) on whose inverse image \(T\) vanishes.

Resolve the closure of \(f^{-1}(L'_U)\) in \(X\) by a map that is an isomorphism over this open subset. At a smooth fibre, a lift of a nonzero tangent vector to \(L'\) pairs nontrivially with some vertical vector under \(\sigma\). Thus \(T\) injects into the second cohomology of the resolution by simplicity. The kernel of restriction to the open subset is spanned by boundary divisor classes, so the injection persists there.

Since \(L'_U\) is affine and \(T\) vanishes on the fibres, Leray identifies this image with a subspace of \(H^1(L'_U,\V)\). Its restriction to each punctured disc about a missing point is zero because \(T\) restricts to zero over a neighbourhood of that point. The Leray sequence for \(j'\) gives the injection.

The monodromy-invariant subspace on \(L'_U\) is a Hodge substructure of \(H^1(A_x,\Q)\) by the theorem of the fixed part. By Lemma~\ref{lem:monodromy}, \(H^1(A_x,\Q)\) is simple. A constant local system would give \(H^1(L',j'_*\V)=0\), so there are no invariants. By self-duality and the Euler characteristic formula,
\[
 \sum_{z\in L'\setminus U}\rk(T_z-1)
 =4n+\dim H^1(L',j'_*\V)\ge 4n+b_2-2 .
\]
\end{proof}

Let \(W\) be a fibre of \(\W\) and \(H\) its monodromy group. Then \(W^H=0\). Fix an \(H\)-invariant positive definite rational inner product \(\langle-,-\rangle\) on \(W\).

\subsection{Evaluation of sections}\label{sec:eval}

Let \(S\) be the connected \(H\)-cover trivializing \(\W\) over the open set of general lines. A marking of \(L\) is a lift to \(S\). Let \(\bar S\) be the normalization of \(G\) in \(\C(S)\) and let \(\mathcal D\to U\) be the restriction of \(I\times_G\bar S\to B\) to \(U\). For general \(x\in U\), write \(D_x\) for the fibre over \(x\) and
\[
 \pi_x\colon D_x\longrightarrow\Sigma_x=\PP(T_xB)
\]
for the resulting finite morphism.

For \(\xi\in T_xB\) and \(y\in X_x\), choose \(\widetilde\xi\in T_yX\) with \(df_y(\widetilde\xi)=\xi\). Since \(X_x\) is Lagrangian, the form \(v\mapsto\sigma_y(v,\widetilde\xi)\) on \(T_yX_x\) is independent of the lift. We identify \(\xi\) with the resulting invariant one-form on \(A_x\).

\begin{lemma}\label{lem:eval-lattice}\label{lem:eval-differential}
There is a full \(H\)-invariant lattice \(\Lambda\subset W\) with the following properties.
\begin{enumerate}
\item For each marked line \(L\) there is an injection \(\Lambda\hookrightarrow H^0(L^\circ,A|_{L^\circ})\). The sections are \(H\)-equivariant and vary algebraically over the incidence of marked lines with points of \(U\).
\item Over a dense open subset \(U'\subset U\), the fibres \(D_x\) are integral. For each \(s\in\Lambda\), evaluation of the corresponding section in (1) extends to a morphism \(\mathcal D|_{U'}\to A|_{U'}\) over \(U'\). Write \(e_s\colon D_x\to A_x\) for its restriction to the fibre over \(x\). For \(s,t\in\Lambda\), \(h\in H\) and \(z\in D_{x,\mathrm{reg}}\) with \(\pi_x(z)=[\xi]\),
\begin{equation}\label{eq:evaluation}
 e_{s+t}=e_s+e_t,\qquad e_{hs}(hz)=e_s(z),\qquad (e_s^*\xi)_z=0 .
\end{equation}
For very general \(x\), we have \(\dim e_s(D_x)>0\) for every \(s\ne0\).
\end{enumerate}
\end{lemma}

\begin{proof}
The proofs of \cite[Lemmas~3.1--3.3]{HD} apply to the \((1,1)\)-summand of Proposition~\ref{prop:line-cohomology}. The simplicity of \(A_x\) for very general \(x\) gives the extension of \(e_s\), and \(W^H=0\) implies that \(e_s\) is nonconstant for \(s\ne0\).
\end{proof}

To evaluate finitely many vectors in \(W\), we first multiply them by a common positive integer so that they lie in \(\Lambda\). The pullbacks of one-forms extend \(\Q\)-linearly to \(W\).

\begin{proposition}[{\cite[Proposition~3.4]{HD}}]\label{prop:evaluation}
Let \(x\in U\) be very general and \(s\in\Lambda\setminus\{0\}\). Write \(Z_s=e_s(D_x)\) and \(H_s=\{h\in H:hs=s\}\). Let \(T^*_{Z_s}A_x\subset T^*A_x\) be the conormal variety of \(Z_s\). The map \((e_s,\pi_x)\) induces an isomorphism
\[
 D_x/H_s\xrightarrow{\ \sim\ }\bigl(\PP(T^*_{Z_s}A_x)\bigr)^\nu .
\]
Here \(\nu\) denotes normalization. The conormal Gauss map to \(\Sigma_x\) has degree \([H:H_s]\).
\end{proposition}

\subsection{Intersection cohomology for lines through a point}

The argument of~\cite[Proposition~3.5]{HD} for \(j=1,3\) also applies to \(j=2\). We use this case in Lemma~\ref{lem:evaluation-curve}.

\begin{proposition}\label{prop:star}
Over a dense open subset of \(U\), the variation with fibre \(\IH^j(\Sigma_x,\W(1))\) is a direct summand of
\[
\begin{cases}
 \bigl(\IH^2(B,\V)(1)\otimes\Q_U\bigr)\oplus\V & j=1,\\
 \IH^3(B,\V)(1)\otimes\Q_U & j=2,\\
 \bigl(\IH^4(B,\V)(1)\otimes\Q_U\bigr)\oplus\V(-1) & j=3.
\end{cases}
\]
\end{proposition}

\begin{proof}
Write \(K_B=\IC_B^H(\V)\). The decomposition theorem gives \(\IC_G^H(\W)\) as a summand of \(Rq_*p^*K_B[n-1]\). The incidence \(I\times_G I\) is the blow-up of \(B\times B\) along the diagonal. Over \(U\), the coefficients are smooth along the centre, and the blow-up formula gives
\[
 \bigl(Rp_*q^*Rq_*p^*K_B\bigr)|_U
 \simeq R\Gamma(B,K_B)\otimes\Q_U^H
 \oplus\bigoplus_{i=1}^{n-1}\V^H[n-2i](-i),
\]
where a variation without a shift is placed in ordinary degree zero. For general \(x\), transversality gives \(\IC_G^H(\W)|_{\Sigma_x}[-(n-1)]\simeq\IC_{\Sigma_x}^H(\W)\). In degree \(j+1-n\) an exceptional summand contributes precisely for \(2i=j+1\), giving \(\V(1-i)\) after the twist by \(1\).
\end{proof}

On an \(H\)-equivariant projective resolution \(\rho:\widetilde D_x\to D_x\), write
\[
 \mathcal R_x^\bullet=\im\bigl(H^\bullet(D_x,\Q)\xrightarrow{\ \rho^*\ } H^\bullet(\widetilde D_x,\Q)\bigr).
\]
We take cup products in this subring and let \(H\) act by inverse pullback. We regard \(W\) as a rational \(H\)-module.

\begin{lemma}\label{lem:cup-multiplicity}
Over a dense open subset \(U'\subset U\), the spaces \(\mathcal R_x^i\) form local systems \(\mathcal R^i\), and the pullbacks by \(e_s\rho\) commute with parallel transport for \(s\in\Lambda\). Write \(\mathcal M=\Hom_H(W,\mathcal R^3)\).
\begin{enumerate}
\item We have
\[
 \dim_\Q\Hom_{U'}(\V(-1),\mathcal M)\le1 .
\]
\item For every morphism of local systems \(\varphi:\V^{\otimes3}\to\mathcal M\),
\[
 \varphi_\C\bigl(H^{1,0}(A_x)^{\otimes3}\bigr)=0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
After shrinking \(U\), take an equivariant resolution of the family and compatible stratifications. The maps from \(H^j(D_x,\Q)\) to \(H^j(\widetilde D_x,\Q)\) and to \(\IH^j(D_x,\Q)\) commute with transport and have the same kernel \cite[Theorem~1.7]{Weber}. Thus \(\mathcal R_x^j\hookrightarrow\IH^j(D_x,\Q)\), compatibly with pullback by the evaluations. Taking the \(W\)-multiplicity space in degree three gives, as in \cite[Lemma~3.6]{HD},
\[
 \mathcal M_x\hookrightarrow \IH^3(\Sigma_x,\W(1)).
\]
By Proposition~\ref{prop:star} the right hand side has at most one copy of the standard representation of \(\Sp_{2n}\) and otherwise only trivial summands. By Lemma~\ref{lem:monodromy}, every map from \(\V^{\otimes3}\) to it is a linear combination of contractions by the symplectic form. Each contraction is zero on three holomorphic one-forms.
\end{proof}

\section{The Discriminant and Evaluation Maps of Rank One}\label{sec:gauss}

\subsection{Discriminant hyperplanes}

\begin{lemma}\label{lem:hyperplane-translation}
Let \(F\subset B\) be a line obtained as the intersection of \(n-1\) hyperplane components of the discriminant, and let \(K=\C(F)\). There is a smooth commutative subgroup scheme \(\mathcal H\subset\operatorname{Aut}_{X_F/F}\) with connected generic fibre and
\[
 \operatorname{Lie}\mathcal H=\Omega_B^1|_F,
 \qquad \operatorname{Lie}\mathcal H_K^{\mathrm{aff}}=N^*_{F/B}|_K,
\]
where \(\mathcal H_K^{\mathrm{aff}}\) is the maximal connected affine subgroup. The quotient \(E=\mathcal H_K/\mathcal H_K^{\mathrm{aff}}\) is an elliptic curve with \(\operatorname{Lie}E=\Omega^1_{K/\C}\).
\end{lemma}

\begin{proof}
Take the closure of the translations over a trait through the generic point of \(F\), then the closure over \(F\) of the identity component of the special fibre as in \cite[Lemma~4.1]{HD}. The infinitesimal action is given by
\begin{equation}\label{eq:hamiltonian-action}
 \iota_{v_\alpha}\sigma=f^*\alpha\quad\text{in }\Omega_X^1|_{X_b},\qquad \alpha\in T_b^*B .
\end{equation}
The \(n-1\) conormals lie in the Lie algebras of affine stabilizers. If \(\mathcal H_K\) were affine, after a finite base change \(F'\to F\) some one-dimensional subgroup would have nonzero image in \(\Omega^1_{\C(F')/\C}\) on Lie algebras. By \eqref{eq:hamiltonian-action} its orbit map \(\PP^1\times F'\dashrightarrow X\) would pull \(\sigma\) back to a nonzero holomorphic two-form, a contradiction.
\end{proof}

\begin{lemma}\label{lem:elliptic-trace}
Let \(f_S:S\to F\) be the relatively minimal elliptic surface with section whose generic fibre is the elliptic curve \(E\) in Lemma~\ref{lem:hyperplane-translation}. There is an inclusion of Hodge structures
\[
 T\hookrightarrow H^2(S,\Q).
\]
\end{lemma}

\begin{proof}
The trace in \cite[Lemma~4.2]{HD} is nonzero on \(H^{2,0}\) by \eqref{eq:hamiltonian-action}. Its restriction to \(T\) is injective since \(T\) is simple.
\end{proof}

\begin{lemma}[{\cite[Lemma~4.3]{HD}}]\label{lem:surface-pg-one}
Let \(Z\) be a smooth projective surface with \(p_g(Z)=1\), and write \(Z_{\min}\) for its minimal model. If there is a nonzero morphism of Hodge structures \(T\to H^2(Z,\Q)\) or \(H^2(Z,\Q)\to T\), then
\[
 \dim T\le22-\rho(Z_{\min}).
\]
If \(\dim T=21\), then \(Z_{\min}\) is a K3 surface of Picard number one.
\end{lemma}

\begin{proposition}\label{prop:hyperplanes}
Let \(F\) be as in Lemma~\ref{lem:hyperplane-translation}, and let \(f_S\colon S\to F\) be the elliptic surface of Lemma~\ref{lem:elliptic-trace}. Then
\[
 \omega_S\simeq\mathcal O_S,\qquad \dim T\le20,\qquad b_2\le22.
\]
Consequently, if \(b_2\ge23\), the equations of the discriminant hyperplanes span a space of dimension at most \(n-2\), and some divisorial component of the discriminant has degree at least two.
\end{proposition}

\begin{proof}
As in \cite[proof of Proposition~4.4]{HD}, the quotient \(\mathcal H_K\to E\) extends to \(\mathcal H\to\mathcal N(E)\) by the N\'eron mapping property. Its differential vanishes on \(N^*_{F/B}\) and induces a nonzero map \(\Omega_F^1\to\lambda^\vee\), where \(\lambda=(\operatorname{Lie}\mathcal N(E))^\vee\). Thus \(\deg\lambda\le2\).

The fibration \(f_S\) has a section, and its smooth locus is the N\'eron model \cite[Example~3.13]{KimAut}. The canonical bundle formula \cite[Theorem~6.8 and \S7.2]{SchuettShioda} gives
\[
 \omega_S\simeq f_S^*(\omega_F\otimes\lambda),\qquad
 0<p_g(S)=h^0(\PP^1,\mathcal O(\deg\lambda-2)),
\]
where positivity follows from Lemma~\ref{lem:elliptic-trace}. Hence \(\deg\lambda=2\) and \(\omega_S\simeq\mathcal O_S\). The fibre and section give \(\rho(S)\ge2\), so \(b_2-2=\dim T\le20\) by Lemma~\ref{lem:surface-pg-one}.

For \(b_2\ge23\), at most \(n-2\) of the equations are independent. If all divisorial components were hyperplanes, a general line through a common point would avoid the other critical values. Over \(\mathbb A^1\) the period map would lift to a bounded domain and be constant, contrary to maximal variation.
\end{proof}

For the rest of this section and in Section~\ref{sec:reconstruction} assume the discriminant has a divisorial component of degree at least two. For \(b_2=22\) and for \(n\) sufficiently large we prove this in Sections~\ref{sec:b22-vertices} and~\ref{sec:arrangement}, respectively.

\subsection{Monodromy on the space of lines}\label{sec:selection}

Fix a Whitney stratification of the discriminant. A line is transverse if each of its intersections with the discriminant lies in a stratum of codimension one in \(B\) and is transverse to that stratum.

For an irreducible divisorial component of the discriminant, consider the closure in \(G\) of the set of lines tangent to it at a smooth point. When this closure has codimension one, we call it the \emph{tangency divisor} of the component. The \emph{Chow divisor} of a stratum of codimension two in \(B\) is the closure in \(G\) of the set of lines meeting that stratum.

\begin{lemma}[{\cite[Lemma~4.5]{HD}}]\label{prop:divisorial-boundary}
The complement of the open set of transverse lines has two types of divisorial components in \(G\).
\begin{enumerate}
 \item The tangency divisors correspond precisely to the irreducible hypersurfaces of degree at least two in the discriminant. A general line \(L\) in such a divisor is tangent to the corresponding component at a unique point \(x\), with intersection multiplicity two. The conormal line to the divisor at \(L\) determines \(x\).
 \item The remaining components are the Chow divisors of the strata of codimension two in \(B\).
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:line-inertia}
Let \(g\) be the action on \(W\) of a meridian around the tangency divisor of a component of the discriminant of degree at least two. For the fibre types in Lemma~\ref{lem:local-monodromy}, one has
\[
 \begin{array}{c|cccc}
 \text{Fibre type} &\mathrm I&\mathrm {II}&\mathrm {III}&\mathrm {IV}\\ \hline
 \rk(g-1)&1&2&2&2\\
 \operatorname{ord}(g)&2&3&4&6
 \end{array}
\]
\end{lemma}

\begin{proof}
Let \(T_0\) be the common monodromy at the two coalescing punctures. Since \(\det(T_0+1)\ne0\), the half twist in \cite[proof of Lemma~4.6]{HD} acts on \(\im(g-1)\simeq\im(T_0-1)\) by \(-T_0^{-1}\). Now apply Lemma~\ref{lem:local-monodromy}.
\end{proof}

\begin{lemma}\label{lem:radon-plane}
On the transverse lines in a general plane \(P\subset B\), \(\W\) is nonzero and absolutely irreducible, and
\begin{equation}\label{eq:planar}
 \IH^2(P^\vee,\W(1))\simeq T.
\end{equation}
\end{lemma}

\begin{proof}
A tangency divisor exists by hypothesis, so \(W\ne0\) by Lemma~\ref{lem:line-inertia}. Since \(\V_\C|_{P\cap U}\) is irreducible by Lemma~\ref{lem:monodromy} and Zariski--Lefschetz, the Radon transform on \(P\) gives the assertion as in \cite[Lemma~4.7]{HD}.
\end{proof}

\begin{lemma}\label{lem:line-roots}
There is an \(H\)-invariant reduced simply laced crystallographic root system \(\Phi\) spanning \(W\). The action of \(H\) on its irreducible components is transitive.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:line-inertia}, \(H\) contains a reflection or an element \(g\) of order \(3,4\) or \(6\) with \(\rk(g-1)=2\). Apply \cite[Lemma~4.8]{HD} to the irreducible representation of Lemma~\ref{lem:radon-plane} with the lattice \(\Lambda\).
\end{proof}

\subsection{Evaluation maps of rank one}\label{sec:ranks}

Assume \(n\ge5\) and write \(m=n-1=\dim D_x\). By countability of \(\Lambda\) we can choose \(x\) so that \(\dim Z_s\) takes its generic value for every \(s\in\Lambda\). Let \(l\) be the pullback of the hyperplane class of \(\Sigma_x\) to \(\widetilde D_x\) and \(\omega\) the class of a relative polarization of \(A\). For \(a\in\V_x\) and \(s\in\Lambda\), write
\[
 a_s=(e_s\rho)^*a,\qquad \eta_s=(e_s\rho)^*\omega .
\]
The class \(a_s\) is linear in \(s\), and \(\eta_s\) is quadratic since \(\omega\in\bigwedge^2\V_x\). Both extend to \(s\in W\).

\begin{lemma}\label{lem:cup-ranks}
Suppose \(W=\bigoplus_i E_i\) is a direct sum of nonzero rational subspaces permuted by \(H\). For a basis \(t_1,\ldots,t_j\) of \(E_i\) in \(\Lambda\), let \(d_i\) be the dimension of the image of \((e_{t_1},\ldots,e_{t_j})\colon D_x\to A_x^j\). Then
\[
 d_i=1\qquad\text{or}\qquad d_i=m\le j .
\]
\end{lemma}

\begin{proof}
We use the proof of \cite[Lemma~4.9]{HD} with \(m\ge4\). Choose the basis orthogonal and write \(\Theta_i=\sum_\nu\eta_{t_\nu}/\langle t_\nu,t_\nu\rangle\). The maps \(s\mapsto l a_s\) and \(s\mapsto\Theta_i a_s\) on the summands \(E_i\) define morphisms \(\V(-1)\to\mathcal M\). Since \(\int\eta_s l^{m-1}>0\) for \(s\ne0\), the first is nonzero. By Lemma~\ref{lem:cup-multiplicity}(1),
\[
 \Theta_i a_s=\lambda l a_s,\qquad \Theta_i^2=\lambda l\Theta_i .
\]
The second equality follows by expanding \(\omega\) into products of one-forms. Since \(e_{t_1}\) is nonconstant, \(d_i\ge1\).

Suppose \(d_i\ge2\). Then \(\int\Theta_i^2l^{m-2}>0\), so \(\lambda>0\) and
\[
 \int\Theta_i^m=\lambda^{m-1}\int l^{m-1}\Theta_i>0 .
\]
Hence \(d_i=m\).

Consider the map
\[
 Q_i\colon\bigwedge^2\V_x\longrightarrow\mathcal R_x^2,\qquad
 a\wedge b\longmapsto\sum_\nu\frac{a_{t_\nu}b_{t_\nu}}{\langle t_\nu,t_\nu\rangle}.
\]
For holomorphic \(a,b,c\) and \(s\in E_i\), Lemma~\ref{lem:cup-multiplicity}(2) gives \(Q_i(a\wedge b)c_s=0\). Since \(d_i=m\), the \(c_s\) span the cotangent space at a general point. Thus \(Q_i(a\wedge b)=0\) since \(m>2\). The kernel of \(Q_i\) is monodromy invariant, so it contains the primitive summand by irreducibility. Projecting onto the polarization line as in \cite[(4.3)]{HD}, we see that for a fixed nonzero holomorphic \(a\) the \(a_{t_\nu}\) alone span that cotangent space. Hence \(j\ge m\).
\end{proof}

Let \(\Phi\) be any \(H\)-invariant simply laced root system spanning \(W\). Such a system exists by Lemma~\ref{lem:line-roots}, and \(H\) permutes its irreducible components transitively by Lemma~\ref{lem:radon-plane}.

\begin{proposition}\label{prop:exceptional}
Suppose \(\dim Z_s\ge2\) for every \(0\ne s\in\Lambda\). Then
\[
 \Phi=\Phi_0^h,\qquad j=\rk\Phi_0\ge n-1,\qquad jh=k,\qquad
 \Phi_0\in\{\mathrm D_4,\mathrm E_6,\mathrm E_7,\mathrm E_8\}.
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:cup-ranks} to the spans of the irreducible components. Since no \(Z_s\) is a curve, each component has rank \(j\ge m\). In type \(\mathrm D_j\) for \(j\ge5\), the shortest dual vectors determine the coordinate axes. The group \(H\) permutes these axes, so a second application of Lemma~\ref{lem:cup-ranks} gives a curve. For \(\mathrm D_4\) the dual lattice has other shortest vectors and the axes need not be preserved.

For \(\mathrm A_j\) take the projections \(s_i\) of the \(j+1\) coordinate vectors to the hyperplane of coordinate sum zero. As in \cite[proof of Proposition~4.10]{HD}, for holomorphic \(a,b,c\) the three-form \(a_{s_i}b_{s_i}c_{s_i}\) is independent of \(i\) by Lemma~\ref{lem:cup-multiplicity}(2). It wedges to zero with all \(a_{s_i}\), which for \(a\ne0\) span the cotangent space at a general point by \cite[(4.3)]{HD}. Since \(m>3\), the three-form vanishes. Thus each \(s=s_i\) gives \(\dim Z_s=2\) after clearing denominators. Applying Lemma~\ref{lem:cup-multiplicity}(1) as in the same proof gives
\[
 l\eta_s^2=\mu l^2\eta_s,\qquad \eta_s^3=0,\qquad \int\eta_s^2l^{m-2}>0 .
\]
Pairing the first equality with \(l^{m-3}\) gives \(\mu>0\), whereas pairing with \(\eta_s l^{m-4}\) gives \(\mu=0\). Both pairings are defined for \(m=4\).
\end{proof}

\begin{corollary}\label{prop:curve-selection}
If \(n\ge10\) and the discriminant has a divisorial component of degree at least two, there exists \(s\in\Lambda\) with \(\dim Z_s=1\).
\end{corollary}

\begin{proof}
Otherwise Proposition~\ref{prop:exceptional} would give \(9\le n-1\le j\le8\).
\end{proof}

\section{The Surface Cover}\label{sec:reconstruction}
\subsection{Tangent directions}

Fix \(0\ne s\in\Lambda\) such that \(Z_s=e_s(D_x)\) is a curve for general \(x\in U\). We use the construction of \cite[\S5]{HD}. For \(n=5\) the estimate for covers of cones admits an equality case, which we exclude using \(H^3(X,\Q)\).

Let \(G_s\) be the normalization of \(G\) in the cover with fibre \(Hs\). Write \(P_y\subset B\) for the hyperplane corresponding to \(y\in B^\vee\). For a linear subspace \(M\subset B\), write \(M^\perp=\{y\in B^\vee:M\subset P_y\}\). The symplectic form identifies \(\PP(T_0A_x)\) with \(\PP(T_x^*B)\simeq x^\perp\).

\begin{proposition}\label{prop:surface}
There is a dominant rational map \(\psi:G_s\dashrightarrow Y\) to a nondegenerate surface \(Y\subset B^\vee\) with \(\deg Y\ge n-1\). If \(a\) lies over \(L\) and \(\psi(a)\) is defined, then \(L\subset P_{\psi(a)}\). For general \(x\in B\), the restriction over \(\Sigma_x\) is
\[
 \bigl(\PP(T^*_{Z_s}A_x)\bigr)^\nu\dashrightarrow Z_s^\nu
 \xrightarrow{\ z\mapsto T_z Z_s\ }Y\cap x^\perp ,
\]
under Proposition~\ref{prop:evaluation}, where we identify \(T_zA_x\) with \(T_0A_x\) by translation.
\end{proposition}

\begin{proof}
The two-form constructed in the proof of~\cite[Lemma~3.3]{HD} is \(H_s\)-invariant and descends to a smooth model of \(G_s\). By~\eqref{eq:evaluation} and Proposition~\ref{prop:evaluation}, the proof of~\cite[Proposition~5.1]{HD} applies. The differential of \(e_s\) has generic rank one. Since a very general \(A_x\) is simple, the tangent directions span \(x^\perp\).
\end{proof}

Let \(J_Y=\{(y,L):y\in Y,\ L\subset P_y\}\).

\begin{proposition}\label{prop:reconstruction}
There is a finite cover \(\phi:S_0\to Y\) and a birational map over \(J_Y\)
\begin{equation}\label{eq:reconstruction}
 G_s\dashrightarrow J_Y\times_Y S_0
 =\{(z,L):z\in S_0,\ L\subset P_{\phi(z)}\}.
\end{equation}
For a general plane \(P\subset B\), the restriction \(G_s|_{P^\vee}\) is birational to \(S_0\). For a general \(x\in B\), \(G_s|_{\Sigma_x}\) is birational to a \(\PP^{n-2}\)-bundle over \(\phi^{-1}(Y\cap x^\perp)\).
\end{proposition}

\begin{proof}
The Stein factorization in \cite[Proposition~5.2]{HD} gives \(S_0\) as the normalization of \(Y\) in the relative algebraic closure of \(\C(Y)\) in \(\C(G_s)\). The applications of \cite[Lemma~3.1]{HD} require only \(\dim B,\dim P_y\ge2\).
\end{proof}

\subsection{Cohomology of the cover}

Write \(\ell=\deg Y\) and \(e=\deg\phi\). For a general line \(L\), the points of \(Y\cap L^\perp\) partition \(Hs\) into \(\ell\) blocks of size \(e\).

\begin{lemma}[{\cite[Lemma~5.3]{HD}}]\label{lem:contact-pairs}
In a general conormal Gauss fibre of \(Z_s\), the ordered pairs of points in distinct blocks form a single monodromy orbit.
\end{lemma}

\begin{proposition}\label{prop:block-spans}
\begin{enumerate}
\item If \(e=1\), the permutation module \(\Q[Hs]\) is isomorphic to \(\Q\oplus W\). On a smooth projective model \(S\) of \(Y\), one has \(p_g(S)=1\) and an inclusion of Hodge structures \(T\hookrightarrow H^2(S,\Q)\).
\item If \(e>1\), the spans \(W_i\) of the blocks have equal dimension and give
\[
 W=\bigoplus_{i=1}^{\ell} W_i,\qquad W_i\perp W_j\ (i\ne j),
 \qquad k=\ell\dim W_1.
\]
\item If \(e>1\) and \(\dim W_i=1\), then \(e=2\) and \(\ell=k\).
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:contact-pairs}, the inner product of markings from distinct blocks is constant. This gives the assertions about \(\Q[Hs]\) and \(W_i\) by \cite[Proposition~5.4]{HD}.

For \(e=1\) project the normalization \(Y^\nu\) finitely to \(P^\vee\) as in Proposition~\ref{prop:reconstruction}. On the common open set of general lines the direct image of \(\Q\) is \(\Q\oplus\W(1)\). Since finite maps are small, \eqref{eq:planar} gives
\begin{equation}\label{eq:normalization}
 \IH^2(Y^\nu,\Q)\simeq\Q(-1)\oplus T .
\end{equation}
A resolution adds only divisor classes in degree two, which proves (1). For \(e>1\) the markings in each block sum to zero since \(\sum_{t\in Hs}t\in W^H=0\) and the sum in (2) is direct.
\end{proof}

For \(e>1\), let \(S_{\mathrm{Gal}}\to Y\) be the Galois closure of \(S_0\to Y\), with group \(G_\phi\), and let \(\widetilde S\) be an equivariant resolution.

\begin{lemma}\label{lem:block-cohomology}
The setwise stabilizer in \(H\) of the \(i\)-th block acts on \(W_i\) through its quotient \(G_\phi\). This representation of \(G_\phi\) is faithful and absolutely irreducible. There is an inclusion of Hodge structures
\begin{equation}\label{eq:blocks}
 T\hookrightarrow\Hom_{G_\phi}(W_i(1),H^2(\widetilde S,\Q)),
 \qquad
 \dim\Hom_{G_\phi}(W_{i,\C},H^{2,0}(\widetilde S))=1.
\end{equation}
\end{lemma}

\begin{proof}
Since \(J_Y\to Y\) has rational generic fibre, the permutation group on a block is \(G_\phi\). The direct sum in Proposition~\ref{prop:block-spans}(2) and the irreducibility of \(W_\C\) give irreducibility of \(W_{i,\C}\). Finite direct image over a general plane gives, as in \cite[Lemma~5.5]{HD},
\[
 \Hom_{G_\phi}\bigl(W_i(1),\IH^2(S_{\mathrm{Gal}},\Q)\bigr)
 \simeq\IH^2(P^\vee,\W(1))\simeq T .
\]
An equivariant resolution adds only divisor classes in degree two. When \(e=2\), the two markings in each block are opposite and \(\IH^2(S_0,\Q)^-\simeq T\).
\end{proof}

\begin{lemma}\label{lem:cover-curves}
For \(e>1\) let \(E=W_i(1)\). For \(e=1\) take \(G_\phi=1\), \(E=\Q\) and let \(\widetilde S\) be a resolution of \(Y\). Over a dense open subset of \(U\) the pullbacks \(C_x\subset\widetilde S\) of \(Y\cap x^\perp\) form a smooth family of curves.
\begin{enumerate}
\item There is an isomorphism of variations
\[
 \Hom_{G_\phi}(E,H^1(C_x,\Q))\simeq\IH^1(\Sigma_x,\W(1)).
\]
The fixed part on the left is \(\Hom_{G_\phi}(E,H^1(\widetilde S,\Q))\) via restriction.
\item Evaluation induces a morphism from this family to \(A\).
\end{enumerate}
\end{lemma}

\begin{proof}
Apply the proof of \cite[Lemma~5.6]{HD} to the \(\PP^{n-2}\)-bundle of Proposition~\ref{prop:reconstruction}. Evaluation is constant on its general fibres. The global invariant cycle theorem for the hyperplane sections gives the fixed part in (1).
\end{proof}

\subsection{Covers of cones}\label{sec:ruling}

\begin{lemma}[{\cite[Lemma~5.7]{HD}}]\label{lem:cone}
If \(e>1\) and \(\dim W_i\ge2\), then \(Y\subset B^\vee\) is a cone over a nondegenerate curve \(B_0\subset\PP^{n-1}\).
\end{lemma}

\begin{lemma}\label{lem:spin-minimum}
On the very general projective model of Lemma~\ref{lem:projective-model}, let \(r=\dim T=b_2-2\ge12\). Every nonzero rational Hodge substructure \(V'\subset H^3(X,\Q)(1)\) satisfies
\[
 \dim V'\ge 2^{\lfloor(r-1)/2\rfloor}.
\]
\end{lemma}

\begin{proof}
The Hodge group of \(T\) is \(\operatorname{SO}(T)\) by Section~\ref{sec:model}, so the special Mumford--Tate Lie algebra of \(H^2(X,\Q)\) is \(\mathfrak{so}(T)\). By \cite[Proposition~2.38]{GKLR} it acts on \(V'\). Since \(H^{3,0}(X)=0\), the Hodge circle has weights \(1,-1\) on \(V'_\C\). As in \cite[proof of Proposition~6.2]{HD}, the first coordinate of each highest weight is \(1/2\). Dominance and integrality of the differences force all the other coordinates to be \(\pm1/2\). Each summand is therefore a spin or half-spin representation.
\end{proof}

\begin{proposition}\label{prop:no-cone-blocks}
If \(e>1\) and either \(n\ge6\) or \(n=5,\ b_2\ge22\), then \(\dim W_i=1\) for every block.
\end{proposition}

\begin{proof}
Suppose \(e>1\) and \(\dim W_i\ge2\). By Lemma~\ref{lem:cone}, \(Y\) is a cone. Let \(\Gamma\) be the normalization of a hyperplane section avoiding the vertex. After equivariant blowups the ruling gives a morphism \(\widetilde S\to\Gamma\) with general fibre \(F\). For \(E=W_i(1)\) write
\[
 2u=\dim\Hom_{G_\phi}(E,H^1(\widetilde S,\Q)),\qquad
 2a=\dim\Hom_{G_\phi}(E,H^1(F,\Q)).
\]
By the calculation on a ruling in \cite[proof of Proposition~5.8]{HD}, \(a\ge1\) and restriction gives \(u\le a\). Combining the same calculation with Lemma~\ref{lem:cover-curves} and Proposition~\ref{prop:star}, we obtain
\[
 (2g(\Gamma)-2)\dim E+(2a+\dim E)\ell
 \le\dim\Hom_{G_\phi}(E,H^1(C_x,\Q))\le2n+2u .
\]
Since \(\ell=\deg Y\ge n-1\),
\[
 2n\ge(2n-4)a+(n-3)\dim E+2(a-u)\ge4n-10 .
\]
Thus \(n=5\) and \(a=u=1\). As \(\V\) has no fixed vectors, the fixed part in Lemma~\ref{lem:cover-curves} embeds by Proposition~\ref{prop:star} and the decomposition theorem into
\[
 \IH^2(B,\V)(1)\hookrightarrow H^3(X,\Q)(1).
\]
Its dimension is two, contradicting Lemma~\ref{lem:spin-minimum} since \(b_2\ge22\) for the tenfolds under consideration.
\end{proof}

\subsection{Jacobians and Prym varieties}

Let \(\eta\) be the generic point of \(B\) and \(K=\C(B)\) its function field. The generic fibre \(X_\eta\) is a torsor under \(A_\eta\). For a smooth projective curve \(C/K\) let \(J(C)=\operatorname{Pic}^0(C)\), and for a double cover \(C'\to C\) of such curves write \(\operatorname{Prym}(C'/C)=\ker(\operatorname{Nm}_{C'/C})^0\).

Suppose \(Z_s\) is a curve and let \(\phi\colon S_0\to Y\) be the cover of Proposition~\ref{prop:reconstruction}. Write \(e=\deg\phi\) and let \(S\to S_0\) be a projective resolution, equivariant if \(e=2\).

Denote the pullback to \(S_K\) of the generic hyperplane section of \(Y\) by \(C\) if \(e=1\) and by \(C'\) if \(e=2\). In the latter case, let \(\iota\) be the involution on \(S\) and write \(C=C'/\iota\). Let \(J_0\) be the image of \((1-\iota^*)\operatorname{Pic}^0(S)_K\) under restriction to \(C'\).

\begin{theorem}\label{thm:surface-cover}
If \(n\ge6\), or if \(n=5\) and \(b_2\ge22\), then \(e\le2\). For all \(n\ge4\) we have the following.
\begin{enumerate}
\item If \(e=1\), then
\[
 p_g(S)=1,\qquad g(C)=n+h^{1,0}(S),\qquad
 T\hookrightarrow H^2(S,\Q).
\]
Evaluation induces a \(K\)-isogeny
\[
 \ker\bigl(J(C)\longrightarrow\operatorname{Alb}(S)_K\bigr)^0
 \longrightarrow A_\eta .
\]
\item If \(e=2\), then
\[
 h^{2,0}(S)^-=1,\qquad g(C')-g(C)=n+h^{1,0}(S)^-,
\]
\[
 T\hookrightarrow H^2(S,\Q)^-,\qquad H^1(S,\Q)^-\hookrightarrow H^3(X,\Q)(1).
\]
Evaluation induces a \(K\)-isogeny
\[
 \operatorname{Prym}(C'/C)/J_0\longrightarrow A_\eta .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
We follow \cite[Theorem~5.9]{HD}. For \(n\ge5\) in the range of Section~\ref{sec:model}, Propositions~\ref{prop:no-cone-blocks} and~\ref{prop:block-spans}(3) give \(e=2\) whenever \(e>1\).

In degree one, Proposition~\ref{prop:block-spans}(1) gives \(p_g(S)=1\) and \(T\hookrightarrow H^2(S,\Q)\). In degree two, the markings in each block sum to zero by the proof of Proposition~\ref{prop:block-spans}, so the block is \(\{t,-t\}\). The action on \(W_i\) is the sign representation. Lemma~\ref{lem:block-cohomology} gives \(h^{2,0}(S)^-=1\) and \(T\hookrightarrow H^2(S,\Q)^-\).

In both cases \(S_0\) is already the Galois closure over \(Y\). For general \(x\in U\), denote the corresponding smooth curves by \(C_x\) and, in degree two, \(C'_x\). Lemma~\ref{lem:cover-curves} gives
\[
\begin{array}{c|cc}
 & \IH^1(\Sigma_x,\W(1)) & \text{fixed part}\\ \hline
 e=1 & H^1(C_x,\Q) & H^1(S,\Q)\\
 e=2 & H^1(C'_x,\Q)^- & H^1(S,\Q)^-
\end{array}
\]
By \eqref{eq:reconstruction}, in degree two the involution exchanges \(t\) and \(-t\), so the evaluation changes sign under \(\iota\). In either case its image generates \(A_x\) up to translation for very general \(x\), since \(A_x\) is simple by Lemma~\ref{lem:monodromy} and the evaluation is nonconstant. Pullback embeds \(\V\) in the indicated variation. By Proposition~\ref{prop:star} and the irreducibility of \(\V\), its complement is constant. Hence
\[
 \begin{aligned}
 H^1(C_x,\Q)&\simeq H^1(S,\Q)\oplus\V_x &&(e=1),\\
 H^1(C'_x,\Q)^-&\simeq H^1(S,\Q)^-\oplus\V_x &&(e=2).
 \end{aligned}
\]
This proves both genus formulas. In degree two, Proposition~\ref{prop:star} and the decomposition theorem for \(X\to B\) give
\[
 H^1(S,\Q)^-\hookrightarrow \IH^2(B,\V)(1)\hookrightarrow H^3(X,\Q)(1).
\]

Let \(a\) denote evaluation on the generic curve, \(C\) in degree one and \(C'\) in degree two. The induced homomorphism \(a_*\) from its Jacobian to \(A_\eta\) is given on degree-zero divisors over \(\overline K\) by
\[
 \Bigl[\sum_j m_j p_j\Bigr]\longmapsto\sum_j m_j a(p_j).
\]
This formula is independent of a base point and commutes with the Galois action. Since pullback on \(H^1\) is injective over the smooth open set, \(a_*\) is surjective. Its restriction to the constant part is zero, since otherwise \(\V\) would admit a nonzero map to a constant local system over a dense open subset of \(U\), contrary to Lemma~\ref{lem:monodromy}.

In degree one the map \(J(C)\to\operatorname{Alb}(S)_K\) is dual to restriction, which has finite kernel by Lemma~\ref{lem:cover-curves}. The principal polarization on \(J(C)\) makes the connected kernel complementary up to isogeny to the image of \(\operatorname{Pic}^0(S)_K\). The connected kernel thus maps onto \(A_\eta\) and has dimension \(n\).

In degree two, \(a_*(1-\iota^*)=2a_*\), so the Prym maps onto \(A_\eta\). Since \(J_0\) is connected and contained in \(\ker\operatorname{Nm}_{C'/C}\), it lies in \(\operatorname{Prym}(C'/C)\). Restriction is injective on \(H^1(S,\Q)^-\) by Lemma~\ref{lem:cover-curves}, hence also on \(H^1(S,\mathcal O_S)^-\). Thus \(\dim J_0=h^{1,0}(S)^-\). Since \(a_*(J_0)=0\), it induces a surjection from \(\operatorname{Prym}(C'/C)/J_0\) onto \(A_\eta\), and both have dimension \(n\).
\end{proof}

\section{Intersections of Discriminant Hyperplanes}\label{sec:b22-vertices}

Assume \(b_2=22\) and take the very general member of Lemma~\ref{lem:projective-model}. At an intersection of discriminant hyperplanes we use the periods of the translation group to count the local branches of the discriminant.

\subsection{Periods of the translation group}

For \(s\in B\), let \(G_s\) be the connected subgroup of \(\operatorname{Aut}(X_s)\) with Lie algebra \(T_s^*B\) obtained by taking the closure of translations on a general line through \(s\), as in the proof of Lemma~\ref{lem:hyperplane-translation}. If \(s\) belongs to an intersection line \(F\) as in Lemma~\ref{lem:hyperplane-translation}, then \(G_s=\mathcal H_s^\circ\) by equality of Lie algebras. Write
\[
 \Gamma_s=\ker\bigl(\exp_s:T_s^*B\longrightarrow G_s\bigr)
           \simeq H_1(G_s,\Z).
\]
For \(x\in U\) we have \(\Gamma_x=M=H_1(X_x,\Z)\). Let \(E\) be an alternating form induced on \(M\) by an ample class of \(X\).

\begin{lemma}\label{b22:periods}
Each \(\alpha\in\Gamma_s\) extends uniquely to a germ at \(s\) of a holomorphic one-form whose value at \(t\) belongs to \(\Gamma_t\). On a sufficiently small ball \(O\) about \(s\), extension gives a primitive embedding
\[
 \Gamma_s\hookrightarrow M^{\pi_1(O\cap U,x)}\subset M .
\]
If a subtorus \(D\subset G_s\) has a fixed point on \(X_s\), then
\[
 E(H_1(D,\Z),\Gamma_s)=0.
\]
\end{lemma}

\begin{proof}
The commuting Hamiltonian vector fields of local base coordinates are complete on the compact fibres. Their flows define a holomorphic map
\[
 \Phi:T^*B\longrightarrow\operatorname{Aut}_{X/B}^{\rm an}
\]
over the coordinate neighbourhood. The graphs of the automorphisms form a flat analytic family, since \(f\) is flat. In a fixed projective embedding of \(X\times X\), the spaces of equations of the graphs in sufficiently high degree vary holomorphically by cohomology and base change. These are the Grassmannian coordinates of the Hilbert scheme, and the graphs lie in its relative automorphism locus. On each scheme-theoretic fibre the differential is the Hamiltonian inclusion of \(T_s^*B\), so the homomorphism is \(\exp_s\) followed by inclusion.

Choose \(n\) local functions near the identity over \(s\), zero on the identity section, with independent differentials on \(T_s^*B\). Their composites with \(\Phi\) have invertible vertical differential at \((s,\alpha)\), as at \((s,0)\). The implicit function theorem gives a unique section germ through \(\alpha\) on which they vanish.

On each general line through \(s\) this germ is a period. Indeed, the closure of the translation group on such a line is smooth with the prescribed Lie algebra by \cite[Proposition~2.42 and Theorem~4.8]{KimAut}, and its relative exponential extends \(\alpha\) to a period along the line. Thus the image of the germ under \(\Phi\) agrees with the identity on all general line germs, hence everywhere by Taylor expansion.

Extend a basis of \(\Gamma_s\) to a common ball \(O\). Over \(O\cap U\) periods are flat sections. If an extended period vanishes at one smooth value, it vanishes throughout \(O\cap U\) and hence at \(s\). If it is divisible there by a positive integer \(a\), its quotient by \(a\) is a period throughout \(O\cap U\) and again at \(s\), by continuity. This proves primitivity in \(M\).

For \(\alpha\in H_1(D,\Z)\) and \(\beta\in\Gamma_s\), act on a point of a nearby smooth fibre by the two extended circles. The integral of a smooth representative of the ample class over this torus is \(E(\alpha,\beta)\). Let the point tend to a fixed point of \(D\), possible by flatness. The orbit maps converge smoothly in the circle parameters and the limiting map factors through one circle. Thus the integral is zero.
\end{proof}

\begin{lemma}\label{lem:two-invariants}
Let \(s\) be a general point of an irreducible subvariety \(Z\subset B\) of codimension \(c\). For a sufficiently small ball \(O\) about \(s\) and \(x\in O\cap U\),
\[
 \rk H_1(X_x,\Z)^{\pi_1(O\cap U,x)}\ge 2n-2c.
\]
\end{lemma}

\begin{proof}
We claim that
\[
 \operatorname{Lie}G_s^{\mathrm{aff}}\subset N^*_{Z/B,s}.
\]
Apply the construction of \(G_s\) over \(\C(Z)\) to a general line through the generic point of \(Z\). After a finite extension choose a point of the fibre and split the connected affine subgroup into copies of \(\mathbb G_a\) and \(\mathbb G_m\). Each orbit gives a rational map
\[
 \PP^1\times Z'\dashrightarrow X
\]
for a smooth projective model \(Z'\) of the extension. The pullback of \(\sigma\) extends across the indeterminacy locus and comes from \(Z'\). If \(\xi\) generates the chosen one-parameter subgroup, then \(\sigma(v_\xi,-)\) vanishes on the image of \(TZ'\) under the differential of the orbit map. Since \(\iota_{v_\xi}\sigma=f^*\xi\), this gives \(\xi|_{TZ}=0\).

Spreading out the group and its Chevalley sequence over a dense open subset gives the claim at general \(s\). Thus \(\dim(G_s/G_s^{\mathrm{aff}})\ge n-c\). The period group of \(G_s\) has rank at least \(2n-2c\) by the homotopy sequence of the quotient. Lemma~\ref{b22:periods} proves the assertion.
\end{proof}

\subsection{Elliptic curves on the intersection lines}

Let \(h\) be the dimension of the span of the equations of the discriminant hyperplanes. On a general line \(L\), write
\[
 N_*=\sum_{s\in L\cap\Delta_*}\rk(T_s-1),
\]
where \(\Delta_*\) is the union of the divisorial components of the discriminant of degree at least two. The hyperplane components contribute \(\kappa_L-N_*\) to the ramification along \(L\).

\begin{proposition}\label{b22:vertices}
For a very general choice of period,
\[
 \begin{array}{lll}
 h\le n &\Longrightarrow& N_*\ge2n+22,\\
 h=n+1 &\Longrightarrow& \kappa_L-N_*\le n+23 .
 \end{array}
\]
If \(h\ge n\), the hyperplanes are in linear general position and the general fibre over each of them has type \(\mathrm I\). In all cases \(N_*>0\).
\end{proposition}

\begin{lemma}\label{b22:elliptic}
Let \(F\) be as in Lemma~\ref{lem:hyperplane-translation}. For a very general choice of period, the elliptic surface \(S_F\) of Proposition~\ref{prop:hyperplanes} is a K3 surface with \(24\) singular fibres, all of type \(\mathrm I_1\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:elliptic-trace} and Proposition~\ref{prop:hyperplanes}, \(S=S_F\) has a section, trivial canonical bundle and a Hodge embedding \(T\hookrightarrow H^2(S,\Q)\). By Noether's formula,
\[
 20=\dim T\le b_2(S)=22-8q(S).
\]
Thus \(q(S)=0\) and \(S\) is a K3 surface. The orthogonal complement of the image is of type \((1,1)\), and all algebraic classes are orthogonal to \(T\) by simplicity. Thus
\[
 T\simeq H^2_{\rm tr}(S,\Q),\qquad \rho(S)=2.
\]

The fibre and the section span \(\NS(S)_\Q\), so every fibre is irreducible. The Weierstrass equation has coefficients
\[
 (a,b)\in H^0(\PP^1,\mathcal O(8))\oplus H^0(\PP^1,\mathcal O(12)),
 \qquad \Delta=4a^3+27b^2
\]
by \cite[\S\S4.10 and 12.7]{SchuettShioda}. The locus where \(\Delta\) has a repeated zero is closed in the \(22\)-dimensional parameter space. It is proper since \(4u^{24}+27v^{24}\) has only simple zeros. The Weierstrass model is smooth in the absence of reducible fibres. Changes of base coordinates and Weierstrass scaling have orbits of dimension four, since K3 surfaces have no nonzero vector fields. Thus the marked periods of surfaces with a repeated discriminant zero vary in dimension at most \(21-4=17\).

The periods of \(X\) vary in dimension \(b_2-4=18\). For each of the countably many markings, sublattices and rational identifications of \(T\) above, the exceptional periods pull back to a set of smaller dimension. We can avoid them simultaneously by covering the parameter strata by countably many compact subsets of marked analytic charts and applying Baire's theorem. This choice works for every such \(F\). Thus the discriminant has \(24\) simple zeros.
\end{proof}

\subsection{Local monodromy at an intersection point}

Let \(H_1,\ldots,H_n\) be discriminant hyperplanes with independent equations. Write
\[
 p=\bigcap_i H_i,\qquad F_i=\bigcap_{j\ne i} H_j .
\]
Denote the elliptic quotient on \(F_i\) by \(E_i\) and its N\'eron model by \(\mathcal N_i\).

\begin{lemma}\label{b22:quotient}
The group \(G_p\) is a torus and \(\Pi=\Gamma_p\subset M\) is Lagrangian. The maps \(G_p\to(\mathcal N_i)_p^\circ\) are characters \(\chi_i:G_p\to\mathbb G_m\) with independent differentials. For
\[
 K_i=\ker\bigl((\chi_i)_*:\Pi\longrightarrow\Z\bigr)
\]
and \(s\in F_i\setminus\{p\}\) sufficiently close to \(p\), there is an integral isomorphism
\[
 K_i^\perp/K_i\simeq H_1(E_{i,s},\Z).
\]
Here \(K_i^\perp\) is taken in \(M\). Monodromy about \(p\) on the right corresponds on the left to transport along a small perturbation into \(U\) of the same circle.
\end{lemma}

\begin{proof}
Each conormal to \(H_i\) at \(p\) belongs to \(\operatorname{Lie}G_p^{\mathrm{aff}}\) by the stabilizer argument of Lemma~\ref{lem:hyperplane-translation}. Thus \(G_p\) is affine. The differential of the quotient map on \(F_i\) is restriction of one-forms followed by the isomorphism
\[
 \Omega_{F_i}^1\xrightarrow{\ \sim\ }\operatorname{Lie}\mathcal N_i
\]
in the proof of Proposition~\ref{prop:hyperplanes}. Hence it is surjective at \(p\). An affine commutative group has trivial image in an elliptic curve, so \(E_i\) has bad reduction at \(p\). By Lemma~\ref{b22:elliptic} the special identity component is \(\mathbb G_m\).

The \(n\) differentials are independent since the \(T_pF_i\) span \(T_pB\). Thus \((\chi_1,\ldots,\chi_n):G_p\to\mathbb G_m^n\) is an isogeny and \(G_p\) is a torus. It has a fixed point on the projective fibre by successively taking limits under commuting one-parameter subgroups. Lemma~\ref{b22:periods} gives the Lagrangian assertion.

Fix \(i\) and write \(K=K_i\). The kernel of the morphism to \(\mathcal N_i\) is smooth along the identity by surjectivity of the differential. The period lattice of the identity component of the kernel at \(p\) is \(K\). The relative exponential extends a basis of \(K\) in the smooth kernel. By uniqueness these are the restrictions of the periods from Lemma~\ref{b22:periods}. For \(s\) in a small punctured disc in \(F_i\) the generic Chevalley sequence spreads out to
\[
 1\longrightarrow A_s\longrightarrow G_s\longrightarrow E_{i,s}\longrightarrow1
\]
with \(A_s\) connected affine of dimension \(n-1\). The \(n-1\) periods in its Lie algebra remain complex linearly independent near \(p\), so \(A_s\) is a torus. The homotopy sequence gives
\[
 0\longrightarrow H_1(A_s,\Z)\longrightarrow \Gamma_s
  \longrightarrow H_1(E_{i,s},\Z)\longrightarrow0.
\]
The kernel \(K=\ker((\chi_i)_*:\Pi\to\Z)\) is primitive in \(\Pi\), and \(\Pi\) is primitive in \(M\) by Lemma~\ref{b22:periods}. Thus \(K\subset H_1(A_s,\Z)\) is an equality, since both have rank \(n-1\). Applying the same lemma to the torus \(A_s\), which has a fixed point, we obtain
\[
 \Gamma_s\subseteq K^\perp,\qquad
 \rk\Gamma_s=n+1=\rk K^\perp .
\]
By Lemma~\ref{b22:periods}, \(\Gamma_s\) is primitive in \(M\), so \(\Gamma_s=K^\perp\).

These identifications commute with transport. Over the punctured disc the tori and elliptic curves have locally constant period lattices. Local bases for \(\Gamma_s\) are obtained by lifting periods of the elliptic curve to the Lie algebra and correcting their exponentials by local logarithms in \(A_s\), then adjoining the torus periods. By uniqueness in Lemma~\ref{b22:periods}, the transition matrices of these bases still agree after extension near each point of the circle.

A finite covering of the circle by these neighbourhoods gives the assertion for sufficiently small perturbations.
\end{proof}

\begin{lemma}\label{b22:branches}
The divisorial branches at \(p\) are precisely \(H_1,\ldots,H_n\), all of type \(\mathrm I\).
\end{lemma}

\begin{proof}
Local monodromy fixes \(\Pi\) pointwise, so in a rational symplectic basis adapted to \(\Pi\) it acts by commuting unipotent shears. By Lemma~\ref{lem:local-monodromy}, each reduced analytic branch \(D\) through \(p\) has type \(\mathrm I\) and a positive meridian acts by
\[
 T_D(x)=x+c_D E(v_D,x)v_D,\qquad 0\ne v_D\in\Pi
\]
with \(v_D\) primitive. The nonzero \(c_D\) have the same sign. Indeed, the normalized period matrix on the universal cover of a transverse punctured disc satisfies \(\tau(w+1)=\tau(w)+B_D\) with \(B_D\) real symmetric. For \(u\in\mathbb R^n\) the Cauchy--Riemann equations give
\[
 \frac{d}{dy}\int_0^1\Im\bigl(u^{\mathsf t}\tau(x+\mathrm i y)u\bigr)\,dx
    =u^{\mathsf t}B_Du.
\]
The integral is nonnegative for all large \(y\), so \(B_D\) is positive semidefinite. In the common basis \(B_D\) is \(c_Dv_Dv_D^{\mathsf t}\) up to the same sign convention for all \(D\).

If \(D\) contains \(F_i\) as a germ, take its meridian near \(s\ne p\) on \(F_i\). It fixes \(\Gamma_s=K_i^\perp\) pointwise. Since local monodromy commutes, changing the path to this meridian does not change its action. Hence
\[
 D\supset F_i\Longrightarrow v_D\in K_i,\qquad
 v_{H_i}\in\bigcap_{j\ne i}K_j,\qquad v_{H_i}\notin K_i,
\]
where the last assertion uses \(\bigcap_i K_i=0\).

On \(K_i^\perp/K_i\) the line \(\Pi/K_i\) is primitive. Complete its generator to an integral basis. The induced matrices are
\[
 \begin{pmatrix}1&a_D\\0&1\end{pmatrix},
 \qquad a_D\in\Z,\qquad a_D=0\ \Longleftrightarrow\ v_D\in K_i .
\]
The nonzero coefficients \(a_D\) have the same sign, since they are \(c_D\) times the square of the coefficient of \(v_D\bmod K_i\) times a common nonzero pairing.

For \(D\not\supset F_i\) the winding number of the perturbed circle of Lemma~\ref{b22:quotient} about \(D\) is its intersection multiplicity \(m_D\) with \(F_i\) at \(p\). This follows by restricting a reduced local equation to \(F_i\). The monodromy is the product of the meridians with these winding numbers, since the action is abelian and a spanning disc can be made transverse to the smooth parts of the divisors, avoiding strata of higher codimension. Branches containing \(F_i\) act trivially on the quotient.

The fibre at \(p\) has type \(\mathrm I_1\) by Lemmas~\ref{b22:elliptic} and~\ref{b22:quotient}, so its monodromy is a primitive shear. Thus
\[
 1=\left|\sum_{D\not\supset F_i}m_Da_D\right|
 =\sum_{D\not\supset F_i}m_D|a_D|\ge m_{H_i}|a_{H_i}|\ge1 .
\]
An additional branch \(D\) would have \(v_D\in K_i\) for every \(i\), contrary to \(\bigcap_i K_i=0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{b22:vertices}]
For \(1\le h\le n\) take \(s\) general in the common intersection of the hyperplanes. Let \(L'\) join \(s\) to a very general \(x\in U\), and let \(T_s\) be the monodromy at \(s\) on \(L'\). By Lemma~\ref{lem:special-line},
\[
 4n+b_2-2\le\sum_{z\in L'\setminus U}\rk(T_z-1).
\]
All intersections away from \(s\) are with components of degree at least two. Perturbing \(L'\) to a general line gives
\[
 N_*\ge 4n+b_2-2-\rk(T_s-1).
\]
If \(h<n\), the local invariant space has dimension at least \(2(n-h)\) by Lemma~\ref{lem:two-invariants}. If \(h=n\), it contains the rank \(n\) lattice of Lemma~\ref{b22:quotient}. Thus \(\rk(T_s-1)\le2n-2\). For \(h=0\) one has \(N_*=\kappa_L\ge4n+b_2-2\).

Suppose \(h\ge n\). Each hyperplane occurs in an independent set of \(n\) hyperplanes and hence has type \(\mathrm I\). Let \(\mathcal S\) be the set of their projective equations, so that
\[
 |\mathcal S|=\kappa_L-N_* .
\]
Given a minimal linear dependence among at most \(n+1\) equations, omit one and complete the others to \(n\) independent equations. The omitted hyperplane would contain their common point. This contradicts Lemma~\ref{b22:branches}. Hence the hyperplanes are in linear general position. On the intersection line of any \(n-1\) of them, all the others give distinct points of bad reduction. Therefore \(|\mathcal S|\le(n-1)+24\), and for \(h=n\) we have \(|\mathcal S|=n\).

Since \(\kappa_L\ge4n+20>n+23\) by \eqref{eq:budget}, we have \(N_*>0\) in both cases.
\end{proof}

\section{The Integral Parabolic Lattice}\label{sec:arith-integral}

In this section and Section~\ref{sec:estimates} assume \(4\le n\le9\) and \(b_2\ge22\). Let \(\ell=L_X\) be the primitive class chosen in Lemma~\ref{lem:arith-choice}. Take a very general member of the family in Lemma~\ref{lem:projective-model} and write \(q=q_X\) and \(d=\operatorname{div}_q(\ell)\). For a general line \(L\), Proposition~\ref{prop:line-cohomology} gives
\[
 r=b_2-2,\qquad k=\dim W,\qquad C=\kappa_L=4n+r+k\le12n+11.
\]
Each \(s\in L\setminus U\) contributes \(\rk(T_s-1)\) positive integers, which we call the local weights. Lemma~\ref{lem:arith-weights} expresses their sum in terms of \(\int_X\sqrt{\operatorname{td}(X)}\) and the degree of the fibre polarization. Lemma~\ref{lem:arith-matrix} relates their product to the determinant of the integral parabolic pairing.

By Propositions~\ref{prop:hyperplanes} and~\ref{b22:vertices} the discriminant has a component of degree at least two. For \(b_2\ge23\) the discriminant hyperplanes have a common point, whereas for \(b_2=22\) we shall also need the case where they have none.

\subsection{The polarization on a smooth fibre}

Let \(\V_\Z=R^1(f_U)_*\Z\). For \(x\in L^\circ\) write
\[
 V=(\V_\Z)_x,\qquad M=V^\vee=H_1(X_x,\Z).
\]
Let \(E\in H^2(X_x,\Z)\) be the primitive polarization on the ray generated by the restriction of an ample class on \(X\). We use the same letter for the alternating form on \(M\). The degree \(P=\int_{X_x}E^n/n!\) is the product of its elementary divisors. Let \(c\) be the normalized Fujiki constant, so that
\[
 \int_X u^{2n}=(2n-1)!!\,c\,q(u)^n .
\]

\begin{lemma}\label{lem:arith-fujiki}
For the inclusion \(\iota_x\colon X_x\hookrightarrow X\), consider the restriction map
\[
 \iota_x^*\colon H^2(X,\Z)\longrightarrow H^2(X_x,\Z).
\]
\begin{enumerate}
\item For some \(m\in\Z_{>0}\),
\[
 \ker\iota_x^*=\ell^\perp,\qquad \im\iota_x^*=\Z mE.
\]
For every \(\beta\in H^2(X,\Z)\) with \(q(\beta,\ell)=d\), we have \(\iota_x^*\beta=mE\).
\item For \(K=2^{v_2(n!)}(2n-1)!!\), we have
\[
 c=P(m/d)^n,\qquad Kc\in\Z.
\]
If \(v_2(c)\le0\), then \(q\) is even.
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(X_x\) is Lagrangian and \(T\) is simple, \(\iota_x^*T=0\). Also \(\iota_x^*\ell=0\). As \(\rho(X)=2\), we have
\[
 \ell^\perp_\Q=\Q\ell+T\subset\ker(\iota_x^*\otimes\Q).
\]
Equality follows because an ample class restricts nontrivially to \(X_x\). Its positive pairing with \(\ell\) determines the sign of \(\iota_x^*\beta\). Polarizing the Fujiki relation gives
\[
 Pm^n=\frac1{n!}\int_X\beta^n\ell^n=c d^n .
\]
At each odd prime \(p\), primitivity of the bilinear form gives an integral class of unit square modulo \(p\), by polarization. Hence \((2n-1)!!\,c\) is integral at \(p\).

For every integral class \(u\) of degree two, the Wu and Cartan formulas give
\[
 \int_X u^{2n}\equiv \int_X\operatorname{Sq}^2(u^{2n-1})
 =\int_X w_2(X)u^{2n-1}=0\pmod 2 ,
\]
since \(c_1(X)=0\). If \(q\) is odd this implies \(v_2(c)\ge1\). If \(q\) is even, choose \(u,v\) with \(q(u,v)\) odd. Then
\[
 \frac{\int_X u^nv^n}{n!c}
 =\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}i
 \left(\frac{q(u)q(v)}4\right)^i q(u,v)^{n-2i}
\]
is odd, since the central binomial coefficient is even for \(i>0\). Thus \(n!c\in\Z_2\), as required.
\end{proof}

Choose a rational ample class \(\theta\) on \(X\) with \(\iota_x^*\theta=E\). For each \(s\in L\setminus U\) write \(g_s=T_s\) on \(V\), and use the same symbol for the contragredient action on \(M\). Write
\[
 M_s=M\cap\im(g_s-1)_{M_\Q}.
\]
In type \(\mathrm I\), choose a generator \(v\) of \(M_s\). Write \(E(v,M)=\delta\Z\) with \(\delta>0\), and let \(k_s\) be the nonzero invariant factor of \(g_s-1\) on \(M\). In the other types \(M_s\) has rank two. Denote by \(a_0\) the positive elementary divisor of \(E|_{M_s}\).

\subsection{Local weights and the Todd class}
For \(s\in L\setminus U\), we define the local weights according to the type of \(X_s\).
\[
\begin{array}{c|cccc}
 \text{Fibre type}&\mathrm I&\mathrm{II}&\mathrm{III}&\mathrm{IV}\\ \hline
 \text{Weights}&Pk_s/\delta&P/a_0,\ P/a_0&P/a_0,\ 2P/a_0&P/a_0,\ 3P/a_0
\end{array}
\]
Write \(y_1,\ldots,y_C\) for these weights, \(S=\sum_i y_i\) and \(\tau=\int_X\sqrt{\operatorname{td}(X)}\).

\begin{lemma}\label{lem:arith-weights}
Each \(y_i\) is a positive integer dividing \(Pm\), and
\begin{equation}\label{eq:arith-sum}
 S^n=24^n n!\,P^{n-1}\tau .
\end{equation}
\end{lemma}

\begin{proof}
For an \(a\)-fold \(Z\), write \(\deg_\theta Z=\int_Z\theta^a/a!\). We use the transverse models of \cite[Theorems~5.1.1, 5.2.1, 5.3.2 and Propositions~6.2.1, 6.2.2]{Kim}. By Bertini and adjunction \(X_L\) is smooth and \(K_{X_L/L}\simeq f_L^*\mathcal O_L(n+1)\). By Lemma~\ref{lem:local-monodromy} the fibres over \(L\) are reduced, so there are local sections through their smooth points.

Over a neighbourhood of \(L\), the smooth locus of \(f\) is a torsor under the group of translations, whose fibres have affine part of dimension at most one by \cite[Theorems~4.7 and 5.2]{KimAut}. On a transverse trait a section identifies the torsor with this group, which maps to the N\'eron model.

Conversely, the identity component of the N\'eron model acts freely on the smooth locus by \cite[Theorem~2.1.5 and Proposition~2.1.6]{Kim}. The orbit map of the section and the map to the N\'eron model are inverse on the identity components since they are inverse on the generic fibre. Thus the transverse fibration is \(\delta\)-regular.

Take \(\beta\) as in Lemma~\ref{lem:arith-fujiki}. Then \(\beta-m\theta\in\Q\ell+T\). On any resolution \(Z\) of a component of \(X_s\), we have
\[
 \beta|_Z=m\theta|_Z,
\]
since \(\ell|_Z=0\) and the simplicity of \(T\) and the Lagrangian property give \(T|_Z=0\).

All components of \(X_s\) have the same degree with respect to \(\theta\). Indeed, the class of a prime divisor above a discriminant component belongs to
\[
 \NS(X)_\Q\cap\ell^\perp_\Q=\Q\ell.
\]
If two such divisors met over the general point, one would cut out a nonzero effective Cartier divisor on a fibre component in the other, contrary to its zero intersection with \(\theta^{n-1}\). By connectedness and equidimensionality there is only one prime divisor over the discriminant component. The components of its geometric generic fibre are conjugate, so their degrees agree.

In type \(\mathrm I\) the fibre consists of a cycle of \(k_s\) ruled varieties over an abelian variety \(A_0\), with the two boundary sections glued by translations. The number of components equals the order of the N\'eron component group. For a prime \(p\), the invariant group
\[
 (M\otimes\Q_p/\Z_p)^{g_s}
\]
modulo its maximal divisible subgroup has order \(p^{v_p(k_s)}\) by the Smith normal form of \(g_s-1\). It is the \(p\)-primary component group. Indeed, invariant torsion sections extend to the N\'eron model, and special torsion points lift uniquely by \'etaleness of multiplication by powers of \(p\). The identity component is divisible and every \(p\)-primary component contains a \(p\)-power torsion point.

The relative exponential map extends periods of the special identity component to invariant periods on nearby fibres. This identifies its period lattice with
\[
 M^{g_s}=v^{\perp_E}.
\]
Indeed, a compatible sequence of \(p\)-power torsion points lies in the identity component, since the component group is finite. Hence the map on periods is an isomorphism after tensoring with \(\Z_p\) for every \(p\), by the identification on Tate modules above. The pairing induced by \(\theta\) is the restriction of \(E\), by transport of the real tori parametrized by pairs of periods.

On each normalized component \(\PP(\mathcal O\oplus\mathcal N)\) we have \(\mathcal N\in\operatorname{Pic}^0(A_0)\). The relative hyperplane class has square zero and restricts to zero on the open semiabelian orbit and on both boundary sections. Thus the pairing on the open group comes from the boundary polarization. Its radical is \(\Z v\). Expanding the Pfaffian along \(v\) gives
\[
 H_1(A_0,\Z)\simeq v^{\perp_E}/\Z v,\qquad P=\delta\deg_\theta A_0 .
\]
The singular locus of \(X_s\) consists of \(k_s\) copies of \(A_0\).

Let \(t\) be the degree of \(\beta\) on a ruling. It is a positive integer, common to the components by equality of their degrees and the formula for the relative hyperplane class. Summing over the components gives
\[
 Pm^n=k_s t\,m^{n-1} P/\delta,\qquad k_s t=m\delta .
\]
Thus \(Pk_s/\delta=Pm/t\), and \(\delta\mid P\) by the Pfaffian expansion.

For types \(\mathrm{II},\mathrm{III},\mathrm{IV}\) let \(u=1,2,3\), respectively. The original central fibre and the special fibre after base change to good reduction are, respectively,
\[
 (C_0\times A_0)/J_0,\qquad (E_0\times A_0)/J_0,
\]
where \(C_0\) is the Kodaira curve, \(E_0\) is an elliptic curve and \(J_0\) acts by translations on \(A_0\). In the second quotient \(J_0\) embeds in both factors. Thus \(E_0\) embeds in the quotient and its first integral homology identifies with \(M_s\).

Inertia acts trivially on \(A_0\) and without invariants on \(H^1(E_0,\Q)\), so the two factors are orthogonal. Taking degrees under the isogeny \(E_0\times A_0\to(E_0\times A_0)/J_0\) gives
\[
  a_0\deg_\theta A_0=|J_0|P ,
\]
where we use the specialization of the polarization on the fibre with good reduction.

Before taking the quotient by \(J_0\), extend the pullback of an integral multiple of \(\theta\) from the generic fibre to the smooth proper model after base change. Pull this extension back along the N\'eron morphism from the base change of the smooth identity component of the original covering model. The two line bundles there differ by a divisor supported on the irreducible special fibre, hence agree numerically on that fibre.

The map from \(\mathbb G_a\times A_0\) to \(E_0\times A_0\) identifies \(A_0\) with the fixed factor by \cite[(6.2.6) and \S6.2.1]{Kim}. The restrictions to the copies of \(A_0\) over points of the connected curve \(C_0\) are numerically equivalent. Thus the reduced singular locus \(A_0/J_0\) of \(X_s\) has \(\theta\)-degree \(P/a_0\).

The normalization of \(C_0\times A_0\) is the disjoint union of \(u\) copies of \(\PP^1\times A_0\). A nontrivial \(J_0\) has order \(u\) and permutes these components transitively by \cite[Theorem~5.2.1 and Table~3]{Kim}. In either case the components map to their images with equal degrees. As above the degree \(t\) of \(\beta\) on a ruling is a common positive integer. Hence
\[
 |J_0|Pm^n=ut\,m^{n-1}|J_0|P/a_0,\qquad ut=ma_0 .
\]
Thus \(uP/a_0=Pm/t\). To prove that both weights are integral divisors of \(Pm\), it remains to show that \(P/a_0\in\Z\).

The form \(PE^{-1}\) is integral on \(V\), and \(V\to M_s^\vee\) is surjective. The pairing \((x,x')\mapsto PE^{-1}(x,(g_s-1)x')\) descends to \(M_s^\vee\), where its matrix is
\[
 \frac P{a_0}\begin{pmatrix}0&1\\-1&0\end{pmatrix}
 (g_s-1)|_{M_s^\vee}
\]
up to sign. Since \(\det((g_s-1)|_{M_s^\vee})=u\) is squarefree, the entries of \((g_s-1)|_{M_s^\vee}\) are relatively prime. Hence \(P/a_0\in\Z\).

The transverse Milnor number is \(1\) in type \(\mathrm I\) and \(u+1\) in the additive cases. Thus \(S\) is the sum of the \(\theta\)-degrees of the components of the singular loci of the fibres over \(L\), counted with these multiplicities. Since the fibres are reduced and \(c_1(X)=0\), \cite[(12) and Theorem~2.14]{Ehrhard} gives
\[
 \frac{S}{P}=24\left(\frac{n!\tau}{P}\right)^{1/n}.\qedhere
\]
\end{proof}

For \(d=1\) we will need a line bundle whose restriction to a smooth fibre has class \(mE\). We use the following deformation both for principal polarizations and for polarizations of degree two.

\begin{lemma}\label{lem:degree-one-class}
If \(d=1\), the fibration admits a projective deformation preserving \(\ell\) with an integral class \(h_X\) such that
\[
 q(h_X,\ell)=1,\qquad \NS(X)_\Q=\Q\ell+\Q h_X .
\]
We may take \(h_X-i\ell\) ample for \(0\le i\le n\) and the period very general in the locus orthogonal to \(\ell\) and \(h_X\).
\end{lemma}

\begin{proof}
Choose an integral \(\beta\) with \(q(\beta,\ell)=1\). Take a real class \(v\) of negative square orthogonal to \(\ell\) and the period plane of \(X\). Choose integral \(v_k\in\ell^\perp\) with \(v_k/k\to v\).

The hyperplane \(v^\perp\) cuts the period domain in \(\PP(\ell^\perp_\C)\) transversely at \([\sigma]\), since \(v\) itself gives a tangent direction on which the defining linear form is nonzero. As \((\beta+v_k)/k\to v\), the hyperplanes orthogonal to \(\beta+v_k\) meet this domain arbitrarily close to \([\sigma]\).

By local Torelli and \cite[Corollary~1.3]{Mat16}, we obtain a nearby Lagrangian fibration over \(\PP^n\) with \(h_X=\beta+v_k\) of type \((1,1)\). For a very general period on this locus the new member, again denoted by \(X\), satisfies \(\NS(X)_\Q=\Q\ell+\Q h_X\).

The new member is projective by \cite[Theorem~2]{HuyProjective}, since \(q(h_X+k'\ell)>0\) for \(k'\gg0\). Modulo \(\Q\ell\), the class \(h_X\) is a positive multiple of any ample class by pairing with \(\ell\). Adding a sufficiently large multiple of \(\ell\), we may assume that \(h_X-i\ell\) is ample for \(0\le i\le n\).
\end{proof}

\subsection{The fixed lattice}

On the integral parabolic cohomology group \(\mathcal H=H^1(L,j_*\V_\Z)\) we use the pairing induced by \(\omega=PE^{-1}\), with sign chosen to agree with integration on \(X_L\) against \(\theta^{n-1}/(n-1)!\). The form \(\omega\) is integral on \(V\) since the elementary divisors of \(E\) divide \(P\).

\begin{lemma}\label{lem:arith-parabolic}
The lattices \(M_s\) generate \(M\) over \(\Z\). Let \(F\subset\mathcal H\) be the inverse image of \(T\) under \(\mathcal H\to\mathcal H_\Q\). Restriction to \(X_L\) followed by the Leray map induces an isometry
\[
 \left(\ell^\perp/\Z\ell,\frac{Pm}{d}\,q_\ell\right)\xrightarrow{\ \sim\ }F.
\]
In particular \(F\) is primitive in \(\mathcal H\).
\end{lemma}

\begin{proof}
Remove a closed set of codimension at least two from \(B\) so that over the remaining \(B'\) we have the transverse models above and topological local triviality along the smooth discriminant strata. Write \(j_B\colon U\hookrightarrow B'\), shrinking \(U\) if necessary.

Over a sufficiently small transverse disc the total space retracts onto \(X_s\). Deleting \(X_s\) induces a surjection on fundamental groups, and a meridian lifted along a local section contracts. Thus \(M\to H_1(X_s,\Z)\) is surjective.

In type \(\mathrm I\) the normalization sequence and the gluings by translations give an extension of \(\Z\) by \(H_1(A_0,\Z)\). In the other cases the projection to \(A_0/J_0\) has simply connected fibre \(C_0\). Hence \(H_1(X_s,\Z)\) is free of rank \(2n-\rk M_s\). The kernel contains \((g_s-1)M\), so
\[
 0\longrightarrow M_s\longrightarrow M\longrightarrow H_1(X_s,\Z)\longrightarrow0
\]
is exact. In particular \(H^2(X_s,\Z)\) is torsion free and \(R^1 f_*\Z=j_{B*}\V_\Z\) on \(B'\).

A covector modulo \(p\) annihilating all \(M_s\) is invariant on \(L^\circ\), hence on \(U\) by Zariski--Lefschetz. It extends to \(R^1 f_*\mathbf F_p\) over \(B'\) since annihilating \(M_s\) is precisely the local extension condition, checked on each stratum.

The complements of \(B'\) and \(f^{-1}(B')\) have codimension at least two by equidimensionality, so restriction preserves \(H^1\) and \(H^2\) on both spaces. Thus \(H^1(f^{-1}(B'),\mathbf F_p)=0\) and pullback on \(H^2(B',\mathbf F_p)\) is injective by primitivity of \(\ell\). The Leray exact sequence gives \(H^0(B',R^1 f_*\mathbf F_p)=0\). The \(M_s\) therefore generate \(M/pM\) for every prime \(p\), hence generate \(M\).

The restrictions of \(\ell^\perp\) to the fibres over \(B'\) vanish on all component resolutions. They therefore vanish rationally on the fibres by \cite[Proposition~8.2.7]{DeligneIII}, and integrally by torsion freeness. Leray identifies \(\ell^\perp/\Z\ell\) with the kernel of
\[
 H^1(B',j_{B*}\V_\Z)\longrightarrow H^3(B',\Z).
\]
Indeed this is the only possible differential from bidegree \((1,1)\), and the base contributes \(\Z\ell\). The target embeds by localization in the Borel--Moore homology of \(B\setminus B'\) in degree \(2n-4\), which is free.

Restriction from \(H^1(B',j_{B*}\V_\Z)\) to \(\mathcal H\) is injective with saturated image. On the complements, use cocycles for the surjection \(\pi_1(L^\circ)\to\pi_1(U)\). If an integral multiple of a cocycle descends, the cocycle vanishes on the kernel since \(V\) is torsion free. It therefore descends, and is an integral coboundary on each meridian, as this is true on \(L^\circ\). The Leray sequence for \(j_B\) gives the assertion. Proposition~\ref{prop:line-cohomology} now identifies the image with \(F\).

By multiplicativity of the Leray spectral sequence and the fibre trace, for \(u,v\in\ell^\perp\) the pairing is
\[
 \frac{1}{(n-1)!}\int_X uv\ell^{n-1}\theta^{n-1}
 =c\,q(\theta,\ell)^{n-1}q(u,v)=\frac{Pm}{d}q(u,v).
\]
Here the trace on top fibre cohomology is evaluation on the fundamental cycle, compatible with specialization by flatness. Thus the induced pairing of sheaves is determined on \(L^\circ\), where integration against \(E^{n-1}/(n-1)!\) gives \(\omega\) up to sign. The equalities follow from the polarized Fujiki relation and Lemma~\ref{lem:arith-fujiki}.
\end{proof}

\subsection{The determinant of the parabolic pairing}

Order the meridians so that their product is one and write \(\rho_s=\prod_{t<s}g_t\). Consider the complex
\[
 V\xrightarrow{D_V}\mathcal M=\bigoplus_s V/V^{g_s}\xrightarrow{A}V,
 \qquad D_Vv=([v])_s,\qquad Ax=\sum_s\rho_sz_s,
\]
where \(x=(x_s)_s\) and \(z_s=(g_s-1)x_s\). The relation \(AD_V=0\) follows by telescoping. A covector annihilating the image of \(A\) is successively fixed by every \(g_s\), hence vanishes. Thus \(I=[V:A(\mathcal M)]\) is finite.

\begin{lemma}\label{lem:arith-matrix}
\begin{enumerate}
\item The group \(\mathcal H\simeq\ker A/D_V(V)\) is free abelian. Its pairing is induced, up to sign, by
\[
 \mathcal B(x,x')=\sum_s\omega(x_s,z'_s)
 -\sum_{t<s}\omega(\rho_tz_t,\rho_sz'_s).
\]
\item There are integral bases in the two variables of \(\mathcal B\) for which its matrix is \(\operatorname{diag}(y_1,\ldots,y_C)\). The basis in the second variable respects the local summands of \(\mathcal M\). Moreover,
\[
 \prod_i y_i=P^{4n-4}I^2|\det\mathcal H|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
A parabolic cocycle has values \(z_s\) on the meridians. The relation among the meridians gives \(Ax=0\), and the coboundaries form \(D_V(V)\). The transpose of \(D_V\) is the sum of the inclusions \(M_s\hookrightarrow M\), which is surjective by Lemma~\ref{lem:arith-parabolic}. Thus \(D_V(V)\) is primitive in \(\mathcal M\).

Remove small open discs about the punctures of \(L\). To compute the cup product, lift the first cocycle to relative cohomology using the boundary primitives \(x_s\). If \(a_s\) is the meridian and \(b_s=\prod_{t<s}a_t\), then
\[
 \partial\sum_s[b_s\mid a_s]=\sum_s[a_s].
\]
Thus the sum of the bar chains represents the relative fundamental class up to orientation. The first cocycle takes the value \(\sum_{t<s}\rho_tz_t\) on \(b_s\). Evaluating on the triangles and subtracting the boundary contribution gives \(-\mathcal B(x,x')\).

The triangular change of coordinates in the first variable
\[
 x_s\longmapsto x_s-\rho_s^{-1}\sum_{t<s}\rho_t z_t \pmod{V^{g_s}}
\]
is unimodular. This reduces diagonalization to the local matrices of \(\omega(x_s,(g_s-1)x'_s)\). In type \(\mathrm I\) we have
\[
 (g_s-1)x'_s=\pm k_s x'_s(v) E(v,-)/\delta ,
\]
so the entry is \(Pk_s/\delta\) up to sign. In the other cases the matrix in Lemma~\ref{lem:arith-weights} has invariant factors \(P/a_0,uP/a_0\).

Telescoping gives \(\mathcal B(D_Vv,x)=\mathcal B(x,D_Vv)=\omega(v,Ax)\). Take a basis of \(D_V(V)\), lifts of a basis of \(\mathcal H\), and lifts of a basis of \(A(\mathcal M)\). Reversing these groups of columns gives a block triangular matrix. Its middle block represents the parabolic form up to sign and each outer block has absolute determinant \(I|\det\omega|=IP^{2n-2}\).
\end{proof}

\subsection{The discriminant hyperplanes}

Let \(\Delta_1\) be the union of the hyperplane components of the discriminant and \(\Delta_*\) the union of its divisorial components of degree at least two. For a general line \(L\),
\[
 L\setminus U=(L\cap\Delta_1)\sqcup(L\cap\Delta_*).
\]

Thus \(N_*\) in Section~\ref{sec:b22-vertices} is the number of local weights on \(L\cap\Delta_*\).

\begin{lemma}\label{lem:arith-nonlinear}
Suppose the discriminant hyperplanes have a common point.
\begin{enumerate}
 \item \(N_*\ge r+2n\).
\item One can choose a general line and ordered meridians so that every element of \(\ker A\) supported on \(L\cap\Delta_1\) maps to \(W\) in \(\mathcal H_\Q\).
\end{enumerate}
\end{lemma}

\begin{proof}
If there are no discriminant hyperplanes then \(N_*=C\), and (2) is immediate. Otherwise let \(s\) be a common point of the hyperplanes, and choose \(O,L'\) as in Lemma~\ref{lem:special-line}. In the inequality of that lemma the term at \(s\) is at most \(2n\). On perturbing \(L'\) to a general line, the points of \(L\cap\Delta_1\) tend to \(s\). At each \(z\ne s\) the local monodromy is conjugate to the product of the nearby meridians, by transport along the boundary of a small disc. Since \(\rk(gh-1)\le\rk(g-1)+\rk(h-1)\),
\[
 r+2n\le\sum_{z\ne s}\rk(T_z-1)\le N_* .
\]

Choose \(L\) close enough to \(L'\) that a single disc in \(L\cap O\) contains \(L\cap\Delta_1\). Take the base point in this disc and order the meridians in the disc first, with paths inside it. Each class in \(F_\Q\) comes from \(T\), so its restriction to the complement of the punctures in the disc is zero. Subtracting a single rational coboundary \(D_Vv\) therefore makes all its coordinates there zero.

In the formula for \(\mathcal B\) in Lemma~\ref{lem:arith-matrix}, the terms involving \(z'_s\) depend only on \(x_t\) with \(t\le s\). Hence this representative pairs to zero with every cocycle supported on \(L\cap\Delta_1\). The classes of these cocycles lie in \(F_\Q^\perp=W\).
\end{proof}

\subsection{Roots from simple tangencies}

Write \(R=\mathcal H\cap W\) and \(J=\operatorname{pr}_W\mathcal H\), where the projection is orthogonal over \(\Q\). In this subsection we choose the sign for which \(W\) is positive definite. Let \(y_*\) be the largest weight at a point of \(L\cap\Delta_*\).

\begin{lemma}\label{lem:arith-matching}
\begin{enumerate}
\item For every weight \(y\) at a point of \(L\cap\Delta_*\) there exists \(\alpha\in R\) with
\[
 (\alpha,\alpha)=2y,\qquad (\mathcal H,\alpha)\subset y\Z .
\]
\item For \(y=y_*\) all vectors in \(R\) satisfying (1) form an \(H\)-invariant simply laced root system \(\Phi\) spanning \(W\). If \(Q\) denotes its root lattice with the pairing divided by \(y_*\), then
\[
 Q\subset R\subset J\subset Q^\vee.
\]
\item Every weight at a point of \(L\cap\Delta_*\) divides \(y_*\). If all components of \(\Phi\) are exceptional, these weights all equal \(y_*\).
\end{enumerate}
\end{lemma}

\begin{proof}
Cut the discriminant by a general plane. By biduality in characteristic zero, a general tangent to a component of degree at least two has contact order two at one smooth point and is otherwise transverse. A base point away from the discriminant extends over a small disc transverse to the tangency divisor, so transport there acts trivially on \(V\).

The two adjacent meridians \(a,b\) near the tangency have the same monodromy \(g\). For \(z\in(g-1)V\), the parabolic cocycle with values
\[
 (z,-g^{-1}z)
\]
on \(a,b\) and zero elsewhere defines a class in \(\mathcal H\). These classes form a copy \(R_0\) of \((g-1)V\), since coboundaries have equal values on \(a,b\) and \(g+1\) is invertible over \(\Q\).

The half twist \(h\) replaces \(a,b\) by \(b,b^{-1}ab\). Thus it sends the values \((v,w)\) to \((w,w+g^{-1}(v-w))\), so
\[
 (h-1)\mathcal H\subset R_0,\qquad h|_{R_0}=-g^{-1}.
\]
Thus \(R_{0,\Q}=\im(h-1)_\Q\subset W\), and the projection of \(\mathcal H\) to this space lies in \((h-1)^{-1}R_0\).

By Lemma~\ref{lem:arith-matrix} the pairing on \(R_0\) is \(\pm\omega((g+1)x,(g-1)x')\). In type \(\mathrm I\) a generator has square \(2Pk_s/\delta\), and the projection lies in \(\frac12 R_0\). Otherwise \(M_s^\vee\) is free of rank one over the Gaussian or Eisenstein integers, since these rings are principal. In a basis \(x,gx\) and the corresponding basis of \(R_0\), the action of \(g\) and the Gram matrix are
\[
 \begin{pmatrix}0&-1\\1& t\end{pmatrix},\qquad
 \frac P{a_0}\begin{pmatrix}2&t\\t&2\end{pmatrix},
 \qquad t=1,0,-1
\]
in types \(\mathrm{II},\mathrm{III},\mathrm{IV}\), respectively. For \(t=1\), \((h-1)^{-1}R_0\) is the dual for the displayed form without the scalar, so both basis vectors satisfy (1). For \(t=0\) it is \(\Z^2+\Z(\frac12,\frac12)\), and the vectors \((1,0),(1,1)\) give the two weights. For \(t=-1\) it is \(\Z^2\), and we take \((1,0),(1,2)\).

The reflections in the vectors for \(y_*\) preserve \(\mathcal H\) and the defining conditions. The Cartan integers are integral, and the set is finite and \(H\)-invariant. It spans by irreducibility, and equal lengths give a reduced simply laced system. Pairing with the roots gives \(J\subset Q^\vee\).

For a vector \(\alpha\) in (1) with \(y<y_*\), choose a root \(\xi\) with \((\xi,\alpha)\ne0\). By Cauchy--Schwarz the two nonzero integers
\[
 \frac{(\xi,\alpha)}{y_*},\qquad \frac{(\xi,\alpha)}y
\]
have product at most four. Thus \(y_*/y\in\{2,3,4\}\), and \(\alpha\in Q^\vee\) has square \(2y/y_*\le1\) in the rescaled pairing.

The duals of \(\mathrm E_6,\mathrm E_7,\mathrm E_8\) have minimum squares \(4/3,3/2,2\), respectively. Indeed, move a vector to the dominant chamber and express it as a nonnegative integral sum of fundamental weights. The inverse Cartan matrices have positive entries and these minima on the diagonal. Hence \(y=y_*\) if all components are exceptional.
\end{proof}

\section{Determinants and the Todd Class}\label{sec:estimates}

The determinant of the parabolic pairing gives a lower bound for \(\prod_i y_i\). To bound \(\sum_i y_i\) from above, we use the orthogonal projection of \(\sqrt{\operatorname{td}(X)}\) to the subalgebra generated by \(H^2(X,\Q)\).

\subsection{Bounds for the determinants}

Let \(\Delta\) be the absolute determinant of the root lattice \(Q\) with the pairing divided by \(y_*\). For each prime \(p\) write \(a=v_p(P)\), \(\mu=v_p(m)\) and
\[
 f_p=\left\lfloor\frac{a+v_pK}{n}\right\rfloor,\qquad
 u_p=\begin{cases}
 4f_p-2 & f_p>0\ \text{and}\ (p\ne2\ \text{or}\ a\le nf_p),\\
 4f_p & \text{otherwise}.
 \end{cases}
\]
Since \(v_pK<n\) for \(4\le n\le9\), both exponents vanish for \(p\nmid P\). Write
\[
 L_0=\prod_p p^{f_p},\qquad
 \mathcal U=\prod_p p^{u_p},\qquad
 c_0=\prod_{p\mid K}p^{\max(0,4v_pK-2n)} .
\]
\begin{lemma}\label{lem:arith-det}
We have \(d\mid mL_0\) and \(\mathcal U^n\mid c_0P^4\). In the original pairing on \(\mathcal H\),
\begin{equation}\label{eq:arith-product}
 \prod_i y_i=P^{4n-4}I^2|\det F|\,|\det J|,\qquad
 |\det J|=\frac{y_*^k\Delta}{[J:Q]^2}.
\end{equation}
For every prime \(p\),
\begin{equation}\label{eq:arith-fixed}
 v_p|\det F|\ge ra+(r-4)\mu-u_p .
\end{equation}
Consequently, for \(B_0=4n+r\),
\begin{equation}\label{eq:arith-lower}
 P^{B_0-4}m^{r-4}y_*^k\mid \mathcal U\Delta\prod_i y_i .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:arith-fujiki} gives \(d\mid mL_0\). Since \(nf_p\le a+v_p K\), and \(nf_p<a\) whenever \(u_p=4f_p>0\), we obtain \(nu_p\le 4a+\max(0,4v_pK-2n)\).

Complete a basis of \(F\) by lifts of a basis of \(J\). Replacing the lifts by their projections preserves the determinant, so Lemma~\ref{lem:arith-matrix} gives \eqref{eq:arith-product}. Since \([J:Q]\mid\Delta\) by Lemma~\ref{lem:arith-matching}, \(v_p|\det J|\ge k v_p y_*-v_p\Delta\).

Let \(w=v_pd\le\mu+f_p\). Lemmas~\ref{lem:arith-choice} and \ref{lem:arith-parabolic} give
\[
 v_p|\det F|=r(a+\mu-w)+v_p|\det q_\ell|
 \ge r(a+\mu)-4w.
\]
This suffices unless \(u_p=4f_p-2\) and \(w=\mu+f_p\). Then \(p\mid d\) and \(q\) has rank at most two modulo \(p\). Indeed, for odd \(p\) a nonsingular ternary subspace would give a nonzero isotropic vector modulo \(p\), lifting to an isotropic vector of unit divisibility.

For \(p=2\) we have \(v_2(c)=a-nf_p\le0\), so \(q\) is even by Lemma~\ref{lem:arith-fujiki}. If the alternating form modulo two has rank at least four, on a nonsingular four-dimensional subspace the quadratic form \(q(x)/2\bmod 2\) vanishes at a nonzero vector by Chevalley--Warning. This vector lifts along a direction with unit pairing. Both conclusions contradict Lemma~\ref{lem:arith-choice}.

Thus at least \(r-2\) invariant factors of \(q_\ell\) are divisible by \(p\), of which at least \(r-4\) are divisible by \(p^w\). Hence
\[
 v_p|\det q_\ell|\ge (r-4)w+2,
\]
which proves \eqref{eq:arith-fixed} in the remaining case. Now \eqref{eq:arith-lower} follows from \eqref{eq:arith-fixed} and \eqref{eq:arith-product}.
\end{proof}

\begin{lemma}\label{lem:arith-disk}
Suppose the discriminant hyperplanes have a common point. Write \(D=Pm/y_*\) and \(\gamma=[J:R]\). Then
\[
 D^{r+1}\mid P^4\mathcal U m^{4n+4}\gamma,\qquad \gamma\mid\Delta.
\]
\end{lemma}

\begin{proof}
Fix a prime \(p\) and work over \(\Z_p\). Write \(a=v_pP\), \(\mu=v_pm\), \(\nu=v_py_*\) and \(\alpha_i=v_py_i\). Let \(\beta_1,\ldots,\beta_k\) be the valuations of the invariant factors of the pairing \(J\times R\) induced by \(\mathcal H\). It is integral since \(J\) is the orthogonal projection of \(\mathcal H\) to \(W\) and \(R=W\cap\mathcal H\). We prove
\[
 \#\{i:\alpha_i\ge t\}-\#\{i:\beta_i\ge t\}
 \le
 \begin{cases}
 C-k & 1\le t\le\nu,\\
 4n-1 & \nu<t\le a+\mu .
 \end{cases}
\]
For the first bound, lift bases of \(J\) and \(R\) to \(\ker A\). Their pairing is obtained from \(\mathcal B\) by composing with integral maps on both sides. Modulo \(p^t\), the image is therefore a subquotient of the image of \(\mathcal B\). The minimum number of generators of a finite abelian \(p\)-group cannot increase under subquotients, so \(\#\{i:\beta_i<t\}\le\#\{i:\alpha_i<t\}\).

For the second bound, use the line and meridians of Lemma~\ref{lem:arith-nonlinear}. By Lemma~\ref{lem:arith-matrix}, we may diagonalize \(\mathcal B\) with a change of basis in the second variable preserving each local summand. Let \(\mathcal M_t\) be the span in this variable of the basis vectors with \(\alpha_i\ge t\). For \(t>\nu\) they are all supported on \(L\cap\Delta_1\) by Lemma~\ref{lem:arith-matching}. The kernel \(K_t\) of \(A|_{\mathcal M_t}\) is primitive in \(\mathcal M\), of rank at least \(\rk\mathcal M_t-2n\).

Let \(\overline K_t\) be the image of \(K_t\) in \(\mathcal H/p\mathcal H\). By Lemma~\ref{lem:arith-nonlinear} we can choose \(s\in L\cap\Delta_*\). The projection to \(V/V^{g_s}\) maps \(D_V(V)\) onto this summand and vanishes on \(K_t\). Since \(\rk(T_s-1)\ge1\),
\[
 \dim_{\mathbf F_p}\overline K_t
 \ge \rk K_t-(2n-1)\ge \#\{i:\alpha_i\ge t\}-(4n-1).
\]

The classes in \(\overline K_t\) lie in \(R/pR\), since \(K_t\) maps to \(R\) and \(R\) is primitive in \(\mathcal H\). Their lifts from \(K_t\) pair into \(p^t\Z_p\) with all of \(\mathcal H\), hence with \(J\). In a Smith basis for \(J\times R\) this gives \(\dim_{\mathbf F_p}\overline K_t\le\#\{i:\beta_i\ge t\}\), proving the second bound.

Since \(y_i\mid Pm\) and \(C-k=4n+r\), summation gives
\[
 \sum_i\alpha_i-\sum_i\beta_i
 \le (4n-1)(a+\mu)+(r+1)\nu .
\]
The determinant of the pairing on \(J\times R\) has absolute value \(\gamma|\det J|\), where \(\gamma=[J:R]\). Thus by \eqref{eq:arith-product} the left side equals
\[
 (4n-4)a+2v_p I+v_p|\det F|-v_p\gamma .
\]
By \eqref{eq:arith-fixed},
\[
 (r+1)v_pD\le 4a+(4n+4)\mu+v_p\mathcal U+v_p\gamma-2v_pI .
\]
Now \(\gamma\mid\Delta\) since \(Q\subset R\subset J\subset Q^\vee\).
\end{proof}

\subsection{The Todd class and Riemann--Roch}

Write \(\operatorname{RR}_X\) for the Riemann--Roch polynomial, so that
\[
 \operatorname{RR}_X(q(\alpha))=\int_X e^\alpha\operatorname{td}(X).
\]
For \(\alpha\in H^2(X,\Z)\) this is an integer by the index theorem for topological line bundles.

Let \((a)_j=a(a+1)\cdots(a+j-1)\) and write
\[
 \begin{aligned}
 A(t)&=\tau\sum_{j=0}^n\binom nj
 \frac{(2n+b_2-2j)_j}{(n+b_2/2-j)_j}\,t^{n-j},\\
 M_k(t)&=\sum_{j=0}^k\binom{k+j+1}{2j+1}t^j .
 \end{aligned}
\]
Thus \(M_0=1,\ M_1=t+2\) and \(M_{k+1}=(t+2)M_k-M_{k-1}\).

\begin{lemma}\label{b22:rr}
There are nonnegative real numbers \(\delta_j\), \(1\le j\le\lfloor n/2\rfloor\), such that for \(t=\lambda(\alpha)=12Pm\,q(\alpha)/(dS)\),
\[
 \operatorname{RR}_X(q(\alpha))=A(t)+\sum_j\delta_j M_{n-2j}(t),\qquad
 \sum_j(n-2j+1)\delta_j=n+1-A(0).
\]
\end{lemma}

\begin{proof}
Write \(s=\sqrt{\operatorname{td}(X)}=\sum_i s_i\) with \(s_i\in H^{4i}(X,\Q)\). By the Nieper--Wißkirchen formula \cite[Corollary~4.6]{Jiang},
\[
 \int_X e^\alpha s=\tau(1+\lambda(\alpha))^n.
\]
The leading term \(\tau\lambda(\alpha)^n=\int_Xe^\alpha\) gives the stated normalization by Lemma~\ref{lem:arith-fujiki} and \eqref{eq:arith-sum}, since \(\lambda\) is positive on K\"ahler classes.

Let \(\pi\) be orthogonal projection for the Poincar\'e pairing onto the subalgebra generated by \(H^2(X,\Q)\). This subalgebra is stable under the Lefschetz action \cite[Theorem~2.15]{GKLR}, so the pairing on it is nondegenerate by the Hodge--Riemann relations. The projection preserves the Hodge decomposition for each induced complex structure and commutes with multiplication by degree-two classes. In particular,
\[
 \int_X e^\alpha s^2=\int_X e^\alpha(\pi s)^2+\int_X e^\alpha(s-\pi s)^2 .
\]

Let \(\xi\) be the cup product of the inverse tensor of \(\lambda\). Applying the corresponding Laplacian \(i\) times to \(\tau t^n\) gives
\[
 \int_X e^\alpha\xi^i=\tau\gamma_i t^{n-i},\qquad
 \gamma_i=4^i\frac{n!}{(n-i)!}(n+b_2/2-i)_i .
\]
Since pure powers span the complementary degree of the subalgebra, \(\pi s_i=\binom ni\xi^i/\gamma_i\). Thus the coefficient of \(t^{n-j}\) in \(\int_X e^\alpha(\pi s)^2\) is
\[
 \tau\sum_{i=0}^j\binom ni\binom n{j-i}\frac{\gamma_j}{\gamma_i\gamma_{j-i}}
 =\tau\frac{\binom nj}{(a)_j}\sum_{i=0}^j\binom ji(a)_i(a)_{j-i}
 =\tau\binom nj\frac{(2a)_j}{(a)_j},
 \qquad a=n+b_2/2-j ,
\]
as in \(A(t)\).

Choose \(\sigma=(\omega_J+\sqrt{-1}\,\omega_K)/2\) for a hyperk\"ahler metric, and write \(\Omega=\sigma\bar\sigma\), \(\lambda_\sigma=\lambda(\omega_J)\). Let \(p_i=(1-\pi)\operatorname{tp}_{2i}\) in the notation of \cite[Definition~4.1]{Jiang}. Since \(p_0=0\), \cite[Proposition~4.2 and Theorem~4.5]{Jiang} give
\[
 p_i\sigma^{k_i+1}=0,\qquad
 s-\pi s=\sum_{i=1}^{\lfloor n/2\rfloor}p_i
 \sum_{a=0}^{k_i}\frac{(k_i-a)!\,\Omega^a}{\lambda_\sigma^a a!k_i!},
 \qquad k_i=n-2i .
\]
For \(i>j\) we have \(n-i-j>k_i\), so \(\int_Xp_ip_j\Omega^{n-i-j}=0\). As in \cite[Corollary~4.4]{Jiang}, \(p_i\) is real and primitive for \(\omega_J\), with Hodge components of bidegrees \((2i-2a,2i+2a)\) in complex structure \(J\). Hence
\[
 \binom{2k_i}{k_i}\int_X p_i^2\Omega^{k_i}
 =\int_Xp_i^2\omega_J^{2k_i}\ge0
\]
by the Hodge--Riemann relations.

Take \(\alpha=x\omega_J\), so \(t=x^2\lambda_\sigma\). In \(\int_X e^\alpha(s-\pi s)^2\) the coefficient of \(t^j\) from \(p_i^2\) is
\[
 \delta_i\sum_{a+b=k_i-j}\binom{a+j}j\binom{b+j}j
 =\delta_i\binom{k_i+j+1}{2j+1},\qquad
 \delta_i=\frac{\int_Xp_i^2\Omega^{k_i}}{\lambda_\sigma^{k_i}(k_i!)^2}.
\]
This proves the polynomial identity. At \(t=0\) we have \(\operatorname{RR}_X(0)=n+1\) and \(M_k(0)=k+1\).
\end{proof}

\begin{lemma}\label{lem:arith-rr}
We have
\begin{equation}\label{eq:arith-todd}
 S^n\le A_*P^{n-1},\qquad
 A_*=12^n(n+1)!\prod_{i=0}^{n-1}\frac{b_2+2i}{b_2+i}.
\end{equation}
If \(m=1\), then \(6\mid S\).
\end{lemma}

\begin{proof}
By Lemma~\ref{b22:rr}, \(\tau(b_2)_n/(b_2/2)_n=A(0)\le n+1\), giving \eqref{eq:arith-todd} by \eqref{eq:arith-sum}.

Suppose \(m=1\) and choose \(\beta\in H^2(X,\Z)\) with \(q(\beta,\ell)=d\). The leading terms of the polynomial in Lemma~\ref{b22:rr} are \(\tau(t^n+2nt^{n-1})\). For \(\alpha=\beta+i\ell\) we have \(t=(24P/S)(i+q(\beta)/(2d))\). The coefficient of \(\binom i{n-1}\) in the integer-valued polynomial \(\operatorname{RR}_X(q(\beta+i\ell))\) is therefore
\begin{equation}\label{eq:arith-newton}
 \frac{Pq(\beta)}{2d}+\frac S{12}+\frac{P(n-1)}2\in\Z .
\end{equation}
Since \(v_pK<n\) for every prime \(p\), we have \(f_p\le v_pP\), so \(d\mid L_0\mid P\) by Lemma~\ref{lem:arith-det}. Multiplication by two gives \(6\mid S\).
\end{proof}

\begin{lemma}\label{lem:rr-integrality}
Suppose \(m=1\). Write \(a=\lfloor n/2\rfloor\) and
\[
 f_j(t)=A(t)+\frac{n+1-A(0)}{n-2j+1}M_{n-2j}(t)
 \qquad(1\le j\le a).
\]
For some integer \(u\) with \(0\le u<2L_0\), the convex hull of the vectors
\[
 (f_j(t_i))_i,\qquad 1\le j\le a,\qquad
 t_i=\frac{24P}{S}\left(i+\frac{u}{2L_0}\right)
\]
meets \(\Z^{n+1}\) for any \(n+1\) consecutive integers \(i\).
\end{lemma}

\begin{proof}
Choose \(\beta\in H^2(X,\Z)\) with \(q(\beta,\ell)=d\). Since \(d\mid L_0\), after adding an integral multiple of \(\ell\) to \(\beta\) we have
\[
 \frac{q(\beta)}{2d}=\frac{u}{2L_0},\qquad 0\le u<2L_0.
\]
Then \(\lambda(\beta+i\ell)=t_i\) and \(\operatorname{RR}_X(q(\beta+i\ell))\in\Z\) by the index theorem. If \(A(0)=n+1\), Lemma~\ref{b22:rr} gives \(A(t_i)\) for all these values. Otherwise the lemma expresses them as a convex combination of the \(f_j(t_i)\) with coefficients
\[
 \frac{(n-2j+1)\delta_j}{n+1-A(0)} .
\]

If \(A(0)=n+1\) it suffices to test \(A(t_i)\) for integrality. Suppose \(A(0)<n+1\). The \(f_j\) are affinely independent since the \(M_{n-2j}\) have distinct degrees. Evaluation at \(n+1\) distinct arguments preserves this independence. Choose \(a-1\) rows of \((f_j(t_i))_{i,j}\) which, together with \((1,\ldots,1)\), form a nonsingular matrix. For each selected row take the integers between its least and greatest entries, including the endpoints. Each choice determines a unique affine combination. It gives a lattice point in the convex hull precisely when its coefficients are nonnegative and its remaining coordinates are integral.
\end{proof}

\section{Exceptional Root Systems}\label{sec:arith-exceptional}

Suppose \(6\le n\le9\) and \(b_2\ge22\). Choose the fibration of Lemma~\ref{lem:arith-choice} and a very general member of the family in Lemma~\ref{lem:projective-model}. Propositions~\ref{prop:hyperplanes} and~\ref{b22:vertices} give a component of the discriminant of degree at least two. We shall prove that some \(Z_s\) is a curve.

\subsection{The possible root lattices}

If \(\dim Z_s\ge2\) for every \(0\ne s\in\Lambda\), then
\[
 \Phi=\mathrm E_j^h,\qquad \max(6,n-1)\le j\le8,
 \qquad k=jh,\qquad \Delta=(9-j)^h
\]
by Proposition~\ref{prop:exceptional}. In this case the \(N_*\) weights at the points of \(L\cap\Delta_*\) all equal \(y_*\) by Lemma~\ref{lem:arith-matching}(3). We use the following values of \(N\) and \(v\).
\[
 \begin{array}{lcc}
 \toprule
 &N&v\\\midrule
 b_2\ge23 & 2n+r &r+1\\
 b_2=22,\ \text{the discriminant hyperplanes have a common point}
     &2n+22&21\\
 b_2=22,\ \text{otherwise}&C-n-23&3n-3\\\bottomrule
 \end{array}
\]

\begin{lemma}\label{lem:arith-table}
If \(\Phi=\mathrm E_j^h\) with \(j\ge n-1\), then \(P=m=d=1\) and
\[
 (n,b_2,j,h)=(6,24,8,1)
 \quad\text{or}\quad
 7\le n\le9,\quad (b_2,j,h)=(22,n-1,2).
\]
\end{lemma}

\begin{proof}
We have \(N_*\ge N\) by Lemma~\ref{lem:arith-nonlinear} for \(b_2\ge23\) and by Proposition~\ref{b22:vertices} for \(b_2=22\). Write \(x=Pm^n\) and \(D=Pm/y_*\). We claim that
\begin{equation}\label{eq:arith-D}
 D^{nv}\mid c_0\Delta^n x^{4n+4}.
\end{equation}
Indeed, Lemma~\ref{lem:arith-disk} gives \(D^v\mid P^4\mathcal U m^{4n+4}\Delta\) in the first two rows, since the hyperplanes have a common point for \(b_2\ge23\) by Proposition~\ref{prop:hyperplanes}. In the last row, use \(N\) copies of \(y_*\) and \(y_i\mid Pm\) for the other weights in \eqref{eq:arith-lower}. Since \(v=N-k\), we get
\[
 P^{B_0-4}m^{r-4}\mid\mathcal U\Delta\, y_*^{N-k}(Pm)^{C-N}
 =\mathcal U\Delta (Pm)^{B_0}/D^v .
\]
Now use \(\mathcal U^n\mid c_0P^4\) from Lemma~\ref{lem:arith-det}.

Let \(s=\max(k-N,0)\). For \(t=s\) or \(k\), cancel \(k-t\) copies of \(y_*\) in \eqref{eq:arith-lower} and apply the arithmetic-geometric mean inequality to the remaining \(B_0+t\) weights. This gives
\[
 P^{B_0-4}m^{r-4}y_*^t
 \le\mathcal U\Delta\left(\frac{S}{B_0+t}\right)^{B_0+t}.
\]
Taking \(n\)-th powers and using \eqref{eq:arith-todd} gives
\begin{equation}\label{eq:arith-x}
 x^{r-4+t}\le c_0\Delta^n D^{nt}
 \left(\frac{A_*}{(B_0+t)^n}\right)^{B_0+t}.
\end{equation}
For \(t=s\), eliminating \(x\) from \eqref{eq:arith-D} and \eqref{eq:arith-x} gives
\[
 D^{nz}\le\left[c_0\Delta^n\left(\frac{A_*}{(B_0+s)^n}\right)^{4n+4}\right]^{B_0+s},
 \qquad z=v(r-4+s)-(4n+4)s.
\]
Since \(C\le12n+11\) and \(k=jh\), we have \(k\le49\) for \(n=8\) and \(k\le56\) for \(n=9\). In the first two rows \(s\le17\) and \(s\le16\), respectively, so \(z\ge32\). In the last row \(s=0\), so \(z>0\) there as well.

For each positive integer \(m\) with \(m^n\mid x\), let \(P=x/m^n\) and require \(D\mid Pm\). Applying the arithmetic-geometric mean inequality to the \(C-N\) weights left after removing \(N\) copies of \(y_*\), we obtain
\begin{equation}\label{eq:exceptional-sum}
 \begin{aligned}
 Ny_*+C-N &\le S\le \min\{CPm,(A_*P^{n-1})^{1/n}\},\\
 P^{B_0-4}m^{r-4}y_*^k
 &\le \mathcal U\Delta y_*^N
 \left(\frac{S-Ny_*}{C-N}\right)^{C-N}.
 \end{aligned}
\end{equation}
The right side of the second inequality increases with \(S\) for \(S\ge Ny_*\). We first check \eqref{eq:exceptional-sum} at the greatest integer allowed by the upper bound for \(S\). All remaining choices have \(m=D=1\), so \(6\mid S\) by Lemma~\ref{lem:arith-rr}.

The ranges for the calculation are
\[
 22\le b_2\le8n+13,\qquad \max(6,n-1)\le j\le8,
 \qquad 1\le h\le(12n+11-B_0)/j .
\]
Take both pairs \((N,v)\) for \(b_2=22\). The third column gives the largest \(D\) allowed by the bound for \(D^{nz}\). For each admissible \(D\), the divisibility in \eqref{eq:arith-D} determines the least possible \(x\) prime by prime. We test its multiples up to the bound in \eqref{eq:arith-x}. The last two columns count the distinct tuples satisfying \eqref{eq:arith-D}--\eqref{eq:arith-x} for both values of \(t\), and those remaining after \eqref{eq:exceptional-sum} and \(6\mid S\), respectively.
\[
 \begin{array}{ccccc}
 \toprule
 n& c_0 & \max D & \#(b_2,j,h,N,v,D,x) & \#(b_2,j,h,P,S)\\\midrule
 6&16&10&36&4\\
 7&4&13&92&17\\
 8&4096&19&168&43\\
 9&1024&32&154&46\\\bottomrule
 \end{array}
\]

For each tuple in the last column we apply Lemma~\ref{lem:rr-integrality} with \(i=1-n,\ldots,1\) and \(\tau=S^n/(24^n n!P^{n-1})\). The only possibilities are
\[
 \begin{array}{ccccccc}
 \toprule
 n & b_2 & j & h & P & S & u\\\midrule
 6&24&8&1&1&54&0\\
 7&22&6&2&1&60&0\\
 8&22&7&2&1&66&0\\
 9&22&8&2&1&72&0\\\bottomrule
 \end{array}
\]
and \(d\mid L_0=1\).
\end{proof}

\subsection{Two components interchanged by monodromy}\label{sec:two-components}

In the last three rows of the table the action of \(H\) on the two components defines a nontrivial quadratic character. We compare the classes supported near two points where it ramifies.

\begin{proposition}\label{prop:two-exceptional}
Suppose \(b_2=22\) and \(P=m=1\). For the root system of Lemma~\ref{lem:arith-matching},
\[
 \Phi\ne\mathrm E_j^2\qquad (j=6,7,8).
\]
\end{proposition}

\begin{proof}
Suppose \(\Phi=\mathrm E_j^2\). Write \(Q_0=\mathrm E_j\) for one root lattice. Then
\[
 Q_0^{\oplus2}\subset R=\mathcal H\cap W\subset (Q_0^\vee)^{\oplus2},
 \qquad \dim W=2j.
\]
By Lemma~\ref{lem:radon-plane}, the monodromy of the lines in a general plane \(\Pi\subset B\) acts irreducibly on \(W\). Thus its action on the two components gives a nontrivial character with values in \(\{\pm1\}\). Any element \(g\) exchanging them carries \((a,0)\) to \((0,\varphi a)\) for an isometry \(\varphi\) of \(Q_0\), so
\[
 P_g=\{(-a,\varphi a):a\in Q_0\otimes\Q\}\subset\im(g-1).
\]
In particular \(\rk(g-1)\ge j\).

By Lemmas~\ref{prop:divisorial-boundary} and~\ref{lem:line-inertia}, the monodromy \(g\) about a general tangency satisfies \(\rk(g-1)\le2\). The only divisors in \(\Pi^\vee\) where the character can ramify are therefore the pencils through points of \(\Pi\) on codimension-two strata. There is at least one such pencil with nontrivial character, since \(\Pi^\vee\) is simply connected. There are at least two by the product relation on a general line in \(\Pi^\vee\). Denote two of the corresponding points of \(\Pi\) by \(s,t\).

For a closed disc \(D\) in a transverse line \(L\) with boundary in \(U\), let \(\mathcal M_D\) be the sum of the local summands of \(\mathcal M\) at punctures inside \(D\). Using consecutive meridians with a common path to \(D\), write
\[
 K_D=\ker(A|_{\mathcal M_D}),\qquad
 U_D=\im(K_D\otimes\Q\longrightarrow\mathcal H_\Q).
\]
In \(H^1(L^\circ,\V)\) the parabolic classes in \(U_D\) are precisely those restricting to zero outside \(D\). Indeed, one rational coboundary makes all exterior coordinates zero, since the exterior meridians generate the fundamental group of the complement of the disc and the other punctures. Thus \(U_D\) is preserved by transport as long as the boundary avoids the punctures.

Take a general line in the pencil through \(s\), and take \(L\) on a small meridian about it. Let \(D\) contain all punctures coalescing at \(s\), in a sufficiently small ball as in Lemma~\ref{lem:two-invariants}. For the corresponding monodromy \(g\),
\[
 P_g\subset \im(g-1)\subset U_D\subset W,\qquad
 \rk(A|_{\mathcal M_D})\le4.
\]
Indeed, outside a small disc about the collision the marked family and local system extend over the centre of the meridian, so the monodromy there is trivial.

By Lemma~\ref{lem:special-line}, \(T\) restricts to zero over a sufficiently small ball about \(s\). Ordering the interior meridians first, one may represent each class of \(T\) with all interior coordinates zero. Lemma~\ref{lem:arith-matrix} then gives \(U_D\perp T\). The interior summands \(\rho_i(g_i-1)V_\Q\) annihilate the common invariant subspace of Lemma~\ref{lem:two-invariants}, so \(\rk(A|_{\mathcal M_D})\le4\).

Write \(u=\dim U_D\) and let \(K'\) be the inverse image of \(P_g\) in \(K_D\). It is primitive in \(\mathcal M_D\), and
\[
 \rk K'\ge j,\qquad \operatorname{codim}_{\mathcal M_D}K'\le 4+u-j.
\]
Since \(y_i\mid Pm=1\), the triangular pairing \(\mathcal B\) is unimodular on \(\mathcal M_D\) by Lemma~\ref{lem:arith-matrix}. Modulo two the right radical on \(K'\) has dimension at most the codimension of \(K'\).

The classes of elements of \(K'\) in \(P_g\cap R\) have the form \((-a,\varphi a)\) with \(a\in Q_0^\vee\), so the pairing on \(K'\) is the pullback of \(\pm2(a,b)\). Since \(|\det Q_0|=9-j\), this form on \(Q_0^\vee\otimes\Z_2\) is integral and vanishes modulo two if either argument lies in \(Q_0\otimes\Z_2\). Hence
\[
 2j-4-u\le\rk_{\mathbb F_2}(\mathcal B|_{K'}\bmod 2)
 \le\dim_{\mathbb F_2}\bigl((Q_0^\vee/Q_0)\otimes\mathbb F_2\bigr)
 =\begin{cases}1&j=7,\\0&j=6,8.\end{cases}
\]
For \(j=6,7,8\) the lower bounds on \(u\) are \(8,9,12\), respectively. In particular \(u\ge j+2\) at both \(s\) and \(t\).

Let \(L_0=\langle s,t\rangle\). We transport both spaces to the same transverse line near \(L_0\).

If \(L_0\) is not a component of the plane discriminant, take disjoint small discs on \(L_0\) around its discriminant points. Project nearby lines onto \(L_0\) from a fixed point of \(\Pi\) off \(L_0\).

For each of \(s,t\) we may start on a meridian about a general member of its pencil arbitrarily close to \(L_0\). The disc there may contain other punctures besides those coalescing at its centre, which only enlarges the space of supported classes. Since the transverse lines in a small ball form a path-connected open set, we may transport both spaces to the same transverse line without letting a puncture cross either boundary.

If \(L_0\) is a component, it is the section of a unique discriminant hyperplane by Bertini's theorem. Take disjoint small discs around \(s,t\) and the remaining points where \(L_0\) meets the other strata. Join the first two discs by a simple arc avoiding the others. Enlarge each of these two discs along the arc so that they overlap only near its midpoint. The punctures from the other components stay inside the original discs.

The single puncture \(h=L\cap L_0\) can move in either enlarged disc. Indeed, in the graph coordinates for lines near \(L_0=\PP(V_0)\) in \(\Pi\), a line is given by a small linear form \(a\in V_0^\vee\), and \(h=\PP(\ker a)\) for \(a\ne0\). Over either open disc the nonzero forms of small norm constitute a punctured disc bundle, still path connected after removing the nontransverse lines.

Choose a common transverse line with \(h\) in the overlap. On the initial line near each pencil, enlarging the corresponding disc adds no punctures. Transport inside the respective open sets therefore gives subspaces \(U_s,U_t\subset W\), each of dimension at least \(j+2\).

Order the punctures in the first disc alone, then \(h\) if present, then those in the second disc alone, followed by the others. Such meridians can be chosen simultaneously for both discs by placing the punctures in this order along an arc and approaching them from the same side, avoiding each disc on the paths to its exterior punctures. For representatives \(x,y\) supported in the first and second discs, respectively, Lemma~\ref{lem:arith-matrix} gives
\[
 \mathcal B(y,x)=\omega(y_h,(g_h-1)x_h)
\]
with right side zero for disjoint discs. The pairing of the two images thus has rank at most two by Lemma~\ref{lem:local-monodromy}. Since the form on \(W\) is nondegenerate,
\[
 2j+4\le\dim U_s+\dim U_t\le \dim W+2=2j+2,
\]
a contradiction.
\end{proof}

\begin{proposition}\label{prop:arith-exceptional}
Let \(6\le n\le9\) and \(b_2\ge22\). On a very general projective model as in Lemmas~\ref{lem:arith-choice} and~\ref{lem:projective-model}, there exists \(s\in\Lambda\) with \(\dim Z_s=1\).
\end{proposition}

\begin{proof}
Otherwise Proposition~\ref{prop:exceptional} gives \(\Phi=\mathrm E_j^h\) with \(j\ge n-1\). By Lemma~\ref{lem:arith-table} and Proposition~\ref{prop:two-exceptional}, only \(n=6,\ b_2=24,\ Q=\mathrm E_8,\ P=m=d=1\) remains. All weights are one and \(J=Q\) is unimodular. Equation~\eqref{eq:arith-product} gives \(|\det F|=1\). By Lemmas~\ref{lem:arith-fujiki} and~\ref{lem:arith-parabolic}, \(F\) is even of signature \((2,20)\), contrary to the signature congruence modulo eight \cite{vdB}.
\end{proof}

\paperpart{II. K3 surfaces and cubic fourfolds}

\section{Double Covers and Involutions on K3 Surfaces}\label{sec:double}

Suppose \(n\ge5\) and the cover of Theorem~\ref{thm:surface-cover} has degree two. Take an equivariant resolution of \(S_0\) and blow up the isolated fixed points of the involution \(\iota\). This gives a smooth surface \(S\) with smooth quotient \(Y_0=S/\iota\) birational to \(Y\). Let \(H_S\) and \(H_Y\) be the pullbacks of \(\mathcal O_Y(1)\) to \(S\) and \(Y_0\). For general \(x\in B\), the pullbacks \(D'\subset S\) and \(D\subset Y_0\) of \(Y\cap x^\perp\) are smooth and connected by Bertini.

By Proposition~\ref{prop:block-spans}, \(k=\deg Y=\dim W\). The degree estimate of Proposition~\ref{prop:surface} and \eqref{eq:budget} give
\[
 H_S^2=2k,\qquad H_Y^2=k,\qquad n-1\le k\le8n+13-b_2\le8n+8.
\]

\subsection{Anti-invariant forms}

Write \(u=h^{1,0}(S)^-\). We bound \(u\) using the hyperplane sections of \(Y\), then compare \(2u\) with the dimensions of the spin representations of \(\mathfrak{so}(T)\).

\begin{lemma}\label{irr:bounds}
Let \(l=K_SH_S\). Then
\[
 0\le l\le4(u+1),\qquad
 u\le\begin{cases}
  16 & (n=5),\\
 14 & (6\le n\le9),\\
 11 & (n\ge10).
 \end{cases}
\]
For a generator \(\omega\) of \(H^0(S,K_S)^-\), multiplication by \(\omega\) induces an isomorphism
\[
 H^0(B^\vee,\mathcal O(1))\xrightarrow[\ \sim\ ]{\ \cdot\omega\ }H^0(S,K_S+H_S)^- .
\]
\end{lemma}

\begin{proof}
Let \(\beta\) be the number of branch points of \(D'\to D\). Riemann--Hurwitz for \(D'\to D\), adjunction on \(S\), and Theorem~\ref{thm:surface-cover}(2) give
\[
 g(D)=n+u+1-\frac{\beta}{2},\qquad l=4(n+u)-\beta-2k.
\]
Write \(H_D=H_Y|_D\). We have \(h^0(D,H_D)\ge n\) by restriction of hyperplanes. If \(H_D\) is special, Clifford's theorem gives \(k\ge2n-2\), so \(l\le4(u+1)\). Otherwise Riemann--Roch gives \(k\ge g(D)+n-1\), so \(l\le2u\). Also \(l\ge0\), since \(K_S\) is effective and \(H_S\) is nef.

To bound \(u\) we may assume \(u\ge2\). Let \(U_S=H^0(S,\Omega^1_S)^-\).

Suppose the evaluation \(U_S\otimes\mathcal O_S\to\Omega_S^1\) has generic rank two. The wedge products in \(\bigwedge^2 U_S\) descend to \(Y_0\), and their restrictions to \(D\) span a space of dimension at least \(u-1\) by the proof of \cite[Lemma~6.1]{HD}. Indeed, \(U_S\) injects into \(H^0(D',\Omega_S^1|_{D'})\) by the positivity of \(\int_S\mathrm i\alpha\wedge\bar\alpha\wedge H_S\) for \(\alpha\ne0\). Let \(L\subset\Omega_S^1|_{D'}\) be the saturation of the line generated by one such form. The kernel and image of
\[
 U_S\to H^0(D',\Omega_S^1|_{D'}/L)
\]
have dimensions \(a,b>0\) with \(a+b=u\). Their products span a space of dimension at least \(a+b-1\), by taking bases with distinct orders at one point.

By adjunction and Clifford's theorem,
\[
 u-1\le h^0(D,K_D-H_D)\le g(D)-\frac{k}{2},\qquad
 2n-2\le k\le k+\beta\le2n+4.
\]

Since \(Y_0\to Y\) is birational, \(D\) normalizes a nondegenerate curve of degree \(k\) in \(\PP^{n-1}\). Write
\[
 k-1=q(n-2)+s,\qquad 0\le s<n-2 .
\]
Castelnuovo's genus bound gives
\[
 u-1\le g(D)-\frac{k}{2}
 \le \binom q2(n-2)+qs-\frac{k}{2}.
\]
Since \(k\ge2n-2\) we have \(q\ge2\). Increasing \(k\) by one increases the last expression by \(q-1/2\), including when \(s=n-3\). At \(k=2n+4\) we obtain
\[
\begin{array}{c|ccc}
 &n=5 & 6\le n\le9 & n\ge10\\ \hline
 (q,s)&(4,1)&(3,9-n)&(2,7)\\
 \binom q2(n-2)+qs-k/2&15&19-n&10
\end{array}
\]
and hence the asserted bounds on \(u\).

Suppose the evaluation has generic rank one. Let \(S\to C\) be the Stein factorization of the composite
\[
 S\longrightarrow\operatorname{Alb}(S)
 \xrightarrow{\,1-\iota_*\,}\operatorname{Alb}(S).
\]
The pullbacks of translation-invariant differentials on the target span \(U_S\). Hence \(C\) is a curve and \(g(C)\ge u\).

Let \(S_{\min}\) be the minimal model of \(S\) and \(H_{\min}\) the pushforward of \(H_S\). The fibration descends to \(S_{\min}\) since the contracted rational curves map to points of \(C\). Since \(p_g(S)>0\), \(K_{S_{\min}}\) is nef and a general fibre \(F\) has genus at least one. The curve \(F\) avoids the centres of the blowups, and \(H_{\min}F\) is the degree of \(F\to Y\) onto its image times the degree of the image curve.

If \(H_{\min}F\le2\), then \(g(F)\ge1\) forces \(F\) to be a double cover of a line. The involution of \(S\to Y\) exchanges the two points over a general point of that line, so it preserves \(F\). It would therefore fix all pullbacks from \(C\), contrary to \(U_S\ne0\). Thus \(H_{\min}F\ge3\).

The fibration on \(S_{\min}\) is relatively minimal, so \(K_{S_{\min}}-(2g(C)-2)F\) is nef by \cite[Theorem~41]{Catanese}. By nefness of \(H_{\min}\) and the blowup formula,
\[
 6(u-1)\le (2g(C)-2)H_{\min}F\le K_{S_{\min}}H_{\min}
 \le K_SH_S\le4(u+1).
\]
Thus \(u\le5\).

Finally, the defining section of \(D'\) is invariant. Equivariant adjunction, Serre duality and vanishing for the big and nef \(H_S\) \cite[Theorem~6.2]{LazarsfeldSeries} give
\[
 h^0(S,K_S+H_S)^-=1+g(D')-g(D)-u=n+1 .
\]
Indeed \(H^1(S,K_S)^-\) has dimension \(u\), and \(H^1(S,K_S+H_S)=0\). Multiplication by \(\omega\) embeds the \(n+1\) ambient sections into this space.
\end{proof}

\begin{proposition}\label{prop:double-cover-irregularity}
If \(n\ge6\) and \(b_2\ge14\), or if \(n=5\) and \(b_2\ge15\), then \(H^{1,0}(S)^-=0\).
\end{proposition}

\begin{proof}
Suppose \(u>0\). Theorem~\ref{thm:surface-cover}(2) gives an inclusion of Hodge structures
\[
 H^1(S,\Q)^-\hookrightarrow H^3(X,\Q)(1).
\]

For \(n\ge6\), Lemmas~\ref{lem:spin-minimum} and~\ref{irr:bounds} give \(32\le2u\le28\), since \(\dim T\ge12\). For \(n=5\) we have \(\dim T\ge13\), giving \(64\le2u\le32\).
\end{proof}

\subsection{The K3 surface and its quotient}

\begin{proposition}\label{prop:double-k3}
If \(u=0\), the minimal model \(Z\) of \(S\) is a K3 surface. The morphism to \(Y\) and the involution descend to \(Z\), and
\[
 \rho(Z)=24-b_2 .
\]
The anti-invariant divisor classes on \(Z\) are spanned over \(\Q\) by the differences \([E]-[\iota E]\) for curves \(E\) contracted by \(Z\to Y\).
\end{proposition}

\begin{proof}
Write \(p_D\colon D'\to D\) for the general curve cover. The ambient hyperplanes give a base-point-free subspace \(W_D\subset H^0(D,H_Y|_D)\) of dimension \(n\), inducing a birational map to the hyperplane section of \(Y\).

By Theorem~\ref{thm:surface-cover}(2), \(g(D')-g(D)=n\). For a nonzero anti-invariant canonical section \(\alpha\) on \(S\), equivariant adjunction gives the first isomorphism in
\[
 p_D^*W_D\xrightarrow[\sim]{\ \cdot\alpha|_{D'}\ }H^0(D',K_{D'})^-
 \simeq H^0(D,K_D\otimes\mathcal L_D),
\]
where \(\mathcal L_D^{-1}\) is the anti-invariant summand of \((p_D)_*\mathcal O_{D'}\). Here \(\alpha|_{D'}\ne0\) by generality of \(D'\), and both spaces in the first map have dimension \(n\). The second isomorphism is the canonical bundle formula for \(p_D\).

The base divisor of \(|K_D\otimes\mathcal L_D|\) pulls back to \(\operatorname{div}(\alpha|_{D'})\), as the anti-invariant generator \(dw/z=2\,dz\) is nonvanishing at a ramification point \(w=z^2\). The base point argument in the proof of \cite[Proposition~6.3]{HD} applies here. Indeed, a base point \(p\) would give
\[
 \mathcal L_D\simeq\mathcal O_D(p-E_0),\qquad
 E_0\ge0,\qquad \deg E_0=1-\deg\mathcal L_D\in\{0,1\}
\]
by Riemann--Roch. The branch divisor \(R\) is reduced, and \(\mathcal L_D\) is nontrivial if \(R=0\). Thus \(R+2E_0\sim2p\) and \(R+2E_0\ne2p\). The two divisors span a base-point-free pencil since \(g(D)=n+1-\deg\mathcal L_D\ge n\). The \(g(D)-\deg E_0=n\) sections pulled back from \(\mathcal O_{\PP^1}(g(D)-1-\deg E_0)\) and multiplied by the section of \(p+E_0\) span \(H^0(D,K_D\otimes\mathcal L_D)\). This contradicts birationality. Hence \(K_SH_S=0\).

For the contraction \(\pi\colon S\to Z\) to the minimal model, write \(K_S=\pi^*K_Z+E\) with \(E\) effective and supported on all exceptional curves. Nefness of \(K_Z\) and \(H_S\) gives
\[
 0=K_SH_S=(\pi^*K_Z)H_S+EH_S,\qquad (\pi^*K_Z)H_S,EH_S\ge0.
\]
By the Hodge index theorem, \((\pi^*K_Z)H_S=0\) and \(K_Z^2\ge0\) give \(K_Z\equiv0\). Since \(p_g(Z)>0\), we have \(K_Z\simeq\mathcal O_Z\). Also \(EH_S=0\), so \(S\to Y\) contracts the exceptional curves and descends to \(Z\).

The involution descends by uniqueness of the minimal model. If \(Z\) were abelian, its action by \(-1\) on \(H^{2,0}(Z)=\bigwedge^2H^{1,0}(Z)\) would force \(H^{1,0}(Z)^-\ne0\). Since \(H^{1,0}(S)^-=0\), \(Z\) is a K3 surface.

The Stein factorization of \(Z\to Y\) is \(Z\to S_0\to Y\), since \(S_0\) is the normalization of \(Y\) in the function field of \(Z\). Let \(R_Z\) be the union of curves contracted by \(Z\to S_0\). The intersection form on its components is negative definite. By the proof of Lemma~\ref{lem:block-cohomology}, \(\IH^2(S_0,\Q)^-=T\). The decomposition theorem for the resolution gives
\[
 H^2(Z,\Q)^-=T\oplus\langle [E]:E\subset R_Z\rangle_\Q^- .
\]
The invariant part is algebraic since \(\iota^*\alpha=-\alpha\). The projection of \(T\) onto \(\NS(Z)_\Q\) vanishes, as \(T\) is simple and has a nonzero \((2,0)\)-part. Thus \(T=\NS(Z)_\Q^\perp\), giving both the assertion on divisor classes and \(\rho(Z)=22-\dim T=24-b_2\).
\end{proof}

\begin{proposition}\label{com:quot}
Suppose \(e=2\) and \(u=0\). Let \(\pi\colon Z\to Q=Z/\iota\) be the quotient of the K3 surface of Proposition~\ref{prop:double-k3}. Write \(M\) for the pullback of \(\mathcal O_Y(1)\) to \(Q\), \(H=\pi^*M\) and \(R\) for the branch divisor.
\begin{enumerate}
\item The quotient \(Q\) is smooth. Either \(Q\) is Enriques and \(R=0\), or \(Q\) is rational and \(R\in|-2K_Q|\) is smooth and nonempty.
\item The hyperplane system is complete, \(B=|M|\), and \(H^2=2M^2\). For its generic member \(C\) and \(C'=\pi^*C\), evaluation induces an isogeny \(\operatorname{Prym}(C'/C)\to A_\eta\) over \(K=\C(B)\).
\end{enumerate}
\end{proposition}

\begin{proof}
The involution acts by \(-1\) on \(H^{2,0}(Z)\). At every fixed point its eigenvalues are \(1,-1\), so the quotient is smooth with smooth branch if the fixed locus is nonempty. The induced map \(Q\to Y\) is birational.

Multiplication by a symplectic form identifies the anti-invariant summand of \(\pi_*\mathcal O_Z\) with \(K_Q\), since invariant two-forms descend. Thus \(R\in|-2K_Q|\). We have \(q(Q)=p_g(Q)=0\). If \(R=0\), the canonical bundle has order two and \(Q\) is Enriques. Otherwise \(K_Q\) has negative intersection with an ample class, so \(Q\) is rational.

A general hyperplane avoids the images of the exceptional curves of \(S\to Z\). Its pullbacks to \(Z\) and \(Q\) therefore give the same curve cover as \(D'\to D\). By Lemma~\ref{irr:bounds}, the ambient sections exhaust \(H^0(S,H_S)^+\), since multiplication by \(\omega\) is injective there. This space identifies with \(H^0(Z,H)^+=H^0(Q,M)\). The intersection formula follows by pullback and the isogeny follows from Theorem~\ref{thm:surface-cover}(2) with \(u=0\).
\end{proof}

\begin{proposition}\label{prop:double-plane}
Suppose \(e=2\) and \(b_2\ge23\). Then \(b_2=23\), and the following hold.
\begin{enumerate}
\item There is a double cover \(Z\to\PP^2\) branched over a smooth plane sextic. The map \(Z\to Y\subset B^\vee\) is its composition with the \(m\)-th Veronese embedding for some \(m>0\). In particular,
\[
 B=|\mathcal O_{\PP^2}(m)|,\qquad n=\frac{m(m+3)}2.
\]
\item Over \(\C(B)\), the generic fibre of \(A\) is isogenous to the Prym of the double cover of the generic plane curve, branched at its \(6m\) intersections with the sextic.
\end{enumerate}
\end{proposition}

\begin{proof}
Propositions~\ref{prop:double-cover-irregularity} and~\ref{prop:double-k3} give \(u=0\) and \(1\le\rho(Z)=24-b_2\le1\). Thus \(b_2=23\). Pullback gives \(1\le\rho(Q)\le\rho(Z)=1\). An Enriques surface has Picard number ten, so Proposition~\ref{com:quot} makes \(Q\) rational. Hence \(Q\simeq\PP^2\) and the branch divisor is a smooth plane sextic.

Write \(M=\mathcal O_{\PP^2}(m)\), where \(m>0\). Completeness gives the Veronese embedding and \(n=h^0(M)-1=m(m+3)/2\). A general member meets the sextic transversely in \(6m\) points, giving the asserted Prym isogeny by Proposition~\ref{com:quot}.
\end{proof}

\subsection{Reduced members}\label{com:quotient}

Suppose \(u=0\). We use the notation of Proposition~\ref{com:quot}, writing \(D\) for the branch divisor and \(C'=\pi^*C\) for \(C\in|M|\).

\begin{lemma}\label{com:red}
Over a general point of every prime divisor in \(|M|\), the pullback curve is reduced. Each component of \(D\) has positive \(M\)-degree. The curves contracted by \(H\) form disjoint chains of smooth rational curves.
\end{lemma}

\begin{proof}
For a smooth pullback curve \(C'\) defined by \(\pi^*s\), adjunction and a generator \(\Omega\) of \(H^0(Z,K_Z)\) give an isomorphism
\[
 T_{B,[s]}\xrightarrow[\sim]{\ v\mapsto
       \operatorname{Res}_{C'}((\pi^*v/\pi^*s)\Omega)\ } H^{1,0}(C')^- .
\]
The intersection form on the covering curves and the polarization pulled back from \(A\) via the isogeny of Proposition~\ref{com:quot} give two flat polarizations on the anti-invariant summand. Their ratio is a flat endomorphism commuting with the Hodge complex structure, positive self-adjoint for the Hodge metric. Its eigenvalues are constant, so the two Hodge norms are uniformly comparable. We compare determinant norms along a general line \(L\subset B\).

At a special pullback curve \(\sum m_j C_j\), choose a bidisc at a general point of each component, off the base points. The parameter of the pencil is \(t=z^m\), \(m=m_j\). A linear combination of the residue frame with coefficients \(c\) has expression
\[
 \frac{a_c(z,w,t)}{m z^{m-1}}\,dw,\qquad
 a_c=\sum_{i=0}^{m-1} z^i a_{c,i}(z^m,w,t).
\]
Summing squares over all \(m\) roots gives, up to a positive constant, the contribution
\[
 \sum_{i=0}^{m-1}|t|^{2(i+1-m)/m}
       \int |a_{c,i}(t,w,t)|^2\,d\mathrm{area}(w).
\]
The smallest eigenvalue of the Gram form is bounded away from zero. Otherwise a convergent sequence of unit vectors would give a nonzero tangent vector whose section vanishes to order at least \(m_j\) along every \(C_j\). It would be a multiple of the defining section.

If \(m\ge2\), a section not vanishing on \(C_j\) shows that the determinant norm grows at least as \(|t|^{-(1-1/m)}\).

Pass to a finite cover making the monodromies unipotent. The algebraic comparison extends meromorphically and the unipotent extension commutes with further finite pullback.

Write \(\nu_s\) for the order of the determinant comparison from \(\det T_B|_L\) to the semistable Hodge line, divided by the ramification index. A regular frame of the unipotent extension has norm bounded above by a power of \(1+|\log|t||\), by the exponential formula for the canonical extension. Thus \(\nu_s\le0\). For fibres of types \(\mathrm{II},\mathrm{III},\mathrm{IV}\) the local orders are \(d_s=6,4,3\).

After the base change giving good reduction, the determinant has a nontrivial inertia character, since exactly one of the two moving eigenlines belongs to \(H^{1,0}\). Hence \(\nu_s\le-1/d_s\). By \cite[Lemma~4.1]{FWZ},
\[
 \sum_s\nu_s=\deg_{\mathrm{norm}}\det F^1-(n+1)
 =-\frac{N_{\mathrm{II}}}6-\frac{N_{\mathrm{III}}}4-\frac{N_{\mathrm{IV}}}3 .
\]
Thus each upper bound on \(\nu_s\) is an equality. If any \(m_j\ge2\), the determinant estimate would give
\[
 -\tfrac13\le\nu_s\le -(1-1/m_j)\le-\tfrac12.
\]
A general line meets every prime divisor, which proves the first assertion.

A branch component contracted to a point would give multiplicity at least two above each hyperplane through that point. Finally the exceptional intersection matrices are negative definite, with diagonal entries \(-2\) by adjunction. The graphs are forests with simple edges. If a contracted curve \(E\) met at least three others, the reduced pullback of a general hyperplane through its image would satisfy \(0=H\cdot E\ge-2+3\).
\end{proof}

\begin{lemma}\label{com:inv}
Let \(Z\to\PP^1\) be an equivariant pencil with connected fibres such that all contracted curves are vertical. Every component of positive \(H\)-degree in a fibre fixed by the involution is invariant. In each fibre exchanged with another there is exactly one component of positive degree.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:double-k3}, for every component \(E\) the class of \(E-\iota E\) is a rational combination of contracted curves. In a fibre \(\sum m_jE_j\),
\[
 \left(\sum m_j x_j E_j\right)^2
 =-\sum_{j<k}m_jm_k(E_jE_k)(x_j-x_k)^2 .
\]
Intersect the relation with the components in this fibre. The coefficients divided by \(m_j\) must all agree by connectedness. Two positive components exchanged in the same fibre would give opposite signs. If \(\iota E\) is in another fibre, any other positive component in the first would give zero where \(E\) gives a nonzero coefficient.
\end{proof}

\subsection{Monodromy at nodes and tangencies}

\begin{lemma}\label{com:scale}
Write \(N=H_1(C',\Z)\), with intersection form \(E\). For local monodromy \(T\) at an ordinary node off \(D\) and at a simple tangency with \(D\), respectively, the endomorphism \(T-1\) of \(N_\Q^-\) is given up to a common sign by
\[
 x\longmapsto E(x,\alpha)\delta,\quad \delta=\alpha-\iota\alpha,
 \qquad x\longmapsto E(x,\beta)\beta ,
\]
where \(\alpha,\iota\alpha\) are the two lifts of the ordinary vanishing cycle and \(\beta\) is the vanishing cycle at the contact.

Suppose a node on \(D\), with both branches transverse to \(D\), admits independent perturbations of the value and the normal linear coefficient after completing the square along \(D\). Then paths can be chosen with \(|E(\alpha,\beta)|=1\). For a monodromy-invariant lattice \(\Gamma\subset N_\Q^-\) normalized by \(\Gamma\cap\Q\delta=\Z\delta\), one has
\[
 \Gamma\cap\Q\beta=\Z s\beta,\quad s=1\text{ or }2,\qquad
 E(\Gamma,\alpha)\subset\Z,\qquad E(\Gamma,\beta)\subset s\Z .
\]
\end{lemma}

\begin{proof}
The two disjoint twists at an ordinary node give the first formula. At a tangency there is a single twist about a circle reversed by \(\iota\). At the specified node take the branch coordinate \(y=z^2\). Completing the square and applying Weierstrass preparation give
\[
 x^2=z^4+uz^2+v=(z^2-a)(z^2-b).
\]
For \(0<a<b\) the intervals between consecutive roots lift to circles. The middle one shrinks at \(a=0\), the outer ones at \(a=b\). Neighbouring circles cross once at their common endpoint in a square-root coordinate. The two twists send \(s\beta\) and \(\delta\), respectively, to
\[
 s\beta\pm s\delta,\qquad \delta\pm 2\beta.
\]
Thus \(s,2/s\in\Z\). Applying the same formulas to any \(x\in\Gamma\) gives the two inclusions.
\end{proof}

\section{Covers of Degree One and K3 Surfaces}\label{sec:degree-one}

Suppose \(n\ge4\), \(Z_s\) is a curve and the cover in Proposition~\ref{prop:reconstruction} has degree one. We first determine the hyperplane system when \(h^{1,0}(S)=0\).

\subsection{The K3 surface and its relative Jacobian}

\begin{lemma}\label{lem:regular-k3}
Suppose \(e=1\) and \(h^{1,0}(S)=0\). The minimal model \(Z\) of \(S\) is a K3 surface. The morphism to \(Y\) descends to \(Z\) and is given by a complete linear system \(|H|\) with
\[
 H^2=2n-2,\qquad \rho(Z)=24-b_2.
\]
The curves contracted by \(|H|\) span a lattice of rank \(23-b_2\).
\end{lemma}

\begin{proof}
Let \(H_S\) be the pullback of \(\mathcal O_Y(1)\) to \(S\). By Theorem~\ref{thm:surface-cover}(1), \(p_g(S)=1\) and a general hyperplane curve \(C_x\) has genus \(n\). By adjunction, multiplication by the restriction of a nonzero section of \(K_S\) gives an injection
\[
 H^0(C_x,H_S|_{C_x})\hookrightarrow H^0(C_x,K_{C_x}).
\]
This map is an isomorphism, since the restricted hyperplanes span a subspace of dimension \(n=g(C_x)\). The divisor sequence gives \(h^0(S,H_S)\le n+1\), so the hyperplane series is complete. Since \(|K_{C_x}|\) is base point free, the section of \(K_S\) has no zero on \(C_x\). Thus \(K_S\cdot H_S=0\).

Let \(\pi\colon S\to Z\) be the contraction to the minimal model. Write \(K_S=\pi^*K_Z+E\), where \(E\) is effective with support the exceptional locus. Since \(K_Z\) and \(H_S\) are nef,
\[
 0=K_S\cdot H_S=K_Z\cdot\pi_*H_S+E\cdot H_S
\]
forces both terms to vanish. Thus \(H_S=\pi^*H\) for \(H=\pi_*H_S\), and \(H^2=2n-2\) by adjunction. The index theorem gives \(K_Z\equiv0\). Since \(K_Z\) is effective and \(h^{1,0}(Z)=0\), \(Z\) is a K3 surface.

By the decomposition theorem for \(Z\to Y^\nu\) and \eqref{eq:normalization},
\[
 H^2(Z,\Q)\simeq\Q(-1)\oplus T\oplus
 \bigoplus_{H\cdot E_i=0}\Q[E_i],
\]
where the \(E_i\) are the contracted irreducible curves. Their intersection matrix is negative definite. Since \(T\) has no rational classes of type \((1,1)\), the two rank formulas follow.
\end{proof}

\begin{proposition}\label{prop:degree-one-surface}
Suppose \(e=1\) and \(b_2\ge23\). Then \(b_2=23\) and \(Y\subset B^\vee\) is a K3 surface of Picard number one.
\begin{enumerate}
\item The embedding is given by \(|h|\), where \(h=\mathcal O_Y(1)\) and \(h^2=2n-2\). If \(n=4,5\), then \(h\) is primitive.
\item Over a dense open subset of \(B=|h|\), evaluation induces an isogeny from the relative Jacobian of the universal curve to \(A\).
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:surface-cover}(1) and Lemma~\ref{lem:surface-pg-one}, the minimal model \(Z\) satisfies \(21\le b_2-2=\dim T\le22-\rho(Z)\). Thus \(b_2=23\) and \(Z\) is a K3 surface of Picard number one. In particular, \(\operatorname{Alb}(S)=0\), and the isogeny in Theorem~\ref{thm:surface-cover}(1) is defined on the entire Jacobian. It extends to an isogeny of abelian schemes over a dense open subset of \(B\).

By Lemma~\ref{lem:regular-k3} the hyperplane class descends to an ample class \(h\) on \(Z\) with \(h^2=2n-2\).

Write \(h=dH\), where \(H\) is the ample generator of \(\operatorname{Pic}(Z)\). If \(n\ge6\), every nonzero effective divisor \(D\) on \(Z\) satisfies
\[
 h\cdot D\ge dH^2=\sqrt{(2n-2)H^2}\ge\sqrt{20}>4.
\]
If \(h\) were not very ample, Knutsen's criterion \cite[Theorem~1.1]{Knutsen} would give a nonzero effective \(D\) with \(h\cdot D\le4\). Thus \(|h|\) embeds \(Z\) as \(Y\).

For \(n=4,5\) the same criterion shows that \(H\) is base point free, and very ample if \(H^2\ge4\). Indeed, failure of either assertion would give a nonzero effective divisor \(D\) with \(2D^2\le H\cdot D\), impossible for a positive multiple of \(H\).

In this range \(d>1\) would force \(n=5\), \(d=2\) and \(H^2=2\). In this case \(|H|\) defines a double cover of \(\PP^2\). Since \(h^0(Z,2H)=6\), every member of \(|2H|\) is the pullback of a conic, contradicting birationality of \(Z\to Y\). Thus \(d=1\) and \(|h|\) embeds \(Z\) as \(Y\).
\end{proof}

\begin{lemma}\label{lem:integral-jacobians}
Suppose \(e=1\) and \(b_2\ge23\). Let \(C/K\) be the generic hyperplane curve of \(Y\).
\begin{enumerate}
\item The fibre of the universal curve over each point of \(B=|h|\) of codimension at most two is geometrically integral.
\item There is an isomorphism of abelian varieties \(\operatorname{Pic}^0(C)\simeq A_\eta\) over \(K\).
\end{enumerate}
\end{lemma}

\begin{proof}
Write \(h=dH\) as in the proof of Proposition~\ref{prop:degree-one-surface}. If \(d=1\), every member of \(|h|\) is integral. For \(d\ge2\), every nonintegral member is a sum of divisors of classes \(aH\) and \((d-a)H\) for some \(1\le a<d\). By Riemann--Roch and Kodaira vanishing, the image of \(|aH|\times |(d-a)H|\to |dH|\) has codimension at least
\[
 a(d-a)H^2-1\ge(d-1)H^2-1\ge3,
\]
since \(H^2\in2\Z_{>0}\) and \(d^2H^2=2n-2\ge10\) for \(d\ge2\) by Proposition~\ref{prop:degree-one-surface}(1). The same argument applies after any algebraically closed extension, since the Picard scheme of a K3 surface is discrete. This proves (1).

For (2), we apply the integral monodromy argument in the proof of \cite[Lemma~6.7]{HD}. A general pencil in \(|h|\) is Lefschetz by \cite[Expos\'e~XVII, Theorem~2.5.2]{KatzLefschetz} and has irreducible fibres by (1). Its vanishing cycles are primitive and generate \(N=H_1(C_x,\Z)\), since the pencil has a section and the blowup of \(Y\) is simply connected \cite[Lemma~4.3]{KobayashiMonden}. The vanishing lines form a single orbit by irreducibility of the dual variety.

Let \(\Gamma\subset N_\Q\) be the inverse image of \(H_1(A_x,\Z)\) under the isomorphism on rational homology induced by the isogeny of Proposition~\ref{prop:degree-one-surface}(2). Monodromy preserves \(\Gamma\), since the inclusion of the open set where the isogeny is defined into the locus of smooth curves induces a surjection on fundamental groups. Thus for some \(m\ge1\) and every vanishing cycle \(\delta\),
\[
 \Gamma\cap\Q\delta=\tfrac1m\Z\delta,\qquad
 (T_\delta-1)m\Gamma\subset\Z\delta.
\]
The first equality gives \(N\subset m\Gamma\) and the second inclusion gives \(m\Gamma\subset N^\vee=N\) by Picard--Lefschetz. The kernel of the isogeny is therefore the full \(m\)-torsion on one fibre, hence on the connected open set by finite \'etaleness. Factoring through multiplication by \(m\) proves (2).
\end{proof}

\subsection{Torsors under the Jacobian}

For \(e=1\) and \(b_2\ge23\), Lemma~\ref{lem:integral-jacobians}(2) identifies \(X_\eta\) with a torsor under \(J(C)\). We will also need the descent of such torsors when the incidence variety is an open subset of the universal curve.

\begin{lemma}\label{lem:twisted-picard-generic}
Let \(B=\PP^n\), \(n\ge2\), and \(K=\C(B)\). Let \(p\colon I\to B\) be a flat family of curves with regular integral total space and smooth projective geometrically connected generic fibre \(C/K\). Let \(h\colon I\to S\) be a morphism to a smooth projective surface. Suppose that
\begin{enumerate}
\item over the generic point of every prime divisor in \(B\) the fibre of \(p\) is geometrically integral of multiplicity one,
\item over a general point of every codimension-two subvariety of \(B\) there is a point where \(p\) is smooth,
\item \(h^*\colon\operatorname{Br}(S)\to\operatorname{Br}(I)\) is surjective.
\end{enumerate}
Let \(Z\) be a \(J(C)\)-torsor over \(K\). If for every prime divisor \(D\subset B\) we have
\[
 Z\bigl(\operatorname{Frac}\mathcal O^{\mathrm{sh}}_{B,D}\bigr)\ne\varnothing,
\]
then \(Z\) is isomorphic as a torsor to a degree component of the Picard space of \((h^*\alpha)|_C\)-twisted line bundles for some \(\alpha\in\operatorname{Br}(S)\).
\end{lemma}

\begin{proof}
We adapt \cite[Lemmas~6.8 and~6.9]{HD} to the case where \(p\) need not be proper. Let \(M=\operatorname{Pic}(C_{\overline K})\) and \(j:\operatorname{Spec}K\to B\). By finite splitting and restriction--corestriction, the image \(\xi\) of \([Z]\) in \(H^1(K,M)\) is torsion. Its image in \(H^0(B,R^1j_*M)\) vanishes at all geometric points above points of codimension at most one by the hypothesis on strict henselizations. The zero locus is open. Thus on some \(U'\subset B\) with complement of codimension at least two, the Leray sequence gives a torsion lift
\[
 \zeta\in H^1(U',j_*M)\hookrightarrow H^1(K,M).
\]

We use the following identifications on \(U'\).
\[
 p_*\mathbf G_m=\mathbf G_m,\qquad R^1p_*\mathbf G_m\simeq j_*M .
\]
Let \(W\to U'\) be an integral \'etale chart and write \(F=\C(W)\). A unit on \(I_W=I\times_B W\) restricts on \(C_F\) to an element of \(F^*\), since the generic curve is proper and geometrically integral. Its orders along every prime divisor of \(W\) vanish, as seen on the components above those divisors. Hence it is a unit on \(W\).

For the second identification, consider restriction to the generic curve. The obstruction to representing an invariant class of line bundles on \(C_{\overline F}\) by a line bundle on \(C_F\) lies in
\[
 \ker\bigl(\operatorname{Br}(F)\longrightarrow\operatorname{Br}(C_F)\bigr).
\]
By flatness and the first hypothesis, each prime divisor of \(W\) has one prime divisor above it in \(I\times_B W\), with multiplicity one and a regular residue-field extension. Restriction on \(H^1(-,\Q/\Z)\) is injective along this extension. Compatibility of residues and purity place the obstruction in \(\operatorname{Br}(W)\) \cite[Lemmas~2.1--2.2]{Alexandrou}.

The obstruction vanishes \'etale locally on \(W\). The descended line bundle extends by taking the closure of a divisor in \(I\times_B W\), which is regular. This proves surjectivity.

For injectivity, a line bundle on \(I\times_B W\) which is trivial on \(C_{\overline F}\) is trivial on \(C_F\) by Hilbert~90. The divisor of a generic trivialization is vertical and is pulled back from \(W\) by flatness and integrality over its prime divisors. The line bundle is thus trivial locally over \(W\).

Write \(I'=p^{-1}(U')\) and \(\Delta=B\setminus U'\). Consider an \(r\)-torsion class in \(\ker[p^*:H^3(U',\mathbf G_m)\to H^3(I',\mathbf G_m)]\). The Kummer sequence gives a lift \(u\in H^3(U',\boldsymbol\mu_r)\) with \(p^*u\) in the image of \(\operatorname{Br}(I')/r\). Since \(p\) is flat, \(I\setminus I'\) has codimension at least two. Purity gives \(\operatorname{Br}(I)\simeq\operatorname{Br}(I')\). Thus \(p^*u\) extends to \(H^3(I,\boldsymbol\mu_r)\).

We claim that the following pullback is injective.
\[
 H^4_{\Delta}(B,\boldsymbol\mu_r)\xrightarrow{\ p^*\ }
 H^4_{p^{-1}(\Delta)}(I,\boldsymbol\mu_r).
\]
In the source we may omit loci of codimension at least three by comparison with singular cohomology and the dimension bound on Borel--Moore homology. The Thom isomorphism then gives one copy of \(\Z/r\) for each codimension-two component of \(\Delta\).

At a general point of each such component choose a smooth point of \(p\) above it. On a transverse disc of complex dimension two in \(I\) mapping isomorphically to a transverse disc in \(B\), the pullback of its Thom class has coefficient one. All other Thom classes restrict to zero there. This proves the claim.

Since \(p^*u\) extends, \(p^*(\partial u)=\partial(p^*u)=0\). Injectivity gives \(\partial u=0\), and \(H^3(B,\boldsymbol\mu_r)=0\) because \(B\) is projective space. Thus \(u=0\) and \(p^*\) on \(H^3(-,\mathbf G_m)\) is injective on torsion.

The Leray differential
\[
 d_2^{1,1}\colon H^1(U',R^1p_*\mathbf G_m)\longrightarrow H^3(U',\mathbf G_m)
\]
has image in \(\ker p^*\), so \(d_2^{1,1}(\zeta)=0\). Hence \(\zeta\) comes from \(H^2(I',\mathbf G_m)=\operatorname{Br}(I')\). Here we use that on a regular integral scheme this cohomology group injects into the Brauer group of the function field. By purity and the surjectivity hypothesis, the class on \(I'\) comes from some \(\alpha\in\operatorname{Br}(S)\).

On the geometric generic curve the gerbe for \((h^*\alpha)|_C\) has a line bundle of weight one by Tsen's theorem. Its differences with its Galois translates represent the restriction of the Leray edge class to \(K\), up to inverting the gerbe \cite[Proposition~3.5]{HuybrechtsMattei}. Thus, after choosing the sign of \(\alpha\), the full twisted Picard space represents \(\xi\) in \(H^1(K,M)\).

The Galois action on the set of degrees is given by a continuous homomorphism to \(\Z\). Its image is finite, hence trivial, so every degree component is a \(J(C)\)-torsor over \(K\). Consecutive components differ by \([\operatorname{Pic}^1(C)]\). By the degree exact sequence, this class generates the kernel of \(H^1(K,J(C))\to H^1(K,M)\). Hence one of the components represents \([Z]\).
\end{proof}

\begin{corollary}\label{com:br}
Let \(p\) and \(h\) satisfy the hypotheses of Lemma~\ref{lem:twisted-picard-generic}. Let \(f\colon X\to B\) be a Lagrangian fibration on a projective IHS manifold \(X\) with \(\rho(X)=2\). For any \(K\)-homomorphism \(u:A_\eta\to J(C)\), the pushout of \(X_\eta\) by \(u\) is a degree component of the Picard space of \((h^*\alpha)|_C\)-twisted line bundles for some \(\alpha\in\operatorname{Br}(S)\). If \(u\) is an embedding, \(X_\eta\) is an \(A_\eta\)-coset in this component.
\end{corollary}

\begin{proof}
For each prime divisor \(D\subset B\), the geometric generic fibre over \(D\) is reduced by \cite[Corollary~1.2]{KOS}. By flatness and Hensel's lemma, a smooth point over the separably closed residue field of \(\mathcal O^{\mathrm{sh}}_{B,D}\) lifts to a section over this ring. Thus \(X_\eta\) and its pushout have points over \(\operatorname{Frac}\mathcal O^{\mathrm{sh}}_{B,D}\), and Lemma~\ref{lem:twisted-picard-generic} applies.

For an embedding the canonical morphism from \(X_\eta\) to the pushout identifies it with a coset. This can be checked after a field extension trivializing the torsor.
\end{proof}

\begin{remark}\label{rem:br-forest}
The map \(\operatorname{Br}(S)\to\operatorname{Br}(I)\) in Lemma~\ref{lem:twisted-picard-generic} is surjective for a projective bundle or an affine space bundle by the projective bundle formula and homotopy invariance. The same holds for such a bundle over \(S\setminus R\) when \(R\) is a forest of smooth rational curves. In fact comparison and duality give
\[
 H^3_R(S,\mu_m)\simeq H_1(R,\Z/m)=0 .
\]
Thus a Kummer lift of any \(m\)-torsion Brauer class on the complement extends to \(S\). The same vanishing holds for the product of the pair with an affine space by homotopy invariance with supports.
\end{remark}

\subsection{Moduli of stable objects}

\begin{proposition}\label{prop:degree-one-type}
If \(6\le n\le9\), \(e=1\) and \(b_2\ge23\), then \(X\) is of \(K3^{[n]}\)-type.
\end{proposition}

\begin{proof}
Let \(C/K\) be the generic hyperplane curve of \(Y\). The universal curve is a projective bundle over \(Y\) and a relative effective Cartier divisor over \(B=|h|\). It is flat over \(B\) with geometrically integral fibres in codimension at most two by Lemma~\ref{lem:integral-jacobians}(1). Applying Corollary~\ref{com:br} to the isomorphism \(A_\eta\simeq J(C)\) of Lemma~\ref{lem:integral-jacobians}(2), we obtain an \(\alpha\in\operatorname{Br}(Y)\) for which \(X_\eta\) is a degree component of the \(\alpha|_C\)-twisted Picard space.

Over a connected open set of smooth members of \(|h|\), the chosen component extends to a family \(P\) with generic fibre \(X_\eta\). Choose a rational \(B\)-field lift \(B_0\) of \(\alpha\). For \(i:C_x\hookrightarrow Y\) and a twisted line bundle \(L\) parametrized by \(P_x\), let \(v=v^{B_0}(i_*L)\) be the twisted Mukai vector. This vector is constant on \(P\), since local universal families differ by tensoring with line bundles from the parameter space.

Let \(H\) be the ample generator of \(\operatorname{Pic}(Y)\). Then
\[
 e^{-B_0}v=(0,h,a_v),\qquad v^2=h^2=2n-2 .
\]

The stability argument in the proof of \cite[Proposition~6.10]{HD} applies to \((Y,h)\). It uses \(\operatorname{Pic}(Y)=\Z H\) and a stability condition \(\sigma_t\) associated with \(B_0+\mathrm{i}tH\), where
\[
 t>0,\qquad t^2\notin\Q,\qquad t^2H^2>h^2+2+2|a_v|.
\]
Then \(\sigma_t\) is generic for \(v\) and \(i_*L\) is stable. Pushforward induces a morphism \(P\to M_{\sigma_t}(v)\) injective on geometric points. Both spaces are irreducible of dimension \(2n\) by the construction of \(P\) and \cite[Theorem~2.15 and the discussion preceding it]{BayerMacri}. Thus \(X\) is birational to \(M_{\sigma_t}(v)\).

If \(v=mv_0\) with \(m\ge2\) and \(v_0\) primitive, then
\[
 10\le m^2v_0^2=2n-2\le16,\qquad v_0^2\in2\Z_{>0},
\]
so \(n=9\), \(m=2\) and \(v_0^2=4\). A stable object \(F_0\) of class \(v_0\) exists by \cite[Theorem~2.15(b)]{BayerMacri}, and \([F_0^{\oplus2}]\) is singular by \cite[Theorem~7.1]{Sacca}. By genericity the strictly semistable locus is the image of the direct sum map from \(M_{\sigma_t}(v_0)^2\). Thus
\[
 \operatorname{codim}\operatorname{Sing} M_{\sigma_t}(v)
 \ge (16+2)-2(4+2)=6.
\]
The moduli space is \(\Q\)-factorial with symplectic singularities \cite[Theorem~3.10 and the discussion preceding Theorem~2.15]{BayerMacri}, hence terminal by \cite[Lemma~5.6]{Sacca}. Birationality to \(X\) now forces smoothness by \cite[Proposition~6.5]{GLR}, a contradiction.

Therefore \(v\) is primitive, and \(M_{\sigma_t}(v)\) is of \(K3^{[n]}\)-type by \cite[Theorem~3.6(a)]{BayerMacri}. Since birational projective IHS manifolds are deformation equivalent \cite[Proposition~5.12]{Sacca}, \(X\) has the same deformation type.
\end{proof}

\section{Double Covers of Plane Cubics}\label{prym:section}

For \(6\le n\le9\) the only solution of \(n=m(m+3)/2\) in Proposition~\ref{prop:double-plane} is \(n=9\), \(m=3\). For \(m\ge4\) the proof of \cite[Proposition~7.6]{HD} uses the union of a cubic tangent to the branch sextic and a curve of degree \(m-3\). For \(m=3\) we use two degenerations, one to a tangent cubic and one to a line and a conic.

\subsection{Vanishing cycles and boundary classes}\label{sec:saturation}

Let \(f:X\to B\) be a flat projective Lagrangian fibration with \(X\) smooth symplectic and \(B\) smooth. Assume the fibre over a general point of each prime divisor has a component of multiplicity one. Let \(\eta\) be the generic point of \(B\) and let \(p:\mathcal C\to B'\) be a flat projective family of connected nodal curves over an open subset \(B'\subseteq B\), with smooth generic fibre \(\mathcal C_\eta\) and a surjection \(J(\mathcal C_\eta)\to A_\eta\) onto the abelian variety of translations of the generic fibre of \(f\).

On a small polydisc in \(B'\), suppose the discriminant of \(p\) consists of transverse smooth branches \(t_i=0\), \(1\le i\le k\), and each node has equation \(zw=t_i\) for some \(i\). Choose a base point \(x\) in the polydisc where both families are smooth and the surjection is defined. Write \(\Gamma=H_1(X_x,\Z)\) and let \(T_i\) be the monodromy on \(\Gamma\) about \(t_i=0\) in this common open set.

\begin{lemma}[{\cite[Lemma~7.3]{HD}}]\label{prym:saturate}
If the images \(L_i=\im(T_i-1:\Gamma_\Q\to\Gamma_\Q)\) are independent lines, then
\[
 \Gamma\cap\sum_i L_i=\bigoplus_i(\Gamma\cap L_i).
\]
\end{lemma}

\begin{lemma}\label{com:cut}
\begin{enumerate}
\item Let \(\widetilde U\to U\) be a connected unramified double cover of compact oriented surfaces with boundary, with involution \(\iota\). Suppose every boundary circle has two lifts. The sum \(w\) of one lift of each oriented boundary circle satisfies
\begin{equation}\label{com:boundary}
 w\in(1-\iota)H_1(\widetilde U,\Z),\qquad
 w=\frac{w-\iota w}{2}\quad\text{in }H_1(\widetilde U,\Q).
\end{equation}

\item Let \(\pi\colon Z\to Q\) be a double cover of smooth projective surfaces with smooth branch \(D\), possibly empty, and \(\pi_*\mathcal O_Z=\mathcal O_Q\oplus\mathcal O_Q(K_Q)\). Assume \(H^1(Q,\mathcal O_Q)=0\).

Let \(C_*=\sum_v C_v\) be a reduced connected member of a complete linear system \(|M|\), with smooth components and no component in \(D\). Assume its only singularities are transverse double points disjoint from \(D\). Suppose the components meet \(D\) only transversely or with ordinary contacts of order two at smooth points of \(C_*\), and each normalized inverse image of \(C_v\) is connected.

Then the crossings and contacts have independent smoothing parameters in \(|M|\), with a common parameter for the two nodes over each crossing. Write \(N=H_1(C',\Z)\) for a nearby smooth covering curve \(C'\). On \(N_\Q^-\) the images of \(T-1\) for the local monodromies \(T\) are independent lines generated by \(\delta_q=\alpha_q-\iota\alpha_q\) at a crossing \(q\) and by \(\beta_r\) at a contact \(r\), where \(\alpha_q,\beta_r\) are the corresponding vanishing cycles.

If the normalized cover of \(C_v\) is \'etale, the boundary class of \eqref{com:boundary} on the part of the smoothing over \(C_v\) satisfies
\[
 w\in(1-\iota)N,\qquad
 w=\sum_{q\in C_v}\pm\frac{\delta_q}{2}+
    \sum_{r\in C_v}\pm\beta_r ,
\]
where the two sums run over the incident crossings and contacts, respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write \(G=\pi_1(U)\) and \(H=\pi_1(\widetilde U)\). Since \(H/[G,H]\) is central in \(G/[G,H]\) and \(G/H\) is cyclic, \(G/[G,H]\) is abelian. Conjugation by an element of \(G\setminus H\) induces \(\iota\) on \(H_{\mathrm{ab}}\), so
\[
 \ker(H_{\mathrm{ab}}\to G_{\mathrm{ab}})=[G,H]/[H,H]=(1-\iota)H_{\mathrm{ab}}.
\]
The image of \(w\) is the full oriented boundary of \(U\), hence zero.

(2) Let \(\Xi\) consist of the crossings and contacts, and let \(E_v\) be the reduced contact divisor on \(C_v\). By restriction to the components and adjunction we have
\[
 0\longrightarrow\mathcal O_Q\longrightarrow\mathcal I_\Xi(M)
 \longrightarrow
 \bigoplus_v\mathcal O_{C_v}(K_{C_v}-K_Q|_{C_v}-E_v)
 \longrightarrow0 .
\]
Indeed, a section vanishing at a crossing restricts to sections vanishing independently on the two branches. Subtracting the crossings from \(M|_{C_v}\) leaves \(\mathcal O_{C_v}(C_v)\). The line bundle \(\mathcal O_{C_v}(-K_Q|_{C_v}-E_v)\) defines the normalized cover, since normalization removes the double zeros of the branch equation. It has positive degree if simple branch points remain and is nontrivial two-torsion otherwise by connectedness. Serre duality on \(C_v\) and \(H^1(Q,\mathcal O_Q)=0\) give \(H^1(Q,\mathcal I_\Xi(M))=0\).

Evaluations at \(\Xi\) are the smoothing differentials up to nonzero scalars by the ordinary node equations, including the equation \(z^2=x^2\) at a contact. The two nodes over a crossing have the same parameter by the local splitting of the cover. The lifted family is flat by the relative Cartier construction and is connected nodal near this member. Properness excludes further singularities nearby.

Cutting a nearby smooth fibre along the vanishing circles gives one connected component for each \(C_v\). By relative homology the relations among the vanishing cycles are generated by the oriented boundaries of these pieces. They have equal coefficients at the two lifts of a crossing with compatible orientations, and zero coefficient on the vanishing circle at a tangency. Thus the differences at the crossings and the vanishing cycles at the tangencies are independent.

The product of the two twists over a crossing and the single twist at a contact give the asserted images, since the pairing on anti-invariants is nondegenerate.

For a component with \'etale normalized cover, remove discs around incident crossings and at each contact a disc containing the two merging branch points of the smoothing. The resulting cover is connected and free with two lifts of every boundary circle, by trivializing the family off the node neighbourhoods. Over a contact disc the covering annulus has oppositely oriented boundary circles homologous up to sign to its core. Formula~\eqref{com:boundary} gives the last assertion.
\end{proof}

\begin{lemma}\label{lem:two-crossings}
Assume the hypotheses of Lemmas~\ref{prym:saturate} and~\ref{com:cut}(2) for the family of double covers near \(C_*\). Suppose that under an identification \(\Gamma_\Q\simeq N_\Q^-\) the Jacobian quotient induces a nonzero rational multiple of \(1-\iota\) on homology and
\[
 (1-\iota)N\subseteq\Gamma\subseteq N^- .
\]
If the normalized inverse image of \(C_v\) is \'etale over \(C_v\), then \(C_v\cdot C_u\le1\) for every \(u\ne v\).
\end{lemma}

\begin{proof}
Suppose \(q,q'\) are distinct crossings of \(C_v\) and \(C_u\). The boundary class of Lemma~\ref{com:cut}(2) belongs to \(\Gamma\) and its component on \(\Q\delta_q\) is \(\pm\delta_q/2\). By Lemma~\ref{prym:saturate},
\[
 \delta_q/2\in\Gamma\subseteq N .
\]
In the smoothing, cross one of the two necks over \(q\) and return over \(q'\). The two normalized inverse images are connected, so one can join the ends to form an integral cycle pairing to \(\pm1\) with \(\delta_q\), a contradiction.
\end{proof}

\subsection{Monodromy of the double covers}

Let \(D\subset\PP^2\) be a smooth sextic, \(S\to\PP^2\) the double cover branched along \(D\), and \(B=|\mathcal O_{\PP^2}(3)|\). Let \(C_u\in B\) be smooth and transverse to \(D\), and let \(C'_u\to C_u\) be its pullback to \(S\). Write \(N=H_1(C'_u,\Z)\) and \(N^-=\ker(1+\iota)\), where \(\iota\) is the involution of the cover.

The general members of the two discriminant divisors give the following vanishing cycles.
\begin{enumerate}
\item A smooth plane curve with a simple tangency to \(D\) gives one node on the cover. Its vanishing cycle \(\beta\) lies above an arc between the two colliding branch points.
\item A plane curve with a node off \(D\) gives two nodes on the cover. Write \(\alpha,\iota\alpha\) for the classes of the two disjoint vanishing circles and let \(\delta=\alpha-\iota\alpha\).
\end{enumerate}
Let \(N_\beta,N_\delta\subset N^-\) be the spans over \(\Z\) of the cycles of each type transported to \(u\) along all paths.

\begin{lemma}\label{prym:vanishing-cycles}
Monodromy is transitive up to sign on each type of cycle. On \((N^-)_\Q\) the local monodromies satisfy \(\im(T_\beta-1)=\Q\beta\) and \(\im(T_\delta-1)=\Q\delta\). Moreover,
\begin{equation}\label{prym:spans}
 (1-\iota)N=2N_\beta+N_\delta .
\end{equation}
\end{lemma}

\begin{proof}
The proof of \cite[Lemma~7.4]{HD} applies to cubics. They separate second jets at one point and first jets at two distinct points, the latter by the monomials \(X^3,X^2Y,X^2Z,Y^3,Y^2X,Y^2Z\) at the first two coordinate points. Marking the point of tangency or the node gives a projective bundle over \(D\) or \(\PP^2\), respectively, so each divisor is irreducible. The normalized covers are connected by the remaining simple branch points. The Picard--Lefschetz formula gives the stated images.

By van Kampen the vanishing cycles of a general pencil generate \(N\), since the blowup of the K3 surface is simply connected and the pencil has a section. The two nodes above a node of a plane cubic give separate relations at the same critical value. Applying \(1-\iota\) gives \eqref{prym:spans}.
\end{proof}

\subsection{Two degenerations of a cubic}

By \cite[Lemma~7.5]{HD}, there is a nonempty \(\operatorname{PGL}_3\)-invariant Zariski open subset \(\mathcal S^\circ\) of the space \(\mathcal S\) of smooth plane sextics such that for every \(D\in\mathcal S^\circ\) there is a smooth plane cubic \(C_0\) with
\[
 C_0\cap D=2R,\qquad R\ \text{reduced},\qquad
 \tau=\mathcal O_{C_0}(3)(-R)\not\simeq\mathcal O_{C_0}.
\]

\begin{proposition}\label{prym:exclude}
Let \(\pi:S\to\PP^2\) be the double cover branched along \(D\in\mathcal S^\circ\). For the generic member \(C\) of \(B=|\mathcal O_{\PP^2}(3)|\), write \(C'\to C\) for its pullback to \(S\).

Let \(f:X\to B\) be a flat projective Lagrangian fibration with connected fibres and smooth symplectic total space. Suppose the fibre over a general point of each prime divisor has a component of multiplicity one. Then the abelian variety of translations of the generic fibre is not isogenous over \(\C(B)\) to \(\operatorname{Prym}(C'/C)\).
\end{proposition}

\begin{proof}
Suppose there is such an isogeny from the Prym variety. It extends over a dense open subset of the locus of smooth plane cubics transverse to \(D\). For a base point \(u\) in this subset, the induced isomorphism on rational homology identifies \(H_1(X_u,\Z)\) with a lattice \(\Gamma\subset(N^-)_\Q\). The monodromy on the full locus of smooth plane cubics transverse to \(D\) preserves \(\Gamma\), since the inclusion of the smaller open subset induces a surjection on fundamental groups.

Let \(c>0\) be the least rational number such that \(c(1-\iota)N\subseteq\Gamma\), which exists by commensurability. The Prym isogeny composed with \(1-\iota\) on \(J(C')\) gives the surjection in Lemma~\ref{prym:saturate}. For both degenerations we use Lemma~\ref{com:cut}(2) with \(Q=\PP^2\), \(M=\mathcal O(3)\) and \(\pi_*\mathcal O_S=\mathcal O\oplus\mathcal O(-3)\).

The inverse image of \(C_0\) has nine nodes and its normalization is the connected \'etale cover defined by \(\tau\). Lemma~\ref{com:cut}(2) gives nine independent smoothing parameters, independent vanishing cycles \(\beta_r\) and a relation
\[
 \sum_{r\in R}\varepsilon_r\beta_r\in(1-\iota)N,\qquad
 \varepsilon_r\in\{1,-1\}.
\]
Multiplication by \(c\) and Lemma~\ref{prym:saturate} give \(c\beta_r\in\Gamma\) for every \(r\), hence \(cN_\beta\subseteq\Gamma\) by Lemma~\ref{prym:vanishing-cycles}.

We next show that \(c\gamma\in\Gamma\) for the circle \(\gamma\) above any embedded arc joining two branch points and avoiding all the others.

The incidence of smooth transverse cubics with two ordered distinct branch points is open in a projective bundle over \(D\times D\) minus the diagonal. Thus monodromy is transitive on ordered pairs. Transport a vanishing arc to one with the prescribed endpoints. Its lifted circle belongs to \(N_\beta\). If \(a,a'\) are lifts of the two arcs with the same ordered endpoints, then \(a-a'\) is closed and the two circles differ by \((1-\iota)[a-a']\). Thus \(c\gamma\in\Gamma\).

Now take the union of a general line and a general conic. They meet at two points off \(D\), and both pullbacks are connected. By Lemma~\ref{com:cut}(2) the two smoothing parameters are independent, as are the differences \(\delta_i=\alpha_i-\iota\alpha_i\). Orient the circles as boundaries on the line side, so that
\[
 \sum_{i=1}^2(\alpha_i+\iota\alpha_i)=0 .
\]
On the line side of a nearby smoothing, pair the six branch points by three disjoint arcs and remove small disjoint disc neighbourhoods of the arcs. The double cover of the remaining planar surface splits, since its boundary loops generate the fundamental group and have trivial monodromy. Label the two node boundaries on one sheet \(\alpha_1,\alpha_2\). Its other three boundaries represent the circles \(\gamma_j\) over the arcs up to sign, giving
\[
 \frac{\delta_1+\delta_2}{2}
 =\alpha_1+\alpha_2
 =\sum_{j=1}^3\varepsilon_j\gamma_j,\qquad
 \varepsilon_j\in\{1,-1\}.
\]
The right side belongs to \(\Gamma\) after multiplication by \(c\). Saturation for the two node parameters gives \(c\delta_i/2\in\Gamma\) for each \(i\). Transport gives \((c/2)N_\delta\subseteq\Gamma\).

By \eqref{prym:spans},
\[
 \frac c2(1-\iota)N=cN_\beta+\frac c2N_\delta\subseteq\Gamma,
\]
contrary to the minimality of \(c\).
\end{proof}

\subsection{Choice of the period}

\begin{proposition}\label{prop:upper-high}
Under the hypotheses of Theorem~\ref{thm:main}, if \(n\ge6\) and \(b_2(X)\ge23\), then \(b_2(X)=23\) and \(X\) is of \(K3^{[n]}\)-type.
\end{proposition}

\begin{proof}
For \(n\ge10\) the assertion follows from \cite[Corollary~1.2]{HD}. Suppose \(6\le n\le9\). Choose the fibration in Lemma~\ref{lem:arith-choice} and take a very general member of the family in Lemma~\ref{lem:projective-model}.

When \(b_2=23\), we may require that every double plane in Proposition~\ref{prop:double-plane} have branch sextic in \(\mathcal S^\circ\), by the period argument in the proof of \cite[Lemma~7.7]{HD}. Indeed, for such a double plane \(Z\), Proposition~\ref{prop:double-k3} identifies \(T\) with \(h^\perp\subset H^2(Z,\Q)\), where \(h\) is the pullback of a line. Both period domains have dimension \(19\). The sextics outside \(\mathcal S^\circ\) vary in dimension at most \(18\) modulo projective equivalence. Their local period images, transported by all rational identifications, form a countable union of sets of measure zero.

The hyperplane pullback still satisfies Lemma~\ref{lem:arith-choice}. Proposition~\ref{prop:arith-exceptional} gives an \(s\) with \(\dim Z_s=1\), and Theorem~\ref{thm:surface-cover} gives \(e=1\) or \(2\). If \(e=1\), Propositions~\ref{prop:degree-one-surface} and~\ref{prop:degree-one-type} give the assertion.

If \(e=2\), Proposition~\ref{prop:double-plane} gives \(b_2=23\), \(n=9\) and \(m=3\). The general fibre over each prime divisor is reduced by \cite[Corollary~1.2]{KOS}, since the projective total space has Picard number two. The Prym isogeny in Proposition~\ref{prop:double-plane}(2) now contradicts Proposition~\ref{prym:exclude}.
\end{proof}

\section{Principal Polarizations in Dimensions Eight and Ten}\label{sec:polarization}

Suppose \(n\in\{4,5\}\) and \(b_2\ge22\). Choose \(\ell\) as in Lemma~\ref{lem:arith-choice} and take a very general projective model as in Lemma~\ref{lem:projective-model}. By Propositions~\ref{prop:hyperplanes} and~\ref{b22:vertices}, the discriminant has a component of degree at least two. We use the notation of Sections~\ref{sec:arith-integral} and~\ref{sec:estimates}.

\subsection{The degree of the polarization}

\begin{lemma}\label{ten:curves}
If \(n=5\) and \(\dim Z_s=1\) for some \(s\in\Lambda\), then
\[
 (e,\deg Y,k)=(1,8,7)\quad\text{or}\quad(2,4,4).
\]
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:surface-cover}, \(e\le2\). If \(e=1\), the minimal model \(Z\) of \(S\) has \(p_g(Z)=1\). The image of \(T\) is orthogonal to all divisor classes on \(S\), so it descends to \(Z\). By Noether's formula,
\[
 21\le\dim T+\rho(Z)\le b_2(Z)=22-8h^{1,0}(Z)-K_Z^2 .
\]
Since \(K_Z\) is nef, \(h^{1,0}(Z)=0\). Lemma~\ref{lem:regular-k3} gives \(\deg Y=8\), and Proposition~\ref{prop:block-spans}(1) gives \(k=\deg Y-1\).

If \(e=2\), then \(k=\deg Y\) by Proposition~\ref{prop:block-spans}. By Propositions~\ref{prop:double-cover-irregularity}, \ref{prop:double-k3} and~\ref{com:quot}, the quotient \(Q\) of the K3 surface \(Z\) satisfies
\[
 \rho(Q)\le\rho(Z)=24-b_2\le2,\qquad M^2=k,\qquad h^0(Q,M)=6 .
\]
Hence \(Q\) is rational and \(K_Q^2=10-\rho(Q)\ge8\). Vanishing for the big and nef line bundle \(\pi^*M\) on \(Z\) and trace give \(H^i(Q,M)=0\) for \(i>0\). Since \(-2K_Q\) is effective, Riemann--Roch and the index theorem give
\[
 0\le-K_Q\cdot M=10-k,\qquad (10-k)^2\ge8k .
\]
Nondegeneracy of \(Y\subset\PP^5\) gives \(k\ge4\), so \(k=4\).
\end{proof}

\begin{proposition}\label{prop:polarization}
We have
\[
 P=m=d=c=1,\qquad C=S=6(n+3),\qquad
 \operatorname{RR}_X(2s)=\binom{s+n+1}{n}.
\]
Moreover \(22\le b_2\le n+19\).
\end{proposition}

\begin{proof}
Write \(r=b_2-2,\ B_0=4n+r\) and \(C=B_0+k\). By Lemma~\ref{lem:arith-nonlinear} for \(b_2\ge23\) and Proposition~\ref{b22:vertices} for \(b_2=22\), \(N_*\ge N\), where
\[
 N=\begin{cases}
 r+2n &\text{if }b_2\ge23,\\
 \min\{2n+22,C-n-23\}&\text{if }b_2=22 .
 \end{cases}
\]
By Lemma~\ref{lem:arith-matching} and \eqref{eq:budget},
\[
 1\le k\le8n+13-b_2<N .
\]
Let \(x\) be the mean of \(N\) such weights. Each divides \(y_*\), so for \(a=N-k\) we have
\[
 \frac{\prod_i y_i}{y_*^k}\le
 x^a\left(\frac{S-Nx}{C-N}\right)^{C-N}
 \le \left(\frac aN\right)^a\left(\frac S{B_0}\right)^{B_0}
\]
by the arithmetic-geometric mean inequality, first on the two groups of weights and then with \(a\) copies of \(Nx/a\). Also \(y_i\le2^{y_i-1}\). Thus \eqref{eq:arith-lower} gives
\begin{equation}\label{eq:small-product}
 P^{B_0-4}m^{r-4}\le\mathcal U\Delta
 \min\left\{2^{S-C},\,\left(\frac aN\right)^a\left(\frac S{B_0}\right)^{B_0}\right\}.
\end{equation}
Taking \(n\)-th powers and using \(\mathcal U^n\mid c_0P^4\) and \eqref{eq:arith-todd}, we obtain
\begin{equation}\label{eq:small-bound}
 (Pm^n)^{r-4}\le c_0\Delta^n
 \left(\frac aN\right)^{na}\left(\frac{A_*}{B_0^n}\right)^{B_0},
 \qquad c_0=\begin{cases}16&n=4,\\36&n=5.\end{cases}
\end{equation}

For \(n=4\) or \(k\le7\), we have \(\Delta\le2^k\) by Hadamard's inequality. For \(n=5,\ k\ge8\), Lemma~\ref{ten:curves} excludes a curve \(Z_s\), so Proposition~\ref{prop:exceptional} gives
\[
 (k,\Delta)=(4h,4^h)\quad\text{or}\quad (jh,(9-j)^h),\qquad j=6,7,8 .
\]
For \(22\le b_2\le8n+12\) and \(1\le k\le8n+13-b_2\), \eqref{eq:small-bound} gives \(Pm^n\le20\). The only choice with \(m>1\) is
\[
 (n,b_2,k,P,m)=(4,22,23,1,2),
\]
contrary to \(59=C\le S\le A_*^{1/4}<43\).

Thus \(m=1\). For each \(P\) allowed by \eqref{eq:small-bound}, take the multiples of six in
\[
 C\le S\le\min\{CP,(A_*P^{n-1})^{1/n}\}
\]
satisfying \eqref{eq:small-product}. This gives \(24\) distinct triples \((b_2,P,S)\) for \(n=4\) and \(34\) for \(n=5\). By Lemma~\ref{lem:rr-integrality} the segment joining \((f_1(t_i))_i\) and \((f_2(t_i))_i\) contains an integral point. Write it as
\[
 \bigl(\xi f_1(t_i)+(1-\xi)f_2(t_i)\bigr)_{i=1-n}^{1},
 \qquad 0\le\xi\le1 .
\]
For \(0\le u<2L_0\), the only possibilities have \(P=1,\ u=0\) and
\[
 \begin{array}{cccc}
 \toprule
 n&b_2&S&\xi\\\midrule
 4&22&42&1911/2455\\
 4&23&42&1323/1712\\
 5&22&48&14/25\\
 5&23&48&290/519\\
 5&24&48&[0,1]\\\bottomrule
 \end{array}
\]
In the last row \(A(0)=6\), so the two endpoints coincide. Now \(d\mid L_0=1\) and \(c=P(m/d)^n=1\). All weights are one, hence \(C=S\). In each row the integral point has coordinates \(\binom{i+n+1}{n}\). Since \(u=0\), these are the values of \(\operatorname{RR}_X(2i)\) at \(n+1\) consecutive integers, proving the formula.
\end{proof}

\subsection{The principal polarization and the fixed lattice}

\begin{lemma}\label{lem:principal-model}
After a deformation preserving \(\ell\), the following hold.
\begin{enumerate}
\item The Picard lattice is a hyperbolic plane, and an ample line bundle \(\mathcal L\) on \(X\) induces a principal polarization on every smooth fibre.
\item The fibre over a general point of each discriminant component has type \(\mathrm I_1\) or \(\mathrm{II}\). The lattice \(\mathcal H\) is unimodular.
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(d=1\), Lemma~\ref{lem:degree-one-class} gives a very general projective member with
\[
 \NS(X)_\Q=\Q\ell+\Q h_X,\qquad q(h_X,\ell)=1
\]
for an ample integral class \(h_X\). Since \(c=1\), Lemma~\ref{lem:arith-fujiki} gives \(P=m=1\) on this member and \(q\) is even. Thus \(\ell,h_X-\tfrac12q(h_X)\ell\) span a unimodular hyperbolic plane, which is the full Picard lattice. Take \(\mathcal L\) with first Chern class \(h_X\).

By Lemma~\ref{lem:arith-weights} all local weights equal one, so types \(\mathrm{III}\) and \(\mathrm{IV}\) cannot occur. In type \(\mathrm I\) the unimodularity of \(E\) gives \(\delta=1\), hence \(k_s=1\). Lemma~\ref{lem:arith-matrix} now gives
\[
 1=I^2|\det\mathcal H|.
\]
Finally \(C=S=6(n+3)\) on the new member as well, by \eqref{eq:arith-sum} and deformation invariance of \(\tau\).
\end{proof}

Use the sign of the parabolic pairing for which \(F\simeq(\ell^\perp/\Z\ell,q_\ell)\) and \(R=F^\perp\subset\mathcal H\) is negative definite. For a lattice \(L\) write \(A_L=L^\vee/L\).

\begin{proposition}\label{prop:root-types}
For the fibration of Lemma~\ref{lem:principal-model}, suppose \(n=5\) or \(b_2\ge23\). Then one of the following holds.
\begin{enumerate}
\item \(b_2=23\) and \(R\simeq\mathrm A_{2n-3}(-1)\).
\item \(n=5\) and \(\mathcal H\) is even.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:arith-parabolic} and~\ref{lem:principal-model}, \(F\) and \(R\) are primitive orthogonal complements in a unimodular lattice. Projection identifies \(\mathcal H/(F\oplus R)\) with both \(A_F\) and \(A_R\), since every functional on a primitive sublattice extends to the full lattice. As \(H\) fixes \(F\) pointwise, it acts trivially on \(A_R\).

By Lemma~\ref{lem:arith-fujiki}, \(F\) is even of signature \((2,b_2-4)\). Since \(y_*=1\), the roots of Lemma~\ref{lem:arith-matching} are precisely the vectors of square \(-2\) in \(R\). They span a lattice \(Q\) of rank
\[
 k=C-4n-b_2+2=2n+20-b_2 .
\]
The group \(H\) permutes its irreducible components transitively.

Suppose \(b_2=22\). Then \(n=5,\ k=8\), so Lemma~\ref{ten:curves} and Proposition~\ref{prop:exceptional} leave \(\mathrm E_8\) and \(\mathrm D_4^2\). In the first case \(R=Q\) is unimodular, hence \(\mathcal H=F\perp R\) is even. In the second, each nonzero class of \(A_{\mathrm D_4}\) has a representative of square \(-1\). An element of \(R/Q\) with both coordinates nonzero would give a root outside \(Q\). An element supported on one component gives the same contradiction upon addition of its translate to the other component. Thus \(R=Q\), contrary to the trivial action on \(A_R\).

Now \(b_2=23\) or \(24\). Since \(8\nmid 6-b_2\), van der Blij's lemma~\cite{vdB} excludes unimodularity of \(F\), hence also of \(R\). A vector of square \(-1\) in \(R\) would have mutually orthogonal translates up to sign. By irreducibility of \(W\) they would span \(W\), making \(R\) unimodular.

Since \(k\in\{5,6,7\}\), the reducible possibilities for \(Q\), up to sign, are
\[
 \mathrm A_1^k,\qquad \mathrm A_2^3,\qquad \mathrm A_3^2.
\]
The subgroup \(R/Q\subset A_Q\) is isotropic for the discriminant bilinear form. For \(\mathrm A_1^k\) it is a binary code with only even weights. Words of weight two or four would give a vector of square \(-1\) or an additional root. Two distinct words of weight six would sum to a word of weight two, and a unique word of weight six would contradict transitivity unless \(k=6\). In this last case
\[
 A_R\simeq\{x\in\mathbb F_2^6:\textstyle\sum_i x_i=0\}/\langle(1,\ldots,1)\rangle ,
\]
so distinct pairs of coordinates give distinct classes in \(A_R\). A permutation fixing all pairs is trivial, contradicting transitivity. If \(R=Q\), component permutations already act faithfully on \(A_Q\).

For \(\mathrm A_2^3\), a nonzero isotropic class has three nonzero coordinates and a representative of square \(-2\). For \(\mathrm A_3^2\), the two cyclic groups of order four have generators of square \(-3/4\) modulo \(\Z\). An isotropic class has both coordinates even, so a nonzero such class has a representative of square \(-1\) or \(-2\). In both cases \(R=Q\), again contradicting the trivial action on \(A_R\).

For the irreducible systems \(\mathrm D_5,\mathrm D_6,\mathrm D_7\), any proper integral extension would be unimodular. For \(\mathrm A_7\) the class of order two has a representative of square \(-2\). The other determinants are square-free. Thus \(R=Q\) is even.

Choose a characteristic vector \(w\in\mathcal H\), so \((w,x)\equiv(x,x)\pmod 2\) for all \(x\in\mathcal H\). Since \(F\) is even and primitive, the functional \((w,-)/2\) on \(F\) extends to \(\mathcal H\). Subtracting twice the vector representing this extension, we may take \(w\in R\). Then \(w/2\in R^\vee\), and van der Blij's lemma gives
\[
 \left(\frac w2,\frac w2\right)
 \equiv \frac{6-b_2-k}{4}
 =-\frac{n+7}{2}\pmod{2\Z}.
\]
For \(n=4\) the congruence excludes \(\mathrm D_5(-1)\), since the class of order two has square \(-1\) modulo \(2\Z\).

For \(n=5\) the class of \(w/2\) is isotropic for the discriminant quadratic form. Apart from \(\mathrm A_7(-1)\), the possibilities are
\[
 \mathrm A_6(-1),\quad \mathrm E_6(-1),\quad
 \mathrm D_6(-1),\quad \mathrm D_7(-1),\quad \mathrm E_7(-1).
\]
The first two discriminant groups have odd order. For the last three the squares of the classes of order two modulo \(2\Z\) are, respectively,
\[
 (-1,-3/2,-3/2),\qquad -1,\qquad -3/2 .
\]
Thus \(w/2\in R\) in each case, and the characteristic property of \(w\) gives \((x,x)\in2\Z\) for every \(x\in\mathcal H\).
\end{proof}

\subsection{The K3 surface}\label{sec:K3}

Suppose that \(b_2=23\) and \(R\simeq\mathrm A_{2n-3}(-1)\) as in Proposition~\ref{prop:root-types}(1). We use the permutation action of \(H\) on the \(2n-2\) coordinates to construct the curve required in Theorem~\ref{thm:surface-cover}.

\begin{lemma}\label{lem:evaluation-curve}
There is an \(H\)-orbit of \(2n-2\) markings \(s\) for which \(\dim Z_s=1\).
\end{lemma}

\begin{proof}
The automorphisms of \(\mathrm A_{2n-3}\) are coordinate permutations and their negatives. The permutations act trivially on the discriminant group, whereas negation acts nontrivially since the group has order \(2n-2\). As in the proof of Proposition~\ref{prop:root-types}, \(H\) acts trivially on \(R^\vee/R\). It therefore acts by permutations.

Project the \(2n-2\) coordinate vectors onto the hyperplane of coordinate sum zero and multiply by a common integer to obtain elements of \(\Lambda\). They form a single orbit \(Hs\), since two distinct orbits would give a nonzero invariant vector in \(W\).

Let \(D_{s,x}=D_x/H_s\). For very general \(x\in U\), the evaluation \(e_s\) descends to a nonconstant morphism \(a_s\colon D_{s,x}\to A_x\) by Lemma~\ref{lem:eval-lattice}(2).

The finite map to \(\Sigma_x\) has permutation local system \(\Q\oplus\W(1)\) over the open set of general lines. Hence
\[
 \IH^2(D_{s,x},\Q)\simeq H^2(\Sigma_x,\Q)\oplus\IH^2(\Sigma_x,\W(1)).
\]
Both summands are constant in \(x\) by Proposition~\ref{prop:star}. As in the proof of Lemma~\ref{lem:cup-multiplicity}, the image of \(H^2(D_{s,x},\Q)\) in the cohomology of a resolution embeds in \(\IH^2(D_{s,x},\Q)\) compatibly with monodromy.

By Lemma~\ref{lem:monodromy}, the primitive part of \(\bigwedge^2\V\) has no constant quotient. It contains \(H^{2,0}(A_x)\) after complexification, so all holomorphic two-forms on \(A_x\) pull back to zero on the resolution. Since invariant one-forms span the cotangent spaces of \(A_x\), the differential of \(a_s\) has rank at most one.
\end{proof}

\begin{corollary}\label{lem:surface-from-evaluation}
For a marking as in Lemma~\ref{lem:evaluation-curve}, \(Y\) is a K3 surface and
\[
 \deg(S_0\to Y)=1,\qquad \operatorname{Pic}(Y)=\Z h,\qquad
 h=\mathcal O_Y(1),\qquad h^2=2n-2 .
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:reconstruction}, the points of \(Y\cap L^\perp\) partition \(Hs\) into \(\deg Y\ge n-1\) blocks. The functions constant on each block and of sum zero form a nonzero \(H\)-submodule of \(W\). By Lemma~\ref{lem:radon-plane} this submodule equals \(W\). Thus every block is a singleton and \(e=1\). The remaining assertions follow from Proposition~\ref{prop:degree-one-surface}(1).
\end{proof}

\begin{proposition}\label{prop:K3}
If \(b_2=23\) and \(R\simeq\mathrm A_{2n-3}(-1)\) on the model of Lemma~\ref{lem:principal-model}, then \(X\) is of \(K3^{[n]}\)-type.
\end{proposition}

\begin{proof}
Let \(C_\eta\) be the generic hyperplane curve on the K3 surface of Corollary~\ref{lem:surface-from-evaluation}. Since the cover has degree one, Lemma~\ref{lem:integral-jacobians}(2) gives an isomorphism over \(K=\C(B)\),
\[
 \operatorname{Pic}^0(C_\eta)\simeq A_\eta.
\]
This isomorphism preserves the principal polarizations since the geometric generic N\'eron--Severi group has rank one by Lemma~\ref{lem:monodromy}.

Let \(\theta\) denote the principal polarization class of \(A_\eta\). The line bundle \(\mathcal L\) of Lemma~\ref{lem:principal-model} defines a morphism
\[
 X_\eta\longrightarrow\operatorname{Pic}^{[\theta]}(A_\eta),\qquad
 z\longmapsto (a\mapsto z+a)^*\mathcal L_\eta.
\]
Over \(\overline K\) this is a translate of the principal polarization, so it is an isomorphism over \(K\). The theta divisor on \(\operatorname{Pic}^{n-1}(C_\eta)\) gives the same identification. Hence
\[
 X_\eta\simeq\operatorname{Pic}^{n-1}(C_\eta).
\]

The moduli space of pure sheaves on \(Y\) with Mukai vector \((0,h,0)\) compactifies this Picard fibration. Since the support is integral, a proper subsheaf of generic rank one has strictly smaller reduced Hilbert polynomial. Thus \(h\) is generic for this primitive Mukai vector. By \cite[Theorem~8.1]{Yoshioka} the moduli space is of \(K3^{[n]}\)-type. It is birational to \(X\), so \cite[Theorem~4.6]{HuybrechtsBasic} gives the assertion.
\end{proof}

\section{Theta Divisors and Cubic Fourfolds}\label{sec:theta}

In case (2) of Proposition~\ref{prop:root-types}, evenness of \(\mathcal H\) gives a theta characteristic preserved by monodromy. We recover a cubic fourfold from the tangent cones to the theta divisors at their triple points.

\begin{proposition}\label{prop:theta-cubic}
On the very general projective model of Lemma~\ref{lem:projective-model}, suppose that
\[
 n=5,\qquad 22\le b_2\le24,\qquad C=48,\qquad \mathcal H\ \text{is even}.
\]
Assume that \(\ell\) is primitive and that a line bundle \(\mathcal L\) on \(X\) induces a principal polarization on the smooth fibres. Then \(X\) is of \(\mathrm{OG10}\)-type.
\end{proposition}

\subsection{An invariant theta characteristic}

Assume the hypotheses of Proposition~\ref{prop:theta-cubic}. Since the image of restriction to a smooth fibre contains a principal polarization, \(P=m=1\). As in Lemma~\ref{lem:principal-model}, Lemma~\ref{lem:arith-weights} gives \(y_i=1\) for all \(i\), and the singular fibres over a general line have type \(\mathrm I_1\) or \(\mathrm{II}\).

\begin{lemma}\label{lem:theta-characteristic}
There is a monodromy-invariant quadratic refinement \(q_*\colon V/2V\to\mathbb F_2\) of \(\omega\bmod 2\). For a vanishing cycle \(v\) of type \(\mathrm I_1\) we have \(q_*(v)=1\). In type \(\mathrm{II}\) the restriction of \(q_*\) to \(\im(g_s-1:V/2V\to V/2V)\) is the odd theta characteristic.
\end{lemma}

\begin{proof}
Write \(A_{\mathrm{par}}\colon\mathcal M\to V\) for the map denoted by \(A\) in Lemma~\ref{lem:arith-matrix}. Since \(P=1\) and \(y_i=1\) for all \(i\), the determinant formula gives \([V:A_{\mathrm{par}}(\mathcal M)]=1\).

For a quadratic refinement \(q_0\) of \(\omega\bmod 2\) and \(x\in\mathcal M\), write
\[
 \varphi(x)=\sum_s\bigl(q_0(\rho_sg_s x_s)+q_0(\rho_s x_s)\bigr).
\]
Each summand is a difference of quadratic refinements of the same alternating form and vanishes on \(V^{g_s}\). Expanding \(q_0(A_{\mathrm{par}}x)\) for \(z_s=(g_s-1)x_s\) gives
\[
 q_0(A_{\mathrm{par}}x)+\varphi(x)
 =\sum_s\omega(x_s,z_s)+\sum_{t<s}\omega(\rho_tz_t,\rho_sz_s)
 =\mathcal B(x,x)\pmod 2.
\]
Thus \(\varphi\) vanishes on \(\ker A_{\mathrm{par}}\) by evenness of \(\mathcal H\). Write \(\varphi=\lambda A_{\mathrm{par}}\) for a linear form \(\lambda\) modulo two. Replacing \(q_0\) by \(q_*=q_0+\lambda\) makes the sum defining \(\varphi\) zero for every \(x\).

Taking \(x\) supported in one summand gives invariance under each \(\rho_sg_s\rho_s^{-1}\). Since \(\rho_s\) is the product of the preceding \(g_t\), induction gives invariance under every \(g_s\). The map \(\pi_1(L^\circ)\to\pi_1(U)\) is surjective. Thus \(q_*\) defines a theta characteristic over \(U\), using the principal polarization to identify \(M\) with \(V\).

In type \(\mathrm I_1\) the monodromy is a transvection along a primitive vector \(v\). If \(\omega(u,v)=1\), then \(q_*(u+v)=q_*(u)\), so \(q_*(v)=1\).

In type \(\mathrm{II}\) let \(V_s=V\cap\im(g_s-1:V_\Q\to V_\Q)\). The characteristic polynomial of \(g_s|_{V_s}\) is \(\Phi_6\). Since \(\Phi_6(1)=1\), the restriction of \(g_s-1\) to \(V_s\) is invertible over \(\Z\). Thus \(V=V^{g_s}\oplus V_s\) is an orthogonal direct sum and \(V_s\) is unimodular. Modulo two, \(g_s\) cyclically permutes the three nonzero vectors of \(V_s/2V_s\). The invariant quadratic refinement takes the value one on all three.
\end{proof}

\subsection{The cubic tangent cone}

Identify \(B\) with the space \(\PP(\C^6)\) of lines in \(\C^6\). Let \(\mathcal E\) be the Hodge bundle of \(A\to U\) and write \(\lambda=\det\mathcal E\). Contraction with the symplectic form identifies \(\mathcal E\) with \(T_B|_U\). On a general line \(L\subset B\) the Hodge bundle in the Deligne extension with residues in \((-1,0]\) is \(T_B|_L\) \cite[proof of Lemma~4.1]{FWZ}.

\begin{lemma}\label{lem:theta-cubic}
The theta divisor with characteristic \(q_*\) has a triple point at the origin on the geometric generic fibre of \(A\). There is a cubic \(G\in\operatorname{Sym}^3\C^6\) whose restriction to \(x^\perp\subset\PP((\C^6)^\vee)\) defines the projectivized tangent cone for general \(x\in B\).
\end{lemma}

\begin{proof}
In period coordinates let \(p_j\) be the first nonzero homogeneous term at the origin of the theta function with characteristic \(q_*\), where \(j\) is its order at a general point of the base. A symplectic change of coordinates with blocks \(a,b,c,d\) sends \(z\) to \((c\tau+d)^{-\mathsf t}z\).

In the theta transformation formula \cite[(21.5.9)]{DLMFTheta} the exponential has constant term one. For half-integral characteristics the multiplier apart from \(\det(c\tau+d)^{1/2}\) is an eighth root of unity. This follows by reindexing the series for the symplectic generators and applying Poisson summation for inversion. Hence
\[
 p_j^{\otimes8}\in H^0\bigl(U^{\mathrm{an}},(\operatorname{Sym}^j\mathcal E)^{\otimes8}\otimes\lambda^4\bigr).
\]

The line spanned by \(p_j\) is algebraic. The symmetric theta divisor with characteristic \(q_*\) is defined \'etale locally, and the lines spanned by its leading terms agree on overlaps. The saturation in \(\operatorname{Sym}^jT_B\) is reflexive of rank one, hence is \(\mathcal O_B(a)\) for some \(a\). On a general line \(L\) the inclusion is a subbundle. Since \(\det T_B=\mathcal O_B(6)\),
\[
 p_j^{\otimes8}|_{L^\circ}\in H^0\bigl(L^\circ,\mathcal O_L(8a+24)\bigr).
\]
We compute its orders at the points of \(L\setminus L^\circ\).

In type \(\mathrm I_1\), choose a local parameter \(t\) and a symplectic basis in which
\[
 \tau_{11}=\frac{\log t}{2\pi\mathrm i}+O(1).
\]
The normalized differentials give a frame of the unipotent extension, since subtracting the logarithmic term makes the period matrix holomorphic and the \(a\)-period matrix remains the identity.

Since \(q_*(v)=1\), the first summation index \(r\) in the Fourier--Jacobi expansion lies in \(\Z+\frac12\). The corresponding term contains \(t^{r^2/2}\), with \(r^2/2\ge1/8\). Taking Taylor coefficients in \(z\) preserves this estimate, so \(p_j^{\otimes8}\) vanishes to order at least one.

In type \(\mathrm{II}\), take \(t=u^6\). In a frame \(\omega_1,\ldots,\omega_5\) of the Hodge bundle after good reduction the pulled-back extension from \(L\) has frame
\[
 u^{-1}\omega_1,\ \omega_2,\ \ldots,\ \omega_5
\]
by \cite[proof of Lemma~4.1]{FWZ}. The unimodular splitting in Lemma~\ref{lem:theta-characteristic} respects the limiting Hodge structure by the action of inertia. The limiting principally polarized abelian variety is therefore the product of the moving elliptic curve and the fixed abelian fourfold.

The elliptic characteristic is odd, so \(p_j(0;0,z')=0\), where \(z'\) denotes the last four variables. In the frame of the extension the polynomial becomes \(p_j(u;uz_1,z')\), whose coefficients are divisible by \(u\). The eighth tensor power contributes \(u^8\) and \(\lambda^4\) contributes \(u^4\), giving order at least two in \(t\).

The orders in types \(\mathrm I_1\) and \(\mathrm{II}\) are therefore at least \(1\) and \(2\), respectively. Summing over \(L\) gives
\[
 8a+24\ge\sum_{s\in L\setminus L^\circ}\rk(T_s-1)=C=48,
\]
so \(a\ge3\).

Write \(\mathcal Q=T_B(-1)\). If \(j>0\), the Euler sequence gives
\[
 0\longrightarrow\mathcal O_B(-1)\otimes\operatorname{Sym}^{j-1}\C^6
 \longrightarrow\mathcal O_B\otimes\operatorname{Sym}^j\C^6
 \longrightarrow\operatorname{Sym}^j\mathcal Q\longrightarrow0.
\]
After twisting by \(\mathcal O_B(j-a)\), the map on global sections
\[
 H^0(B,\mathcal O_B(j-a))\otimes\operatorname{Sym}^j\C^6
 \longrightarrow H^0(B,(\operatorname{Sym}^j T_B)(-a))
\]
is surjective since \(H^1(B,\mathcal O_B(j-a-1))=0\). The inclusion \(\mathcal O_B(a)\hookrightarrow\operatorname{Sym}^j T_B\) gives a nonzero section on the right, so \(a\le j\). For \(j=0\) the same inequality follows directly from the inclusion.

By Lemma~\ref{lem:monodromy} the very general abelian fibre is simple. Its principal polarization is indecomposable, so \cite[Theorem~3]{CM} gives \(j\le3\). Thus \(a=j=3\). The Euler sequence now identifies
\[
 H^0(B,\operatorname{Sym}^3\mathcal Q)\simeq\operatorname{Sym}^3\C^6.
\]
The inclusion of \(\mathcal O_B(3)\) corresponds to a cubic \(G\). For a line \(\widehat x\subset\C^6\) representing \(x\in B\), the image of \(G\) in \(\operatorname{Sym}^3(\C^6/\widehat x)\) is its restriction to \(x^\perp\).
\end{proof}

\subsection{Pencils of curves and hyperelliptic Jacobians}

\begin{lemma}\label{jac:pencil}
Let \(X\to B\) be a very general member of the family in Lemma~\ref{lem:projective-model}. Suppose the discriminant has a component of degree at least two and \(A_\eta\) is isogenous over \(K=\C(B)\) to the Jacobian of a smooth projective curve of genus \(n\). Then
\[
 \kappa_L\le6(n+3).
\]
In case of equality, \(b_2=23\). Over a general line the family of curves is birational to a pencil in \(|h|\) on a K3 surface \(Z\), with \(h^2=2n-2\). All members of the pencil are integral, and the general member is smooth.
\end{lemma}

\begin{proof}
Extend the curve and the isogeny over an open subset of \(B\). On a general line \(L\), let \(p\colon S\to L\) be the relatively minimal smooth projective surface model, with general fibre \(D_L\). Write \(m_s\) for the number of components over \(s\). The isogeny identifies the rational variations on their common smooth locus and hence their intermediate extensions. The decomposition theorem for \(p\) gives
\[
 H^2(S,\Q)\simeq H^1(L,j_*\V)\oplus\Q(-1)^{\oplus2}
 \oplus\bigoplus_{s\in L}\Q(-1)^{\oplus(m_s-1)}.
\]
The two Tate classes come from a fibre and a divisor of nonzero fibre degree, the others from the components of singular fibres. Proposition~\ref{prop:line-cohomology} gives
\[
 p_g(S)=1,\qquad b_2(S)=\kappa_L-4n+2+\sum_s(m_s-1).
\]
Let \(\pi:S\to Z\) contract \(S\) to its minimal model, \(h=\pi_*D_L\), and let \(E_1,\ldots,E_a\) be the total exceptional classes. All \(D_L\cdot E_i\) are positive, since otherwise the last blowup above the corresponding centre gives a vertical \((-1)\)-curve. By Noether's formula, nefness of \(K_Z\) and adjunction,
\[
 \begin{aligned}
 \kappa_L-4n-20+8h^{1,0}(Z)+K_Z^2+\sum_s(m_s-1)&=a,\\
 a\le\sum_i D_L\cdot E_i&\le K_S\cdot D_L=2n-2 .
 \end{aligned}
\]
This gives \(\kappa_L\le6(n+3)\).

Suppose equality holds. Then \(a=2n-2\), all \(D_L\cdot E_i=1\), and all fibres are irreducible. Since \(K_Z\cdot h=0\) and \(h^2=2n-2\), the index theorem and \(p_g(Z)=1\) give \(K_Z\sim0\). Hence \(Z\) is a K3 surface. The last exceptional curve is a section, so the fibres are reduced as well. Their images form a pencil of integral curves in \(|h|\), and the general member is smooth since all its multiplicities at the successive base points are one.

Restriction and Leray give an isomorphism of rational Hodge structures
\[
 D_L^\perp/\Q[D_L]\xrightarrow{\ \sim\ }H^1(L,j_*\V)=T\oplus W_L.
\]
Indeed, on removing the fibres outside the common smooth locus, the kernel of restriction is generated by their classes. A class of fibre degree zero restricts to zero on each irreducible fibre and hence on a neighbourhood of it by proper base change. Its Leray image is therefore parabolic. The two spaces have the same dimension by \eqref{eq:budget}. Since \(T\) has no nonzero rational classes of type \((1,1)\),
\[
 \langle E_i-E_j\rangle_\Q
   =D_L^\perp\cap(\pi^*H^2(Z,\Q))^\perp
   \ \hookrightarrow\ W_L .
\]
The subspace on the left is negative definite of dimension \(2n-3\).

This subspace is preserved by monodromy on the space of lines. Indeed, take the relatively minimal model and its contraction over the geometric generic line, and spread them out over a finite Galois cover of an open subset of the Grassmannian. After shrinking, the cover is \'etale and the models are relatively minimal on every line in this open set. For the latter assertion, the degrees of possible vertical \((-1)\)-curves are bounded by the degree of a fibre, so their occurrence is constructible by the relative Hilbert scheme.

The subspace \(\langle E_i-E_j\rangle_\Q\) defines a local subsystem on the cover by smooth proper base change. The relatively minimal regular model of a positive-genus curve over a smooth curve is unique, as is the minimal model of a nonruled surface. Thus conjugation preserves the intersection, and it descends to the open set. Shrinking the open set induces a surjection on fundamental groups.

By Lemma~\ref{lem:radon-plane}, \(W_L\) is irreducible under monodromy. Hence
\[
 k=2n-3,\qquad b_2=\kappa_L-4n+2-k=23
\]
by \eqref{eq:budget}.
\end{proof}

\begin{lemma}\label{lem:no-hyperelliptic-five}
Under the hypotheses of Proposition~\ref{prop:theta-cubic}, the geometric generic fibre of \(A\) is not a hyperelliptic Jacobian with its canonical polarization.
\end{lemma}

\begin{proof}
Suppose that \(A_{\overline K}\), with its principal polarization, is the Jacobian of a hyperelliptic curve of genus five, where \(K=\C(B)\). By arithmetic Torelli \cite[Theorem~1.3.1(i)]{SerreTorelli}, the curve and a polarized isomorphism descend to \(K\). Propositions~\ref{prop:hyperplanes} and~\ref{b22:vertices} give a component of the discriminant of degree at least two. Since \(\kappa_L=48\), Lemma~\ref{jac:pencil} gives a pencil of integral curves in \(|h|\) on a K3 surface \(Z\), with \(h^2=8\).

For a smooth member \(D\), adjunction and \(H^1(Z,\mathcal O_Z)=0\) give
\[
 0\longrightarrow\C\longrightarrow H^0(Z,h)
 \longrightarrow H^0(D,K_D)\longrightarrow0 .
\]
Thus \(|h|\) is base point free of dimension five. Its morphism cannot be birational, since it restricts to the canonical map on the general hyperelliptic member of a pencil covering \(Z\).

The image in \(\PP^5\) has degree at least four, so \(h^2=8\) forces a double cover of a surface of degree four. By \cite[Theorem~13.1]{DEP}, this is the Veronese surface or a rational normal scroll, possibly a cone.

In the first case the hyperplanes cutting singular conics form a divisor. In the second, the hyperplanes containing a ruling line form a divisor, since these lines vary in a curve and any hyperplane contains only finitely many of them. In both cases all sections in the divisor are reducible or nonreduced, and so are their pullbacks. The pencil must meet the divisor, a contradiction.
\end{proof}

\subsection{The intermediate Jacobian over the function field}

Let \(Y=\{G=0\}\subset\PP((\C^6)^\vee)\), where \(G\) is the cubic of Lemma~\ref{lem:theta-cubic}. Write \(J_Y\) for the family of intermediate Jacobians of its smooth hyperplane sections, realized as the relative Albanese of the Fano surfaces of lines \cite[Theorem~11.19]{CG}.

\begin{lemma}\label{lem:cubic-descent}
A general hyperplane section of \(Y\) is smooth, and
\[
 A_{\C(B)}\simeq (J_Y)_{\C(B)}
\]
as principally polarized abelian varieties. On a general line \(L\subset B\), the discriminant of the hyperplane sections has order
\[
 \delta_s=\rk(T_{J,s}-1)\le2
\]
at each \(s\in L\), where \(T_{J,s}\) denotes the local monodromy of \(J_Y\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:theta-cubic} and \cite[Corollary~2.2.4]{CM}, the principally polarized geometric generic fibre of \(A\) is either a hyperelliptic Jacobian or the intermediate Jacobian of a smooth cubic threefold.

To pass from complex fibres to the geometric generic fibre, choose a countable algebraically closed field of definition \(k_0\) and a very general complex point generic over \(k_0\). The polarized isomorphisms in either alternative are parametrized by schemes of finite type over \(k_0(B)\), using the Albanese varieties of the Fano surfaces in the second case. A complex point on either scheme therefore gives a point over \(\overline{k_0(B)}\).

Lemma~\ref{lem:no-hyperelliptic-five} excludes the first case. The theta divisor of the intermediate Jacobian has a unique triple point, and the projectivized tangent cone there is the cubic threefold \cite{MumfordTheta}. Thus a general hyperplane section of \(Y\) is smooth and its intermediate Jacobian is isomorphic to the corresponding principally polarized abelian variety \(A_x\).

By Lemma~\ref{lem:monodromy}, the geometric generic fibre of \(A\) has endomorphism algebra \(\Q\), so its polarized automorphisms are \(\{\pm1\}\). Over a common dense open subset of \(B\), the polarized isomorphisms between \(A\) and \(J_Y\) form a \(\{\pm1\}\)-torsor. Write \(\chi\) for its character.

The discriminant of a cubic in five variables is the resultant of its five quadratic partial derivatives. It has degree \(5\cdot2^4=80\) in the cubic coefficients. A scalar change of variables gives the exponent \(3\cdot80/5=48\) of the determinant in its transformation law. Applied to the section of \(\operatorname{Sym}^3\mathcal Q\) given by \(G\), the discriminant is a section of \((\det\mathcal Q)^{48}=\mathcal O_B(48)\).

For \(s\) on a general line \(L\), write \(T_{A,s}\) for the local monodromy of \(A\). We claim that
\[
 \rk(T_{J,s}-1)\le\delta_s.
\]
Trivialize \(\mathcal Q\) on a small disc about \(s\) and perturb the coefficient arc with its boundary in the smooth locus. The perturbed arc meets the discriminant transversely in \(\delta_s\) nodal cubics. Its monodromy is a product of \(\delta_s\) Picard--Lefschetz transformations, and \(\rk(uv-1)\le\rk(u-1)+\rk(v-1)\).

If \(\chi\) ramifies at \(s\), then \(T_{J,s}=-T_{A,s}\) after identifying the fibres at the base point of the meridian. By Lemma~\ref{lem:local-monodromy}, \(T_{A,s}\) has no eigenvalue \(-1\). Hence
\[
 \rk(T_{J,s}-1)=10>\rk(T_{A,s}-1)
\]
at every ramification point, whereas the two ranks agree elsewhere. Thus
\[
 48=\sum_s\rk(T_{A,s}-1)\le\sum_s\rk(T_{J,s}-1)
 \le\sum_s\delta_s=48.
\]
Equality forces \(\chi\) to be unramified on \(L\), hence trivial there. By Zariski--Lefschetz it is trivial on the common open set. Consequently
\[
 A_{\C(B)}\simeq (J_Y)_{\C(B)},\qquad
 \delta_s=\rk(T_{J,s}-1)\le2
\]
for every \(s\) on a general line.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:theta-cubic}]

The singular locus of \(Y\) is finite by Lemma~\ref{lem:cubic-descent}. Suppose \(y\in\operatorname{Sing}(Y)\). A general pencil has axis disjoint from \(y\), and its member through \(y\) is smooth away from \(y\) by Bertini. In local coordinates \((z_1,\ldots,z_4,t)\) centred at \(y\), with \(t\) the pencil parameter, write \(h(z,t)=0\) for \(Y\). The discriminant order at this member is
\[
 \delta_s=\operatorname{length}
 \C\{z_1,\ldots,z_4,t\}/(h,\partial_{z_1}h,\ldots,\partial_{z_4}h).
\]
Indeed, the equations have an isolated common zero at \(y\). A small general perturbation preserves their local intersection multiplicity and gives one simple zero for each transverse intersection with the nodal locus of the discriminant.

Since \(\delta_s\le2\), the Zariski tangent space of the local algebra has dimension at most one. The equation \(h\) has no linear term, so the four partial derivatives have independent linear terms. In particular the Hessian of \(h\) has rank at least four. Its restriction to a general hyperplane through \(y\) is nondegenerate. Choosing the pencil accordingly, the Morse lemma with parameter \(t\) gives
\[
 h=z_1^2+\cdots+z_4^2+\psi(t),\qquad \delta_s=\operatorname{ord}_0\psi\ge2.
\]
The local monodromy is a power of a Picard--Lefschetz transformation, so \(\rk(T_{J,s}-1)\le1\), contradicting \(\delta_s=\rk(T_{J,s}-1)\). Thus \(Y\) is smooth.

On the generic fibre of \(f\), the line bundle \(\mathcal L_{\C(B)}\) has a one-dimensional space of sections. Its theta divisor has a unique geometric triple point, which is therefore defined over \(\C(B)\). Taking this point as origin gives
\[
 X_{\C(B)}\simeq A_{\C(B)}\simeq(J_Y)_{\C(B)}
\]
by Lemma~\ref{lem:cubic-descent}. Thus \(X\) is birational to the total space of \(J_Y\). By \cite[Proposition~1.5]{SaccaIJ}, \(J_Y\) is birational to a projective IHS manifold of \(\mathrm{OG10}\)-type. The assertion follows from \cite[Theorem~4.6]{HuybrechtsBasic}.
\end{proof}

\begin{proposition}\label{prop:upper-low}
Under the hypotheses of Theorem~\ref{thm:main}, suppose either \(n=4,\ b_2\ge23\) or \(n=5,\ b_2\ge22\). Then \(X\) is of \(K3^{[n]}\)-type or, for \(n=5\), of \(\mathrm{OG10}\)-type.
\end{proposition}

\begin{proof}
Choose the fibration of Lemmas~\ref{lem:arith-choice} and~\ref{lem:projective-model}. By Proposition~\ref{prop:polarization} and Lemma~\ref{lem:principal-model} we may deform to the model with a line bundle inducing the principal polarization. Proposition~\ref{prop:root-types} leaves two possibilities.

In case (1), Corollary~\ref{lem:surface-from-evaluation} gives a K3 surface and Proposition~\ref{prop:K3} shows that \(X\) is of \(K3^{[n]}\)-type. In case (2), Proposition~\ref{prop:theta-cubic} shows that \(X\) is of \(\mathrm{OG10}\)-type, so \(b_2=24\).
\end{proof}

\section{Jacobians in Dimension Eight}\label{sec:low-jacobians}

On a general line \(L\), let \(i,j\) count the points of types \(\mathrm I_1,\mathrm{II}\), respectively.

\begin{lemma}\label{eight:schottky}
On the very general model of Lemma~\ref{lem:projective-model}, let \(n=4\) and suppose the polarization is principal, \(C=42\) and every singular fibre on a general line has type \(\mathrm I_1\) or \(\mathrm{II}\). Then there exist a smooth curve \(D/K\) of genus four and a quadratic character \(\epsilon\) of \(\operatorname{Gal}(\overline K/K)\) such that
\[
 J(D)\simeq A_\eta^\epsilon
\]
as principally polarized abelian varieties. If \(D\) is hyperelliptic, we can take \(\epsilon=1\).
\end{lemma}

\begin{proof}
Write \(\mathcal E=T_B|_L\) for the extended Hodge bundle as in the proof of Lemma~\ref{lem:theta-cubic}. The Schottky--Igusa form of weight eight gives a section of \((\det\mathcal E)^8\).

At a point of type \(\mathrm I_1\) the width is one in the principal polarization. The Fourier expansion has zero constant term in the degenerating coordinate, so the order is at least one. At a point of type \(\mathrm{II}\) the change of frame for \(t=u^6\) contributes \(u^8\). Hence the order in \(t\) is at least two.

Since
\[
  8\deg\mathcal E=40<42=i+2j ,
\]
the form vanishes on every general line. The geometric generic fibre is simple by Lemma~\ref{lem:monodromy}, hence is a Jacobian by \cite[Theorem~5.8]{KNRR}. The assertion follows from \cite[Theorem~1.3.1]{SerreTorelli}.
\end{proof}

Suppose \(D\) is nonhyperelliptic. By Max Noether's theorem the canonical quadric spans the kernel of
\[
 \operatorname{Sym}^2 H^0(D,\omega_D)\longrightarrow H^0(D,\omega_D^2).
\]
Since \(\epsilon^2=1\), the symmetric square is independent of the twist by \(\epsilon\). Via the symplectic form the kernel defines a line in \(\operatorname{Sym}^2 T_B\) at the generic point. Its saturation is a reflexive sheaf of rank one, hence \(\mathcal O_B(a)\) for some integer \(a\).

\begin{lemma}\label{eight:quadric}
Let \(\pi:L'\to L\) be a finite cover of degree \(d'\) on which the character is trivial and the family of curves has a stable model \(p:\mathcal D\to L'\). Write
\[
 \mathcal E'=p_*\omega_p,\qquad
 \mu:\operatorname{Sym}^2\mathcal E'\longrightarrow p_*\omega_p^2,\qquad
 \mathcal K'=\ker\mu .
\]
Let \(\delta\) be the sum of the thicknesses of the nodes, counting \(xy=u^k\) with multiplicity \(k\). Then
\[
 \mathcal K'\subset\pi^*\mathcal O_L(a),\qquad
 \frac{\delta+z+w}{d'}+\frac{8j}{6}=40+a\le42 ,
\]
where \(z=\operatorname{length}(\operatorname{coker}\mu)\) and \(w=\operatorname{length}(\pi^*\mathcal O_L(a)/\mathcal K')\).
\end{lemma}

\begin{proof}
The Euler sequence gives
\[
 0\to\C^5\otimes\mathcal O_B(1-a)\to
 \operatorname{Sym}^2\C^5\otimes\mathcal O_B(2-a)\to
 (\operatorname{Sym}^2 T_B)(-a)\to0 .
\]
Thus \(a\le2\). The saturated inclusion remains saturated on \(L\), since its quotient is locally free outside codimension two.

The stable differentials give the Hodge bundle of the unipotent extension. Indeed, resolving the nodes of the total space does not change \(p_*\omega_p\). On the resulting semistable family the relative logarithmic differentials are the relative dualizing sheaf. After trivializing the character, we obtain
\[
 \mathcal E'\subset\pi^*\mathcal E,\qquad
 \lambda:=\deg\mathcal E'=d'(5-j/6)
\]
by \cite[Lemma~4.1 and its proof]{FWZ}. The local colength is zero except over type \(\mathrm{II}\), where it is one sixth of the ramification index. Thus \(\mathcal K'\subset\pi^*\mathcal O_L(a)\) by saturation of the latter in \(\pi^*\operatorname{Sym}^2\mathcal E\).

On the semistable resolution the number of nodes is \(\delta\). Noether's formula gives \(\omega_p^2=12\lambda-\delta\), where the left side denotes the self-intersection. The total space before resolution has rational double points, and the resolution is crepant. By surface Riemann--Roch and \(R^1p_*\omega_p^2=0\),
\[
 \deg p_*\omega_p^2=13\lambda-\delta,\qquad
 d'a-w=5\lambda-(13\lambda-\delta-z).
\]
This gives the formula.
\end{proof}

\begin{lemma}\label{eight:local}
At a point \(x\) of \(L'\) of ramification index \(k\), let \(\delta_x,z_x,w_x\) be the local contributions to \(\delta,z,w\), respectively, in Lemma~\ref{eight:quadric}. Then
\[
 \frac{\delta_x+z_x+w_x}{k}\ge
 \begin{cases}
 0&\text{at good reduction of }A,\\
 1&\text{in type }\mathrm I_1,\\
 2/3&\text{in type }\mathrm{II}.
 \end{cases}
\]
The inequality is strict if \(\epsilon\) ramifies at \(\pi(x)\).
\end{lemma}

\begin{proof}
We can work with \(k=6\) in type \(\mathrm{II}\), and otherwise with \(k=2\) or \(1\) according as the character ramifies or not. The Jacobian has unipotent monodromy on these covers, so the curve has stable reduction by \cite[Theorem~2.4]{DM69}. On the unipotent extension, the deck action on the limiting differentials is the finite part of the action for \(A\) multiplied by the local sign. The stable family and multiplication of differentials commute with further finite base change. All three lengths are therefore multiplied by the additional ramification index.

At good reduction, equality requires a smooth curve and surjective multiplication. If the character ramifies, the involution acts by \(-1\) on all differentials. The quotient has genus zero, so the curve is hyperelliptic, contradicting surjectivity.

In type \(\mathrm I_1\), the Picard--Lefschetz sum has rank one and width \(k\). All nonseparating vanishing cycles are primitive and proportional, since their squares occur with positive coefficients. Thus their thicknesses sum to \(k\).

Equality requires that there be no separating nodes and that multiplication be surjective on the special fibre. Its dual graph has first Betti number one and no bridges. If it has several vertices, it is a circuit with component genera positive and summing to three. Products of regular differentials on distinct components give at least two independent relations, whereas surjectivity allows only one.

The remaining fibre is irreducible with one node. If the character ramifies, the involution acts by \(-1\) on the dualizing differentials, including those of the genus-three normalization \(Y\). Thus \(Y\) is hyperelliptic. The negative eigenspace in \(H^0(Y,K_Y^2)\) has dimension one, and these quadratic differentials extend to the nodal curve. Products of dualizing differentials are invariant, again a contradiction.

In type \(\mathrm{II}\) the fibre is of compact type. Write \(\zeta=\exp(2\pi i/6)\). For the generator \(u\mapsto\zeta u\), the eigenvalues on dualizing differentials are
\[
  \epsilon_x\zeta,\ \epsilon_x,\ \epsilon_x,\ \epsilon_x ,
\]
where \(\epsilon_x\in\{1,-1\}\) is the local sign, by the frame in \cite[proof of Lemma~4.1]{FWZ}. A nontrivial cycle of positive-genus components would contribute a full orbit of eigenvalues under roots of unity of order at least two. Thus each such component is fixed.

The eigenvalue \(\epsilon_x\zeta\) occurs on an elliptic component. Otherwise on a component of genus \(g\ge2\) the square of the generator has order three and quotient genus \(g-1\). If this square has \(r\) fixed points, Riemann--Hurwitz gives
\[
 2g-2=3(2g-4)+2r .
\]
This forces \(g=2\) and \(r=1\), impossible for a cyclic cover by the relation on meridians.

We must prove \(\delta_x+z_x+w_x\ge4\). If at least three components have positive genus, the multiplication map on the special fibre has rank at most \(3+1+1=5\), so \(z_x\ge4\) and \(\delta_x>0\). Otherwise stability gives an elliptic tail and a smooth component \(Y\) of genus three.

If \(Y\) is nonhyperelliptic, multiplication has rank seven, so \(z_x\ge2\). All relations are cross products of elliptic and genus-three differentials. The elliptic differential maps to zero modulo \(u\) in \(\pi^*\mathcal E\), so \(w_x\ge1\). Since \(\delta_x\ge1\), the inequality follows. Here the sign is positive, since the negative sign on \(H^0(Y,K_Y)\) would imply hyperellipticity.

If \(Y\) is hyperelliptic, multiplication has rank six and \(z_x\ge3\). Suppose \(\epsilon_x=-1\). On \(Y\) the generator acts by the hyperelliptic involution. Write \(\mu_0\) for multiplication on the special fibre. Its cokernel contains an eigenvector of eigenvalue \(-1\) from \(H^0(Y,K_Y^2)\), whereas the eigenvalues on \(\ker\mu_0\) are \(1,\zeta,\zeta,\zeta\). If \(z_x=3\), the three nonunit Smith factors of \(\mu\) would all have order one. Hence the map
\[
 \ker\mu_0\longrightarrow\operatorname{coker}\mu_0,\qquad
 v\longmapsto [u^{-1}\mu(\widetilde v)\bmod u]
\]
would be surjective, where \(\widetilde v\) is any lift. Division by \(u\) gives only the eigenvalues \(\zeta^{-1},1\) in the image. Thus \(z_x\ge4\), proving strictness.
\end{proof}

\begin{proposition}\label{eight:exclude}
Under the hypotheses of Theorem~\ref{thm:main}, if \(n=4\), then \(b_2(X)\ne22\).
\end{proposition}

\begin{proof}
Suppose \(b_2=22\). On the model of Lemma~\ref{lem:principal-model}, the hypotheses of Lemma~\ref{eight:schottky} hold by Proposition~\ref{prop:polarization}. For a nonhyperelliptic curve in Lemma~\ref{eight:schottky}, Lemmas~\ref{eight:quadric} and~\ref{eight:local} give
\[
  42=i+2j\le\frac{\delta+z+w}{d'}+\frac{8j}{6}=40+a\le42 .
\]
Hence the character is unramified on a general line. Such a line meets every branch divisor, so purity and simple connectivity of \(B=\PP^4\) give \(\epsilon=1\). In the hyperelliptic case take the trivial character from the outset. Since \(\kappa_L=42\), Lemma~\ref{jac:pencil} now gives \(b_2=23\), a contradiction.
\end{proof}

\paperpart{III. The covering surface and its minimal model}

\section{Vanishing Cycles and Finite Translations}\label{com:section}

We work on the very general projective model of Lemma~\ref{lem:projective-model}, assuming \(n\ge5\), \(5\le b_2\le22\) and \(\dim Z_s=1\) for some \(s\). We compare the integral lattices on the two sides of the isogenies in Theorem~\ref{thm:surface-cover}.

A choice of point on a smooth fibre \(X_x\) identifies it with its translation group \(A_x\). Since translations act trivially on homology, the identification
\[
 \Gamma=H_1(X_x,\Z)\simeq H_1(A_x,\Z)
\]
is independent of this choice.

\subsection{Generation by local monodromy}

\begin{lemma}\label{com:gen}
Let \(U\subset B\) be a dense open subset over which \(f\) is smooth, and fix \(x\in U\). Let \(T_i\) denote the monodromies on \(\Gamma\) around the divisorial components of \(B\setminus U\), with all choices of paths to \(x\). Then
\[
 \Gamma=\sum_i(\Gamma\cap L_i),\qquad L_i=\im(T_i-1:\Gamma_\Q\to\Gamma_\Q).
\]
\end{lemma}

\begin{proof}
By \cite[Remark~3.5]{KOS}, \(f^*\mathcal O_B(1)\) is primitive in \(\operatorname{Pic}(X)\). The exponential sequence gives primitivity of its first Chern class in \(H^2(X,\Z)\).

Remove a closed subset of \(B\setminus U\) of codimension at least two in \(B\) so that \(B'\setminus U\) is smooth on the remaining open set \(B'\). By flatness and purity, restriction to \(B'\) and \(f^{-1}(B')\) preserves \(H^1\) and \(H^2\). For \(k=\mathbb F_p\) the map \(H^2(B',k)\to H^2(f^{-1}(B'),k)\) is injective by primitivity. Since \(H^1(f^{-1}(B'),k)=0\), the Leray spectral sequence gives
\[
 H^0(B',R^1f_*k)=0 .
\]
Let \(j:U\hookrightarrow B'\) and \(\mathcal L=R^1(f_U)_*\Z\). Since \(\rho(X)=2\), the fibre over a general point of each divisorial component of the discriminant is reduced by \cite[Corollary~1.2]{KOS}. Thus \cite[Corollary~2.14]{DMS} gives \(R^1f_*\Z=j_*\mathcal L\) on \(B'\). The morphism
\[
 (j_*\mathcal L)/p\longrightarrow j_*(\mathcal L/p)
\]
is injective since the integral invariants are saturated.

The meridians normally generate \(\pi_1(U,x)\) since \(B\) is simply connected. If the sum in the statement were proper, for some prime \(p\) there would be a nonzero character
\[
 \chi\colon\Gamma\longrightarrow\mathbb F_p,\qquad
 \chi|_{\Gamma\cap L_i}=0\quad\text{for all }i.
\]
In particular \(\chi\) is monodromy invariant. At each point of \(B'\setminus U\) it lifts to an invariant integral character, since \(\Gamma/(\Gamma\cap L_i)\) is free. It therefore gives a nonzero section of \((j_*\mathcal L)/p\subset R^1f_*k\), a contradiction.
\end{proof}

\begin{lemma}\label{lem:integral-map}
Let \(A_1,A_2\) be abelian schemes over a connected open subset of \(B\), and let \(u\in\Hom(A_1,A_2)\otimes\Q\). If at one complex point \(x\)
\[
 u_*H_1(A_{1,x},\Z)\subseteq H_1(A_{2,x},\Z),
\]
then \(u\) is a homomorphism. If \(u_*\) is an isomorphism of lattices, \(u\) is an isomorphism.
\end{lemma}

\begin{proof}
Choose \(m>0\) such that \(mu\) is a homomorphism. The inclusion implies \(A_{1,x}[m]\subseteq\ker(mu)_x\). Since both \(A_i[m]\) are finite \'etale over a connected base, \(mu\) vanishes on \(A_1[m]\) and factors through \([m]\). In the second case the induced map on integral homology is an isomorphism at every point, so \(u\) is an isogeny of degree one.
\end{proof}

We apply Lemma~\ref{lem:integral-map} to rational homomorphisms over \(K=\C(B)\) after extending them over a common dense open subset of \(B\).

\begin{lemma}\label{com:affine}
Let \(Z\) be a smooth projective surface and \(C\) a general member of a pencil with nonempty base locus. Let \(R\) be a union of components of the member at infinity, disjoint from the base locus. Assume that \(C\) meets every other component of the reduced member at infinity transversely in its smooth locus. Suppose that over the affine line the total space is smooth and the members are connected and nodal.

If \(\alpha\) ranges over the vanishing cycles at finite critical values, transported along all paths to \(C\), then the sequence
\[
 \bigoplus_\alpha\Z\alpha\longrightarrow H_1(C,\Z)
 \longrightarrow H_1(Z\setminus R,\Z)\longrightarrow0
\]
is exact.
\end{lemma}

\begin{proof}
Over the affine line the first homology of the total space is that of the smooth fibre modulo the subgroup generated by the vanishing cycles. Indeed, a base point gives a section. Over the complement of the critical values, the first homology is the direct sum of the coinvariants of \(H_1(C,\Z)\) and the first homology of the base. Filling in the discs about the critical values contracts the base loops and attaches one vanishing thimble for each node, even when several nodes lie in the same fibre. By the Picard--Lefschetz formula, \(\im(T-1)\) lies in the subgroup generated by the vanishing cycles for each local monodromy \(T\).

Away from the base points the total space is the complement of the support at infinity. At a base point the affine incidence has equation \(x+t y^a=0\), where \(a\) is the multiplicity at infinity. In the coordinates \((y,t)\) the base section is \(y=0\), so a transverse circle maps to a meridian of the component at infinity with winding number one. By the homology sequence of the pair, adjoining the base sections and passing to \(Z\setminus R\) impose the same relations on \(H_1\).
\end{proof}

\begin{lemma}
For a K3 surface \(Z\) and a negative definite configuration \(R\) of smooth rational curves, there is an exact sequence
\begin{equation}\label{com:meridians}
 H_2(Z,\Z)\xrightarrow{\ (\cdot E)_{E\subset R}\ }
 \bigoplus_{E\subset R}\Z\longrightarrow H_1(Z\setminus R,\Z)\longrightarrow0 .
\end{equation}
The image of the basis vector indexed by \(E\) is a meridian about \(E\). If \(\bar L\) is the primitive closure in \(H_2(Z,\Z)\) of the lattice \(L\) generated by the components of \(R\), then
\[
 H_1(Z\setminus R,\Z)\simeq\Hom(\bar L/L,\Q/\Z).
\]
\end{lemma}

\begin{proof}
After deleting the crossings, excision and the Thom isomorphism identify the relative homology in degree two with the middle term of \eqref{com:meridians}. Since \(H_1(Z,\Z)=0\), the homology sequence of the pair gives \eqref{com:meridians}. By unimodularity every integral functional on \(\bar L\) extends to \(H_2(Z,\Z)\). Thus the cokernel is \(\Hom(L,\Z)/\Hom(\bar L,\Z)\), as claimed.
\end{proof}

\subsection{Monodromy and multidegrees}

\begin{lemma}\label{com:chain}
Suppose that \(A_\eta\to J(C)\) is a homomorphism with finite kernel, and that the pushout of \(X_\eta\) is a degree component of a twisted Picard space as in Corollary~\ref{com:br}. Assume that the twisting class on the full incidence variety is pulled back from the surface.

Over a general disc transverse to a prime divisor of \(B\), suppose the incidence variety is regular and the family of curves is semistable. The central curve consists of one integral component \(C_0\) and disjoint chains of \(h_j-1\) components joining pairs of points of \(C_0\). The components are individually defined over the generic point of the divisor. A chain of length one may consist of a smooth elliptic curve.

Let \(T\) be the local monodromy on \(N=H_1(C,\Z)\) for a nearby smooth fibre \(C\). Identify \(\Gamma\) with its image in \(N\) under the homomorphism above. Then
\[
 \Gamma\cap (T-1)\Gamma_\Q\ \subseteq\ (T-1)N
      =\bigoplus_j h_j\Z c_j ,
\]
where \(c_j\) is the vanishing cycle at either end of the \(j\)-th chain, up to sign. Additional nonseparating nodes of \(C_0\) count as chains with \(h_j=1\).
\end{lemma}

\begin{proof}
Each prime divisor on \(B\) has irreducible inverse image. Indeed a prime over it has degree zero against an ample class on the general fibre. Since \(\rho(X)=2\), its class is proportional to \(f^*\mathcal O_B(1)\). Since \(\operatorname{Pic}^0(X)=0\), a positive multiple is linearly equivalent to a pullback. As \(f_*\mathcal O_X=\mathcal O_B\), every section of this line bundle comes from \(B\). The support therefore contains the entire inverse image.

On the smooth locus of \(f\) along this divisor, the pushout map assigns to a point the multidegree on the chains modulo the columns of their intersection matrices.

To see that this assignment is well defined, take an \'etale local section of the curve through a smooth point and split the gerbe there. Rigidification gives a twisted line bundle on the generic curve over the chart of \(X\). The pulled-back incidence is regular since the chart is smooth over the base. As the Brauer group of the incidence variety injects into that of its generic point, the incidence variety admits a twisted line bundle. Dividing the rigidified bundle by the restriction of this bundle to the generic curve gives an ordinary line bundle, which extends by taking the closure of a divisor.

For a \(\mu_m\)-gerbe the degrees are \(1/m\) times the degrees of the descended \(m\)-th power. Differences of extensions are vertical, so the changes are columns of the intersection matrices after eliminating \(C_0\) using the full fibre. Since each component is defined over the generic point, the multidegree modulo these columns is locally constant on the smooth locus over a dense open of the divisor. It is constant there by irreducibility.

Write \(\gamma=(T-1)v\in\Gamma\) with \(v\in\Gamma_\Q\). Take the transverse disc on a general algebraic line. The class of \(v\) modulo \(\Gamma\) defines an invariant torsion section over the punctured disc. Use this torsion section to translate an \'etale local section of \(f\) through a smooth point of the fibre. Both sections extend over the strict henselization by properness, since this branch of the finite torsion cover is unramified. They meet the smooth locus by Bertini on the inverse image of a general line and the section differential.

The two twisted line bundles on the curve family therefore have the same multidegree modulo the columns of the intersection matrices. Twisting their quotient by vertical divisors makes its degree zero on every component, including \(C_0\).

Its first Chern class vanishes on the central curve, hence over a smaller disc by proper base change. The exponential sequence gives a single-valued logarithm. On the punctured disc this logarithm and the rational period \(v\) differ by an integral period. Thus \(\gamma\in(T-1)N\).

The vanishing cycles of the \(h_j\) nodes in the \(j\)-th chain are homologous up to sign. Loops through the chains returning along \(C_0\) are dual to the \(c_j\). The Picard--Lefschetz formula therefore gives \((T-1)N=\bigoplus_j h_j\Z c_j\).
\end{proof}

\subsection{A pencil through the contracted points}

\begin{lemma}\label{tr:infinity}
Let a base-point-free system \(B=\PP^n\) on a smooth projective surface \(Z\) have two-dimensional image. Write \(R\) for the union of the contracted curves. Suppose that their images consist of at most \(n\) points. Away from the corresponding hyperplanes of \(B\), assume that the curves are smooth and connected or connected and nodal outside a subset of codimension at least two, and that each node has a nonzero smoothing differential there.

For a smooth general member \(C'\), let \(V\subset N=H_1(C',\Z)\) be generated by all transports of the individual vanishing cycles away from these hyperplanes. Then inclusion induces
\[
 N/V\xrightarrow{\ \sim\ }H_1(Z\setminus R,\Z).
\]
\end{lemma}

\begin{proof}
Choose a hyperplane through all the contracted points and take its pullback as the member at infinity. A general second member misses \(R\) and meets each other component of the reduced support transversely away from the crossings, since the restriction there is generated of positive degree. There are base points since the image of the morphism defined by the linear system is two-dimensional.

Under projection from the chosen member, the bad loci of codimension at least two miss a general direction. Each discriminant divisor either misses that direction or projects dominantly and generically \'etale. Thus at finite parameters the pencil meets only the stated divisors, and transversely. Apply Lemma~\ref{com:affine}. All other transports in \(V\) also bound in \(Z\setminus R\), by the cylinder of transport and the vanishing thimble.
\end{proof}

\subsection{Finite groups of translations}

Write \(K=\C(B)\). We first use the assumption \(\rho(X)=2\) to extend isomorphisms of the generic fibre.

\begin{lemma}\label{tr:extension}
Let \(g\colon W\to B\) be a surjective morphism from a normal projective variety with \(K_W\sim0\). Every \(K\)-isomorphism \(X_\eta\xrightarrow{\sim} W_\eta\) extends to an isomorphism \(X\xrightarrow{\sim}W\) over \(B\).
\end{lemma}

\begin{proof}
On a smooth common resolution \(X\xleftarrow{a}\widetilde X\xrightarrow{b}W\), the pullback of a generator of \(K_X\) is regular and vanishes on each \(a\)-exceptional prime. It descends to a top form off a subset of codimension at least two in \(W\). Its ratio to a generator of \(K_W\) extends by normality to a regular function on \(W\), hence is a nonzero constant. Thus the strict transform of every prime divisor of \(W\) maps to a prime divisor of \(X\).

Let \(D\) be a very ample divisor on \(W\), \(D_X=a_*b^*D\), and \(L_B\) a hyperplane in \(B\). For integers \(j,k\ge0\), we have
\[
 H^0(W,k(D+jg^*L_B))=H^0(X,k(D_X+jf^*L_B))
\]
in the common function field. One inclusion follows by pulling back effective divisors by \(b\) and pushing forward by \(a\). For the other, test the divisor of a section along the strict transforms of all primes of \(W\).

Since \(\rho(X)=2\), an ample class and \(f^*L_B\) span \(\NS(X)_\Q\). The coefficient of the ample class in \(D_X\) is positive by restriction to \(X_\eta\). Hence \(D_X+jf^*L_B\) is ample for \(j\gg0\), and taking \(\operatorname{Proj}\) gives the assertion.
\end{proof}

Let \(G\subset\Gamma_\Q/\Gamma\) be a finite subgroup fixed pointwise by monodromy. We compare its subgroups on different monodromy lines.

\begin{proposition}\label{tr:independent}
Let \(D_1,\ldots,D_s\) be distinct prime divisors of \(B\), with \(s\le n\). Near the generic point of each \(D_i\) suppose there is a flat projective family of connected curves with smooth generic fibre whose Jacobian surjects onto \(A_\eta\) over \(K\). Assume that along \(D_i\) the curves are nodal, with local equations \(xy=t\) at the nodes for a local parameter \(t\) of \(D_i\).

For meridians \(T_i\) about \(D_i\) assume \(\dim W_i=1\), where \(W_i=(T_i-1)\Gamma_\Q\). If \(G_i=G\cap((W_i+\Gamma)/\Gamma)\), then the map
\[
 \bigoplus_{i=1}^s G_i\longrightarrow G,\qquad
 (g_i)\longmapsto\sum_i g_i
\]
is injective.
\end{proposition}

\begin{proof}
Choose \(m>0\) such that \(mG=0\). By the finite \'etale description of \(A[m]\), the elements of \(G\) give \(K\)-rational translations of the torsor \(X_\eta\). By Lemma~\ref{tr:extension} with \(W=X\), they extend to automorphisms over \(B\). Each automorphism multiplies \(\sigma\) by a scalar. This scalar is one, since contracting \(\sigma\) with lifts of tangent vectors on \(B\) gives translation-invariant one-forms on smooth fibres.

After omitting the trivial summands and renumbering, assume \(G_i\ne0\) for all \(i\). At a general point of \(D_i\) the fibre of \(f\) has a component of multiplicity one by~\cite[Corollary~1.2]{KOS}. The abelian variety \(A_\eta\) has a N\'eron model over the image of the smooth locus of \(f\). After removing a subset of codimension at least two from the base, this model has affine rank at most one and acts regularly on the inverse image of the remaining open set~\cite[Theorems~1.2 and~1.3(1),(4)]{KimAut}. Near the generic point of \(D_i\), the surjection \(u\) from the generic Jacobian to \(A_\eta\) extends to a homomorphism from the relative Picard group of multidegree zero to this model by~\cite[Lemma~7.1]{HD}.

Take a transverse disc and write \(W_i\cap\Gamma=\Z v\) and \(k=|G_i|\). For the monodromy \(T_C\) of the curves, the vanishing cycles span \(\im(T_C-1)\) over \(\Q\) by the Picard--Lefschetz calculation in~\cite[proof of Lemma~7.2]{HD}. Since \(u_*\) is surjective over \(\Q\) and commutes with monodromy, \(u_*\im(T_C-1)=W_i\). Hence some vanishing cycle \(a\) satisfies \(u_*a=dv\) with \(d>0\) after a choice of orientation.

In the chart \(xy=t\), glue trivial line bundles on a neighbourhood of the node and on the complement of a smaller neighbourhood by \(\exp(2\pi\mathrm i/(dk))\) and \(1\) on the two overlaps. On a nearby smooth fibre the integral cocycle \((1,0)\) evaluates on a loop as its intersection number with \(a\), up to sign. Thus the glued bundle represents \(\pm a/(dk)\) in the Jacobian. Its image under \(u\) generates \(G_i\), since
\[
 u_*\left(\frac{a}{dk}\right)=\frac{v}{k},\qquad
 G_i=\big\langle v/k+\Gamma\big\rangle .
\]
On the central fibre, varying the gluing scalar gives an algebraic \(\mathbb G_m\)-action, which has a fixed point by properness. The translation defined by the glued bundle agrees with the corresponding element of \(G_i\) over the punctured disc, hence over the whole disc by flatness and separatedness.

By properness of \(f\), the image \(f(X^{G_i})\) contains \(D_i\). Since nontrivial translations act freely on smooth fibres, some component \(F_i\) of \(X^{G_i}\) maps onto \(D_i\). It is smooth and symplectic. For \(\dim F_i=2a\), the Hamiltonian fields of functions from \(B\) are tangent to \(F_i\) and commute in the Poisson bracket. Consequently
\[
 n-1=\dim f(F_i)\le a<n,\qquad \operatorname{codim}_X F_i=2 .
\]

The quotient \(X/G\) has symplectic singularities \cite[Proposition~2.4]{BeauvilleSingularities}. Let \(Y\to X/G\) be a projective crepant \(\Q\)-factorial terminalization \cite[Corollary~1.4.3 and the following paragraph]{BCHM}. The images of the \(F_i\) are distinct, since they lie over different divisors. At the general point of each image the stabilizer acts faithfully on the normal symplectic plane. It is finite abelian, hence cyclic, and the transverse surface singularity is of type \(\mathrm A\). Over each image there is an exceptional prime on \(Y\), since the curves of the minimal transverse resolution have discrepancy zero and \(Y\) is terminal.

The symplectic quotient \(X/G\) has \(H^1(\mathcal O)=0\) by trace, and its reflexive two-forms pull back to multiples of \(\sigma\). By \cite[Definition~1, Proposition~11 and Theorem~2]{Schwald}, \(Y\) has a nondegenerate Beauville--Bogomolov form \(q\) of rank at least three and satisfies the Fujiki relation. Let \(e_i\) be the classes of positive Cartier multiples of the chosen primes. Each \(e_i\) has positive intersection with the \((2n-1)\)-st power of an ample class. For \(h\in H^2(Y,\C)\), the coefficient of \(t_1\cdots t_s\) in \(q(h+\sum t_i e_i)^n\) is
\[
 q(h)^{n-s}\left(\frac{2^s n!}{(n-s)!}\prod_{i=1}^s q(h,e_i)+q(h)P(h)\right)
\]
for a polynomial \(P\). The irreducible quadratic polynomial \(q(h)\) divides none of the linear factors. Thus the coefficient is not identically zero as a polynomial in \(h\), so the Fujiki relation gives \(e_1\cdots e_s\ne0\). Since each \(e_i\) lifts to cohomology with support on the corresponding divisor, the divisors have a common point.

Choose \(x\in X\) over the image of this point in \(X/G\). Translating each \(F_i\) by an element of \(G\), we may assume that \(x\in F_i\) for all \(i\). Since \(G\) is abelian, \(G_i\) still fixes \(F_i\) pointwise. Linearize the finite abelian stabilizer at \(x\) in symplectic pairs of inverse characters. Each \(G_i\) acts faithfully on just one pair and trivially on all others, since its fixed germ has codimension two. The pairs are distinct, for equal fixed germs would give the same component and the same image in \(B\). This proves injectivity.
\end{proof}

\subsection{The integral lattice on a K3 surface}

Let \(Z\) be a K3 surface with a base-point-free linear system \(B\) defining a morphism with two-dimensional image. Let \(C'\) be a smooth general member of \(B\). In the Jacobian case write \(p=1\). In the Prym case the members are invariant under an involution \(\iota\) of \(Z\) and we write \(p=1-\iota\). Suppose \(A_\eta\) is isogenous over \(K\) to the image of \(p\) on the generic Jacobian. Via a rational isogeny write
\[
 N=H_1(C',\Z),\qquad \Gamma\subset pN_\Q,\qquad
 \Phi=H_1(Z\setminus R,\Z),\qquad V=\ker(N\to\Phi),
\]
where \(R\) is the full union of contracted curves and \(E\) is the intersection form on \(N\).

\begin{proposition}\label{tr:chains}
Suppose \(R\) is a disjoint union of chains of smooth rational \((-2)\)-curves with at most \(n\) orbits under the covering group. Assume the following.
\begin{enumerate}
\item Distinct orbits give distinct hyperplanes. At a general point of each hyperplane the member consists of a smooth integral residual curve and the corresponding chains joining pairs of points on it, with all nodes smoothed to order one. The components are defined over the function field of the hyperplane. On an invariant chain in the Prym case the two attachments are exchanged. The residual linear system defines a rational map with two-dimensional image and has no fixed curve outside \(R\).
\item An open subset of the incidence, with the full generic fibre, satisfies the hypotheses of Corollary~\ref{com:br} for the projection to \(Z\).
\item The map \(N\to\Phi\) is onto and
\[
 pV\subseteq\Gamma,\qquad E(\Gamma,V)\subseteq\Z.
\]
For every divisorial monodromy \(T\) away from the hyperplanes in (1), assume \(\Gamma\cap(T-1)\Gamma_\Q\subseteq N\).
\end{enumerate}
Then \(pN\subseteq\Gamma\subseteq N\cap pN_\Q\). In the Jacobian case \(R=\varnothing\). In the Prym case every chain is a single invariant curve.
\end{proposition}

\begin{proof}
Let \(C_0\) be the residual curve over a general point of one of the hyperplanes in (1). We claim that
\[
 H_1(C_0\setminus R,\Z)\longrightarrow H_1(Z\setminus R,\Z)=\Phi
\]
is surjective. It suffices to show that none of the finitely many characters of prime order of \(\Phi\) vanishes on the image.

For such a character take the corresponding connected cyclic \'etale cover of \(Z\setminus R\). Resolve the normalization of \(Z\) in this cover, remove the fixed part of the pulled-back residual system and resolve its base points. The resulting system still has two-dimensional image, so its general member is big and nef. It is smooth by Bertini and connected by Kawamata--Viehweg vanishing and Serre duality. Thus the inverse image of \(C_0\setminus R\) away from the base points is irreducible. The cover cannot split over \(C_0\setminus R\).

Loops on \(C_0\setminus R\) transport across the disc away from the nodes, so their classes are fixed by \(T\). For \(\gamma\in\Gamma\cap(T-1)\Gamma_\Q\) they are orthogonal to \(\gamma\). Subtracting such classes reduces every element of \(N\) to \(V\). Thus
\[
 E(\gamma,N)\subseteq\Z,\qquad \gamma\in N
\]
by unimodularity. Lemma~\ref{com:gen} now gives \(\Gamma\subseteq N\). By Lemma~\ref{lem:integral-map} the scaled rational homomorphism \(A_\eta\to J(C')\) is integral with finite kernel. Its pushout is a twisted Picard component by Corollary~\ref{com:br}, and the class from \(Z\) extends over the full incidence.

For a chain of length \(h-1\), let \(\alpha\) be an end vanishing cycle and write \(c=\alpha-\iota\alpha\) for exchanged chains, \(c=\alpha\) otherwise. The necks along one chain are homologous up to sign, and a loop through the chain returning on the residual curve meets its end circle once and the other chains trivially. On an invariant chain with exchanged attachments \(\iota\alpha=-\alpha\). Picard--Lefschetz and Lemma~\ref{com:chain} therefore give
\[
 (T-1)\Gamma_\Q=\Q c,\qquad
 \Gamma\cap\Q c\subseteq (T-1)N\cap\Q c=h\Z c.
\]

The finite group
\[
 G=pN/(pN\cap\Gamma)\subset\Gamma_\Q/\Gamma
\]
is a quotient of \(\Phi\), via \(z\mapsto pz\bmod\Gamma\). It is fixed pointwise by monodromy, since a transported loop sweeps a cylinder in \(Z\setminus R\). At an attachment \(xy=t\), the circle represents a meridian of the end component. By \eqref{com:meridians} the meridians on a chain are successive multiples of the first, which is killed by \(h\). On exchanged chains the two end meridians have opposite images since \(p\iota=-p\). Thus each orbit contributes one generator \(p\alpha\bmod\Gamma\) on the corresponding monodromy line. Their cyclic groups form a direct sum by Proposition~\ref{tr:independent}, applied to the surjection obtained from \(p\) and the isogeny to \(A_\eta\).

In the Jacobian and exchanged cases the generator has order \(h\). In the invariant Prym case \(p\alpha=2c\), so its order is divisible by \(h/\gcd(h,2)\). We may therefore prescribe a character on one orbit, zero elsewhere, taking value \(1/h\) in the first two cases and \(2/h\) in the third if \(h>2\).

Let \(\Lambda\) be the lattice of the contracted curves. By \eqref{com:meridians} the character belongs to \(\bar\Lambda/\Lambda\), where \(\bar\Lambda\) is the primitive closure. On a chain with end value \(j/h\) the inverse Cartan matrix gives a representative of square \(-j(h-j)/h\). Indeed, up to sign the \(j\)-th dual basis vector has this square and first coefficient \(1-j/h\). Taking zero on the other chains gives representatives in \(\bar\Lambda\) of absolute square
\[
 1-1/h,\qquad 2(1-1/h),\qquad 2(h-2)/h,
\]
respectively. Each number lies strictly between zero and two, contrary to the evenness of the K3 lattice. Thus in the Jacobian case there are no contracted curves. In the Prym case each remaining chain consists of one curve preserved by \(\iota\). A nonzero generator on such a chain would give an end value \(1/2\), again impossible. Hence \(G=0\).
\end{proof}

\section{Linear Systems in Degree One}\label{k3:main}

\subsection{Adjoint linear systems}

The following form of Reider's argument will also be used for a double cover in Section~\ref{irr:section}.

\begin{lemma}\label{tr:adjoint}
Let \(\mu:S\to Z\) be the contraction of a smooth projective surface to its minimal model, with \(K_Z\) nef. Suppose that a base-point-free linear system of class \(L\) defines a morphism with two-dimensional image. Write \(h=L^2\), \(l=K_SL\). Let \(\Xi\) consist of \(s=1\) or \(2\) distinct points with the same image, away from the images of contracted curves. Suppose \(\Xi\) fails to impose independent conditions on \(|K_S+L|\), but every proper subset imposes independent conditions. Suppose
\[
 h>\max\{4s,(2s-1)^2,2sl+s^2\}.
\]
Through each point of \(\Xi\) there is a connected effective nef divisor \(\Theta=\mu^*P\) with relatively prime multiplicities such that
\[
 1\le L\Theta\le s,\qquad \Theta^2=K_S\Theta=0,\qquad
 \mathcal O_\Theta(\Theta)\simeq\mathcal O_\Theta.
\]
If \(K_Z\not\equiv0\), then \(\kappa(Z)=1\) and \(\Theta\) is a full fibre of the induced pluricanonical fibration on \(S\).
\end{lemma}

\begin{proof}
The Serre construction and Bogomolov instability \cite[Theorems~3.13 and~4.2]{LazarsfeldSeries} give a rank-two bundle with a section cutting out \(\Xi\) and an exact sequence
\[
 0\to\mathcal O_S(L-B_0)\to\mathcal E\to\mathcal I_W(B_0)\to0,
 \qquad (L-2B_0)L>0 .
\]
Indeed \(h>4s\) and the destabilizing difference lies in the positive cone. The projected section is nonzero, since a section of \(\mathcal O_S(L-B_0)\) would have divisorial zeros. Denote its divisor by \(B_1\). A general hyperplane through the common image cuts \(B_1\) properly and contains \(\Xi\). The Chern classes and the index theorem give
\[
 s\le d=LB_1<h/2,\qquad
 d-B_1^2=s-\operatorname{length}(W),\qquad B_1^2\le d^2/h .
\]
Thus \(d<2s\), so \(B_1^2<1\). It follows that \(d=s\), \(B_1^2=0\) and \(W=\varnothing\).

On \(B_1\) the original section factors through \(\mathcal O_{B_1}(L-B_1)\) and cuts out \(\Xi\), as one sees by a local splitting. The hyperplane cuts the same scheme by length. Hence
\[
 \mathcal O_{B_1}(L-B_1)\simeq\mathcal O_{B_1}(\Xi)
 \simeq\mathcal O_{B_1}(L).
\]
Take the connected component \(\Theta\) through the given point, with multiplicities. Its normal bundle is trivial, so it is nef of square zero. The hyperplane cuts it with length one at that point, hence the multiplicities are relatively prime.

In the total exceptional classes \(E_i\) write
\[
 L=\mu^*H-\sum a_i E_i,\qquad
 \Theta=\mu^*P-\sum b_i E_i .
\]
Here \(H,P\) are nef, \(a_i,b_i\ge0\), and \(\sum a_i=l-K_ZH\le l\). Since \(H^2=h+\|a\|^2\) and \(P^2=\|b\|^2\), the index theorem gives
\[
 s\ge L\Theta=HP-a\cdot b
 \ge(\sqrt{h+l^2}-l)\|b\|.
\]
Since \(h>2sl+s^2\), the coefficient exceeds \(s\). Thus \(b=0\) and \(\Theta=\mu^*P\). Projecting \(K_Z,P\) to \(H^\perp\) gives
\[
 0\le K_S\Theta=K_ZP\le 2(K_ZH)(HP)/H^2\le 2ls/h<1 .
\]

If \(K_Z\not\equiv0\), then \(K_Z^2=0\) by the index theorem. By the classification of surfaces, \(\kappa(Z)=1\) and \(K_Z\) is numerically a positive multiple of a fibre of the pluricanonical fibration. Thus \(\Theta\) is vertical. By the intersection matrix of the fibre and coprimality, the fibre is \(m\Theta\) for some \(m\ge1\).

For a local base coordinate \(t\), normalize the base change \(t=v^m\). Locally \(t\) is a unit times the \(m\)-th power of an equation of \(\Theta\). The resulting cover of the surface is \'etale there and restricts on \(\Theta_{\rm red}\) to the cyclic cover defined by its line bundle \(\mathcal O_{\Theta_{\rm red}}(\Theta)\) and the trivialization of its \(m\)-th power. This cover splits since the line is trivial and all units on the connected reduced support are constant. The normalized family still has connected general fibre, hence connected special fibre by Stein factorization. Therefore \(m=1\).
\end{proof}

\subsection{The minimal surface in degree one}\label{one:main}

For the rest of this section and in Section~\ref{kum:main} we assume \(n\ge5\) and \(e=1\).

\begin{proposition}\label{one:surf}
The map to \(Y\) is induced by a complete linear system \(|H|\) on the minimal model \(Z\) of \(S\). Exactly one of the following holds.
\begin{enumerate}
\item \(Z\) is a K3 surface, \(H^2=2n-2\), and \(\rho(Z)=24-b_2\). The curves contracted by \(|H|\) span a lattice of rank \(23-b_2\).
\item \(Z\) is abelian, \(H\) is very ample, \(H^2=2n+2\), \(\rho(Z)=1\), and \(b_2=7\).
\end{enumerate}
For the generic member \(C/K\), where \(K=\C(B)\), evaluation induces a \(K\)-isogeny
\[
 \ker\bigl(J(C)\longrightarrow\operatorname{Alb}(Z)_K\bigr)^0
 \longrightarrow A_\eta .
\]
\end{proposition}

\begin{proof}
Write \(L\) for the hyperplane class on \(S\) and \(q=h^{1,0}(S)\). By Theorem~\ref{thm:surface-cover}(1), \(p_g(S)=1\), \(g(C)=n+q\), and evaluation gives the asserted isogeny since \(\operatorname{Alb}(S)=\operatorname{Alb}(Z)\). If \(q=0\), Lemma~\ref{lem:regular-k3} proves (1).

Suppose \(q>0\). Let \(\pi\colon S\to Z\) be the contraction to the minimal model and \(H=\pi_*L\). Both \(H\) and \(K_Z\) are nef. By Noether's formula,
\[
 1\le b_2(Z)=22-8q-K_Z^2,\qquad q\le2.
\]
The map from \(C\) to its nondegenerate image in \(\PP^{n-1}\) is birational. Since Castelnuovo's genus bound in degree \(2n-2\) is \(n\), adjunction gives
\[
 L^2\ge2n-1\ge9,\qquad 0\le K_SL=2n+2q-2-L^2\le3 .
\]
By vanishing and Riemann--Roch,
\[
 h^0(S,K_S+L)=2-q+\tfrac12(K_S+L)L=n+1 .
\]
Thus multiplication by a nonzero canonical section identifies the space of hyperplane sections with \(H^0(S,K_S+L)\). In particular \(|L|\) is complete.

If \(K_SL>0\), choose a general point on a component of the canonical divisor of positive \(L\)-degree. It is a base point of \(|K_S+L|\), and its image avoids the finitely many images of contracted curves. Lemma~\ref{tr:adjoint} applied to this point gives a connected effective divisor \(P\) on \(Z\) with
\[
 HP=1,\qquad P^2=K_ZP=0.
\]
If \(K_Z\not\equiv0\), the lemma shows that \(P\) is a full fibre of the pluricanonical fibration. Thus a general genus-one fibre has \(H\)-degree one. Otherwise \(Z\) is abelian since \(p_g(Z)=1\) and \(q>0\). Then \(H\) is ample, so \(HP=1\) makes \(P\) integral and adjunction makes it a smooth elliptic curve. A general translate of \(P\), or a general fibre in the first case, misses the centres of the blow-ups. On this curve \(L\) would be globally generated of degree one, a contradiction.

It follows that
\[
 0=K_SL=K_ZH+(K_S-\pi^*K_Z)L .
\]
The exceptional divisor \(K_S-\pi^*K_Z\) contains every exceptional curve. Thus \(L=\pi^*H\), and the index theorem gives \(K_Z\equiv0\). Hence \(Z\) is abelian and \(H^2=2n+2\).

The big and nef divisor \(H\) is ample since an abelian surface has no curves of negative square. The restriction of \(|H|\) to a general translate of any elliptic curve is birational, so its degree is at least three. For every other integral curve \(D\), adjunction and the index theorem give
\[
 (HD)^2\ge H^2D^2\ge2H^2 .
\]
Thus \(H\) is very ample by \cite[Corollary~2.6]{LazarsfeldSeries}. Since \(Z=Y\), \eqref{eq:normalization} gives \(H^2(Z,\Q)\simeq\Q(-1)\oplus T\). Therefore \(\rho(Z)=1\) and \(b_2=2+\dim T=7\).
\end{proof}

\subsection{Contracted curves on the K3 surface}

Suppose that \(Z\) is a K3 surface as in Proposition~\ref{one:surf}(1). Write \(R\) for the union of the contracted curves and \(Z^\circ=Z\setminus R\).

\begin{lemma}\label{k3:span}
The surface \(Y\) is normal and \(Z^\circ\simeq Y_{\mathrm{reg}}\). For each singular point \(p_i\) of \(Y\), the exceptional curves above \(p_i\) form a chain. Over a general point of the hyperplane \(D_i\subset B\) of hyperplane sections through \(p_i\), the member of \(|H|\) is the union of this chain and a smooth integral curve joining its ends. All nodes are smoothed to first order transversely to \(D_i\).
\end{lemma}

\begin{proof}
A general \(C\in|H|\) is embedded by its complete canonical system, since restriction is surjective by \(H^1(Z,\mathcal O_Z)=0\) and the system maps \(C\) birationally. Max Noether's theorem gives normal generation on \(C\). Lifting products and subtracting a multiple of the equation of \(C\) gives normal generation on \(Z\) by induction. The full section ring is integrally closed by the divisorial valuation criterion on \(Z\). Thus \(Y\) is normal. The volume form on \(Z\) trivializes \(K_Y\) off the images of the contracted curves, so the contraction is crepant. Hence the singularities are Du Val and \(Z^\circ\simeq Y_{\mathrm{reg}}\).

For a smooth member \(C=(s=0)\), a generator \(\Omega\) of \(H^0(Z,K_Z)\) gives
\[
 T_{B,[s]}\xrightarrow[\sim]{\ v\mapsto\operatorname{Res}_C((v/s)\Omega)\ } H^{1,0}(C).
\]
By Proposition~\ref{one:surf}, the generic Jacobian is isogenous to \(A_\eta\). Thus the proof of Lemma~\ref{com:red} applies to the whole of \(H^{1,0}(C)\). The two flat polarizations again give uniformly comparable Hodge norms. Along a general line the normalized orders \(\nu_x\) of the determinant of the residue map satisfy
\[
 \sum_x\nu_x=-N_{\mathrm{II}}/6-N_{\mathrm{III}}/4-N_{\mathrm{IV}}/3
\]
by \cite[Lemma~4.1]{FWZ}. The inertia bounds in the proof of Lemma~\ref{com:red} thus give equality at every point. A component of multiplicity \(m\ge2\) would give \(-1/3\le\nu_x\le-(1-1/m)\le-1/2\).

In particular the pullback of a general hyperplane through \(p_i\) is reduced. A contracted curve meeting three others would satisfy \(0\ge-2+3\) by intersection with this pullback. Hence the exceptional locus over \(p_i\) is a chain, say of length \(h-1\). The germ of \(Y\) is \(xy=z^h\). Hyperplanes through \(p_i\) span its cotangent space, so a general one cuts out a node. For \(h>2\) its equation has nonzero linear coefficient of \(z\), and for \(h=2\) its tangent plane cuts the quadratic cone in two distinct lines.

The first blow-up separates the branches. They meet the exceptional divisor transversely at smooth points, one on each line if \(h>2\), away from the centre of any further blow-up. Thus the strict transform joins the ends of the chain at distinct points. Away from \(R\) it is smooth and integral by Bertini, since projection from \(p_i\) has two-dimensional image. Indeed, if the image were a curve, then \(Y\) would be a cone covered by lines, contrary to \(p_g(Z)=1\). Finally a perturbation by a section avoiding \(p_i\) is nonzero along the entire chain, so each node has smoothing parameter of order one.
\end{proof}

\begin{lemma}\label{k3:curves}
The incidence over \(Z^\circ\),
\[
 \mathcal I^\circ=\{(z,C)\in Z^\circ\times B:z\in C\},
\]
satisfies the hypotheses of Corollary~\ref{com:br}. Away from the \(D_i\), the general singular member of any divisorial family is integral with one ordinary node. The corresponding vanishing cycles form a single orbit up to sign whenever they occur.
\end{lemma}

\begin{proof}
The projection to \(Z^\circ\) is a projective bundle, and \(R\) is a forest of rational curves. Hence \(\operatorname{Br}(Z)\to\operatorname{Br}(\mathcal I^\circ)\) is surjective by Remark~\ref{rem:br-forest}. The map to \(B\) is flat as the restriction of a relative Cartier divisor with Cartier fibres. Lemma~\ref{k3:span} gives geometric integrality over the generic point of each \(D_i\).

Away from the \(D_i\) the members are connected by big and nef vanishing. The conormal variety is irreducible. If its image is a hypersurface, the general tangent hyperplane has a unique point of contact by biduality. The Hessian is nonsingular there by generic \'etaleness of the conormal projection. The resulting node cannot separate two components. Otherwise a dualizing differential would have at most one simple pole on each component and hence residue zero. It would vanish in the dualizing line at the node, contradicting global generation of \(\omega_C=H|_C\). The orbit assertion follows by transport along the connected open subset of the dual parametrizing one-node sections.

If a member has no smooth point off \(R\), all noncontracted components occur at least twice. Their reduced sum \(D\) satisfies \(HD\le n-1\). Restriction of \(H^0(Z,D)\) to a general smooth \(C\) is injective since \(H(D-H)<0\). By Clifford's theorem or Riemann--Roch on \(C\),
\[
 \dim|D|\le(n-1)/2<n-2.
\]
For fixed component classes and multiplicities the map recording \(D\) has finite fibres, since the curves in \(R\) are fixed. There are only countably many choices by discreteness of \(\operatorname{Pic}(Z)\). Over \(\C\) these families cannot cover a dense open subset of a codimension-two subvariety of \(B\).
\end{proof}

\begin{theorem}\label{k3:exclusion}
The K3 case of Proposition~\ref{one:surf} cannot occur if \(1\le23-b_2\le n\).
\end{theorem}

\begin{proof}
There are at most \(23-b_2\) singular points by Proposition~\ref{one:surf}. For a general \(C\), let \(N=H_1(C,\Z)\) and let \(V\) be generated by all transports of the vanishing cycles away from the \(D_i\). By Lemmas~\ref{k3:curves} and~\ref{tr:infinity},
\[
 N/V\simeq H_1(Z^\circ,\Z).
\]
This group is finite by \eqref{com:meridians}. Hence vanishing cycles occur. They are primitive in \(N\) since the corresponding nodes are nonseparating.

Use the isogeny of Proposition~\ref{one:surf} to view \(\Gamma\) in \(N_\Q\). Since the circles form one orbit up to sign, a rational rescaling makes \(\Gamma\cap\Q a=\Z a\) for every such circle \(a\). If \(E\) denotes the intersection form on \(N\), the transvections \(x\mapsto x\pm E(x,a)a\) preserve \(\Gamma\), so
\[
 V\subseteq\Gamma,\qquad E(\Gamma,V)\subseteq\Z .
\]
These are all the nontrivial divisorial monodromies away from the \(D_i\).

Over \(D_i\) the residual curve varies in the system induced by projection from \(p_i\), which has two-dimensional image and no base points on \(Z^\circ\). The chain is fixed, and each component is defined over the generic point of \(D_i\) by Lemma~\ref{k3:span}. The incidence of Lemma~\ref{k3:curves} has the same generic fibre as the universal curve.

Proposition~\ref{tr:chains} for \(p=1\) now excludes every contracted curve, contrary to \(23-b_2>0\).
\end{proof}

\section{The Abelian Surface}\label{kum:main}

Suppose \(Z\) is abelian as in Proposition~\ref{one:surf}(2). We have \(\rho(Z)=1\) and \(B=|H|\) with \(H^2=2n+2\). Let \(C/K\) be the generic member and write
\[
 J=\operatorname{Pic}^0(C),\qquad P=\ker(J\longrightarrow Z_K)^0 .
\]
The homomorphism is induced by the inclusion of \(C\) and takes a degree-zero cycle to its sum on \(Z\).

\begin{theorem}\label{kum:type}
If \(Z\) is abelian, then \(X\) is of generalized Kummer type.
\end{theorem}

We embed \(X_\eta\) as a coset of \(P\) in a twisted Picard space and apply Lemma~\ref{tr:extension} to compare its compactification with an Albanese fibre.

\subsection{The generic fibre}

\begin{lemma}\label{kum:coset}
The homomorphism \(J\to Z_K\) has connected kernel and
\[
 A_\eta\simeq P=\ker(J\to Z_K)
\]
over \(K\). For some \(\alpha\in\operatorname{Br}(Z)\), the torsor \(X_\eta\) embeds as a \(P\)-coset in a degree component of the Picard space of \(\alpha|_C\)-twisted line bundles.
\end{lemma}

\begin{proof}
Write \(\NS(Z)=\Z N_0\), \(N_0^2=2d\) and \(c_1(H)=kN_0\) with \(k>0\), so \(k^2d=n+1\). A nonintegral member of \(|H|\) decomposes into two effective nonzero divisors of classes \(iN_0,(k-i)N_0\), \(0<i<k\). The line bundle of the first varies in dimension two and determines that of the second. By Riemann--Roch and Kodaira vanishing these members have codimension at least
\[
 n-\bigl(2+(i^2d-1)+((k-i)^2d-1)\bigr)=2i(k-i)d-1\ge3.
\]
Indeed \(d\ge2\) when \(k=2\), and \(i(k-i)\ge2\) when \(k\ge3\). The parameter spaces are products of projective bundles over Picard torsors. Thus the universal curve has geometrically integral fibres in codimension at most two.

Since \(H\) is very ample, biduality as in Lemma~\ref{k3:curves} gives a single ordinary node on a general member of any divisorial family of singular members. For a general smooth member \(C_x\), Lemma~\ref{tr:infinity} with no contracted curves gives an exact sequence
\[
 \bigoplus_a\Z a\longrightarrow H_1(C_x,\Z)\longrightarrow H_1(Z,\Z)\longrightarrow0 ,
\]
where \(a\) runs through the transported vanishing cycles. Surjectivity on integral homology gives a connected kernel on a general complex fibre. The kernel over \(K\) is therefore connected as well, since the component group is finite \'etale over a dense open set. The circles generate
\[
 L=\ker[H_1(C_x,\Z)\longrightarrow H_1(Z,\Z)]
\]
and form one orbit up to sign by irreducibility of the dual variety.

The intersection form is nondegenerate on \(L_\Q\), since by hard Lefschetz it is nondegenerate on the orthogonal complement coming from \(H^1(Z,\Q)\). Thus the nonzero divisorial monodromy images in \(L_\Q\) are exactly the lines \(\Q a\) by Picard--Lefschetz. Use the isogeny of Proposition~\ref{one:surf} to view \(\Gamma\) in \(L_\Q\). A single rational rescaling gives \(\Gamma\cap\Q a=\Z a\) for all \(a\). Lemma~\ref{com:gen} now gives \(\Gamma=L\), and Lemma~\ref{lem:integral-map} gives \(P\simeq A_\eta\).

The universal curve is a projective bundle over \(Z\) and is flat over \(B\) with Cartier fibres. By the codimension estimate and Remark~\ref{rem:br-forest}, Corollary~\ref{com:br} applies to \(P\hookrightarrow J\).
\end{proof}

\subsection{Twisted sheaves on the universal curve}

Let \(a>0\) satisfy \(a\alpha=0\). Since \([a]^*\) acts by \(a^2\) on \(H^2(Z,\mu_a)\), the Kummer sequence gives \([a]^*\alpha=0\). On the pullback of a \(\mathbb G_m\)-gerbe representing \(\alpha\) we can therefore choose a line bundle of weight one. Its direct image under the finite \'etale map of gerbes is a locally free twisted sheaf \(G\) of rank \(r>0\).

Since \(H^3(Z,\Z)\) is torsion free, the exponential sequence allows us to represent the gerbe by \(\exp(2\pi\mathrm i\beta)\) for a holomorphic additive two-cocycle \(\beta\) on a fixed affine open cover of \(Z\). Choose a continuous additive cochain \(\gamma\) with \(\partial\gamma=\beta\) and write \(G_{\rm top}\) for the topological vector bundle obtained by untwisting \(G\) with \(\exp(2\pi\mathrm i\gamma)\).

For pure one-dimensional twisted sheaves \(\mathcal F\), use the Hilbert polynomial of \(G^\vee\otimes\mathcal F\) with respect to \(H\) to define semistability. Fix this polynomial to be that of the pushforward of a twisted line bundle in the component of Lemma~\ref{kum:coset}. Let \(p\colon M\to B\) be the support map on the moduli space of such semistable sheaves with Fitting divisor in \(|H|\). The space \(M\) is projective by \cite[Theorem~2.1]{YoshiokaTwisted}, since fixing the line bundle of the Fitting divisor is a closed condition. Define \(s\) by
\[
 rs=\chi(G^\vee\otimes\mathcal F)+c_1(G_{\rm top})\cdot H .
\]

\begin{lemma}\label{kum:charts}
The number \(s\) is an integer. Let \(p_0\colon M_0\to B\) be the support map for ordinary \(H\)-semistable sheaves with Fitting divisor in \(|H|\) and Mukai vector
\[
 v=(0,c_1(H),s).
\]
On small analytic balls \(U\subset B\) there are isomorphisms \(M|_U\simeq M_0|_U\) induced by untwisting on the universal divisor \(\mathcal C_U\subset Z\times U\).
\end{lemma}

\begin{proof}
A family with support map to \(U\) is a family of modules on the pullback of \(\mathcal C_U\). In fact a pure sheaf of dimension one on a smooth surface is Cohen--Macaulay and has a square locally free presentation of length one. The presentations exist locally in flat families by lifting generators, using flatness of the kernel and applying Nakayama's lemma to lift its local basis. The determinant cuts out the Fitting divisor and annihilates the module by the adjugate identity. This construction commutes with base change.

Since \(\mathcal C_U\to U\) is proper of relative dimension one and \(U\) is Stein, coherence of the higher direct images and Cartan's theorem B give \(H^2(\mathcal C_U,\mathcal O)=0\). All finite intersections in the induced cover of \(\mathcal C_U\) are Stein, being closed analytic subspaces of products of affine opens with \(U\). On this cover choose a holomorphic cochain \(\zeta\) with \(\partial\zeta=\beta|_{\mathcal C_U}\). Untwist by \(\exp(2\pi\mathrm i\zeta)\). On the reduced support, \(\zeta-\gamma|_{\mathcal C_U}\) is a continuous additive coboundary by fineness. Thus the bundle obtained from \(G\) is topologically the restriction of \(G_{\rm top}\).

For a twisted sheaf \(\mathcal E\) on a member and its untwisting \(\mathcal E_0\),
\[
 \chi(G^\vee\otimes\mathcal E)
 =r\chi(\mathcal E_0)-c_1(G_{\rm top})\cdot c_1(\mathcal E_0).
\]
Indeed, filter by sheaves on reduced integral curves and point sheaves, and apply Riemann--Roch on the curves. This proves the formula also on nonreduced members. Taking \(\mathcal E=\mathcal F\) gives \(s=\chi(\mathcal F_0)\). For each subsheaf of dimension one, the correction to the constant term of the reduced Hilbert polynomial is
\[
 -\frac{c_1(G_{\rm top})\cdot c_1(\mathcal E_0)}{rH\cdot c_1(\mathcal E_0)}
 =-\frac{c_1(G_{\rm top})\cdot H}{rH^2},
\]
independent of the subsheaf since \(\rho(Z)=1\). Thus untwisting preserves semistability and \(S\)-equivalence in both directions.

The inverse operation is tensoring by the inverse trivialization. To descend these operations to the coarse spaces, apply them to the framed families in the semistable Quot schemes. Locally the resulting flat families have classifying maps by a high twist, base change for sections and choice of frames. The maps to the quotients are independent of frames and descend since analytifications of GIT quotients are analytic Hilbert quotients, also on saturated open sets \cite[Example~2.11 and Proposition~2.12(i)]{Mayrand}.
\end{proof}

\subsection{The Albanese fibre}

Tensoring by \(H\) adds \(H^2\) to \(s\), so we may assume \(s\ne0\). Write \(v=mw\) with \(w\) primitive and \(m\ge1\). Take a reference sheaf in \(M_0\). In the Albanese morphism of \cite[\S2.2.1]{PeregoRapagnetta} the determinant is fixed on \(M_0\). Write
\[
 d_0\colon M_0\longrightarrow Z,\qquad K_0=d_0^{-1}(0)
\]
for the other coordinate, given by the determinant of the Fourier--Mukai transform relative to the reference sheaf, and its zero fibre.

\begin{lemma}\label{kum:fibre}
There is a morphism \(d_1\colon M\to Z\) whose zero fibre \(W\) is isomorphic to \(X\) over \(B\). Locally over \(B\) in the analytic topology, \(W\) is isomorphic to \(K_0\).
\end{lemma}

\begin{proof}
The polarization \(H\) is \(v\)-general since equality of reduced Hilbert polynomials forces proportional Mukai vectors by \(\rho(Z)=1\). We have \(w^2>0\) and \(v^2=2n+2\ge12\). By \cite[Theorem~1.10 and case~(1) following it]{PeregoRapagnetta}, \(K_0\) is a normal irreducible symplectic variety, smooth precisely when \(m=1\).

On a smooth support \(C_x\), tensoring by \(\mathcal O_{C_x}(z_1-z_2)\) adds \(z_1-z_2\) to \(d_0\), since elementary modifications have point quotients whose Poincar\'e transforms are the corresponding line bundles. Hence the fibres of \(K_0\to B\) over smooth members are cosets of the connected kernel in Lemma~\ref{kum:coset}. For \(D\in\widehat Z=\operatorname{Pic}^0(Z)\),
\[
 d_0(\mathcal F\otimes D)=d_0(\mathcal F)+\lambda(D),
 \qquad \lambda:\widehat Z\longrightarrow J(C_x)\longrightarrow Z .
\]
Indeed tensoring by \(D\) translates the Fourier--Mukai transform by \(D\). Its effect on the determinant is independent of \(\mathcal F\), since the determinants differ by degree-zero line bundles. Thus the formula holds on all of \(M_0\). The map \(\lambda\) is an isogeny since the map on lattices is cup product with \(c_1(H)\) followed by Poincar\'e duality. Tensoring therefore gives
\[
 K_0\times\widehat Z\xrightarrow{\ \sim\ }M_0\times_{Z,\lambda}\widehat Z .
\]
In particular \(M_0\) is normal and irreducible. Both \(p_0\) and \(p_0|_{K_0}\) have connected fibres by Stein factorization, and \((p_0)_*\mathcal O_{M_0}=\mathcal O_B\), also analytically.

On a cover by balls \(U_i\) take the cochains \(\zeta_i\) in Lemma~\ref{kum:charts}. For \(t\in\C\) write
\[
 L_{ij}(t)=\exp\bigl(2\pi\mathrm i\,t(\zeta_j-\zeta_i)\bigr)
\]
for the line bundles on the relative divisors over the overlaps. Since the differences \(\zeta_j-\zeta_i\) satisfy the cocycle identity before exponentiation, \(L_{ij}(t)\otimes L_{jk}(t)\simeq L_{ik}(t)\) for every \(t\). The signs are chosen so that tensoring by \(L_{ij}(1)\) is the transition from chart \(j\) to chart \(i\). Each \(L_{ij}(t)\) has degree zero on every reduced component. By the filtration and descent in Lemma~\ref{kum:charts}, tensoring by \(L_{ij}(t)\) induces an automorphism of \(M_0\) over the overlap, holomorphic in \(t\).

On a smooth support the difference
\[
 d_0(\mathcal F\otimes L_{ij}(t))-d_0(\mathcal F)
\]
is a homomorphism in \(t\). Its derivative at zero descends by \(p_0\) to a holomorphic map \(v_{ij}:U_i\cap U_j\to\operatorname{Lie}Z\). Hence by density the difference equals \(\exp_Z(tv_{ij})\) everywhere on the overlap. The cocycle identity gives \(v_{ij}+v_{jk}=v_{ik}\). Since \(H^1(B,\mathcal O_B)=0\), we can write \(v_{ij}=v_i-v_j\). Tensor the \(i\)-th chart by the restriction of
\[
 D_i(t)=\exp_{\widehat Z}\bigl(-t(d\lambda)^{-1}v_i\bigr).
\]
The transitions given by \(D_i(t)L_{ij}(t)D_j(t)^{-1}\) preserve \(d_0\). For \(t=1\) the local maps \(d_0\) therefore give a holomorphic map \(d_1:M\to Z\), algebraic by projectivity. Its zero fibre \(W\) is locally isomorphic over \(B\) to \(K_0\). Thus \(W\) is normal, and irreducible since \(W\to B\) has connected fibres.

The canonical volume form of \(K_0\) glues on \(W\). Over smooth members the transitions are translations, and dividing the volume form by a local volume form of \(B\) gives a translation-invariant relative form on each abelian torsor. The forms agree everywhere on the smooth locus by density. Thus \(K_W\sim0\).

On a smooth member the pushforward of a twisted line bundle is stable, since every proper nonzero subsheaf has finite positive colength. Conversely a pure sheaf with this Fitting divisor is the pushforward of a torsion-free sheaf of rank one on the curve. Thus on smooth members the fibres of \(p\) are twisted Picard spaces of the prescribed degree.

Lemma~\ref{kum:coset} gives a rational map \(X\dashrightarrow M\) over \(B\). Its composition with \(d_1\) is constant since a resolution of \(X\) has no holomorphic one-forms. Tensoring by a fixed element of \(\widehat Z\) translates the constant to zero. The resulting map \(X_\eta\to W_\eta\) is an isomorphism. Indeed, over a dense open subset of \(B\) the image of each \(X_x\) is a coset of \(\ker(J(C_x)\to Z)\). Since \(W_x\) is a coset of the same subgroup and contains this image, the two coincide. Lemma~\ref{tr:extension} gives \(X\simeq W\) over \(B\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{kum:type}]
By Lemma~\ref{kum:fibre}, \(K_0\) is smooth, so \(m=1\). Since \(v^2/2=n+1\ge3\), \(K_0\) is of generalized Kummer type by \cite[Theorem~1.10 and case~(1) following it]{PeregoRapagnetta}.

The transitions \(D_i(t)L_{ij}(t)D_j(t)^{-1}\) in the proof of Lemma~\ref{kum:fibre} glue \(K_0|_{U_i}\times\C\) to a smooth proper family over \(\C\). Indeed the projection to \(\C\) is a submersion on each chart, and properness over \(B\times\C\) is local on the target. The fibres over \(0\) and \(1\) are \(K_0\) and \(X\), respectively.
\end{proof}

\begin{corollary}\label{one:classification}
Suppose \(n\ge5\), \(5\le b_2\le22\) and \(23-b_2\le n\). If the cover in Theorem~\ref{thm:surface-cover} has degree one, then \(b_2=7\) and \(X\) is of generalized Kummer type.
\end{corollary}

\begin{proof}
Theorem~\ref{k3:exclusion} excludes case~(1) of Proposition~\ref{one:surf}. In case~(2) apply Theorem~\ref{kum:type}.
\end{proof}

\section{K3 Surfaces of Picard Number Two}\label{b22:ruled}

Let \(n\ge6\) and \(b_2=22\). Take a very general member of the family of Lemma~\ref{lem:projective-model}. Suppose the discriminant has a component of degree at least two and \(Z_s\) is a curve for some \(s\in\Lambda\).

\begin{proposition}\label{low:double}
The cover in Theorem~\ref{thm:surface-cover} cannot have degree two.
\end{proposition}

\subsection{The quotient surface}

Suppose the cover has degree two. By Propositions~\ref{prop:double-cover-irregularity}, \ref{prop:double-k3} and~\ref{com:quot}, we have
\[
 u=0,\qquad \pi\colon Z\longrightarrow Q=Z/\iota,\qquad
 T\simeq \NS(Z)_\Q^\perp,\qquad \rho(Z)=24-b_2=2,
\]
where \(Z\) is a K3 surface. Write \(D\) for the branch divisor and \(M\) for the pullback of the hyperplane class to \(Q\). For \(C\in B=|M|\) write \(C'=\pi^*C\). Over \(K=\C(B)\) we have an isogeny
\begin{equation}\label{low:isogeny}
 \operatorname{Prym}(C'_\eta/C_\eta)\longrightarrow A_\eta .
\end{equation}

\begin{lemma}\label{b22:ruled-table}
The quotient \(Q\) admits a ruling with fibre \(F\) and a section \(E\) of square \(-d\) such that
\[
 Q=\mathbb F_d,\quad d\in\{0,1,4\},\qquad
 H=E+dF,\qquad M=aH+wF,\quad a\ge1,\quad w\ge0 .
\]
If \(d=0\) we may assume \(w\ge a\). If \(d=4\) then \(w>0\). For a smooth connected curve \(D_0\) the branch divisor is
\[
 D=\begin{cases}
 D_0\in|-2K_Q|&d=0,1,\\
 E\sqcup D_0,\quad D_0\in|3H|&d=4 .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Since \(\rho(Q)\le2\), the surface \(Q\) is rational by Proposition~\ref{com:quot}. If \(Q=\PP^2\), then \(M\) is ample and \(Z\to Y\) contracts no curves. By Proposition~\ref{prop:double-k3} every divisor class on \(Z\) would be invariant, whereas the invariant subspace has rank one by pullback and trace.

Thus \(Q=\mathbb F_d\), and pullback and trace now give \(\NS(Z)_\Q=\pi^*\NS(Q)_\Q\). We have
\[
 D\sim4E+(2d+4)F,\qquad D\cdot E=4-2d .
\]
For \(d=2\) the inverse image of \(E\) would consist of two disjoint \((-2)\)-curves exchanged by \(\iota\). For \(d>2\) the smooth divisor \(D\) contains \(E\) and \((D-E)\cdot E=0\) forces \(d=4\). In each case \(D_0\) is big and nef, hence connected.

The bounds on \(a,w\) follow from bigness and nefness of \(M\), interchanging the rulings if necessary. When \(d=4\), Lemma~\ref{com:red} gives \(w=M\cdot E>0\).
\end{proof}

Direct image to the base of the ruling and adjunction give
\begin{equation}\label{b22:genus}
 n+1=(a+1)(w+1+ad/2),\qquad
 g(C)=(a-1)(w+ad/2-1)
\end{equation}
for a smooth \(C\in|M|\). We will choose curves on \(Q\) by varying \(D_0\).

\begin{lemma}\label{b22:periods-branch}
Let \(\mathcal U\) be a dense open subset of the linear system of \(D_0\), invariant under automorphisms of \(Q\) preserving the ruling. Then \(D_0\in\mathcal U\) for a very general choice of period.
\end{lemma}

\begin{proof}
The dimensions of the linear systems of \(D_0\) for \(d=0,1,4\) are \(24,24,27\), and the automorphism groups preserving the ruling have dimensions \(6,6,9\), respectively. Stabilizers are finite since their elements lift to automorphisms of the K3 surface preserving the pullback of an ample class on \(Q\).

The periods are locally constant along these orbits in a local marking. Thus a proper invariant closed subset gives periods varying in dimension at most \(17\), by taking local slices transverse to the orbits. The period domain in Lemma~\ref{lem:projective-model} has dimension \(b_2-4=18\). In local markings only countably many rational isomorphisms \(T\simeq\NS(Z)_\Q^\perp\) occur. Hence the excluded periods have measure zero.
\end{proof}

\subsection{Vanishing circles}

For a smooth covering curve write \(N=H_1(C',\Z)\), with intersection form \((\, ,\,)\). Via \eqref{low:isogeny} we regard \(\Gamma\) as a lattice in \(N^-_\Q\), up to rational homothety. Write \(\delta=\alpha-\iota\alpha\) for the difference of the vanishing cycles above an ordinary node of \(C\) off \(D\), and \(\beta_j\) for the vanishing cycle at a simple tangency to a component \(D_j\) of \(D\). We consider nodes and contacts off the contracted locus of \(|M|\). A contact divisor occurs only for \(M\cdot D_j\ge2\).

\begin{lemma}\label{low:cycles}
After rescaling \(\Gamma\), we have
\[
 \Gamma\cap\Q\delta=\Z\delta,\qquad
 \Gamma\cap\Q\beta_j=s_j\Z\beta_j,\quad s_j\in\{1,2\},
 \qquad (1-\iota)N\subseteq\Gamma
\]
for all parallel translates of \(\delta\) and the \(\beta_j\).
\end{lemma}

\begin{proof}
The system \(|M|\) embeds \(Q\) except that it contracts \(E\) when \(d=1,\ w=0\). Away from the contracted section the incidence of members singular at a marked point is a projective bundle. We show that a general such member has an ordinary node, and that the point may also be chosen general on any \(D_j\) with \(M\cdot D_j\ge2\).

For \(a\ge2\), let \(J=E+F\) if \(d=0\) and \(J=H\) otherwise. Off \(E\), products of two sections of \(J\) vanishing at the chosen point times sections of the globally generated \(M-2J\) give arbitrary quadratic terms and have no other common zero. For a point on the branch component \(E\) when \(d=4,\ w\ge2\), take \(J=H+F\) instead. Bertini gives the assertion, with both branches transverse to \(D_j\) at a point of \(D_j\).

For \(a=1\), a singular member contains a ruling fibre. Take this fibre and a general section in \(|M-F|\) through the chosen point. The system \(|M-F|\) embeds \(Q\) unless \(w=1\), in which case \(d=4\) by \eqref{b22:genus}, and it embeds the complement of \(E\). In this last case \(M\cdot E=1\). At a general point of each \(D_j\) under consideration both branches can again be taken transverse to \(D_j\).

In all cases \(|M|\) separates first jets at the chosen points. By Lemma~\ref{com:scale}, we may choose paths so that \(|(\alpha,\beta_j)|=1\), whence \(|(\delta,\beta_j)|=2\). The divisors of nodal members and of contacts with each nonlinear branch component are irreducible by the incidences and distinct by biduality. Their general points have no other singularities or contacts. Thus the classes \(\delta\) form one orbit up to sign, as do the \(\beta_j\) for each fixed \(j\). Paths can be moved into the common open set of the two local systems. Scaling to make \(\delta\) primitive gives the first two assertions by Lemma~\ref{com:scale}.

Take a general pencil of pullbacks on \(Z\). If \(d=1,\ w=0\), take the member containing \(E\) at infinity. By Lemma~\ref{b22:periods-branch} the branch meets \(E\) transversely. The member at infinity then consists of a smooth rational \((-2)\)-curve above \(E\) and the smooth connected inverse image of a general member of \(|(a-1)H+F|\). The \((-2)\)-curve misses the base points. Its class is primitive, so its complement has trivial first homology by \eqref{com:meridians}.

In either case the base points are simple, and all finite singular fibres come from nodes or contacts. The members are connected by vanishing for the big and nef class \(\pi^*M\). By Lemma~\ref{com:affine} the individual vanishing cycles generate \(N\) integrally. Their images under \(1-\iota\) are \(\pm\delta\) or \(\pm2\beta_j\).
\end{proof}

Composing \(1-\iota\) on \(J(C'_\eta)\) with \eqref{low:isogeny} gives a surjection onto \(A_\eta\). The fibres of \(f\) over general points of prime divisors are reduced by \cite[Corollary~1.2]{KOS}. The pullbacks form a flat projective family of connected curves, nodal near the members in Lemma~\ref{com:cut}(2). Thus for their independent monodromy lines \(\ell_i\), Lemma~\ref{prym:saturate} gives
\begin{equation}\label{b22:saturation}
 \Gamma\cap\bigoplus_i\ell_i=\bigoplus_i(\Gamma\cap\ell_i).
\end{equation}
Smoothing all but one crossing or contact identifies its line with the corresponding line in Lemma~\ref{low:cycles}.

\subsection{Hyperplane sections of positive genus}

\begin{lemma}\label{b22:contact}
Suppose \(a\ge2\). There is a smooth curve \(A\) in the indicated class such that \(A\) meets \(D\) only in ordinary contacts and the normalization of \(\pi^{-1}A\) is connected.
\[
\begin{array}{ccccc}\toprule
 d&\text{Condition}&A&g(A)& D_0-A\\\midrule
 0&&2E+2F&1&2E+2F\\
 1&w\ge1&2H+F&1&2H+F\\
 1&w=0&3H&1&H+2F\\
 4&&2H&3&H\\\bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
Fix a general smooth \(A\) of the given class and vary \(D_0\). When \(d=4\), \(A\) misses \(E\), so in all cases \(\mathcal O_A(D_0)\simeq\mathcal O_A(-2K_Q)\). For a nontrivial \(\epsilon\in\operatorname{Pic}^0(A)[2]\), a general section of \(\mathcal O_A(-K_Q)\otimes\epsilon\) has reduced zero divisor \(R\), since the degrees are \(8,8,9,12\), respectively. Its square lifts to a section of \(\mathcal O_Q(D_0)\), since \(H^1(Q,D_0-A)=0\) by the ruling.

The systems in the last column are base point free. A general lift defines a smooth curve by Bertini away from \(R\) and by varying the normal derivative at each point of \(R\). It misses \(E\) for \(d=4\). The normalized double cover of \(A\) is defined by \(\epsilon\).

The differentials of the contact conditions as \(A\) varies are evaluations at \(R\) up to units. They are independent, since \(H^1(Q,\mathcal O_Q)=0\) and
\[
 H^1(A,\mathcal O_A(A)(-R))^\vee
   \simeq H^0(A,\mathcal O_A(K_Q)(R))=H^0(A,\epsilon)=0 .
\]
Thus the incidence with the contacts marked dominates the branch space. Ordinary contact and nontriviality of the two-torsion class are open there, so Lemma~\ref{b22:periods-branch} applies.
\end{proof}

\begin{proposition}\label{b22:positive-genus}
Under the assumptions of Lemma~\ref{b22:ruled-table}, \(a\ge2\) is impossible.
\end{proposition}

\begin{proof}
Take \(A\) as in Lemma~\ref{b22:contact}, with \(D|_A=2R\). In the four rows of the table the classes \(M-A\) are respectively
\[
 (a-2)E+(w-2)F,\quad (a-2)H+(w-1)F,\quad (a-3)H,\quad (a-2)H+wF .
\]
They are globally generated, since \(w\ge a\) if \(d=0\) and \(a\ge3\) if \(d=1,\ w=0\) by \eqref{b22:genus}.

Suppose \(M-A\ne0\). A general \(B_1\in|M-A|\) is smooth, possibly a union of disjoint fibres. Each component meets \(D_0\) and \(A\) positively and transversely, with \(A\cap B_1\) disjoint from \(D\). Thus every component has connected inverse image. If \(d=1,\ w=0\), both \(A\) and \(B_1\) miss \(E\).

By Lemmas~\ref{com:cut}(2) and~\ref{low:cycles}, the boundary class over \(A\) in the smoothing of \(A+B_1\) satisfies
\[
 \sum_{p\in A\cap B_1}\pm\frac{\delta_p}{2}
       +\sum_{r\in R}\pm\beta_r\in(1-\iota)N\subseteq\Gamma .
\]
By \eqref{b22:saturation}, each \(\delta_p/2\) belongs to \(\Gamma\), contrary to primitivity.

Suppose \(M=A\). Since \(w>0\) if \(d=4\), only the first three rows are possible, giving
\[
 (n,d,a,w)=(8,0,2,2),\quad(8,1,2,1),\quad(9,1,3,0).
\]
In all three cases \(D=D_0\) is connected. Lemma~\ref{com:cut}(2) gives
\[
 \sum_{r\in R}\pm\beta_r\in(1-\iota)N\subseteq\Gamma ,
\]
so by \eqref{b22:saturation} we have \(\beta_r\in\Gamma\). Thus the vanishing cycle at every simple tangency belongs to \(\Gamma\).

We claim that \(N^-\subseteq\Gamma\). Give a smooth member \(C\) a cell decomposition whose vertices are precisely the branch points and lift it to \(C'\). If an integral cycle \(c\) represents an anti-invariant class, write \((1+\iota)c=\partial b\). The anti-invariant top cycle \(b-\iota b\) vanishes since the involution preserves orientation. Faces occur in pairs, so \(b=(1+\iota)b_0\). Then \(c-\partial b_0\) is a sum of differences of lifted edges.

Modulo \((1-\iota)N\), each difference depends only on the endpoints, since lifts of two paths joining the same ramification points differ by a cycle. The incidence of ordered pairs of distinct points of \(D\) on smooth transverse members is irreducible. Indeed, off the contracted locus it is open in a projective bundle over the pairs, since \(|M|\) separates them. Transporting the vanishing cycle of a tangency therefore gives a difference of lifts for every pair. This proves the claim.

In the three rows with \(M=A\), decompose \(M\) respectively as
\[
 (E+F)+(E+F),\qquad H+(H+F),\qquad H+2H .
\]
General members in each pair are smooth rational curves, transverse to the branch in positive degree, and meet in two points off \(D\). In the last pair they miss \(E\). Let \(\alpha_i,\iota\alpha_i\) be the circles above the two crossings, oriented as the boundary of the first component. Then
\[
 \alpha_1+\iota\alpha_1+\alpha_2+\iota\alpha_2=0,\qquad
 \frac{\delta_1+\delta_2}{2}=\alpha_1+\alpha_2\in N^-\subseteq\Gamma .
\]
This contradicts \eqref{b22:saturation} and Lemma~\ref{low:cycles}.
\end{proof}

\subsection{Rational hyperplane sections}

Suppose \(a=1\). Then \(M=H+wF\) with \(w>0\) and \(n=2w+d+1\). Each smooth \(C\in|M|\) is a section of the ruling. Its inverse image \(C'\) is hyperelliptic with \(2n+2\) branch points. In the notation of Lemma~\ref{low:cycles}, the involution acts by \(-1\) on \(N\), so
\[
 2N\subseteq\Gamma,\qquad
 \Gamma\cap\Q\alpha=2\Z\alpha .
\]
Here \(\alpha\) is a vanishing cycle when a ruling fibre splits off, since \(\delta=2\alpha\).

\begin{lemma}\label{low:lines}
We have \(\Gamma\subseteq N\). At least one branch component \(D_j\) with \(M\cdot D_j\ge2\) has \(s_j=1\).
\end{lemma}

\begin{proof}
The only divisorial degenerations come from a ruling fibre splitting off or from simple contact, since \(|M|\) is very ample and \(D\) is smooth. Thus Lemmas~\ref{com:gen} and~\ref{low:cycles} give \(\Gamma\subseteq N\).

If every \(s_j=2\), the same generators lie in \(2N\), so \(\Gamma=2N\). Rescaling by \(1/2\) and applying Lemma~\ref{lem:integral-map} gives an isomorphism \(A_\eta\simeq J(C'_\eta)\).

To apply Corollary~\ref{com:br}, consider the universal curve over \(|M|\) on \(Z\). Delete from it the pairs \((z,C)\) where \(C\) contains the ruling fibre through \(\pi(z)\). The resulting open incidence is an affine space bundle over \(Z\), since containing that fibre imposes one further linear condition on members through \(\pi(z)\). It is flat over \(|M|\), with the same generic fibre.

At a general contact the pullback is integral since simple branch points remain. When a ruling fibre splits off, the residual section has \(2n-2\) simple branch points. Thus the open incidence has geometrically integral fibres of multiplicity one over generic points of divisors. After removing all ruling fibres from a member, the residual section has a point off \(D\) and the removed fibres unless the section is itself in \(D\). Such a point lifts to a relative smooth point.

The only branch section is \(E\) when \(d=4\). The locus \(E+|(4+w)F|\) has codimension \(w+1\). If \(w=1\), condition (2) of Lemma~\ref{lem:twisted-picard-generic} may thus fail on a single linear subspace of codimension two. In the proof of that lemma, the transverse discs still show that \(\partial u\) is supported on this subspace. Its Thom class generates \(H^4(B,\boldsymbol\mu_r)\), whereas \(\partial u\) maps to zero there. Thus \(\partial u=0\) as required.

By Remark~\ref{rem:br-forest} and Corollary~\ref{com:br}, the torsor corresponds to a twisted Picard component with twisting class pulled back from \(Z\). When a single ruling fibre splits off, its pullback is elliptic and meets the residual component at two nodes. Both components are defined over the generic point of this divisor, since the ruling fibre is unique. The twisting class extends from \(Z\) to the full incidence variety, a projective bundle over \(Z\). Over a general transverse disc the family is semistable. Lemma~\ref{com:chain} applied to the rescaled lattice gives
\[
 N\cap\Q\alpha\subseteq2\Z\alpha ,
\]
a contradiction.
\end{proof}

\begin{lemma}\label{low:graphs}
Suppose \(d=4\). There is a smooth section \(A\in|H+2F|\) meeting \(E\) transversely at two points and \(D_0\) in nine ordinary contacts.
\end{lemma}

\begin{proof}
Fix a general \(A\) in this system and a nowhere zero section of \(\mathcal O_E(3H)\). Since \(A\simeq\PP^1\) and \(3H\cdot A=18\), we can prescribe the restriction to \(A\) as the square of a section of \(\mathcal O_A(9)\). At the two points of \(A\cap E\) prescribe nonzero square roots of the given values on \(E\). A general such section has nine distinct zeros \(R\) off \(E\).

The two restrictions lift together since \(3H-A-E=E+6F\) is globally generated with vanishing \(H^1\). By Bertini off \(A\cup E\) and variation of the normal derivative at \(R\), a general lift gives a smooth curve \(D_0\) disjoint from \(E\). As \(A\) varies, the nine contact differentials are the evaluations
\[
 H^0(A,N_{A/Q})=H^0(\PP^1,\mathcal O(8))
 \xrightarrow{\ \sim\ }\bigoplus_{p\in R}N_{A/Q,p}
\]
up to units. All normal deformations come from \(|H+2F|\). Thus the incidence dominates \(|3H|\), and Lemma~\ref{b22:periods-branch} applies.
\end{proof}

\begin{proposition}\label{low:scroll}
Under the assumptions of Lemma~\ref{b22:ruled-table}, \(a=1\) is impossible.
\end{proposition}

\begin{proof}
Write \(\mathcal R=C\cap D\) for a general section \(C\). We have
\[
 N/2N=\{\text{even subsets of }\mathcal R\}/\langle\mathcal R\rangle .
\]
Indeed, the lifts of successive arcs along a simple path through the branch points have, modulo two, the adjacency matrix of a path on \(2n+1\) vertices as their intersection matrix. Its rank is \(2n\). The endpoint pairs have the same matrix for the parity of intersection. Both spaces have dimension \(2n\), so these presentations have the same kernel.

Testing against the lifted arcs identifies the vanishing cycle of a tangency with its endpoint pair, since interior crossings lift twice. A single lift of a boundary enclosing an even subset represents that subset. In particular, a circle at a ruling fibre splitting off represents the four branch points on that fibre. Every pair on a given \(D_j\) occurs by transport when \(M\cdot D_j\ge2\), since the incidence of ordered pairs is open in a projective bundle by very ampleness of \(M\).

If \(D\) is connected, Lemma~\ref{low:lines} gives \(s_0=1\). Its contact pairs span \(N/2N\). Since \(2N\subseteq\Gamma\), we obtain \(\alpha\in\Gamma\), a contradiction. Thus \(d=4\) and \(D=E\sqcup D_0\).

If \(s_0=1\), choose a general \(A\in|H|\) and \(w\) general ruling fibres. The section \(A\) misses \(E\), so its twelve branch points all lie on \(D_0\). They give a sum of contact pairs. Modulo two their union represents the same class as the complementary \(w\) groups of four points. Thus the sum of the \(w\) ruling circles belongs to \(\Gamma\). Their lines are independent by Lemma~\ref{com:cut}(2), since each component has connected inverse image. Equation~\eqref{b22:saturation} would put each ruling circle in \(\Gamma\).

Hence \(s_0=2\). By Lemma~\ref{low:lines}, \(w=M\cdot E\ge2\) and \(s_E=1\). Take \(A\) as in Lemma~\ref{low:graphs} together with \(w-2\) general ruling fibres. The normalized cover of \(A\) is connected since it is branched at the two points on \(E\). The corresponding pair lies in the image of \(\Gamma\) in \(N/2N\). Its complement gives
\[
 \sum_{i=1}^{w-2}\alpha_i+\sum_{r=1}^{9}\beta_r\in\Gamma ,
\]
where the \(\beta_r\) are the vanishing cycles at the nine tangencies to \(D_0\). Lemma~\ref{com:cut}(2) and \eqref{b22:saturation} give \(\beta_r\in\Gamma\), contrary to \(s_0=2\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{low:double}]
By Lemma~\ref{b22:ruled-table} the integer \(a=M\cdot F\) is positive. Propositions~\ref{b22:positive-genus} and~\ref{low:scroll} exclude \(a\ge2\) and \(a=1\), respectively.
\end{proof}

\begin{corollary}\label{low:exclude}
Suppose \(b_2=22\) and \(n\ge6\). On a very general projective model as in Lemma~\ref{lem:projective-model} with a component of the discriminant of degree at least two,
\[
 \dim Z_s\ne1\qquad\text{for every }s\in\Lambda .
\]
\end{corollary}

\begin{proof}
Otherwise Theorem~\ref{thm:surface-cover} and Proposition~\ref{low:double} give a cover of degree one, whereas Corollary~\ref{one:classification} would imply \(b_2=7\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(n=4,5\) apply Propositions~\ref{prop:upper-low} and~\ref{eight:exclude}. If \(n\ge6\) and \(b_2\ge23\), Proposition~\ref{prop:upper-high} gives the assertion.

Suppose \(n\ge6\) and \(b_2=22\). Choose the fibration as in Section~\ref{sec:model}, using Lemma~\ref{lem:arith-choice} for \(6\le n\le9\). On a very general projective model, Proposition~\ref{b22:vertices} gives a component of the discriminant of degree at least two. Proposition~\ref{prop:arith-exceptional} for \(6\le n\le9\) and Corollary~\ref{prop:curve-selection} for \(n\ge10\) give \(s\in\Lambda\) with \(\dim Z_s=1\), contrary to Corollary~\ref{low:exclude}.
\end{proof}

\paperpart{IV. Double covers in high dimensions}

\section{Discriminants Supported on Hyperplanes}\label{sec:arrangement}

By Theorem~\ref{thm:main}, it suffices to prove Theorem~\ref{thm:classification} for \(5\le b_2\le21\). We work with the fibration of Lemma~\ref{lem:projective-model}.

\subsection{Lines meeting the discriminant hyperplanes}

If all divisorial components are hyperplanes, we bound \(n\) using the number of points at which these hyperplanes meet a line. For each line \(F\subset B\) write \(Q_F\) for the intersections of \(F\) with the hyperplanes not containing it.

\begin{lemma}\label{arr:lines}
Suppose that all divisorial components of the discriminant are hyperplanes. Then \(|Q_F|\ge3\) for every line \(F\subset B\). If \(F\) is the intersection of \(n-1\) such hyperplanes with independent equations, then \(|Q_F|\le24\).
\end{lemma}

\begin{proof}
Over \(K=\C(F)\) take the group in the proof of Lemma~\ref{lem:hyperplane-translation}, using the local ring of a general plane through \(F\) at the generic point of \(F\). Write \(R\) for its connected affine part and \(P\) for its abelian quotient. The orbit argument in Lemma~\ref{lem:hyperplane-translation} gives
\[
 \operatorname{Lie}R\subseteq N^*_{F/B}|_K,\qquad \dim P\ge1.
\]
Indeed, any one-parameter subgroup whose differential restricts nontrivially to \(F\) would give a ruled surface on which \(\sigma\) pulls back nontrivially.

We claim that \(P\) has good reduction off \(Q_F\). The plane meets the critical values outside \(F\) and the given hyperplanes in a finite set. The smooth group over the local ring extends to a neighbourhood of the generic point of \(F\) in the plane, agreeing with translations over the smooth locus. For each \(m\ge2\), after shrinking the open subset of \(F\), the \(m\)-torsion of its identity component is finite \'etale and surjects onto \(P[m]\), since \(R\) is divisible on geometric points.

At \(p\in F\setminus Q_F\) take a small bidisc with \(F=\{v=0\}\). Outside \(F\) the fibration there is smooth. Choose a small circle about \(p\) in the open subset of \(F\) for this \(m\), and lift it to the \(m\)-torsion. The torsion is \'etale over the plane wherever the group is smooth. Finitely many inverse charts along the lifted path deform it to a lift on a parallel slice \(v\ne0\).

Distinct endpoints would remain distinct by separatedness, whereas on the parallel slice the translations extend over the entire disc of smooth fibres. Thus the monodromy on \(P[m]\) is trivial for every \(m\). The N\'eron--Ogg--Shafarevich criterion gives good reduction at \(p\).

If \(|Q_F|\le2\), the period map on the universal cover of \(F\setminus Q_F\) is constant by boundedness of the Siegel domain. The integral polarized monodromy is finite. The finite cover corresponding to the kernel of the monodromy representation completes to \(\PP^1\). On this cover the classifying map with full level structure is constant. A smooth model of the quotient over this cover is therefore \(P_0\times\PP^1\).

The trace construction of Lemma~\ref{lem:elliptic-trace} gives a nonzero holomorphic two-form on this model vanishing on pairs of fibre directions.

Indeed, lift the generic point of \(P\) to the group and translate a point of \(X_K\), passing to finite extensions as in that proof. Vertical vectors lift to orbit directions, whose pairings are zero. A vertical vector lifting \(dt\) pairs with a lift of \(\partial_t\) to give \(1\), independently of the lift modulo \(\operatorname{Lie}R\). All holomorphic two-forms on the product come from \(P_0\), a contradiction.

For an intersection line the elliptic surface of Proposition~\ref{prop:hyperplanes} has \(\deg\lambda=2\). The map \(\Omega_F^1\to\lambda^\vee\) is an isomorphism. At \(p\in Q_F\) the \(n-1\) conormals and one further conormal span the whole Lie algebra. The stabilizer argument of Lemma~\ref{lem:hyperplane-translation} makes the connected special group affine. Its map to an elliptic curve has zero differential, excluding good reduction. The Euler numbers of the singular fibres are positive and sum to \(24\) \cite[\S6.7]{SchuettShioda}.
\end{proof}

\subsection{The number of hyperplanes}

We now apply Lemma~\ref{arr:lines} to the defining linear forms. Let \(E\) be a family of \(N\) labelled vectors spanning \(\C^r\). Write the vectors of \(E\) as the columns of a matrix in a basis chosen from \(E\). Let \(S_i\subset\{1,\ldots,N\}\) be the support of its \(i\)-th row. The supports \emph{shatter} a set \(D\) of labels if every subset of \(D\) occurs as \(S_i\cap D\).

\begin{lemma}\label{arr:support}
Suppose that in every two-dimensional quotient by the span of a subfamily of \(E\), the nonzero images have at most \(24\) distinct directions. In any basis chosen from \(E\), the row supports shatter no set of \(90\) labels.
\end{lemma}

\begin{proof}
Suppose that the supports shatter \(\{p_i,q_i:1\le i\le45\}\). None of these columns belongs to the basis, since each occurs in more than one row. Choose basis vectors whose rows have the following supports on these labels.
\[
\begin{array}{cc}\toprule
 \text{Basis vector}&\text{Support}\\ \midrule
 e&\{q_1,\ldots,q_{45}\}\\
 y_0,\ y_{45}&\{p_1\},\ \{p_{45}\}\ \text{respectively}\\
 y_i\ (1\le i<45)&\{p_i,p_{i+1}\}\\
 w_i,\ z_i&\{p_i,q_i\},\ \{q_i\}\ \text{respectively}\\ \bottomrule
\end{array}
\]
For each \(i\), retain \(w_i\) if \(\epsilon_i=1\) and \(z_i\) if \(\epsilon_i=0\). Divide out by the discarded basis vectors and by all basis vectors outside the table. In the resulting space of dimension \(92\), impose the relations \(q_i=p_i=0\). The \(q_i\) express the retained vectors as nonzero multiples of \(e\). The \(p_i\) then give, in order,
\[
 y_i=a_i y_{i-1}+\epsilon_i b_i e,\qquad a_i,b_i\in\C^* .
\]
The coefficients are independent of the choices of \(\epsilon_i\), since \(z_i\) has zero \(p_i\)-coordinate in its row. The quotient has basis \(e,y_0\), and for \(A_i=a_1\cdots a_i\) we have
\[
 A_i^{-1}y_i=y_0+\left(\sum_{h=1}^i\epsilon_h b_h/A_h\right)e.
\]
Choose a real linear functional on \(\C\) nonzero on all \(b_i/A_i\). After changing its sign, at least \(23\) values are positive. Take \(\epsilon_i=1\) exactly at these indices. The images of \(y_0,\ldots,y_{45}\) have at least \(24\) directions. Together with \(e\) this contradicts the hypothesis.
\end{proof}

\begin{lemma}\label{arr:finite}
Under the hypotheses of Lemma~\ref{arr:support}, suppose that \(N\le12r\) and that each hyperplane in \(\C^r\) omits at least \(r\) columns. Then \(r\) is bounded by an absolute constant.
\end{lemma}

\begin{proof}
In any basis each row support has size at least \(r\). We first bound the size \(M\) of a family of row supports with pairwise symmetric differences of size at least \(r/100\). Choose \(t=\lceil3600\log(M+1)\rceil\) labels independently and uniformly. The probability that some two traces coincide is at most
\[
 \binom M2(1-1/1200)^t<1 .
\]
For a choice separating all traces, Lemma~\ref{arr:support} gives
\[
 M\le\sum_{j=0}^{89}\binom tj .
\]
Indeed, on deleting the last label, the union of the two families of traces has the same shattering bound, and the intersection shatters no set of \(89\) labels. Induction on \(t\) and the bound gives the inequality. Thus \(M\) is bounded independently of \(r\).

Suppose \(r\) tends to infinity. Assume that in some basis at least \(cr\) rows have supports of size at most \(ur\), where \(c>0\) and \(1\le u\le12\) are fixed. Initially \(c=1\) and \(u=12\). Take a maximal family among these rows with pairwise symmetric differences of size at least \(r/100\), and denote its size by \(M\). One of its supports \(S\) has at least \(cr/M-1\) other rows with supports \(T\) satisfying
\[
 |S\mathbin{\triangle}T|<r/100 .
\]
On \(S\cap T\) the ratios of the two coordinates take at most \(22\) values, since the two basis directions already occur in the corresponding quotient. For each such row mark the labels realizing a most frequent ratio. At least \((|S|-r/100)/22\) labels are marked. By averaging over \(S\), some label is marked by at least \(0.99(cr/M-1)/22\) rows.

Replace the basis vector corresponding to \(S\) by the column with this label. In each of these rows the entries at all its marked labels cancel, and new nonzero entries can occur only in \(S\setminus T\). Its new support has size at most
\[
 ur+\frac r{100}-\frac{0.99r}{22}<(u-1/40)r .
\]
Thus we may decrease \(u\) by \(1/40\) and replace \(c\) by a smaller positive constant. After a fixed number of repetitions we obtain a row of size less than \(r\), a contradiction.
\end{proof}

\begin{corollary}\label{arr:nonlinear}
For \(n\) sufficiently large, some divisorial component of the discriminant has degree at least two.
\end{corollary}
\begin{proof}
Suppose that all divisorial components are hyperplanes. Their equations give \(N\le\kappa_L\le12n+11\) columns by Lemma~\ref{lem:local-monodromy} and \eqref{eq:budget}. These columns span the dual vector space, for otherwise a line \(F\) through a common point would satisfy \(|Q_F|\le1\). Nor can two proper subspaces cover the columns. Joining points of their projective annihilators would give a line \(F\) with \(|Q_F|\le2\), contrary to Lemma~\ref{arr:lines}.

Thus every hyperplane in the dual vector space omits at least \(n+1\) columns, since fewer would span a proper subspace. A two-dimensional quotient by the span of a subfamily corresponds to an intersection line. By Lemma~\ref{arr:lines}, the images in this quotient have at most \(24\) directions. Lemma~\ref{arr:finite} now bounds \(n+1\).
\end{proof}

\section{Anti-invariant One-forms on the Double Cover}\label{irr:section}

Suppose \(S_0\to Y\) in Theorem~\ref{thm:surface-cover} has degree two. We use the notation of Section~\ref{sec:double}. In particular, \(D'\subset S\) is the pullback of a general hyperplane section of \(Y\), \(D=D'/\iota\) and \(u=h^{1,0}(S)^-\).

\begin{theorem}\label{irr:main}
For all sufficiently large \(n\) we have \(u=0\).
\end{theorem}

Suppose that \(u>0\) for arbitrarily large \(n\). Since \(p_g(S)>0\), the contraction \(\mu\colon S\to Z\) to the minimal model is unique. We will show that \(Z\simeq S_0\) is abelian and that the hyperplane sections of \(Z/\iota\) are sections of a ruling over an elliptic curve. When one ruling splits off, the monodromy on the integral homology of the curves will contradict Lemma~\ref{com:chain}.

\subsection{The canonical divisor}

Write \(g=g(D)\), \(g'=g(D')\), \(l=K_SH_S\) and \(k=H_S^2/2\). Let \(\omega\) generate \(H^0(S,K_S)^-\). By adjunction, Theorem~\ref{thm:surface-cover}(2) and Lemma~\ref{irr:bounds},
\[
 g'=g+n+u,\qquad l=2(g+n+u-1-k),\qquad 0\le l\le48 .
\]
By Lemma~\ref{irr:bounds}, multiplication by \(\omega\) identifies the space of hyperplane sections with \(H^0(S,K_S+H_S)^-\). Since it is injective on \(H^0(S,H_S)^+\), the hyperplane sections span \(H^0(S,H_S)^+\). We use Reider's argument to study the zeros of \(\omega\).

\begin{lemma}\label{irr:reider}
Suppose \(l>0\). Through a general point \(z\) of any component of \(\operatorname{div}(\omega)\) of positive \(H_S\)-degree there is a connected effective nef divisor \(\Theta\) with
\[
 1\le H_S\Theta\le2,\qquad \Theta^2=K_S\Theta=0,\qquad
 \mathcal O_\Theta(\Theta)\simeq\mathcal O_\Theta .
\]
The multiplicities of \(\Theta\) have greatest common divisor one.
\end{lemma}

\begin{proof}
The image \(y\) of \(z\) avoids the finitely many images of contracted curves. All sections of \(H^0(S,K_S+H_S)^-\) vanish at \(z\) by Lemma~\ref{irr:bounds}. If \(z\) is fixed, it lies on a fixed curve and \(\iota\) acts by \(-1\) on \((K_S+H_S)|_z\). Thus every section of \(K_S+H_S\) vanishes at \(z\).

Take \(Z_0=\{z\}\) if \(z\) is a base point of the adjoint system, and \(Z_0=\{z,\iota z\}\) otherwise. In the latter case the two evaluations are proportional and nonzero.

Since \(H_S^2\ge2(n-1)>\max\{9,4l+4\}\) for \(n\) sufficiently large, Lemma~\ref{tr:adjoint} applies to \(Z_0\). If \(\kappa(Z)=1\), it also gives that \(\Theta\) is a full fibre of the induced pluricanonical fibration.
\end{proof}

\subsection{The minimal surface}

The involution descends to \(Z\) by uniqueness of the minimal model.

\begin{lemma}\label{irr:kappa}
The minimal surface \(Z\) is abelian and \(u=1\).
\end{lemma}

\begin{proof}
Since \(K_S-\mu^*K_Z\) is effective, \(\mu^*K_Z\cdot H_S\le l\). The Hodge index theorem gives
\[
 0\le K_Z^2\le l^2/H_S^2<1.
\]

Suppose \(\kappa(Z)=1\) and let \(r:Z\to C_1\) be the pluricanonical fibration. Its general fibre has genus one and \(K_Z\) is numerically a positive multiple of a fibre. In particular \(l>0\). By Lemma~\ref{tr:adjoint} applied as in Lemma~\ref{irr:reider}, the fibre of \(r\mu\) through the chosen point is \(\Theta\).

The general fibre now has \(H_S\)-degree at most two, so \(\iota\) fixes the base pointwise by the degree argument for the general fibre in the proof of Lemma~\ref{irr:bounds}. A nonzero anti-invariant one-form \(\lambda\) on \(Z\) restricts nontrivially to the general fibre. Otherwise, over the smooth values of \(r\), the form \(\lambda\) would be a section of \(r^*\Omega^1_{C_1}\). Since \(r_*\mathcal O_Z=\mathcal O_{C_1}\), it would be pulled back from \(C_1\) and hence invariant. Thus
\[
 H^0(C_1,K_{C_1})\hookrightarrow H^0(Z,K_Z)^-,
 \qquad \nu\longmapsto\lambda\wedge r^*\nu ,
\]
and \(g(C_1)\le1\).

Each fibre has a component mapping nontrivially to \(\operatorname{Alb}(Z)\), by intersecting the fibre with the pullback of an ample class. Such a component has arithmetic genus at least one. Its intersection with \(K_Z\) is zero, so its square is nonnegative by adjunction. The fibre intersection formula forces it to be the whole reduced fibre and to have square zero. It is a smooth elliptic curve since its normalization has positive genus.

Write the fibres as \(m_t F_t\). The restriction of \(\lambda\) to each \(F_t\) is nowhere zero, by integrating \(\mathrm i\lambda\wedge\bar\lambda\) on \(m_t F_t\). For a nonzero meromorphic differential \(\nu\) on \(C_1\) we obtain
\[
 \operatorname{div}(\lambda\wedge r^*\nu)
 =r^*\operatorname{div}(\nu)+\sum_t(m_t-1)F_t .
\]
Every nonzero holomorphic two-form has this expression for some \(\nu\), since the quotient by one such meromorphic form is constant on general fibres. For a holomorphic two-form, \(m_t\operatorname{ord}_t(\nu)+m_t-1\ge0\) at each \(t\), so \(\nu\) is holomorphic.

If \(m_t>1\), the support of \(\mu^*F_t\) lies in \(\operatorname{div}(\omega)\) and contains a component of positive \(H_S\)-degree. Lemma~\ref{irr:reider} there would give a fibre of multiplicity one, a contradiction. Therefore \(K_Z\equiv(2g(C_1)-2)F\) for a general fibre \(F\), contradicting \(g(C_1)\le1\) and \(\kappa(Z)=1\).

Thus \(\kappa(Z)=0\). By the classification of surfaces \(Z\) is abelian, since \(p_g(Z)>0\) and \(u>0\). The involution has determinant \(-1\) on one-forms, giving \(u=1\).
\end{proof}

\begin{lemma}\label{irr:abelian}
The morphism \(S\to Y\) descends to a finite morphism \(Z\to Y\), and \(Z\simeq S_0\) over \(Y\).
\end{lemma}

\begin{proof}
By Lemma~\ref{irr:kappa}, \(Z\) is abelian. The class \(H=\mu_*H_S\) is ample, since it is nef of positive square and every curve on an abelian surface has nonnegative square by translation. If \(l=0\), the blowup formula gives \(H_S=\mu^*H\).

Suppose \(l>0\). By Lemma~\ref{tr:adjoint}, \(\Theta\) is the pullback of a connected nef divisor of square zero on \(Z\) with relatively prime multiplicities. Its components have nonnegative square, so they have square zero and are disjoint. Thus it is a single smooth elliptic curve \(F\) by adjunction and the absence of rational curves.

Its translates form the fibres of an elliptic quotient of \(Z\). Their degree is at most two, so \(\iota\) acts trivially on the base and \(HF=2\). The induced map from \(D'\) factors through \(D\), which maps with degree one to the elliptic base. Thus \(g=1\), \(g'=n+2\) and \(k\ge n\) by Riemann--Roch on \(D\).

Write \(m_i\) for the nonnegative multiplicities at the successive blowup centres. Adjunction gives
\[
 \sum_i m_i=l\le2,\qquad H^2=2n+2+\sum_i m_i(m_i-1).
\]
For every fibre \(F\), \(H-2F\) is ample since it has positive square, positive intersection with \(H\), and there are no curves of negative square. Vanishing gives surjectivity of restriction to \(2F\).

The kernel of restriction from \(2F\) to \(F\) is the degree-two bundle \(H|_F\) since the normal bundle is trivial. It is generated and has vanishing \(H^1\), so \(|H|\) is base point free and realizes arbitrary values and first derivatives in a transverse direction.

By Riemann--Roch \(h^0(H)=H^2/2\). If all \(m_i\le1\), then \(h^0(H)=n+1\), so the ambient sections span the complete system and have no base point. If \(m_i=2\) for some \(i\), then \(h^0(H)=n+2\). Vanishing to order two at a point of \(Z\) imposes at least two independent conditions by the transverse derivative calculation, leaving at most \(n\) sections.

A positive infinitely near multiplicity requires a positive multiplicity at the underlying centre by nefness on the transformed exceptional curve. This excludes \(l>0\). The descended morphism \(Z\to Y\) is finite by ampleness and identifies \(Z\) with the normalization \(S_0\) in its function field.
\end{proof}

Let \(\tau\) be the linear part of \(\iota\), and let \(E=(1+\tau)Z\), \(F=(1-\tau)Z\) be the two elliptic subgroups of \(Z\).

\begin{lemma}\label{irr:product}
The curves \(E,F\) are nonisogenous, \(b_2(X)=6\), and
\[
 Z\simeq(E\times F)/G,\qquad T\simeq H^1(E,\Q)\otimes H^1(F,\Q).
\]
Here \(G\) is the graph of an isomorphism between subgroups of \(E[2]\) and \(F[2]\).
\end{lemma}

\begin{proof}
Since the representation of the deck group is the sign character, the calculation in Lemma~\ref{lem:block-cohomology} and Lemma~\ref{irr:abelian} give
\[
 T\simeq \IH^2(S_0,\Q)^-\simeq H^2(Z,\Q)^- .
\]
The kernel \(G\) of addition \(E\times F\to Z\) projects injectively onto \(E\cap F\) in each factor. For \(x\in E\cap F\) we have \(x=\tau(x)=-x\). Thus
\[
 H^2(Z,\Q)^-\simeq H^1(E,\Q)\otimes H^1(F,\Q),\qquad b_2(X)-2=\dim T=4.
\]

The curves are nonisogenous, since the graph of an isogeny would contribute a nonzero rational \((1,1)\)-class to the tensor product, whereas \(T\) contains none. Thus every line bundle on \(E\times F\) is an external product, by constancy of the map to \(\operatorname{Pic}^0(F)\) given by the differences of its fibre restrictions and by the see-saw principle.
\end{proof}

\subsection{The quotient and its pencils}

By Lemma~\ref{irr:product}, \(m=|G|\) belongs to \(\{1,2,4\}\). Changing the origin in \(F\), we may lift \(\iota\) to \((x,y)\mapsto(x+c,-y)\) with \(2c=0\), since the projection of \(G\) to \(F\) is injective. We write \(G\) for either projected subgroup as well. Let \(\pi\colon Z\to Q=Z/\iota\) and let \(R\) be the branch divisor. There are two possibilities.
\begin{enumerate}
\item If \(c\notin G\), the involution is free and \(m\le2\). The surface \(Q\) is the quotient of \(E\times F\) by the group generated by \(G\) and the lift. This group acts on \(E\) as a translation subgroup \(G_1\subset E[2]\) of order \(2m\).
\item If \(c\in G\), another change of origin in \(F\) allows \(c=0\). Let \(T_0=E/G\) and \(F_0=F/\{\pm1\}\simeq\PP^1\). We have
\[
 Q=(E\times F_0)/G,\qquad p\colon Q\longrightarrow T_0 .
\]
The divisor \(R\) pulls back to the four horizontal curves marked by \(F[2]\). Each component \(R_j\) is isomorphic to \(E\) and maps by the quotient isogeny to \(T_0\), since the action on the four marks is free.
\end{enumerate}

The hyperplane bundle \(M\) on \(Q\) is ample and \(B=|M|\) by Lemmas~\ref{irr:bounds} and~\ref{irr:abelian}. Write \((d,a)\) for the degrees of its pullback along \(E\) and the second factor of the respective product. Both product covers are \'etale and the pullbacks are external products.

General horizontal and vertical curves map birationally to their images in \(Y\), since a general point of either factor has trivial stabilizer and \(Q\to Y\) is birational. Thus \(d\ge3\), and \(a\ge3\) in the free case. A nonzero two-torsion translation preserving a degree-\(d\) line bundle on \(E\) forces \(d\) even. In the free case \(a\) is even if \(m=2\). Counting sections on the product gives
\[
 n+1\le d(a+1),
\]
so for \(n\) sufficiently large, \(d<100\) implies \(a>900\).

A node of a member of \(|M|\) off \(R\) gives two exchanged nodes on \(Z\). A simple tangency to \(R_j\), which we call a contact, gives a single node by the local equation \(z^2=f(x)\) with \(f\) having a double zero.

\begin{lemma}\label{irr:pencil}
A general pencil pulls back to \(Z\) with simple base points. Its singular members arise from
\begin{enumerate}
\item a single ordinary node off \(R\), or
\item a single simple tangency to some \(R_j\).
\end{enumerate}
The members of type (1) lie on one irreducible divisor of \(|M|\), and those of type (2) on one irreducible divisor for each \(R_j\). For each \(R_j\) there is a member with an ordinary node on \(R_j\), both branches transverse to \(R_j\), otherwise smooth and transverse to \(R\).
\end{lemma}

\begin{proof}
Let \(P\) be a line bundle of degree \(d\) on a smooth curve \(C\) of genus zero or one. For a finite subscheme \(\xi\subset C\), Riemann--Roch gives
\[
 H^0(C,P)\twoheadrightarrow H^0(\xi,P|_\xi)
 \quad\text{if}\quad
 \operatorname{length}(\xi)\le
 \begin{cases}
 d+1 & \text{if } g(C)=0,\\
 d-1 & \text{if } g(C)=1.
 \end{cases}
\]
On the product we prescribe compatible Taylor coefficients along each orbit and average over the group to descend.

For \(d\ge100\) one can prescribe arbitrary sections of the second factor as coefficients of jets in the first, of total length up to ten on the quotient base, since the group has order at most four. This embeds \(Q\).

For \(d<100\) we interpolate in the second factor. This embeds the open locus where the stabilizer of the second coordinate is trivial and separates it from the remaining horizontal curves.

A nontrivial stabilizer of a point of the second factor has order two, since it acts faithfully on the tangent line and has exponent two. Its generator acts by reflection in the normal direction and by a nontrivial translation on \(E\). On the corresponding reduced horizontal curve in \(Q\) the restricted system is complete of degree \(d/2\).

The first normal coefficient independently runs through the sections of the same bundle twisted by the nontrivial order-two character line of the translation cover. This follows by splitting the direct image of \(\mathcal O_E\) into its two eigensheaves. Both systems are generated, since \(d/2\ge2\).

Thus the differential has rank two except possibly at finitely many ramification points of the horizontal maps, where it has rank at least one. The locus of members singular on these horizontal curves has codimension at least two even when the point varies.

Suppose the involution is free or \(a\ge2\). Over the open subset where the morphism is an embedding, the incidence of tangent hyperplanes is irreducible. We show that the Hessian at a general point of this incidence is nondegenerate.

For \(d\ge100\) prescribe zero restriction to the vertical curve and first normal coefficient vanishing simply there. For \(d<100\) use the horizontal instead. This gives a nonsingular Hessian. The kernel of the differential of the conormal projection is the radical of the Hessian, by differentiating the critical point equations.

The image is therefore a hypersurface, generically with ordinary tangency. Differentiating the value equation recovers the point of tangency as the annihilator of the tangent space to this hypersurface, proving uniqueness.

In the branched case the same argument applies on each embedded \(R_j\). For \(d<100\) its restriction is the complete system of degree \(d\), and for \(d\ge100\) second jets there are arbitrary. The recovered points vary on distinct subvarieties, so the divisors are distinct. Since the map is immersive along \(R\), members singular at a point of \(R\) form a locus of codimension at least two.

To obtain the node on \(R_j\) when \(d\ge100\), prescribe restriction to the vertical curve with one double zero there and the other zeros simple away from \(R\). The first two normal coefficients allow a nondegenerate quadratic term nonzero along \(R_j\). Bertini applies away from this vertical curve since values there remain free.

For \(d<100\) prescribe a section on \(R_j\) with one double zero at a general point and only simple zeros elsewhere. If \(d=3\), avoid the finitely many points at which a section can have a triple zero. Choose the normal jets as before and apply Bertini off \(R_j\), using generation also on the special horizontal curves.

It remains to consider \(a=1\) in the branched case. A section of \(M\) is locally a linear polynomial on the ruling with two coefficient functions on \(T_0\). Removing their common divisor leaves a section of \(p\), which we call the residual section.

For \(s=1,2,3\), a common divisor of length at least \(s\) has codimension \(s\). Indeed the incidence over \(\operatorname{Sym}^s T_0\) is a projective bundle cut out by \(2s\) independent conditions, with finite fibres over its image.

Write \(\Delta\) for the resulting prime divisor for \(s=1\). Its general member consists of one ruling and a residual section meeting transversely off \(R\). The residual section meets \(R\) transversely, since interpolation still applies after subtracting a ruling. We may instead impose that the crossing be on a given \(R_j\) with residual section transverse to it, giving the required node.

Away from \(\Delta\) contact of order at least \(s=2,3\) at a fixed point of \(R_j\) imposes \(s\) conditions by interpolation, since \(R_j\to T_0\) is \'etale. The incidence is irreducible for each \(j\). Two contacts must have distinct base values and impose independent conditions. A common zero at a prescribed contact imposes one more condition. A common zero elsewhere imposes two conditions with one free parameter. Thus general contacts are simple and unique.

After removing \(s\le2\) rulings the residual section meets \(R\) in \(4(d-sm)/m\) points counted with multiplicity, by intersection on the product. It cannot be contained in \(R\), whose components have square zero.

In all cases a general pencil has nonempty transverse base locus away from \(R\) and the exceptional horizontal curves, by ampleness, generation and immersion on the complement. Each singularity smooths transversely in the pencil, since the differential of its smoothing parameter is evaluation at the point up to a unit.
\end{proof}

\subsection{Vanishing cycles and the fixed elliptic curve}

Let \(C=C_x\) be a general smooth member transverse to \(R\), let \(C'=\pi^{-1}C\), and write
\[
 N=H_1(C',\Z),\qquad \jmath\colon N\longrightarrow H_1(Z,\Z),\qquad
 L=\ker \jmath,\qquad V=(L_\Q)^- .
\]
Here \(\jmath\) is induced by inclusion. It is surjective, since otherwise a nonzero character of prime order vanishing on its image would define a connected \'etale cover of \(Z\) with disconnected pullback of \(C'\). A smooth ample divisor is connected by Hodge index, since disjoint parts would have positive square.

The intersection form \((\, ,\,)\) is nondegenerate on \(V\). In fact \(L_\Q\) is orthogonal to the subspace dual by Poincar\'e duality to the restrictions from \(H^1(Z,\Q)\), which is nondegenerate by hard Lefschetz. The two eigenspaces are orthogonal.

The intersection form thus identifies \(V\) with the rational homology of the quotient of the Prym variety by its fixed part. Via the isogeny over \(K=\C(B)\) in Theorem~\ref{thm:surface-cover}(2), we regard \(\Gamma=H_1(X_x,\Z)\) as a lattice in \(V\).

The lattice \(\Gamma\) is stable under monodromy on the locus of smooth covers, since the isogeny extends over a dense open subset and every loop can be moved into it. On the Jacobian of the generic covering curve, composing \(1-\iota\) with the quotient by the fixed part and the isogeny gives a surjection onto \(A_\eta\).

Over a node off \(R\), denote the two vanishing cycles by \(\alpha,\iota\alpha\) and write \(\delta=\alpha-\iota\alpha\). At a simple tangency to \(R\), write \(\beta\) for the vanishing cycle. The involution reverses \(\beta\), the core of the annulus over a disc containing the two merging branch points. All individual circles contract in \(Z\). On \(V\) the Picard--Lefschetz transformations are respectively
\begin{equation}\label{irr:twists}
 x\longmapsto x\pm(x,\delta)\delta/2,\qquad
 x\longmapsto x\pm(x,\beta)\beta ,
\end{equation}
since \((x,\iota\alpha)=-(x,\alpha)\). We allow either orientation of a vanishing circle and all paths to the reference curve. The cycles \(\delta\) form one monodromy orbit up to sign, as do the cycles \(\beta\) for each fixed \(R_j\). Indeed, by Lemma~\ref{irr:pencil} the curves with just one node, or just one simple tangency to \(R_j\), form a connected open subset of the corresponding divisor.

\begin{lemma}\label{irr:lattice}
The individual circles in a general pencil generate \(L\) over \(\Z\). After a rational homothety of \(\Gamma\) we have
\[
 \Gamma\cap\Q\delta=\Z\delta,\qquad (1-\iota)L\subseteq\Gamma.
\]
In the branched case each \(R_j\) admits transports with \(|(\alpha,\beta)|=1\) and \(|(\delta,\beta)|=2\).
\end{lemma}

\begin{proof}
Blowing up the base points gives a pencil with a section, and the total space still has first homology \(H_1(Z,\Z)\). Over the punctured sphere the fundamental group is generated by the image of the fundamental group of a fibre and the meridians lifted along the section, subject to the monodromy relations.

Over a disc about a critical value the total space retracts onto the singular fibre. This contracts the lifted meridian and each vanishing cycle separately, even when two nodes lie over the same value. The twists act trivially modulo these circles. Van Kampen and abelianization give the asserted generation.

At the node on \(R_j\) in Lemma~\ref{irr:pencil} choose coordinates \(x,y\) with \(R_j=(y=0)\). Complete the square in \(x\) at its critical point. The critical value has order two in \(y\) by the Hessian. Preparation in \(y\) and absorption of a unit give the equation on the double cover
\[
 x^2=z^4+s z^2+t,\qquad y=z^2,
\]
with \(s,t\) independent since first jets prescribe the constant and linear terms of the critical value. For \(x^2=(z^2-v_1)(z^2-v_2)\), \(0<v_1<v_2\) small, the lifts of the three consecutive intervals between the real roots are the outer circles \(\alpha,\iota\alpha\) and the middle circle \(\beta\).

The outer circles vanish as \(v_2\to v_1\), the middle one as \(v_1\to0\). Adjacent circles meet once transversely at the common endpoint in a square-root coordinate. This proves both pairings.

In the free case some \(\delta\ne0\) by generation and \(V\ne0\). Thus in both cases the single orbit permits the stated scaling. Applying the contact transformation to \(\delta\) gives \(2\beta\in\Gamma\) for every contact. The images of the individual generators under \(1-\iota\) give the inclusion.
\end{proof}

We use reducible members \(\sum C_v\) of \(|M|\) with smooth components meeting transversely off \(R\) without triple points. Intersections with \(R\) are transverse or simple contacts. We require the normalized inverse image of every \(C_v\) to be connected.

\begin{lemma}\label{irr:joint}
Let \(v_i\in\Gamma\) be primitive generators of the lines \(\Q\delta\) at the crossings and \(\Q\beta\) at the contacts of such a member. Then
\[
 \Gamma\cap\sum_i\Q v_i=\bigoplus_i\Z v_i.
\]
\end{lemma}

\begin{proof}
Let \(W\) be the reduced set of crossings and contacts, and \(U_v\) the reduced contact divisor on \(C_v\). Write \(\mathcal L_R^{-1}\) for the anti-invariant summand of \(\pi_*\mathcal O_Z\). The nowhere vanishing anti-invariant two-form trivializes \(K_Q+\mathcal L_R\), by the local expression \(dx\wedge dy/z\) for \(y=z^2\). We have an exact sequence
\[
 0\longrightarrow\mathcal O_Q\longrightarrow\mathcal I_W(M)
 \longrightarrow\bigoplus_v\mathcal O_{C_v}(K_{C_v}+\mathcal L_R|_{C_v}-U_v)
 \longrightarrow0 .
\]
At a crossing, functions vanishing there restrict independently to the two branches with the crossing subtracted, removing the other components from \(M|_{C_v}\). Adjunction gives the formula. Each summand has zero \(H^1\) by duality, since \(\mathcal L_R|_{C_v}-U_v\) defines the normalized cover and so has positive degree or is nontrivial two-torsion.

To prove \(H^1(\mathcal I_W(M))=0\), it remains to show that the connecting map surjects onto \(H^1(\mathcal O_Q)\), of dimension one by invariance on \(Z\). Translate the divisor by \(E\). Its infinitesimal normal section vanishes at crossings since the gradient vanishes, and at contacts since the translation is tangent to \(R\).

Its boundary is up to sign the derivative of the translated line bundle in \(\operatorname{Pic}(Q)\), by logarithmic differentiation of local equations on overlaps. Pulling back to the product gives multiplication by \(\pm d\) on the first Picard factor, so this derivative is nonzero. Thus \(H^1(\mathcal I_W(M))=0\).

The evaluations at \(W\) are independent. They are the differentials of the smoothing parameters up to units, with a single parameter for both exchanged nodes. Properness excludes other singularities nearby.

The projective family of covering curves is flat as a relative Cartier divisor with Cartier fibres, and is connected nodal near the member by openness and semicontinuity. Its discriminant here consists of transverse smooth branches.

Cutting a smoothing along the pinched circles gives one connected piece per \(C_v\). Relations among the circles are vertex boundary sums on the dual graph, by the homology sequence of the pair consisting of the surface and the circles.

Orient both edges above each crossing by the same orientation of the edge on the quotient. The boundary sums have equal coefficients on paired edges and zero coefficients on contact loops. Thus the differences at the crossings and the vanishing cycles at the tangencies are independent. Nondegeneracy on \(V\) and \eqref{irr:twists} give the independent monodromy lines.

The fibre of \(f\) over a general point of each prime divisor of \(B\) is reduced by \cite[Corollary~1.2]{KOS}. The surjection \(J(C')\to A_\eta\) therefore satisfies the hypotheses of Lemma~\ref{prym:saturate}. Its conclusion is preserved by any common rational rescaling of the lattice and the primitive generators.
\end{proof}

\subsection{Components with \'etale double covers}

Suppose one component \(C_0\) in Lemma~\ref{irr:joint} has a connected \'etale double cover after normalization. On its part of a nearby smoothing remove discs at crossings and at contacts, including the two merging branch points in each contact disc. Let \(w\in N\) be the sum of one oriented lift of each boundary circle. By Lemma~\ref{com:cut} and the full boundary relation,
\begin{equation}\label{irr:half}
 w=(1-\iota)v=\sum_{\text{crossings on }C_0}\pm\delta/2+
                 \sum_{\text{contacts on }C_0}\pm\beta
 \qquad (v\in N).
\end{equation}
In particular \(\jmath(v)\) is invariant. The obstruction to \(w\in(1-\iota)L\) is precisely the class of \(\jmath(v)\) in
\[
 H_1(Z,\Z)^+/\jmath(N^+).
\]
Indeed, two choices of \(v\) differ by an element of \(N^+\), and the resulting obstruction is additive in \(w\). For any elliptic quotient of \(E\) write \(\Lambda\) with the corresponding subscript for its period lattice in the same covering line. The periods of \(Z\) consist of pairs lifting matched elements of \(G\). Thus
\[
 H_1(Z,\Z)^+=\Lambda_E,\qquad
 (1+\iota)H_1(Z,\Z)=2\Lambda_{E/G}\subset \jmath(N^+).
\]

\begin{lemma}\label{irr:free}
The involution \(\iota\) on \(Z\) has fixed points.
\end{lemma}

\begin{proof}
Suppose it is free. The map \(C\to E/G_1\) surjects on integral first homology. Otherwise the base change of \(Q\) by a connected cyclic \'etale cover of \(E/G_1\) would be connected by connectedness of the fibres, with disconnected pullback of the smooth ample \(C\).

Transfer from \(C\) to \(C'\) gives \(2\Lambda_{E/G_1}\subset \jmath(N^+)\), of index \(2/m\) in \(\Lambda_E\).

If \(m=1\) and \(a\) is odd, the degree-\(a\) map \(C'\to E\) gives \(a\Lambda_E\subset \jmath(N^+)\) by pullback and duality, since \(\iota\) translates \(E\). Thus the obstruction vanishes except possibly for \(m=1\) and \(a\) even, when its group has order at most two.

Choose \(t=2\) in this last case and \(t=1\) otherwise. The four horizontal curves indexed by \(F[2]\) descend to \(4/m\) curves on \(Q\) whose inverse images on \(Z\) are single elliptic curves with a free translation involution. Subtract \(t\) of them from \(M\). The remainder has degrees \((d,a-mt)\) with \(a-mt\ge2\) by parity.

The residual line bundle is ample and globally generated. For \(d\ge100\) interpolate over \(E\) and use generation on \(F\). Otherwise interpolate over \(F\), using generation in degree \(d/2\) on the special horizontal curves as in Lemma~\ref{irr:pencil}. A general residual member is smooth, meets each selected curve transversely and has connected inverse image by ampleness.

For \(t=1\) the obstruction vanishes. For \(t=2\) either one obstruction is zero or the two are equal and have sum zero. Choose a nonempty subset with zero total obstruction. The sum of the corresponding classes \(w\) belongs to \(\Gamma\) by Lemma~\ref{irr:lattice}, but at a crossing with the residual member it has coefficient \(\pm1/2\) on a primitive \(\delta\). This contradicts Lemma~\ref{irr:joint}.
\end{proof}

Let \(h_0=p|_{C_0}\) and let \(\xi\in H^1(C_0,\Z/2)\) be the character of the \'etale normalized cover. Identify \(\operatorname{Pic}^0(T_0)[2]\) with \(\Lambda_{T_0}/2\Lambda_{T_0}\).

\begin{lemma}\label{irr:obstruction}
The norm of \(\xi\) under \(h_0\) is
\begin{equation}\label{irr:norm}
 \operatorname{Nm}_{h_0}(\xi)=(h_0)_*\operatorname{PD}(\xi)=\jmath(v)\bmod 2\Lambda_{T_0}.
\end{equation}
If \(C_0\) meets another component, then \(\operatorname{Nm}_{h_0}(\xi)\ne0\).
\end{lemma}

\begin{proof}
The first equality holds because the Jacobian norm acts by pushforward on periods and the intersection form identifies characters with their Poincar\'e duals. For the second equality, triangulate the punctured \(C_0\) with at most one boundary edge per triangle and lift each triangle once, compatibly with the chosen boundary lifts.

The boundary of their sum differs from the chosen boundary chain by \((1-\iota)b\) for an integral chain \(b\). Its boundary \(\partial b\) is invariant. Choosing one vertex per pair with its coefficient gives a zero-chain of degree zero, bounding a chain \(b'\) by connectedness. Thus \(v\) may be taken to be \(\pm[b-b'-\iota b']\).

Modulo two its projection consists of the edges where neighbouring lifts disagree. A transverse loop in the interior meets these with parity its change of sheet, giving \(\operatorname{PD}(\xi)\) after filling the discs. The complement of the discs moves by smooth transport, giving homotopic maps to \(T_0\), which proves \eqref{irr:norm}.

In particular the norm lies in \(\Lambda_E/2\Lambda_{T_0}\). If it vanishes, \(w\in\Gamma\) by Lemma~\ref{irr:lattice}. Any crossing on \(C_0\) then contradicts Lemma~\ref{irr:joint} by \eqref{irr:half}.
\end{proof}

\begin{lemma}\label{irr:graph}
For any nonempty subset \(I\) of the indices of the \(R_j\), there is a \(G\)-equivariant map \(P:E\to F_0\) of degree two whose graph descends to a section \(C_0\) of \(p\) with
\[
 C_0|_{R_j}=
 \begin{cases}
 x_j+y_j,\quad x_j\ne y_j & (j\in I),\\
 2x_j & (j\notin I).
 \end{cases}
\]
The inverse image of \(C_0\) in \(Z\) is integral.
\end{lemma}

\begin{proof}
Write \(E_0=E/\{\pm1\}\). The \(G\)-actions on the four branch values in \(E_0\) and the four marks in \(F_0\) are free. Choose an equivariant isomorphism \(\psi:E_0\to F_0\) taking branch values to the marks outside \(I\) and avoiding those in \(I\).

For \(m=1\) prescribe at most three images. For \(m=2\) conjugate both involutions to \(z\mapsto-z\). At most one orbit is prescribed, and a scaling matches it. For \(m=4\) nothing is prescribed. The second generator in either action has the form \(z\mapsto c/z\), which we can scale to \(1/z\). Whenever parameters remain, a general choice avoids the other marks. Otherwise one further coincidence identifies the two four-point sets by equivariance, making \(E\) and \(F\) isomorphic, contrary to Lemma~\ref{irr:product}.

Take \(P:E\to E_0\xrightarrow{\psi}F_0\). Each \(R_j\) is identified with the copy of \(E\) over any representative of its orbit. The intersection divisor is the fibre of \(P\) over that representative. Since \(I\ne\varnothing\), the normalized double cover is branched, hence connected.
\end{proof}

\begin{proposition}\label{irr:ruling}
The morphism \(p|_C\colon C\to T_0\) has degree \(a=1\).
\end{proposition}

\begin{proof}
Suppose \(a\ge2\). We construct a member as in Lemma~\ref{irr:joint} with a component \(C_0\) meeting another component and satisfying \(\operatorname{Nm}_{h_0}(\xi)=0\). This contradicts Lemma~\ref{irr:obstruction}.

Apply Lemma~\ref{irr:graph} with \(I\) the full index set. The resulting \(P\) is unramified over all four marks.

Suppose \(d\ge100\). Take a degree-two map \(P_1\colon T_0\to F_0\) with a general projective change of target. Its inverse images of the marks are simple and disjoint from the images in \(T_0\) of the marked inverse images under \(P\). For every \(r\in F[2]\) the coincidences
\[
 P_1(x\bmod G)=P(x)+r
\]
are transverse, where \(+r\) acts on \(F_0\). This follows by generic smoothness since evaluation of projective transformations is submersive. Distinct \(r\)'s have no simultaneous coincidences by avoiding the finitely many points where two translates agree.

Over \(T_0\) take the double cover of lifts \(U\in F\) of \(P(x)\), modulo simultaneous \(G\)-translations of \(x,U\), and the double cover of lifts \(V_1\in F\) of \(P_1\). Their branch sets are nonempty, simple and disjoint. Their fibre product is smooth connected, since the quadratic extensions are distinct. The diagonal sign acts freely.

Addition \((x,U,V_1)\mapsto(x,U+V_1)\) maps the product to \(Z\) and its quotient by this sign to \(Q\). The latter map embeds the quotient as a curve \(C_0\). Over an unramified value the two sums \(U\pm V_1\) are distinct modulo sign since neither term is two-torsion. At a branch point the sum is not two-torsion and has nonzero derivative in the ramification parameter, coming from the ramified lift. This proves injectivity and immersion.

The inverse image of \(C_0\) normalizes to the fibre product. Contacts occur exactly at the indicated coincidences, where the sum passes simply through two-torsion and the quotient squares a local coordinate. Intersecting on the product with the horizontal at zero gives \(2+2m\) coincidences counted twice, so \(C_0\) has bidegree \((4+4m,2)\).

If the second double cover has defining line \(J\) and branch divisor \(B_J\in|2J|\), its normalized pullback along \(h_0\) has defining line \(h_0^*J\) minus the reduced ramification over \(B_J\), since the double zeros are removed. This is the cover of \(C_0\) above, by the two projections of the fibre product. Thus
\[
 \operatorname{Nm}_{h_0}(\xi)=2J-B_J=0
 \quad\text{in }\operatorname{Pic}(T_0).
\]

The remainder has degrees \((d-4-4m,a-2)\). For \(a>2\) it is ample and generated by interpolation over \(E\). Bertini gives a smooth residual curve meeting \(R\) and \(C_0\) transversely away from the contacts, with connected lift by ampleness.

For \(a=2\) the remainder comes from a bundle of degree \((d-4-4m)/m\ge2\) on \(T_0\) by fibrewise triviality. A general divisor is a nonempty disjoint union of rulings meeting \(C_0\) transversely off \(R\), each with connected lift.

Suppose now \(d<100\), so \(a>900\). For \(d=3\) we have \(m=1\). Reserve a general ruling as residual member and denote the difference from \(M\) by \(M_0\). For \(d\ge4\) take \(M_0\) to be the class of the graph section of \(P\) plus \(10R\). In either case \(M_0\) has degrees \((2,a_0)\) with \(a_0=a\) or \(41\).

We have \(H^1(M_0-R)=0\) by K\"unneth and trace on the product cover. On each \(R_j\) take any square root of the degree-two restriction of \(M_0\) and prescribe the square of a nonzero section of that root. The restrictions lift simultaneously and have one double zero on each \(R_j\).

For the smoothness assertions, a bundle of degrees \((b,c)\) with \(b\ge2,\ c\ge37\) is generated off the special horizontal curves by interpolation on \(F_0\). On these curves the value and normal coefficient run independently through the two systems of degree \(b/2\) of Lemma~\ref{irr:pencil}.

In degree one their forced zeros are simple and distinct since the bundles differ by nontrivial two-torsion. Thus the possible base points are isolated and the normal derivative varies freely there. This applies to \(M_0-R\) and, for \(d\ge4\), to \(M-M_0\).

A general lift \(C_0\) is smooth by Bertini away from the prescribed zeros and the isolated base points of the corrections. At those points vary the normal derivative, using that the special horizontal curves miss \(R\). This gives exactly the prescribed contacts. For \(d\ge4\) a general residual curve meets \(R\) and \(C_0\) transversely away from the contacts.

At a common forced point its tangent varies since the restricted zero is simple and the normal derivative is free. Both curves and the residual inverse image are connected by ampleness. For \(d=3\) a contact could occur on the reserved ruling over \(t\) only if the original degree-three bundle represented \(3t\), excluded by generality. Bertini on that ruling gives transversality using the corrections.

The normalized lift of \(C_0\) is \'etale and connected. If it split, the two exchanged curves would be numerically equivalent since \(\iota\) fixes the factor classes spanning \(\NS(Z)_\Q\). Their intersection would be \(C_0^2/2=2a_0/m\), whereas they meet just at the \(4/m\) contacts with multiplicity one.

The line bundle defining this \'etale double cover is \(\mathcal L_R|_{C_0}(-U_0)\), where \(U_0\) is the reduced contact divisor on \(C_0\). The norm of \(\mathcal L_R|_{C_0}\) is independent of the lift since it is the pushforward of \(c_1(\mathcal L_R)c_1(M_0)\) in the Chow group. The contribution from each contact is the norm of the chosen root under \(R_j\simeq E\to T_0\).

Varying even one root by \(E[2]\) changes the norm by all of \(\Lambda_E/2\Lambda_{T_0}\) inside \(\Lambda_{T_0}/2\Lambda_{T_0}\). By \eqref{irr:norm} this suffices to make the norm zero. The residual divisor meets \(C_0\) by positivity. This gives the required member in both ranges of \(d\).
\end{proof}

\subsection{The lattice for a section of the ruling}

By Proposition~\ref{irr:ruling}, \(C\simeq T_0\), \(g'=n+2\), and
\[
 H^2=2n+2=4d/m .
\]
Thus \(d=m(n+1)/2\) tends to infinity with \(n\). The complete system \(|H|\) has dimension \(n\) by Riemann--Roch, so equals the given system. Over \(K\) write
\[
 J=\operatorname{Pic}^0(C'),\qquad P=\ker(J\longrightarrow Z_K),
\]
using \(C'\) also for the generic curve. The kernel is connected by surjectivity of \(\jmath\) on periods, which holds throughout the smooth open and hence generically. Its lattice is \(L\). Projection to \(T_0\) identifies the invariant rational homology of \(C'\) with \(H_1(T_0,\Q)\), so \(L_\Q=V\).

In particular \(P\) maps isogenously to the Prym modulo its fixed part. Indeed it is contained in the Prym since the norm is the composite with projection to \(T_0\), and its intersection with the fixed part is finite by nondegeneracy of the restriction from \(Z\). These homomorphisms are defined over \(K\) using degree-zero classes.

\begin{proposition}\label{irr:iso}
There is an isomorphism of abelian varieties \(A_\eta\simeq P\) over \(K\).
\end{proposition}

\begin{proof}
Over a general point of \(\Delta\), the covering curve consists of the elliptic curve over a fibre of \(p\) and the connected inverse image of the residual section. They meet in two points. The two boundary circles satisfy \(\iota\alpha=-\alpha\), so \(\delta=2\alpha\). By Lemma~\ref{irr:lattice},
\[
 \Gamma\cap\Q\alpha=2\Z\alpha,\qquad 2L\subseteq\Gamma.
\]
For the contacts with \(R_j\) write \(\Gamma\cap\Q\beta_j=c_j\Z\beta_j\) with \(c_j>0\). Using \(|(\alpha,\beta_j)|=1\) in \eqref{irr:twists} gives \(2/c_j,c_j\in\Z\), hence \(c_j=1\) or \(2\).

Let \(I\) be the set of indices with \(c_j=1\). Suppose it is nonempty. For \(j\in I\) any two distinct points of \(C\cap R_j\) can be joined by an arc whose doubled lift represents a transported \(\beta_j\).

In fact the incidence of two ordered distinct points on \(R_j\) on a smooth transverse section is open in a projective bundle over the locus in \(R_j\times R_j\) of pairs over distinct base values, by interpolation. It is connected, so monodromy is transitive on such pairs. The local vanishing cycle is \(b-\iota b\) for a lift \(b\) of the short joining arc, and equivariant transport preserves this expression.

We claim
\begin{equation}\label{irr:arcs}
 (1-\iota)N\cap L\subseteq\Gamma .
\end{equation}
Transport \(b\) around a loop of this incidence variety to \(b'\) with the same endpoints. The endpoint trajectories realize all homology pairs on \(R_j\times R_j\), since passing to a dense open surjects on fundamental groups and the projective bundle has connected fibres.

For \(v=[b'-b]\) we have \((1-\iota)v\in\Gamma\) by \(c_j=1\). In \(Z\), \(\jmath(v)\) equals up to sign the difference of the endpoint trajectories by the chain swept out by \(b\). These generate \(\Lambda_E\) since the ramification curve over \(R_j\) is a translate of \(E\).

If \((1-\iota)v_0\in L\), then \(\jmath(v_0)\in\Lambda_E\). Subtracting combinations of the \(v\)'s brings \(v_0\) into \(L\), where \(1-\iota\) acts by two. This proves \eqref{irr:arcs}.

Apply Lemma~\ref{irr:graph} to \(I\). The difference \(M-C_0\) has degree zero on the ruling fibres, so it is pulled back from \(T_0\) by cohomology and base change. The line bundle on \(T_0\) has degree \((d-2)/m\). Thus we can add a nonempty union of distinct rulings to \(C_0\) to obtain a member of \(|M|\), with all crossings off \(R\).

Each normalized lift is connected by the remaining simple branching. Apply Lemma~\ref{irr:joint}. For a nearby smoothing write \(\alpha_l\) for the circle at one of the two nodes over each crossing, and \(\beta_s\) for the vanishing cycles at the tangencies. The primitive vectors on the independent lines are \(2\alpha_l,2\beta_s\), since every contact is outside \(I\).

On the part of the quotient smoothing corresponding to \(C_0\), remove discs at the crossings and contacts. Pair the remaining branch points separately on each \(R_j\) for \(j\in I\), and remove disc neighbourhoods of disjoint joining arcs. The arcs can be drawn successively since deleting an interior disc preserves connectedness.

The complement has an \'etale double cover with two lifts of every boundary. For a connected cover use Lemma~\ref{com:cut}, and for a split cover take the boundaries of one sheet. The sum of one oriented lift per boundary belongs to \((1-\iota)N\) and has the form
\[
 \sum_l\pm\alpha_l+\sum_s\pm\beta_s+\sum_q\pm\gamma_q ,
\]
where each \(\gamma_q\) is the doubled lift of a new arc, the core of the annulus over its disc.

For each new arc choose a transported \(\beta_q\in\Gamma\) joining the same endpoints as above. With consistent orientations \(\gamma_q-\beta_q\in(1-\iota)N\) by subtracting the two lifted paths.

Replacing the \(\gamma_q\)'s by these \(\beta_q\)'s thus gives a sum in \((1-\iota)N\cap L\), hence in \(\Gamma\) by \eqref{irr:arcs}. Subtracting the \(\beta_q\)'s leaves
\[
 \sum_l\pm\alpha_l+\sum_s\pm\beta_s\in\Gamma .
\]
Since there is at least one crossing, this contradicts Lemma~\ref{irr:joint}, which requires the coefficient of each \(\alpha_l\) in this sum to be even.

Thus every \(c_j=2\). For the local monodromies \(T_s\) along prime divisors, Lemma~\ref{com:gen} gives
\[
 \Gamma=\sum_s\bigl(\Gamma\cap\im(T_s-1)_{\Q}\bigr).
\]
At divisors where the curves are smooth the monodromy is trivial. By Lemmas~\ref{irr:pencil} and~\ref{irr:lattice}, the nonzero summands generate \(2L\), so \(\Gamma=2L\).

After rescaling, the \(K\)-quasi-isogeny identifies the two lattices. Lemma~\ref{lem:integral-map} gives an isomorphism over \(K\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{irr:main}]
By Proposition~\ref{irr:iso}, \(X_\eta\) is a \(P\)-torsor. We apply Corollary~\ref{com:br} to the inclusion \(P\hookrightarrow J(C')\).

Let \(\mathcal I^\circ\subset Z\times B\) consist of incident pairs for which the member does not contain the entire ruling through the marked point. Over \(Z\) it is a projective bundle minus a relative hyperplane by interpolation of the two coefficients. It is thus a Zariski locally trivial affine-space bundle, regular and integral, with Brauer group pulled back from \(Z\).

The map to \(B\) is flat of relative dimension one, being open in the universal Cartier divisor with Cartier fibres. Its generic fibre is \(C'\).

At the generic point of \(\Delta\) the fibre of \(\mathcal I^\circ\to B\) is the residual double cover minus the attaching points. Over every other prime divisor there is at most one simple contact generically, by Lemma~\ref{irr:pencil}. In both cases simple branch points remain, so the fibre is geometrically integral of multiplicity one.

In codimension two at most two rulings have been removed, counted with multiplicities. The residual section is not contained in \(R\), so away from \(R\) and the removed rulings there are smooth points of the incidence over \(B\).

The twisting class from \(Z\) extends to the full incidence, a projective bundle over \(Z\). On a general disc transverse to \(\Delta\) the family is regular and semistable by Lemma~\ref{irr:pencil}. The two components are defined over \(\C(\Delta)\), since the common zero of the two coefficients is unique and the field has characteristic zero. The elliptic component meets the residual curve in two nodes. Under the isomorphism of Proposition~\ref{irr:iso} the lattice of translations is \(\tfrac12\Gamma=L\). Lemma~\ref{com:chain} now gives
\[
 \alpha\in L\cap(T-1)L_\Q\ \subseteq\ (T-1)N=2\Z\alpha,
\]
which is impossible since a loop through the elliptic component and back through the residual curve meets \(\alpha\) once.
\end{proof}

\section{Nef Isotropic Classes of Bounded Degree}\label{sec:bounded-pencils}
For \(n\) sufficiently large, Theorem~\ref{irr:main} reduces the case of a double cover to a K3 surface with involution as in Section~\ref{sec:double}. We use the following lemma on both rational and Enriques quotients.

Write \(\nu_q\) for the volume of the unit ball in \(\mathbb R^q\), with \(\nu_0=1\). Fix a positive integer \(A_0\) such that
\[
 A_0\nu_q(7/30)^q>1\quad(0\le q\le19),
 \qquad l=336,\qquad d_0=15l(A_0+1).
\]

\begin{lemma}\label{pen:alternatives}
Let \(Q\) be a smooth projective surface for which \(\Lambda=\operatorname{Num}(Q)\) is unimodular of signature \((1,\rho-1)\), with \(\rho\le20\). Suppose \(C^2\ge-4\) for every irreducible curve \(C\) on \(Q\). Let \(M\in\Lambda\) be nef with \(M^2>64d_0^2\). At least one of the following holds.
\begin{enumerate}
\item There is an integral class \(P\) such that \(P\) and \(M-336P\) are big and nef.
\item There is a primitive nef isotropic class \(f\) with \(1\le M\cdot f\le d_0\). Every curve of \(M\)-degree zero is perpendicular to \(f\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that (1) fails. Write
\[
 s=\sqrt{M^2},\qquad x=M/s,\qquad
 \|v\|^2=2(x\cdot v)^2-v^2,\qquad \delta=7/15 .
\]
In this metric \(\Lambda\) has covolume one.

Suppose first that the minimum length is at least \(2/3\). By Minkowski's theorem the cylinder
\[
 P=tx+u,\qquad |t|\le A_0,\qquad u\perp x,\qquad \|u\|\le\delta
\]
contains a nonzero lattice point. Up to sign \(t>\delta\), since \(2\delta^2<4/9\). Thus \(P^2>0\) and \((M-lP)^2>0\). For an irreducible curve \(C\) let \(r=x\cdot C\ge0\). Then
\[
 |P\cdot C-tr|\le\delta\sqrt{r^2+4}\le\delta(r+2).
\]
Since \(P\cdot C\) is integral and \(2\delta<1\), we obtain
\[
 0\le (1-2\delta)P\cdot C\le(t+\delta)r,\qquad
 lP\cdot C\le d_0r\le M\cdot C ,
\]
contrary to our assumption.

A shortest nonzero vector \(f\in\Lambda\) therefore has \(\|f\|<2/3\). It is primitive and \(f^2=0\) by integrality. Choose the sign so that \(b=M\cdot f>0\). Then \(s^2>9b^2/2\). By unimodularity we can split off a plane
\[
 \Lambda=(\Z f+\Z g)\perp W,\qquad
 f\cdot g=1,\qquad g^2=\epsilon\in\{0,1\},
\]
adding multiples of \(f\) to \(g\) to arrange the last condition. Write \(M=af+bg+w\), \(w\in W\), and use the positive scalar product on \(-W\). For \(P=uf+mg+z\) and \(C=rf+hg+y\) with \(z,y\in W\), \(m,h>0\) and \(C^2\ge-4\), completing the square gives
\begin{equation}\label{pen:index}
 P\cdot C\ge \frac{hP^2}{2m}-\frac{2m}{h}
       +\frac{m}{2h}|y-hz/m|^2 .
\end{equation}
For \(P=M\) the right side is positive. Applying this to \(-C\) if \(f\cdot C<0\) contradicts nefness of \(M\) for an irreducible curve \(C\). Thus \(f\) is nef, and every curve of \(M\)-degree zero is perpendicular to \(f\).

Suppose \(b>d_0\). In \(W_\mathbb R/W\) the \(A_0+1\) balls of radius \(\delta/2\) centred at \(iw/b\), \(0\le i\le A_0\), cannot be disjoint. Indeed the torus has volume one and each ball embeds since the minimum length in \(-W\) is at least one. Thus
\[
 1\le m\le A_0,\qquad z\in W,\qquad |z-mw/b|\le\delta .
\]
For \(W=0\) take \(m=1,\ z=0\). Choose \(u\in\Z\) so that \(4m^2<P^2\le4m^2+2m\). For \(e=b-lm>14b/15\),
\[
 \frac{(M-lP)^2}{e}
 =\frac{M^2}{b}-\frac{lP^2}{m}-\frac{lmb}{e}|w/b-z/m|^2
 >\frac92 b-\left(6+\frac{15\delta^2}{14}\right)lm>4b .
\]
By \eqref{pen:index} both classes are positive on curves with \(h>0\). If \(h=0\), then \(|y|\le2\) and
\[
 \left|P\cdot C-\frac mb M\cdot C\right|\le2\delta,\qquad
 0\le (1-2\delta)P\cdot C\le\frac mb M\cdot C
\]
by integrality. Since \(b>15lm\), both classes are big and nef, a contradiction. Hence \(b\le d_0\).
\end{proof}

\section{The Choice of a Pencil}\label{pen:section}

In the situation of Propositions~\ref{prop:double-k3} and~\ref{com:quot}, let \(\pi:Z\to Q\) be the quotient of the K3 surface and \(D\in|-2K_Q|\) its branch divisor, possibly empty. Thus \(Q\) is rational or Enriques, with \(p_g(Q)=q(Q)=0\). The complete system \(B=|M|\) is generated and maps \(Q\) birationally onto its image. The anti-invariant rational divisor classes on \(Z\) are spanned by differences \(E-\iota E\) of contracted curves.

Let \(X\) be a smooth projective IHS manifold of dimension \(2n\) and Picard number two with a flat Lagrangian fibration \(X\to B\) with connected fibres. Let \(K=\C(B)\) and let \(C_\eta\) be the generic member of \(|M|\). Suppose that the abelian variety \(A_\eta\) of translations of the generic fibre is isogenous over \(K\) to
\[
 \ker\bigl(\operatorname{Nm}\colon J(\pi^{-1}C_\eta)\to J(C_\eta)\bigr)^0 .
\]
We keep these hypotheses in Sections~\ref{scr:main} and~\ref{ell:section}.

We exclude the first alternative of Lemma~\ref{pen:alternatives}. The second gives a pencil of bounded \(M\)-degree whose general fibre has genus zero or one.

\subsection{Decompositions of the hyperplane class}

For a smooth member \(C_x\) with smooth inverse image \(C'\), write \(N=H_1(C',\Z)\). Via the isogeny we view \(\Gamma=H_1(X_x,\Z)\) as a lattice in \(N_\Q^-\), up to a common rational rescaling. We use the vanishing cycles \(\alpha,\iota\alpha,\beta\) and the difference \(\delta=\alpha-\iota\alpha\) of Lemma~\ref{com:scale}. We will use Lemma~\ref{prym:saturate} to compute the intersection of \(\Gamma\) with sums of monodromy lines.

\begin{lemma}
For every big and nef line bundle \(P\) on \(Q\),
\begin{equation}\label{pen:van}
 H^1(Q,P)=H^1(Q,K_Q+P)=0 .
\end{equation}
\end{lemma}

\begin{proof}
Since \(\pi_*\mathcal O_Z=\mathcal O_Q\oplus\mathcal O_Q(K_Q)\), both groups are summands of \(H^1(Z,\pi^*P)\), which vanishes by Kawamata--Viehweg vanishing.
\end{proof}

\begin{lemma}\label{pen:large}
There is no decomposition \(M=82H+R\) with \(H\) big and globally generated and \(R\) globally generated.
\end{lemma}

\begin{proof}

Suppose such a decomposition exists.

Let \(q\colon Q\to\PP^m\) be the morphism of \(H\) and \(Q\to Y\to\PP^m\) its Stein factorization. The first map is birational to the normal surface \(Y\). Write \(\Sigma\subset Y\) for the points over which it has exceptional curves.

The union \(R_Z\) of the curves over \(\Sigma\) on \(Z\) consists of \(r\le19\) smooth rational \((-2)\)-curves. In fact they are perpendicular to \(\pi^*H\) and independent by the Hodge index theorem. In a dependence, separating the signs would give two numerically equivalent effective sums with no common component, of negative square and nonnegative mutual intersection. In particular \(|\Sigma|\le19\).

Write \(H_Y\) for the hyperplane pullback to \(Y\). Then \(3H_Y\) is very ample and \(|K_Q+3H|\) is generated off the exceptional curves. To see this, \(R^1q_*\mathcal O_Q\) and \(R^1q_*\mathcal O_Q(K_Q)\) vanish by \eqref{pen:van}, Leray and Serre vanishing after high twists. Higher direct images vanish by fibre dimension. The sheaves
\[
 q_*\mathcal O_Q(2H),\qquad q_*\mathcal O_Q(K_Q+3H)
\]
are \(0\)-regular by \eqref{pen:van} and \(H^2(Q,\mathcal O_Q)=H^2(Q,K_Q+H)=0\). Generation of the second sheaf gives the assertion off the exceptional curves since \(Y\to\PP^m\) is finite. Generation of the first gives all sections of \(2H_Y\) on any scheme fibre of this finite map. Multiplication by a nonvanishing linear form separates any length-two subscheme in such a fibre. For a length-two subscheme mapping isomorphically onto its image, use a nonvanishing section of \(2H_Y\) times linear forms.

Let \(E_H\) and \(E_M\) be the unions of the curves of degree zero on \(Z\) for \(\pi^*H\) and \(\pi^*M\), respectively. Then \(E_M\subseteq E_H=R_Z\). Products of five hyperplanes of the embedding by \(3H_Y\) separate second jets at two distinct smooth points of \(Y\). Indeed, to prescribe one jet, use the cube of a linear form vanishing at the other point. Off \(\Sigma\) we can also require the perturbations to vanish over \(\Sigma\), using one additional hyperplane through each of its points and avoiding the two given points, since
\[
 3(5+|\Sigma|)\le72<82.
\]
The remaining factors are generated. Thus we can prescribe the jets off the exceptional locus while retaining the restriction of a general member to the exceptional curves.

By the same product construction choose a member at infinity of \(|M|\) whose pullback to \(Z\) contains \(E_H\). The pullback of a general second member misses \(E_M\) and meets the remaining components of the reduced divisor at infinity transversely away from their intersections. The pullback of each finite member meets \(E_H\) only at these base points, where it is smooth by the local equation \(x+t y^a=0\) of Lemma~\ref{com:affine}.

If a finite member has singular pullback, it has either one ordinary node off \(D\) or one simple tangency to \(D\), in both cases away from \(\pi(E_H)\). Indeed, the two incidences impose three conditions over a surface and two over a curve. A second such point, a degenerate quadratic part or higher contact imposes a further condition, by the jet calculation. A node on \(D\) already has codimension at least two. Projection from the chosen member meets the divisorial loci transversely along a general direction, as in Lemma~\ref{tr:infinity}. The pullbacks are connected by vanishing on \(Z\).

The incidence of ordinary nodes off \(\pi(E_H)\cup D\) is irreducible. Every tangency of a finite member lies on a branch component of positive \(H\)-degree. On each such component the incidence of simple tangencies away from \(\pi(E_H)\) is open in a projective bundle by the same jet calculation. Thus for each component the corresponding vanishing cycles form one orbit up to sign under monodromy in \(|M|\).

At a general point of each such component we can prescribe a node with both branches transverse to \(D\), with no other singularity or contact, and perturb the value and the normal linear coefficient independently. Normalize \(\Gamma\) so that the difference \(\delta=\alpha-\iota\alpha\) at a node off \(D\) is primitive. Its nonvanishing follows from the crossings constructed below. Lemma~\ref{com:scale} gives \(2\beta\in\Gamma\) for every contact in the pencil. Lemma~\ref{com:affine} therefore gives
\[
 (1-\iota)\ker[N\longrightarrow H_1(Z\setminus E_M,\Z)]\subseteq\Gamma .
\]
By \eqref{com:meridians} the order of \(H_1(Z\setminus E_M,\Z)\) is the index of the lattice generated by the components of \(E_M\) in its primitive closure. The square of the index divides the absolute determinant of this lattice, which is at most \(2^{19}\) by the Gram determinant inequality. It follows that
\begin{equation}\label{pen:quotient}
 \big|(1-\iota)N/\big((1-\iota)N\cap\Gamma\big)\big|\le 2^{19/2}.
\end{equation}

We construct ten smooth curves \(J_i\in|8H|\) avoiding the exceptional locus, each with connected \'etale normalized inverse image. If \(D=\varnothing\), take general members of \(|8H|\). Their inverse images are smooth and connected by Bertini and vanishing. Otherwise use the equations
\[
 s^2+Dv=0,\qquad s\in H^0(Q,4H),\quad v\in H^0(Q,8H+2K_Q),
\]
using \(D\) also for a defining section. Take \(s\) general, avoiding \(\Sigma\) and cutting the noncontracted branch transversely. The bundle of \(v\) is generated off the exceptional locus since \(8H+2K_Q=2(K_Q+3H)+2H\). A general choice misses the exceptional locus, an open condition satisfied at \(v=0\), and is smooth by Bertini off \(D\). At the zeros of \(s\) on \(D\), take \(v\) nonzero. These are simple contacts. The smooth member is connected by index since its class is big nef.

For \(J=8H\) we have \(J^2>J\cdot D\), since adjunction on a smooth connected \(H\)-member gives \(H\cdot D\le2H^2+4\). If the normalized pullback split, its two components would meet at \(J\cdot D/2\) transverse nodes, with difference of square \(2(J^2-J\cdot D)>0\) perpendicular to \(\pi^*J\). So the normalized cover is connected and \'etale.

Choose the ten curves successively with disjoint contact sets, transverse intersections and no triple points. This is possible by Bertini on the previous curves, using the variations \(Dv\) away from \(D\) and the exceptional locus in the branched case. Add a general member \(J_0\) of \(|2H+R|\). It and its inverse image are smooth and connected since both systems are generated with positive square. It meets every \(J_i\) transversely off the branch and the exceptional locus. We have
\[
 J_0+\sum_{i=1}^{10}J_i\in|M|.
\]

By Lemma~\ref{com:cut} all crossings and contacts smooth independently and the monodromy lines are independent. Keeping one crossing while smoothing the others gives the ordinary nodal degeneration, so the corresponding \(\delta_q\ne0\) is primitive in \(\Gamma\). For \(1\le i\le10\) the boundary class \(w_i\in(1-\iota)N\) of \(J_i\) has coefficient \(\pm1/2\) along \(\delta_q\) at any \(q\in J_i\cap J_0\), where every other \(w_j\) has coefficient zero. By Lemma~\ref{prym:saturate} the \(2^{10}\) subset sums are distinct modulo \(\Gamma\), contradicting \eqref{pen:quotient}.
\end{proof}

\begin{lemma}\label{pen:nef}
There is no integral class \(P\) such that \(P\) and \(M-336P\) are big and nef.
\end{lemma}

\begin{proof}
Suppose such a class \(P\) exists and choose a line bundle representing it. On a K3 surface a primitive nef isotropic class \(E\) gives a free pencil. Riemann--Roch gives a nonzero moving part, of nonnegative square and perpendicular to \(E\). By index and primitivity it is a positive integral multiple of \(E\). Ample intersection forces equality and no fixed part. Square zero excludes base points, and the Stein base is rational by irregularity zero.

Let \(L\) be a big and nef integral class on a K3 surface. We show that \(|2L|\) is base point free. Its moving part \(P'\) is nonzero nef. If big, \(P'^2=(2L)^2\) by vanishing and Riemann--Roch. The fixed part is perpendicular to both nef classes by subtracting the squares, so vanishes by index. If the moving part is not big, \(P'=mE\) for a primitive pencil, with \(m=1+(2L)^2/2\), contradicting \((2L)^2\ge m(2L)\cdot E\ge2m\).

If \(|2L|\) were composed with a pencil, resolving the base points would give a complete moving system from \(\PP^1\) of degree \(1+(2L)^2/2\). Pushing down makes \(2L\) divisible by this integer, whose square exceeds \((2L)^2\). A general member \(J\) is therefore integral by Bertini. Its full dualizing system is induced by adjunction and irregularity zero. A base point \(z\) would give by curve duality a nonconstant rational function \(u\) with \(u\mathcal I_z\subset\mathcal O_J\).

At a singular point \(u\mathcal I_z\subset\mathcal I_z\) locally, since a unit in the product would make the maximal ideal principal. This makes \(u\) integral there, hence regular on the normalization everywhere. At a smooth point the single simple pole would make \(J\simeq\PP^1\), contradicting adjunction.

Taking norms of sections of \(2\pi^*P\) now gives generation of \(H=4P\), since a section can avoid both points over a given point. Let \(q\) be the morphism of \(H\). As in Lemma~\ref{pen:large}, \(R^jq_*\mathcal O_Q(M)=0\) for \(j>0\), by \eqref{pen:van} for \(M+tH\) with \(t\) large. Since \(M-84H\) is big nef, \eqref{pen:van} and duality give
\[
 H^1(Q,M-83H)=H^2(Q,M-84H)=0 .
\]
Thus \((q_*\mathcal O_Q(M))(-82)\) is \(0\)-regular. The relative evaluation onto \(M\) is surjective since \(M\) is generated. Pulling back gives generation of \(M-82H\), excluded by Lemma~\ref{pen:large}.
\end{proof}

\subsection{Pencils of bounded degree}

\begin{lemma}\label{pen:extract}
For \(n\ge64d_0^2+2\), there is a morphism \(p\colon Q\to\PP^1\) with connected fibres such that all curves contracted by \(|M|\) are vertical. Its general fibre \(F\) has numerical class \(\lambda f\), where \(f\) is primitive nef isotropic and
\[
 \lambda\in\{1,2\},\qquad 1\le M\cdot f\le d_0,\qquad
 d=M\cdot F\le\lambda d_0 .
\]
There are two possibilities.
\begin{enumerate}
\item \(F\) is rational, \(\lambda=1\) and \(D\cdot F=4\).

\item \(F\) has genus one, \(D\) is vertical and \(d\ge3\).
\end{enumerate}
\end{lemma}

\begin{proof}
The lattice \(\Lambda=\operatorname{Num}(Q)=H^2(Q,\Z)/\mathrm{tors}\) is unimodular of signature \((1,\rho-1)\) by Poincar\'e duality and the index theorem. We have \(\rho\le20\) by pullback to \(Z\). Every irreducible curve \(C\) has \(C^2\ge-4\). On a branch component \(C^2=4(g(C)-1)\) by adjunction, and otherwise \(K_Q\cdot C\le0\).

Restricting sections to a smooth integral \(M\)-member gives \(M^2\ge n-1\). Hence \(M^2>64d_0^2\). Lemmas~\ref{pen:nef} and~\ref{pen:alternatives} give a primitive nef isotropic \(f\), with \(1\le b=M\cdot f\le d_0\) and \(f\cdot C=0\) for each contracted curve \(C\).

Choose a line bundle representing \(f\). The primitive class on the ray of \(\pi^*f\) gives a free pencil on \(Z\) by the argument in Lemma~\ref{pen:nef}. Thus \(\pi^*f\) is globally generated, and so is \(2f\) by norms. The Stein factorization of the morphism of \(|2f|\) gives a pencil with base \(\PP^1\), since \(q(Q)=0\). Its general fibre \(F\) has numerical class \(\lambda f\) with \(\lambda\mid 2\). All contracted curves are vertical.

Since \(K_Q\cdot F\le0\), adjunction gives genus zero or one. In genus zero \(K_Q\cdot F=-2\), so \(D\cdot F=4\). Here \(\lambda=2\) contradicts the evenness of \(K_Q\cdot f+f^2\).

In genus one \(D\) is vertical. The restriction of \(|M|\) to \(F\) is birational onto its image, so \(d\ge3\).
\end{proof}

The possibilities for a general fibre \(F\) are treated as follows.
\[
 \begin{array}{ccc}\toprule
 g(F)& M\cdot F & \text{Section}\\ \midrule
 0&1&\text{\ref{scr:one}}\\
 0&\ge2&\text{\ref{pen:higher}}\\
 1&\ge3&\text{\ref{ell:section}}
  \\ \bottomrule
 \end{array}
\]

\subsection{The fibres of a rational ruling}

Suppose \(F\) is rational. Write \(D_h\) for the horizontal part of \(D\). In a reducible fibre write \(V\) for a component of \(D\), \(U\) for a \((-1)\)-curve not contained in \(D\) and \(E\) for a \((-2)\)-curve.

\begin{lemma}\label{pen:graphs}
The reduced supports of the reducible fibres are trees of smooth rational curves of types \(U,E,V\). Any integral change of multidegrees perpendicular to the vector of multiplicities is induced by a divisor on the fibre. Every \(E\) is contracted by \(|M|\), and each \(U\) of positive degree meets \(D\) at two distinct points.
There is a morphism \(Q\to\mathbb F_e\) over the base contracting at most \(18\) exceptional curves, with \(0\le e\le4\). For the components \(D_i\) of \(D_h\) and the set \(S\) of reducible fibre values and branch values of \(D_h\to\PP^1\),
\[
 \sum_i g(D_i)\le52,\qquad |S|\le130 .
\]
\end{lemma}

\begin{proof}
We have \(D_h\cdot F=4\). The inverse image of a general fibre is a connected double cover branched at four distinct points. Thus \(p\pi\) has connected fibres by Stein factorization. It is equivariant and every curve contracted by \(\pi^*M\) is vertical, so Lemma~\ref{com:inv} applies.

Each reducible fibre is obtained by successive point blowups of a smooth rational fibre. Its components have negative square, and \(K_Q\cdot F=-2\) ensures a component of negative canonical degree, necessarily a \((-1)\)-curve. Contract it over the base and repeat. An irreducible fibre is reduced by primitivity and smooth by arithmetic genus. The reduced supports are therefore transverse trees of smooth rational curves.

The number of blowups is at most \(18\), since each raises the Picard number by one. In the component basis given by the full fibre and the total transforms of the exceptional curves, the intersection matrix is \(\operatorname{diag}(0,-1,\ldots,-1)\). In particular any integral change of multidegrees perpendicular to the multiplicity vector comes from an integral divisor on this fibre.

On the resulting ruled surface \(\mathbb F_e\), write \(\sigma\) for a section of square \(-e\). Its strict transform has square at least \(-4\), so \(e\le4\). The image of \(D\) has class \(4\sigma+(2e+4)F\). The images of the \(D_i\) have classes \(h_i\sigma+c_iF\) with \(h_i>0,\ c_i\ge0\), whence
\[
 \sum h_i=4,\quad \sum c_i\le12,\quad
 \sum g(D_i)\le\sum(1+h_ic_i)\le52
\]
by adjunction. Riemann--Hurwitz gives \(|S|\le18+2\cdot52+8\).

By adjunction every component is of type \(U,E\) or \(V\), and \(V^2=-4\). Each \(V\) has positive \(M\)-degree, and the contracted curves on \(Z\) form disjoint chains by Lemma~\ref{com:red}. Every \(E\) misses \(D\), and \(U\cdot D=2\).

Each \(E\) is contracted, and each \(U\) of positive degree meets \(D\) in two distinct points by Lemma~\ref{com:inv}. Indeed the two components over an \(E\) or over a \(U\) tangent to \(D\) are exchanged. Their difference cannot belong to the span of contracted components if both have positive degree, by the fibre intersection matrix, whose only kernel is the fibre line.
\end{proof}

\paperpart{V. Pencils on the quotient surface}

\section{Pencils of Rational Curves}\label{scr:main}

Suppose that the general fibre \(F\) of a pencil \(p\colon Q\to\PP^1\) as in Lemma~\ref{pen:extract} is rational. Write \(d=M\cdot F\). For \(d=1\) the general member of \(|M|\) is a section, and the branch points of its double cover describe the homology modulo two. For \(d\ge2\) we construct a multisection tangent to the branch divisor whose normalized double cover is connected and \'etale.

\subsection{Curves tangent to the branch divisor}

In Lemma~\ref{pen:graphs} let \(\sigma,F\) denote the pullbacks of the negative section and a fibre of \(\mathbb F_e\), taking any section of square zero if \(e=0\). Write \(E_i\) for the total transforms of the exceptional curves of the successive blowups. For a divisor \(P\) of fibre degree \(m>0\), write
\[
 P=m\sigma+cF-\sum_i u_i E_i .
\]
If \(P\) is nef on the fibres, then \(0\le u_i=P\cdot E_i\le m\), since each \(E_i\) is a subcycle of a fibre.

\begin{lemma}\label{pen:restrictions}
Suppose \(P\) has nonnegative degree on each vertical curve and \(c\ge14m+1000\). Then \(P\) is big and globally generated. For any sum \(G\) of at most \(1000\) scheme-theoretic fibres, possibly repeated, the restriction map
\[
 H^0(Q,P)\longrightarrow H^0(G,P|_G)
\]
is surjective. On every reduced fibre the restrictions give the complete linear system.
\end{lemma}

\begin{proof}
For \(0\le k\le1000\), the bounds \(e\le4\) and \(\#\{E_i\}\le18\) give
\[
 (P-kF)^2\ge 2m(c-k)-22m^2>4m^2.
\]
By \eqref{pen:index}, \(P-kF\) has positive degree on every horizontal curve, so it is big and nef. Equation~\eqref{pen:van} gives the surjection.

For a scheme fibre \(G\), \(H^1(\mathcal O_{kG})=0\) for all \(k\ge1\), by rationality and \(H^0(K_Q+kF)=0\). In particular line bundles on \(kG\) are determined by their multidegrees. Indeed, for the nilradical \(\mathcal I\) of \(\mathcal O_{kG}\) we have
\[
 H^1(kG,\mathcal I)=0,\qquad 1+\mathcal I\xrightarrow[\sim]{\ \log\ }\mathcal I.
\]
The first equality follows since the reduced tree has only constant functions. Thus restriction to the reduction is injective on Picard groups, and on the tree one matches frames successively across the nodes.

We can prescribe a section by prescribing local Cartier divisors with the required multidegrees at smooth points of the reduced support, using a unit as local equation elsewhere. We can choose transverse arcs, a smooth tangency of order two in place of two intersections, or an ordinary node with both branches transverse. Lifting from \(3G\) fixes the two-jets of the equations up to units. The construction applies to components of arbitrary multiplicity.

Sections on the reduced tree also extend. The ideal of the reduction in \(G\) has vanishing \(H^1\), which persists after tensoring with \(P\) by multiplying by a section with finite zero scheme as just constructed. Matching values on the tree gives generation everywhere and arbitrary polynomial restriction on each component.

At a crossing of two components of positive degree we can prescribe both first derivatives when the value is zero. At a smooth point of a positive component two transverse arcs with different slopes give first-jet separation.
\end{proof}

In both cases we will add general ruling fibres to a curve of bounded degree. This allows us to vary the coefficient of \(F\) in a prescribed parity class.

\begin{lemma}\label{pen:contact}
Let \(\epsilon=0\) or \(1\), let \(c_0\) be a positive integer and write
\[
 L=j\sigma-\sum_i u_i E_i,\qquad L_0=L+\epsilon F .
\]
Suppose \(L\) is nef on the fibres. In each of the following cases there is a smooth connected \(A\in|L+cF|\) with
\[
 c_0\le c\le C(d_0,c_0),\qquad c\equiv\epsilon\pmod2 .
\]
\begin{enumerate}
\item On \(\mathbb F_e\), \(0\le e\le4\), let \(j=1\) and \(R\in|-2K_{\mathbb F_e}|\) be reduced with only ordinary nodes. Write its horizontal part as \(T+T'\), with \(T\cdot F\le3\). Let \(P\) consist of at most \(20\) intersections of distinct components on distinct fibres, one on each vertical component, and suppose
\[
 L_0\cdot R_i\equiv|P\cap R_i|\pmod2
\]
for every component \(R_i\) of \(T\). Then \(A\) passes through \(P\), transverse to both branches, and avoids the other nodes. Off \(P\) it meets \(T\) only in simple tangencies and is transverse to \(T'\).
\item On \(Q\), let \(2\le j\le d_0\) and suppose \(L_0\cdot D_i\) is even for every component \(D_i\) of \(D\), including the vertical ones. Then \(A\) meets \(D\) only in simple tangencies and the normalization of \(\pi^{-1}A\) is connected. On each reducible fibre \(A\) avoids the crossings and \(D_h\), and meets each component outside \(D\) transversely.
\end{enumerate}
\end{lemma}

\begin{proof}
In (1) choose a local section through each point of \(P\) transverse to both branches. Its restriction to \(T\) defines a Cartier divisor there. Write \(Z_P\) for their sum. In (2) let \(T=D_h\) and \(Z_P=0\). In either case there is a line bundle \(\mathcal L_T\) on \(T\) with
\[
 \mathcal L_T^2\simeq L_0|_T(-Z_P).
\]
Indeed, the degrees are even on the normalization of each component, and gluing scalars at the nodes have square roots. For \(T=\varnothing\) we omit the square conditions.

Over \(k=\C(\PP^1)\), the function field of the ruling base, consider pairs
\begin{equation}\label{pen:squares}
 q\in H^0(\PP^1_k,\mathcal O(j)),\qquad
 z\in H^0(T_k,\mathcal L_T),\qquad
 \operatorname{ev}(q)=s_{Z_P}z^2 ,
\end{equation}
where \(\operatorname{ev}\) denotes restriction to \(T_k\) and \(s_{Z_P}\) cuts out \(Z_P\). After separating the \(t=T\cdot F\) points, the projection to \(q\) is a base change of coordinatewise squaring. It is therefore a finite surjective morphism over \(k\).

If \(t\le j+1\), restriction is surjective. Choose a right inverse \(s\) and write
\[
 q=s(s_{Z_P}z^2)+w,\qquad w\in\ker(\operatorname{ev}).
\]
If \(t=j+2\), the one linear relation among the evaluations gives a quadric \(Q_0(z)=0\) of rank \(t=3\) or \(4\). After separating the points the form is diagonal with nonzero coefficients, since any \(j+1\) evaluations are independent. By Tsen's theorem there is a nonzero isotropic vector \(v\) over \(k\). Writing \(Q_0(y)=B_0(y,y)\), projection from \([v]\) gives
\[
 z=Q_0(y)v-2B_0(v,y)y,\qquad
 q=\operatorname{ev}^{-1}(s_{Z_P}z^2).
\]
The rational points of the quadric are dense. We may therefore choose \(v\) so that its polynomial has distinct roots away from all the horizontal branch points.

Choose rational frames. Exclude finitely many ruling values so that the fibres are smooth, the four horizontal points distinct and unramified, and the frames, maps and splittings regular of constant rank. In (1) exclude the vertical components of \(R\) and the images of its nodes. Whenever \(t=j+2\), exclude the values where the polynomial for \(v\) fails the condition above.

At each excluded value \(s\) we prescribe a local equation \(q_s\) over the completed base. In (1) take the chosen section if \(s\) lies under \(P\), and otherwise a section missing all horizontal points. In (2) on the scheme fibre \(G\) prescribe transverse arcs on components outside \(D\) and ordinary contacts at distinct points of vertical branch components, avoiding \(D_h\) and the crossings. The construction on \(3G\) in Lemma~\ref{pen:restrictions} applies to a sufficiently positive twist of \(L_0\), trivializing the twist locally. In both cases \(q_s|_T/s_{Z_P}\) is a unit in local frames, so it has a square root in the finite algebra over the completed base by Hensel's lemma.

We approximate these local pairs by the displayed parametrizations. On the quadric we may perturb the local nonzero vector \(z_s\) arbitrarily little in the Laurent series field so that \(B_0(v,z_s)\ne0\). Indeed the cone is smooth there and a local open subset is Zariski dense, by local coordinates on the rational quadric. Taking \(y=z_s\) now multiplies its polynomial by \(4B_0(v,z_s)^2\).

Give \(z,w\) weights \(1,2\) in the first parametrization and \(y\) weight one in the second. The corresponding degrees of \(q\) are \(\nu=2,4\). Clearing local poles of the parameters by weighted multiplication thus changes \(q\) by a square. After increasing the powers used to clear the poles, there are fixed even integers \(m_s\ge0\) such that division by the \(m_s\)-th power of a local parameter gives \(q_s\) up to a unit to the required order. Finitely many jets of the parameters suffice, since a rational frame differs from a basis of the free module \((p_*L_0)_s\) by a matrix with poles of finite order. In particular we can preserve the section on \(3G\) up to a unit from the base.

For \(k'\) sufficiently large take parameters of weight \(a\) in \(H^0(\PP^1,\mathcal O(ak'))\) in these frames, prescribing the chosen jets. At any other value their first jets are unrestricted. In the second parametrization the locus
\[
 B_0(v,y)=Q_0(y)=0
\]
has codimension two. Where \(B_0(v,y)=0\ne Q_0(y)\) we obtain the roots for \(v\). For \(B_0(v,y)\ne0\) the map to the cone is smooth. Indeed, \(B_0(v,z)=-2B_0(v,y)^2\) determines \(B_0(v,y)\) infinitesimally, and the formula for \(z\) modulo \(v\) then determines \(y\) modulo \(v\).

At a fixed ruling value each of the following conditions has codimension at least two. Indeed the projection in \eqref{pen:squares} is finite, and the parametrization is smooth off the exceptional loci just considered.
\begin{enumerate}
\item The polynomial is zero, has a double root at a horizontal branch point, or vanishes at two such points.
\item It has a triple root, or a root at a horizontal branch point and another multiple root.
\end{enumerate}
If \(q\) has no root on \(T\), the projection from pairs to polynomials is \'etale. A double root off the branch with zero base derivative imposes at least two conditions on the first jet, allowing the root to vary. So does a nontransverse intersection with \(T'\) in (1). If exactly one coordinate of \(z\) vanishes, it is a local parameter on the space of pairs, by the diagonal equation in the quadratic case. A multiple zero of this coordinate again imposes two conditions. Since the base has dimension one, a general choice avoids all these loci. A simple zero of a coordinate gives contact of order two by \eqref{pen:squares}.

Removing the prescribed fibre multiplicities gives a smooth curve of class
\[
 L+cF,\qquad c=\epsilon+\nu k'-\sum_s m_s .
\]
For \(k'\) large, \(c\ge14j+1000\), so the class is big and nef by the proof of Lemma~\ref{pen:restrictions}. Thus the smooth curve is connected.

In (2) evaluation on one more general fibre dominates \(\operatorname{Sym}^j\PP^1\). If the normalized cover split, one component on \(Z\) would cut out a degree-\(j\) divisor on the elliptic curve over that fibre lifting this tuple. The countably many line bundles on \(Z\) restrict to at most countably many linear systems of degree \(j\), each of dimension \(j-1\). Their images cannot cover an open subset of \(\operatorname{Sym}^j\PP^1\).

It remains to bound one such \(c\) uniformly. The data form finitely many families of finite type, since \(e\le4\), there are at most \(18\) blowups and \(0\le u_i\le j\le d_0\). We may stratify by the incidences of blowup centres and the degrees of the branch components. For fixed \(c\), existence of \(A\) is constructible by Chevalley's theorem. In (2) we mark the reduced divisor \(E\) with \(D|_A=2E\). Connectedness of the normalized cover is the open condition
\[
 h^0(A,\mathcal O_A(-K_Q)(-E))=0
\]
by the degree-zero line bundle of order dividing two defining this cover. The constructible sets for \(c\ge c_0\) of the required parity cover the complex points. On each irreducible stratum one is dense by uncountability, hence contains a dense open subset. Noetherian induction gives a finite subcover.
\end{proof}

\subsection{Sections of the ruling}\label{scr:one}

\begin{theorem}\label{scr:exclude}
For all sufficiently large \(n\) there is no rational ruling of \(Q\) with \(M\cdot F=1\) for which every curve contracted by \(|M|\) is vertical.
\end{theorem}

Suppose \(d=1\) for arbitrarily large \(n\). We first contract the components of the ruling fibres on which \(M\) has degree zero.

\begin{lemma}\label{scr:scroll}
There is a contraction \(q\colon Q\to Y=\mathbb F_e\) over the ruling base such that
\[
 0\le e\le4,\qquad M=q^*(\sigma+al),\qquad 2a-e=n-1 ,
\]
where \(\sigma\) is a section of square \(-e\) and \(l\) is a ruling fibre. The Stein factorization of \(g=q\pi\) gives a double cover of \(Y\) branched along a reduced divisor \(R\in|-2K_Y|\). Each ruling fibre not contained in \(R\) contains at most one singular point of \(R\).
\end{lemma}

\begin{proof}
A general \(C\in |M|\) is a section of the ruling. Since \(C\) is rational, the Prym variety of \(C'=\pi^*C\to C\) is \(J(C')\), so \(g(C')=n\). By adjunction \(2M^2=(C')^2=2n-2\). Since \(H^1(Z,\mathcal O_Z)=0\), the system of \(H=\pi^*M\) has dimension \(n\) and coincides with the pullback of \(|M|\).

Each reducible fibre has exactly one component of positive \(M\)-degree, of multiplicity one. Since \(K_Q\cdot F=-2\), some \((-1)\)-curve in it has degree zero. Contract such a curve and descend \(M\). The same argument applies at every step, giving a morphism \(q\colon Q\to Y=\mathbb F_e\) and \(M=q^*\Lambda\), where \(\Lambda=\sigma+al\).

Write \(g=q\pi\colon Z\to Y\). Its Stein factorization \(Z\to\overline Z\to Y\) gives a resolution of the normal double cover \(\overline Z\to Y\). This cover is flat since a normal surface is Cohen--Macaulay, and its branch \(R\) is reduced by normality. The canonical sheaf of the cover is trivial since it is so off a finite set by the resolution.

The double cover formula and torsion-freeness of \(\operatorname{Pic}(Y)\) give \(R\sim-2K_Y=4\sigma+(2e+4)l\). Over the open set where \(q\) is an isomorphism, \(R\) agrees with the image of the branch divisor of \(\pi\). If \(e>2\), the negative section lies in \(R\) by intersection, and \((R-\sigma)\cdot\sigma=4-e\ge0\). Thus \(e\le4\).

We have \(2a-e=M^2=n-1\), so \(a-e\ge(n-5)/2\) and \(\Lambda\) is very ample. Over a fibre not contained in \(R\), the positive component in \(Q\) is a \((-1)\)-curve if the fibre is reducible, by Lemma~\ref{pen:graphs}. Its intersection with the full fibre is zero, so it has just one neighbour. The other components form a connected tree contracted to a single point. Off its image \(R\) is smooth.
\end{proof}

In the notation of Lemma~\ref{scr:scroll}, write \(\Lambda=\sigma+al\), \(g=q\pi\), and let \(p_\nu\) denote the singular points of \(R\).

\begin{lemma}\label{scr:local}
We have \(\operatorname{mult}_{p_\nu}R=2\). The pullback of a general section through \(p_\nu\) consists of a smooth integral residual curve and a chain of \(h_\nu-1\) rational curves joining two points of the residual curve. All \(h_\nu\) nodes smooth to first order in the same parameter.
\end{lemma}

\begin{proof}
The points \(p_\nu\) correspond precisely to the connected exceptional configurations on \(Z\), since the local equation of the cover is \(z^2=u\) for a reduced equation \(u\) of \(R\), and there are no \((-1)\)-curves on \(Z\). These configurations have total rank at most \(\rho(Z)-2\le18\), being perpendicular to \(g^*\operatorname{Pic}(Y)\).

The resolution is crepant since a generator of the canonical sheaf of the normal cover and a K3 two-form differ on their common open by an invertible function extending over the finite complement on the normal cover. At a branch point of multiplicity \(m\) blow up \(Y\) in coordinates \(x,y=xv\) and normalize in the double cover.

At a general point of the exceptional line the equation is \(z^2=x^m\) times a unit. For the two-form on the cover we obtain
\[
 \operatorname{ord}\left(\frac{dx\wedge dy}{z}\right)=
 \begin{cases}
  1-m/2 &\text{if \(m\) is even},\\
  3-m &\text{if \(m\) is odd},
 \end{cases}
\]
where \(x=s^2\) in the odd case. The form extends on \(Z\), so the order is nonnegative. For \(m=3\) the order is zero, so the valuation is a prime divisor on \(Z\), as every exceptional divisor over a smooth surface has positive discrepancy. The pullback of a general section through this point has order two along that prime. This contradicts Lemma~\ref{com:red} for the hyperplane of members of \(|\Lambda|\) through \(p_\nu\).

A member of \(|\Lambda|\) is given by two binary forms of degrees \(a,a-e\). If coprime they give a graph over the ruling base. At distinct ruling values they permit arbitrary prescribed coefficient jets of total length at most \(a-e+1\). Thus the general graph through \(p_\nu\) is transverse to the tangent cone there and otherwise meets the branch transversely away from its singularities. Indeed at a moving smooth point unramified over the ruling base, contact imposes two conditions before varying the point.

At a smooth point of \(R\) where the tangent is vertical, the graph is automatically transverse. A common zero at a fixed parameter imposes two conditions. Even at the parameter of \(p_\nu\) this imposes one condition beyond passage through \(p_\nu\). There remain simple branch points since \(\Lambda\cdot R=2n+2\). These ensure integrality of the lifted residual curve.

Take the graph equation as local coordinate \(t\). Preparation and completion of the square in the other coordinate put the local double cover in the form \(xy=t^{h_\nu}\), with \(h_\nu\ge2\) the order of the discriminant of the prepared quadratic. For \(1\le j\le h_\nu\) the charts of the resolution are
\[
 x=v^j w^{j-1},\qquad
 y=v^{h_\nu-j}w^{h_\nu-j+1},\qquad t=vw .
\]
The transitions \((v,w)\mapsto(1/w,vw^2)\) give the chain of \((-2)\)-curves. The first-order smoothing at every node is evaluation of the perturbing section at \(p_\nu\), up to a unit. The nodes persist on the hyperplane through \(p_\nu\) since nearby graphs there are still transverse to the tangent cone. Thus they all have this same reduced smoothing divisor.
\end{proof}

\subsubsection{The homology of a smooth fibre}

Let \(L=H_1(C',\Z)\) for a smooth pullback curve \(C'\), with intersection form \((\, ,\,)\). Since \(\iota\) acts by \(-1\) on \(L\), the isogeny identifies \(\Gamma\) with a lattice in \(L_\Q\).

We use three kinds of vanishing cycles. Denote by \(\alpha\) the cycle obtained when a ruling fibre splits off, by \(\beta_j\) a cycle arising from contact with a horizontal component \(R_j\) of \(R\), and by \(\tau_\nu\) a cycle obtained when the section passes through \(p_\nu\). Normalize \(\Gamma\) by \(\Gamma\cap\Q\alpha=2\Z\alpha\).

Let \(E\subset Z\) be the exceptional locus of the resolution.

\begin{lemma}\label{scr:lattice}
All singularities of \(R\) are ordinary nodes. We have
\begin{equation}\label{scr:scales}
 2L\subseteq\Gamma\subseteq L,\qquad
 \Gamma\cap\Q\beta_j=c_j\Z\beta_j,\qquad c_j\in\{1,2\},
\end{equation}
and \(c_j=1\) for at least one horizontal component.
\end{lemma}

\begin{proof}
The divisorial components of the discriminant and their monodromies are as follows.
\begin{enumerate}
\item The resultant divisor \(W\) of the two binary forms parametrizes members of \(|\Lambda|\) containing a ruling fibre. A general member of \(W\) is the union of a ruling fibre and a residual graph, meeting transversely off the branch. Their inverse images are smooth connected curves meeting in two points. The boundary of either component shows that the two vanishing cycles agree up to sign. Each is nonseparating, so \(\alpha\) is primitive. Both smoothings have the same parameter, evaluation at the crossing, so the monodromy is
\[
 x\longmapsto x\pm2(x,\alpha)\alpha .
\]
\item For each irreducible horizontal component \(R_j\) of \(R\), simple contact defines an irreducible divisor with vanishing cycle \(\beta_j\). The monodromy is \(x\mapsto x\pm(x,\beta_j)\beta_j\). The contact incidence is a projective bundle on the smooth unramified open of \(R_j\). By the interpolation in Lemma~\ref{scr:local}, a general such section has no other tangency and avoids the singularities of \(R\).
\item The hyperplane \(D_\nu\) of members of \(|\Lambda|\) through \(p_\nu\) gives the monodromy \(x\mapsto x\pm h_\nu(x,\tau_\nu)\tau_\nu\), where \(\tau_\nu\) is any one of the vanishing cycles in Lemma~\ref{scr:local}. They agree up to sign by taking the boundary of each intermediate component. A loop going along the chain and closing on the residual normalization meets each cycle once.
\end{enumerate}
A coprime pair defines a graph, so these are all the divisorial components. Each family of circles for a given irreducible divisor is one orbit up to sign. For each \(j\) take a general ruling and a residual graph meeting at a general point of \(R_j\), both transverse to \(R_j\). We can prescribe first jets there, and the local comparison in Lemma~\ref{com:scale} gives \(|(\alpha,\beta_j)|=1\) for suitable paths. The ordinary node in this comparison lies on the resultant since a singular member of the scroll system contains a ruling.

By Lemma~\ref{com:scale}, since \(\alpha-\iota\alpha=2\alpha\), we have
\[
 c_j\in\{1,2\},\qquad
 (\Gamma,\alpha)\subseteq\Z,\qquad
 (\Gamma,\beta_j)\subseteq c_j\Z.
\]
Since there are at most \(18\) singular points, Lemma~\ref{tr:infinity} gives a surjection \(L\to H_1(Z\setminus E,\Z)\) whose kernel is generated by the transports of \(\alpha\) and the \(\beta_j\). In particular twice the kernel lies in \(\Gamma\).

The hyperplanes \(D_\nu\) are distinct by very ampleness. At \(D_\nu\) the two attachments are exchanged since the local graph cuts the branch with multiplicity two. The residual curve and all exceptional components are defined over the generic point of \(D_\nu\). The residual system has no base points off \(E\). Its image is a surface, since otherwise the smooth nonplanar scroll would be a cone with vertex \(p_\nu\).

Let \(\mathcal I\subset Z\times B\) be the universal curve, a projective bundle over \(Z\). Over \(W\) the extra component is the moving ruling fibre. Its closure
\[
 \mathcal E=\{(z,C)\in\mathcal I:\ C\text{ contains the ruling at }g(z)\}
\]
is a smooth projective bundle over \(Z\). For fixed \(z\) both binary forms must vanish at its ruling parameter. This is one additional linear condition on the hyperplanes through \(g(z)\). The general fibre of the ruling on \(Z\) is a smooth connected elliptic curve, a double cover branched at four points.

Over \(D_\nu\) each exceptional curve above \(p_\nu\) gives its product with \(D_\nu\). Their union over all \(\nu\) is exactly the inverse image of \(E\) in \(\mathcal I\). Deleting these products and \(\mathcal E\) gives an affine-space bundle over \(Z\setminus E\), since in each projective bundle fibre we remove a hyperplane varying as a subbundle.

The open incidence is flat over \(B\), being open in the relative Cartier divisor, and has the same generic fibre since the generic member avoids the singular points of \(R\) and contains no ruling fibre. As \(E\) is a forest of rational curves, the Brauer group of \(Z\) surjects onto that of this open incidence by Remark~\ref{rem:br-forest}.

After the deletions the general curve over each divisor is geometrically integral of multiplicity one. For \(W\) and \(D_\nu\) this follows from the residual graphs, and at a simple contact the other branch points give the assertion. Over the general point of every codimension-two subvariety there is a relative smooth point outside all the deleted components. In fact the locus with a common factor of degree at least \(k\) has codimension \(k\) for \(k\le3\), by multiplying a general coprime pair by a varying degree-\(k\) form.

After removing at most two rulings the residual graph cannot be a branch component since \(a-2>2e+4\), the bound on the second coefficient of a component of \(R\). Take a point on this graph away from all removed rulings and from \(R\), and lift it to \(Z\).

Proposition~\ref{tr:chains} applies with \(1-\iota=2\). It gives \(2L\subseteq\Gamma\subseteq L\) and \(h_\nu=2\) for every \(\nu\). The discriminant of the quadratic in Lemma~\ref{scr:local} thus has order two, so \(R\) has only ordinary nodes.

For any rational rescaling \(\Gamma'\subseteq L\) of \(\Gamma\), the inclusion gives an isogeny to the Jacobian over \(K\) by Lemma~\ref{lem:integral-map}. By Corollary~\ref{com:br} and Lemma~\ref{com:chain},
\[
 \Gamma'\cap\Q\alpha\subseteq 2\Z\alpha,\qquad
 \Gamma'\cap\Q\tau_\nu\subseteq 2\Z\tau_\nu .
\]
Indeed, over the generic point of \(W\) the ruling fibre is unique, so both the elliptic component and the residual curve are defined there. If every \(c_j=2\), these inclusions for \(\Gamma\) and Lemma~\ref{com:gen} imply \(\Gamma\subseteq 2L\). Taking \(\Gamma'=\Gamma/2\) contradicts the first inclusion.
\end{proof}

\subsection{Branch points on a section}

For a smooth graph transverse to \(R\), denote its \(2n+2\) branch points by \(\mathcal R\). We label each by the component of \(R\) containing it.

\begin{lemma}\label{scr:branch-pairs}
There is an identification
\begin{equation}\label{scr:marks}
 L/2L=\{\text{even subsets of }\mathcal R\}/
                   \langle\mathcal R\rangle,\qquad
 (A_1,A_2)=|A_1\cap A_2|\pmod2 ,
\end{equation}
with addition by symmetric difference. Under this identification \(\beta_j\) represents a pair of points with label \(j\), \(\alpha\) the four branch points on a ruling fibre, and \(\tau_\nu\) the pair colliding at \(p_\nu\). Every pair of distinct points with label \(j\) occurs by transport of \(\beta_j\).
\end{lemma}

\begin{proof}
Join successive marks along a simple path. The lifted circles have the path adjacency matrix of size \(2n+1\) modulo two, of rank \(2n\) by its successive equations. The corresponding endpoint pairs span the displayed quotient with the same matrix. Both spaces have dimension \(2n\), so the kernels of the two presentations coincide.

Every lifted joining arc represents its pair by testing against these circles, since interior crossings lift twice. A single lift of a boundary enclosing an even set represents that set, by testing crossings of the same arcs with the boundary.

The vanishing cycle \(\beta_j\) thus represents the two points on \(R_j\) that coalesce at a contact. The incidence of ordered distinct points on the smooth open of \(R_j\) lying on one graph is an open subset of a projective bundle by two independent evaluations. Its irreducibility gives two-transitivity.

The vanishing cycle \(\alpha\) at a node where a ruling fibre meets the graph off \(R\) represents the four marked points on that fibre. The circle \(\tau_\nu\) represents the two marks colliding at \(p_\nu\), by the boundary over a small disc about them. At an intersection of two components these labels are distinct.
\end{proof}

Write \(T\) for the sum of horizontal components with \(c_j=2\) and \(T'\) for the sum of the others. By Lemma~\ref{scr:lattice}, \(T'\ne0\), so \(T\cdot l\le3\).

\begin{lemma}\label{scr:graph}
There are \(\epsilon\in\{0,1\}\) and a set \(P\) of at most \(20\) intersections of distinct components of \(R\) on distinct ruling fibres, one point on every vertical branch component, such that for each horizontal \(R_j\)
\begin{equation}\label{scr:parity}
 (\sigma+\epsilon l)\cdot R_j\equiv |P\cap R_j|\pmod2 .
\end{equation}
\end{lemma}

\begin{proof}
There are at most \(2e+4\le12\) vertical components. If a section \(S\sim\sigma+cl\) occurs in \(R\), take \(\epsilon\equiv c\bmod2\). Include its intersection with each vertical component and one intersection with each other horizontal component meeting \(S\) in odd degree. Since \(S\cdot R\) is even, \eqref{scr:parity} holds for \(S\) too.

Without sections the possibilities are one horizontal component or two bisections. Take \(\epsilon=0\) and one intersection point with the first component on each vertical. For two bisections \(2\sigma+c_i l\), \(c_i\ge2e\), their intersection is \(2(c_1+c_2-2e)>0\), with positivity for \(e=0\) by irreducibility. Choose one intersection if needed to correct parity on the second. Evenness of \(R\) gives the remaining parity. None of these intersections of horizontal components is on a vertical branch fibre.

By Lemma~\ref{scr:scroll} the chosen points lie on distinct fibres.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{scr:exclude}]
Apply Lemma~\ref{pen:contact}(1) on \(Y\) with \(c_0=100\) and the choices of Lemma~\ref{scr:graph}. To the resulting graph \(A\in|\sigma+bl|\) add \(k=a-b\) general ruling fibres, where \(k>0\) for \(n\) large since \(b\) is bounded. The normalized pullback of \(A\) is connected since at least \(b-e-|P|>0\) transverse intersections remain on \(T'\).

There is one smoothing parameter for each added fibre, each contact with \(T\) and each \(p\in P\), with derivative given by evaluation at the corresponding point of \(A\). The restriction \(H^0(Y,\Lambda)\to H^0(A,\Lambda|_A)\) is onto since \(H^1(Y,kl)=0\), and
\[
 k+|P|+\frac{A\cdot T}{2}
 \le k+20+\frac{3b+12}{2}\le a+b-e+1=h^0(A,\Lambda|_A).
\]
These evaluations are independent. The local discriminant consists of just these transverse branches by properness and the node equations. At a ruling fibre or a point of \(P\) the two vanishing cycles agree up to sign. A loop through the corresponding component returning through the connected normalization meets the chosen circle once and the other chosen circles zero times. The same construction applies at each contact. Thus the monodromy lines are independent, and Lemma~\ref{prym:saturate} applies by the isogeny from the generic Jacobian and \cite[Corollary~1.2]{KOS}.

Write \(\alpha_s,\beta_t,\tau_p\) for the vanishing cycles at the ruling fibres, the tangencies and the chosen intersection points, respectively. In \eqref{scr:marks} the sum
\[
 w=\sum_s\alpha_s+\sum_t\beta_t+\sum_{p\in P}\tau_p
\]
represents the complement of the remaining transverse marks on \(T'\). Indeed, at every added fibre the four corresponding marks separate from the graph, and every vertical branch component meets \(A\) at a point of \(P\). By \eqref{scr:parity} the remaining marks of each label occur in even number. Pairing them within each label expresses \(w\) modulo \(2L\) as a sum of transports of \(\beta_j\) with \(c_j=1\). Thus \(w\in\Gamma\) by \eqref{scr:scales}. Its projection onto each ruling line is \(\alpha_s\), contradicting simultaneous saturation since \(\Gamma\cap\Q\alpha_s=2\Z\alpha_s\).
\end{proof}

\subsection{Multisections of the ruling}\label{pen:higher}

\begin{theorem}\label{pen:main}
For all sufficiently large \(n\) the pencil of Lemma~\ref{pen:extract} cannot have rational general fibre \(F\) with \(M\cdot F\ge2\).
\end{theorem}

Suppose \(2\le d\le d_0\) for arbitrarily large \(n\). Write \(M=d\sigma+aF-\sum_i m_iE_i\) on \(Q\). Since \(n-1\le M^2\le2ad\), we have
\begin{equation}\label{pen:coefficient}
 a\ge\frac{n-1}{2d_0}.
\end{equation}
Let \(R_Z\) be the union of the curves contracted by \(|\pi^*M|\), and write \(N=H_1(C',\Z)\) for a smooth covering curve.

\begin{lemma}\label{pen:ordinary}
After a rational rescaling of \(\Gamma\) we have
\begin{equation}\label{pen:aff}
 (1-\iota)N\subseteq\Gamma\subseteq N^- .
\end{equation}
Every component of \(R_Z\) is an invariant \((-2)\)-curve disjoint from all other components.
\end{lemma}

\begin{proof}
By Lemma~\ref{pen:restrictions} and the first-jet calculation in its proof, the incidences of singular points and of tangencies off the contracted curves are projective bundles over the corresponding open sets. On smooth ruling fibres we can prescribe arbitrary coefficient jets of a polynomial of degree \(d\) at distinct values up to total length \(1000\).

For a node choose a double root off the four branch points and otherwise simple roots, and prescribe the first and second base derivatives to give an ordinary node. For a horizontal contact choose a simple root at one branch point and impose a double zero along the branch. All other roots can avoid the branch points.

On a vertical branch component of degree one, a double zero forces the section to vanish identically there, of codimension two. In higher degree prescribe one simple tangency by the construction on the triple fibre in Lemma~\ref{pen:restrictions}. Take all other intersections transverse and away from the crossings of fibre components. Conditions over a different ruling value are independent of these by the same lemma. Thus off the hyperplanes through contracted curves the general divisorial degenerations are single nodes or simple contacts. There is one monodromy orbit up to sign for the nodes and one for contacts on each component carrying them.

For every such branch component we can prescribe an ordinary node on it transverse on both branches, with no other singularity or contact. Use a double root at the branch point with free base jets in the horizontal case and the transverse nodal arcs on the triple fibre in the vertical case. Lemma~\ref{com:scale} gives \(\delta=\alpha-\iota\alpha\ne0\). Normalize \(\Gamma\) by \(\Gamma\cap\Q\delta=\Z\delta\). For each contact we have
\[
 \Gamma\cap\Q\beta=\Z s\beta,\qquad s=1\ \text{or}\ 2.
\]

The smoothing differentials are evaluations, nonzero since \(M\) is generated. The pullbacks are connected since \(\pi^*M\) is big and nef. The contracted curves have at most \(19\) components by negative definiteness on the K3 surface. Lemmas~\ref{tr:infinity} and~\ref{com:scale} give
\[
 N\twoheadrightarrow H_1(Z\setminus R_Z,\Z),\qquad
 (1-\iota)V_0\subseteq\Gamma,\qquad (\Gamma,V_0)\subseteq\Z ,
\]
where \(V_0\) is the kernel of the surjection, generated by the individual vanishing cycles at nodes and tangencies.

Let \(B_0\) be one connected component of the contracted curves on \(Q\), with its reduced structure. No component belongs to \(D\) by Lemma~\ref{com:red}, so \(\pi^*B_0\) is reduced. It consists of one invariant chain or two exchanged chains, since the quotient is connected. For any component \(C_0\) in such a chain,
\[
 \pi^*(M-B_0)\cdot C_0=2-\#\{\text{neighbours of }C_0\}.
\]
Every vertical component outside \(B_0\) meeting it has positive degree and meets it once, since the fibre is a tree. Thus \(M-B_0\) is nef on the fibres and its coefficient of \(F\) is at least \(a-1\). By Lemma~\ref{pen:restrictions}, \(|M-B_0|\) is base point free and defines a morphism with two-dimensional image.

The members containing \(B_0\) form a hyperplane since \(M\) is generated and trivial on \(B_0\). A general residual member misses the other contracted curves, so these hyperplanes are distinct. Its pullback is smooth integral by Bertini and meets each chain transversely at the two ends, at two distinct points for a single curve. Indeed the system is generated, and a general member avoids the crossings and the finitely many fixed points of \(\iota\) on the chains. On an invariant chain the two attachments are therefore exchanged.

All components are defined over the generic point of this hyperplane. The nodes persist along it, and the smoothing differentials are evaluations up to units, hence nonzero.

The incidence over \(Z\setminus R_Z\) is a projective bundle, flat over \(|M|\) as an open subset of the relative Cartier divisor. Its Brauer group is the image of that of \(Z\) by Remark~\ref{rem:br-forest}. Over the generic point of each of these hyperplanes the open residual curve is geometrically integral of multiplicity one.

Away from these hyperplanes the curve on \(Q\) is connected since \(M\) is big and nef. If a member with only one ordinary node were reducible, its two components would meet once. For the component of smaller \(M\)-degree \(m\) the index theorem gives
\[
 m-1\le m^2/M^2,\qquad 1\le m\le M^2/2 .
\]
Since \(M^2>4\), we get \(m=1\) and square zero. This is impossible by \eqref{pen:index} for a horizontal curve, by negative self-intersection on a reducible fibre and by \(d\ge2\) on an integral fibre. As \(M\cdot D=4a+O_{d_0}(1)\), simple branch points remain even for a node or a contact. Thus the general pullback over every other divisor is geometrically integral of multiplicity one.

On three general ruling fibres we may prescribe independent restrictions. On each, the polynomials without a simple root off the four branch points form a proper closed subset. Failure on all three has codimension at least three. Hence over the general point of every codimension-two subvariety the open incidence has a relative smooth point. Proposition~\ref{tr:chains} now gives both assertions.
\end{proof}

\subsection{The reducible fibres}

By Lemma~\ref{pen:graphs}, a \((-2)\)-curve in a fibre would be contracted and would lift to two exchanged curves. A \((-1)\)-curve tangent to \(D\) would likewise be contracted and would lift to two intersecting curves. Both are excluded by Lemma~\ref{pen:ordinary}. Thus the components of each reducible fibre are of two kinds,
\[
 U^2=-1,\quad U\cdot D=2\ \text{at distinct points},\qquad
 V^2=-4,\quad V\subset D,\quad M\cdot V>0 .
\]

\begin{lemma}\label{pen:path}
A reducible fibre containing no \(V\) is \(U+U'\). Otherwise the components \(V_1,\ldots,V_k\) form a path with a single \(U\) between consecutive vertices. The remaining \(U\)'s meet just one \(V_i\), and we call them arms. At least one endpoint has an arm.

If every component of \(D_h\) has ruling degree at most two, the multiplicities \(n_i\) of the \(V_i\) and numbers \(a_i\) of arms at them are as follows.
\[
\begin{array}{ccc}\toprule
 k &(n_1,\ldots,n_k)&(a_1,\ldots,a_k)\\ \midrule
 1 &(1)&(4)\\
 k\ge2 &(1,\ldots,1)&(2,0,\ldots,0,2)\\
 3 &(1,2,1)&(1,1,1)\\ \bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
Two adjacent \(U\)'s have sum of square zero, so they exhaust the fibre by the fibre intersection matrix and primitivity of \(F\). Otherwise the \(V_i\) are disjoint and each \(U\) joins two of them or meets one \(V_i\) and \(D_h\). Its multiplicity is the sum of the multiplicities of the adjacent \(V_i\). Joining the \(V_i\) across these curves gives a tree since the reduced fibre is a tree. If \(v_i\) denotes the valency, intersection with \(V_i\) and \(D_h\) gives
\[
 (4-v_i-a_i)n_i=\sum_{j\sim i}n_j,\qquad \sum_i a_in_i=4 .
\]
A vertex has at most three neighbours. At a trivalent vertex, each neighbour has multiplicity at least \(n_i/3\), forcing equality and three terminal neighbours without arms. This contradicts the second equation. Thus the tree is a path. Summation gives \(\sum_i(2-v_i)n_i=2\), so the ends have multiplicity one.

For \(k=1\) we have \(a_1=4\). Otherwise write \(s_i=n_{i+1}-n_i\). Then
\[
 s_1=2-a_1,\qquad s_{k-1}=a_k-2,\qquad
 s_{i-1}-s_i=a_i n_i\quad(1<i<k).
\]
If neither end had an arm, the slopes would decrease from \(2\) to \(-2\). The first drop must be three at height three. The remaining drop of one would have to occur at an interior vertex of height one, impossible by concavity.

If every horizontal component has degree at most two, then \(n_i\le2\) whenever \(a_i>0\), since each arm meets \(D_h\). On a nonconstant path the first slope is positive and must drop at height at most two. Thus it is one, drops to \(-1\) at the second vertex and reaches height one at the third. The equations give the table.
\end{proof}

\subsection{Even intersections with the branch components}

To apply Lemma~\ref{pen:contact}(2), we choose the degrees of a multisection on the components of each fibre. Adding a fibre changes its intersection with each horizontal component by the ruling degree of that component.

\begin{lemma}\label{pen:parity}
There is a decomposition
\begin{equation}\label{pen:decomposition}
 M=J+T+W_0+bF,\qquad b\ge1,\qquad 2\le j=J\cdot F\le d ,
\end{equation}
where \(W_0\) is a reduced sum of disjoint \((-1)\)-curves in reducible fibres. The divisors \(J\) and, if nonzero, \(T\) satisfy Lemma~\ref{pen:restrictions}. For every component \(D_i\) of \(D\), \(J\cdot D_i\) is even. We may choose \(J\) so that \(|J|\) contains a curve as in Lemma~\ref{pen:contact}(2).
\end{lemma}

\begin{proof}
For a given \(j\), integral degrees \(j_C=J\cdot C\) on the components of each reducible fibre with weighted sum \(j\) determine \(J\) up to a multiple of \(F\), by Lemma~\ref{pen:graphs}. We require
\begin{equation}\label{pen:vertical}
 0\le j_C\le(M-W_0)\cdot C .
\end{equation}
Including a curve \(U\) in \(W_0\) increases the upper bound at \(U\) by one and decreases it by one at each neighbour.

Suppose a component of \(D_h\) has ruling degree three or four. Take \(j=d\) and \(j_C=(M-W_0)\cdot C\). On each path orient the vertices towards an endpoint with an arm. Proceed in this order. At a nonfinal vertex \(V_i\) include the \(U\) joining it to the next vertex in \(W_0\) if the remaining degree at \(V_i\) is odd. At the last vertex use an arm if necessary. Since \(M\cdot V_i\ge1\), the subtraction at the preceding vertex leaves nonnegative degree. This gives even degrees on the vertical branch components. The sum of the horizontal degrees is even since \(D=-2K_Q\). For horizontal degrees \(3,1\), a twist by \(F\) makes both intersections even if necessary.

Suppose now that all components of \(D_h\) have ruling degree at most two. We take \(j=2\). The class \(J+K_Q\) is vertical since its restriction to the generic rational fibre has degree zero. Also \(K_Q\cdot D_i\) is even by adjunction. To compute the horizontal parities, write \(J+K_Q\) on each reducible fibre modulo the full fibre. In a fibre with vertical branch write \(x_i\) for the coefficient of \(V_i\). Intersecting with \(U\) gives the coefficient of \(U\) as
\[
 1-j_U+\sum_{V_i\cap U\ne\varnothing}x_i .
\]
On a fibre meeting \(D_h\) in four distinct points, record at each point the coefficient of its component modulo two. Summing these entries on each horizontal component gives its intersection modulo two. For the choices below their sum is even. Modulo addition of the full fibre the vector belongs to
\[
 P_2=\{(y_1,y_2,y_3,y_4)\in\mathbb F_2^4:\textstyle\sum y_i=0\}/
       \langle(1,1,1,1)\rangle .
\]

The following choices have weighted sum two and even \(j_{V_i}\). Degrees not specified are zero.
\begin{enumerate}
\item On \(U+U'\) give one to each component. If one has \(M\)-degree zero include it in \(W_0\), since the other has degree at least two. The contribution to \(P_2\) is zero since \(J+K_Q\) has degree zero on both components.

\item At a single vertex \(V_1\) give two to \(V_1\) if \(M\cdot V_1\ge2\). Otherwise some arm has positive degree. Give two to it, including it in \(W_0\) if necessary. All four arm coefficients agree modulo two.

\item On the path \((1,2,1)\) give one to the middle arm, including it in \(W_0\) if necessary. We may take \(x_1=x_2=x_3=0\). The two outer arms have coefficient one and the middle arm has coefficient zero. The middle arm meets a single bisection and occurs with multiplicity two in the full fibre. Thus the intersections with each horizontal component agree modulo two with those of the full fibre.

\item On a path \((1,\ldots,1)\) with \(k\ge2\), give one to a \(U\) joining consecutive vertices, or give one to an arm at each end. Include each selected \(U\) of degree zero in \(W_0\). This reduces the bound in \eqref{pen:vertical} at each \(V_i\) by at most one.

For the first choice, if the selected \(U\) joins \(V_i\) to \(V_{i+1}\), intersection with \(V_\ell\) gives
\[
 x_{\ell+1}-x_\ell=
 \begin{cases}
 -1&\ell<i,\\
 0&\ell=i,\\
 1&\ell>i .
 \end{cases}
\]
Both arms at each end have equal coefficients. Hence we obtain zero in \(P_2\) for even \(k\), and the pair of intersections at one end for odd \(k\). For the second choice all \(x_i\) can be zero. The two arms of coefficient one give a pair across the ends. Thus at least three of the four classes in \(P_2\) occur.
\end{enumerate}

If \(D_h\) contains a bisection, then for each path in (4) the three available classes include either zero or the pair of points on this bisection. Either choice gives even degrees on each horizontal component modulo the degrees of a full fibre. One final twist by \(F\) corrects all the parities.

For four sections the same four labels apply to every fibre and (3) cannot occur. We need the sum in \(P_2\) to be zero. If all paths in (4) have even \(k\), choose zero everywhere. Otherwise one odd path gives three choices. Any other reducible fibre gives at least two. Indeed, in (1) we may instead give both units to a positive component, including it in \(W_0\) if necessary. This adds a nonzero pair in \(P_2\). In (2) we may give one to each of two arms, including in \(W_0\) those of degree zero. When \(M\cdot V_1=1\), choose one positive arm. Two subsets of a group of order four of sizes at least three and two have sum the entire group.

If there were just one reducible fibre, of type (4) with \(k\) odd, the branch would consist of \(k+4\) smooth rational curves. Contracting the fibre to a smooth one requires \(2k+2\) blowdowns. Hence
\[
 -k-4=K_Q^2=8-(2k+2),
\]
which gives \(k=10\), a contradiction.

Write \(J=j\sigma+cF-\sum_i u_iE_i\), with \(c\) in the parity class just determined. By Lemma~\ref{pen:contact}(2) we may choose \(c\ge14j+1000\) bounded in terms of \(d_0\). For \(j=d\), \eqref{pen:vertical} is equality everywhere by the weighted sums, so take \(T=0\). Otherwise take \(T\) of fibre degree \(d-j\) with the remaining vertical degrees and coefficient \(14(d-j)+1000\) of \(F\). The coefficient of \(F\) in \(W_0\) is at most \(18\), so \(b\ge1\) for \(n\) large by \eqref{pen:coefficient}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pen:main}]
In \eqref{pen:decomposition} choose \(A\in|J|\) as in Lemma~\ref{pen:contact}(2). Add \(W_0\), a general member of \(|T|\) if \(T\ne0\), and \(b\) general ruling fibres. The resulting divisor is connected since \(M\) is big and nef. The crossings are transverse off \(D\), with no triple points, by Lemmas~\ref{pen:restrictions} and~\ref{pen:contact}. Each component of \(W_0\) has connected double cover branched at two distinct points, and each general fibre at four. The pullback of the general \(T\)-member, when present, is smooth and integral by Bertini.

The generic Jacobian surjects onto \(A_\eta\) via \(1-\iota\) and the Prym isogeny. The general fibre over each divisor is reduced by \cite[Corollary~1.2]{KOS}. Since the normalized cover of \(A\) is connected and \'etale and \(A\) meets each added fibre in \(j\ge2\) points, \eqref{pen:aff} contradicts Lemma~\ref{lem:two-crossings}.
\end{proof}

\section{Pencils of Genus One}\label{ell:section}

Assume the hypotheses of Section~\ref{pen:section}, allowing \(D=\varnothing\). We apply Lemma~\ref{lem:two-crossings} first to the reduction of a multiple fibre and then to a horizontal curve whose normalized inverse image is \'etale.

\begin{theorem}\label{ell:main}
For \(n\) sufficiently large there is no morphism \(p\colon Q\to\PP^1\) with connected fibres such that every curve contracted by \(|M|\) is vertical and the general fibre \(F\) satisfies
\[
 g(F)=1,\qquad F\equiv\lambda f,\qquad \lambda\in\{1,2\},\qquad
 1\le M\cdot f\le d_0
\]
for a primitive class \(f\in\operatorname{Num}(Q)\).
\end{theorem}

\subsection{The two marked fibres}

Suppose such pencils exist for arbitrarily large \(n\). Write \(d=M\cdot F\). As in Lemma~\ref{pen:extract},
\[
 M^2\ge n-1,\qquad 3\le d\le2d_0,\qquad D\cdot F=-2K_Q\cdot F=0 .
\]
Every component of \(D\) is vertical and has positive \(M\)-degree by Lemma~\ref{com:red}.

\begin{lemma}\label{ell:stein}
The Stein factorization of \(p\circ\pi\) has the form
\[
 Z\xrightarrow{\ g\ }\PP^1\xrightarrow{\ \nu\ }\PP^1,
 \qquad \deg\nu=2 ,
\]
where the general fibre of \(g\) has genus one. Away from the two branch values of \(\nu\), the inverse image of each fibre of \(p\) is the disjoint union of two copies exchanged by \(\iota\), and the component multiplicities of the fibre of \(p\) have greatest common divisor one.
\end{lemma}

\begin{proof}
If \(\pi^{-1}F\) were connected, the free involution on it would be a translation. It would preserve the differential obtained by dividing a holomorphic symplectic form \(\Omega\) on \(Z\) by a local base differential, contrary to \(\iota^*\Omega=-\Omega\).

The intermediate curve in the Stein factorization has genus zero since \(H^1(Z,\mathcal O_Z)=0\). Base change by \(\nu\) induces the quadratic extension \(\C(Z)/\C(Q)\). Away from the two branch values of \(\nu\), the base change is \'etale over \(Q\), so it agrees with \(Z\) by normality.

The fibre class of \(g\) is primitive. If it were \(mH\) with \(m>1\), Riemann--Roch on \(Z\) would give \(h^0(H)\ge2\) and \(2=h^0(mH)\ge m+1\).
\end{proof}

We call the branch values of \(\nu\) \emph{marked}.

By Lemmas~\ref{ell:stein} and~\ref{com:inv}, each unmarked fibre has exactly one component of positive \(M\)-degree. Above a marked value, \(\iota\) preserves every component of positive \(\pi^*M\)-degree.

\begin{lemma}\label{ell:fibres}
For a marked value let \(G\) be the fibre of \(p\) and \(D_G\) the sum of the components of \(D\) in \(G\). If \(D_G=0\), then \(G=2B_0\) for a smooth elliptic curve \(B_0\). If \(D_G\ne0\) and \(G\) has irreducible support, then \(G=D_G\) is a smooth elliptic curve.

In every other case the branch components are smooth rational \((-4)\)-curves. We call the \((-1)\)-curves joining them \emph{connectors}. The possibilities are as follows.
\begin{enumerate}
\item A polygon of \(k\ge1\) branch components of multiplicity one alternating with \(k\) connectors of multiplicity two. For \(k=1\) the two components meet twice or are tangent at one point.
\item Two branch components of multiplicity one joined by one connector of multiplicity four, with a \((-2)\)-curve of multiplicity two attached to the connector.
\item A star with one branch component of multiplicity three and three branch leaves of multiplicity one, each joined to the centre by a separate connector of multiplicity four.
\end{enumerate}
All intersections are transverse except for the indicated tangency.
\end{lemma}

\begin{proof}
Locally the quadratic extension adjoins the square root of a parameter with divisor \(G\). Thus \(D_G\) consists of the components of odd multiplicity. If \(D_G=0\), the corresponding fibre of \(g\) has a component invariant under the free action. Its normalization cannot be rational, so by adjunction and the fibre intersection matrix it is the entire smooth elliptic fibre. Its quotient has multiplicity two by base change. For irreducible support with branch the odd multiplicity divides \(\lambda\le2\).

In a reducible fibre every component has negative square. A branch component \(B_i\) has \(B_i^2=4(g(B_i)-1)\) by adjunction. For any other component \(U\), we have \(K_Q\cdot U\le0\), so \(U\) is smooth rational of square \(-1\) or \(-2\), meeting \(D\) with total multiplicity two or zero, respectively.

Delete the \(B_i\). Each remaining connected configuration is negative definite and contains a \((-1)\)-curve. It contains only one such curve, since a reduced path between two would have nonnegative square. Intersections of multiplicity at least two contradict negative definiteness on two vertices. The \((-1)\)-curve has at most one neighbour in the configuration, by squaring twice that curve plus two neighbours. Contracting it raises the square of its neighbour by one, preserving negative definiteness. Induction gives a chain beginning at the \((-1)\)-curve.

Let \(n_i\) be the multiplicity of \(B_i\). Regard a chain of \(r\) curves as an edge from \(B_i\) to \(B_j\), allowing \(i=j\). The fibre equations give successive multiplicities \(r,r-1,\ldots,1\) times \(n_i+n_j\). At \(B_i\) they give
\[
 4n_i=\sum_{e=ij}r_e(n_i+n_j),
\]
counting a loop twice. A loop is the only edge and has \(r_e=1\). For \(i\ne j\), the two equations at the ends of an edge with \(r_e\ge2\) force \(r_e=2\), \(n_i=n_j\) and no further edges.

Otherwise all \(r_e=1\), and the valency is at most three. At a trivalent vertex each neighbouring multiplicity is at least \(n_i/3\) by the neighbour's equation. Equality holds for all three, so the neighbours are leaves. If all valencies are at most two, summation gives \(\sum_i(2-\operatorname{val}(i))n_i=0\). Hence the graph is a cycle and all \(n_i\) are equal. The common factor in the multiplicities is odd and divides \(\lambda\), so is one.
\end{proof}

\subsection{Restrictions to fibres}

Let \(P\in\operatorname{Pic}(Q)\) be nef on the fibres, with \(m=P\cdot F>0\).

\begin{lemma}\label{ell:restriction}
If \(P^2>4m^2+2rm\) for an integer \(r\ge1\), then \(P-rF\) is big and nef and is positive on every horizontal curve. For any fibres \(G_1,\ldots,G_r\), possibly repeated, restriction gives a surjection
\[
 H^0(Q,\mathcal O_Q(P))\longrightarrow H^0(G_1+\cdots+G_r,\mathcal O(P)).
\]
\end{lemma}

\begin{proof}
Write \(P'=P-rF\). For an irreducible horizontal curve \(H\) write \(h=F\cdot H\). Choose \(F'\in\langle P,F\rangle_\Q\) with \((F')^2=0\) and \(F\cdot F'=1\). Write
\[
 H=hF'+cF+y,\qquad y\perp\langle P,F\rangle.
\]
By adjunction and the index theorem, \(-4\le H^2=2hc+y^2\le2hc\). Since \(P'=mF'+((P')^2/2m)F\), we obtain
\[
 P'\cdot H\ge\frac{h(P')^2}{2m}-\frac{2m}{h}.
\]
Since \((P')^2>4m^2\), this is positive for \(h\ge1\). The vertical degrees of \(P'\) are nonnegative, so \(P'\) is big and nef. Restriction is surjective by \(H^1(Q,P')=0\) in \eqref{pen:van}.
\end{proof}

\begin{lemma}\label{ell:cycles}
Let \(G\) be a fibre of \(p\). For every nonzero subcycle \(Y\le G\) we have \(p_a(Y)\le1\). Equality requires \(Y=G\) at an unmarked value and \(2Y\ge G+D_G\) at a marked value. If \(\xi\subset G\) is finite and \(H^1(G,\mathcal I_{\xi,G}(P))\ne0\), then some such \(Y\) satisfies
\begin{equation}\label{ell:degree}
 P\cdot Y+2-2p_a(Y)\le\operatorname{length}(\xi\cap Y).
\end{equation}
\end{lemma}

\begin{proof}
By the restriction sequence and Riemann--Roch on \(Z\), a fibre of \(g\) has only constant functions. On twice a fibre there is one more function, the base parameter modulo its square. At a ramification point of \(\nu\), this parameter can be chosen anti-invariant. Taking invariants on \(\pi^*G\) gives \(h^0(\mathcal O_G)=1\), so \(h^1(\mathcal O_G)=1\). Since \(H^1(\mathcal O_G)\to H^1(\mathcal O_Y)\) is surjective, the genus bound follows.

At an unmarked value \(K_Q\cdot Y=0\), so equality implies \(Y^2=0\). The fibre matrix has kernel generated by its multiplicity vector. For components \(V_i\) of multiplicities \(m_i\), this follows from
\[
 \Big(\sum_i m_ix_i V_i\Big)^2
 =-\sum_{i<j}m_im_j(x_i-x_j)^2 V_i\cdot V_j .
\]
The gcd condition gives \(Y=G\).

At a marked value let \(E=(G-D_G)/2\). Near \(G\) the anti-invariant summand \(\mathcal O_Q(K_Q)\) of \(\pi_*\mathcal O_Z\) is \(\mathcal O_Q(E)\). Dividing the square root of the base parameter by a local equation of \(E\) gives a generator with square a local equation of \(D_G\) up to a unit.

By adjunction \(\omega_G\simeq\mathcal O_G(E)\). The section cutting out \(E\) restricts to a generator of \(H^0(\omega_G)\). If \(p_a(Y)=1\), duality for the surjection on \(H^1\) shows that the ideal of \(Y\) annihilates this section. At each generic point this requires \(Y\ge G-E\).

For the last assertion duality gives a nonzero map \(\mathcal I_{\xi,G}\to\omega_G(-P)\). Let \(Y\) have multiplicities the generic lengths of its image. The image lies in the ideal of \(G-Y\) with this twist, as is seen in the truncated discrete valuation rings at generic points and then by purity on \(G-Y\). This twisted ideal is \(\omega_Y(-P)\). The map induces an injection
\[
 \mathcal I_{\xi\cap Y,Y}\hookrightarrow\omega_Y(-P).
\]
Indeed, the kernel of restriction maps to zero generically, hence everywhere by purity of the target. The induced map is generically invertible and the source is pure. Comparing Euler characteristics gives \eqref{ell:degree}.
\end{proof}

\begin{corollary}\label{ell:generated}
Suppose \(P^2>4m^2+2m\).
\begin{enumerate}
\item If \(m\ge3\), the system \(|P|\) is base point free. For \(m=2\) its base points lie on marked fibres \(G\) with \(P\cdot D_G=0\).

\item Let \(G\) be a fibre of \(p\). If \(P\cdot Y\ge3\) for every subcycle \(Y\le G\) of arithmetic genus one, then \(|P|\) separates subschemes of length two on \(G\) disjoint from the components of \(P\)-degree zero.
\end{enumerate}
\end{corollary}

\begin{proof}
By Lemma~\ref{ell:restriction} it suffices to work on \(G\). For a subcycle of arithmetic genus one Lemma~\ref{ell:cycles} gives
\[
 P\cdot Y=m\quad\text{at an unmarked value},\qquad
 2P\cdot Y\ge m+P\cdot D_G\quad\text{at a marked value}.
\]
Thus \eqref{ell:degree} is impossible for a point outside the stated exceptions. A subcycle with \(p_a(Y)\le0\) meeting a length-two subscheme as in the statement has \(P\cdot Y>0\), again excluding \eqref{ell:degree}. The remaining case follows from \(P\cdot Y\ge3\).
\end{proof}

\begin{lemma}\label{ell:jets}
Let \(B'\) be a reduced subdivisor of the union of the reducible fibres, possibly zero. If \(M-B'\) is nef on the fibres, Lemma~\ref{ell:restriction} applies to \(M-B'\) for \(r\le100\).
\end{lemma}

\begin{proof}
Omitting one component from each reducible fibre gives independent classes in \(f^\perp/\Z f\), of rank \(\rho(Q)-2\le18\), by the fibre intersection matrix. There are at most \(18\) such fibres with at most \(36\) components in all. Since every component has square at least \(-4\),
\[
 (M-B')^2\ge M^2-36d-144>4d^2+200d
\]
for large \(n\).
\end{proof}

\subsection{Nodes and tangencies to the branch divisor}

Let \(R\subset Q\) be the union of the curves contracted by \(|M|\), and write \(Z^\circ=Z\setminus\pi^{-1}R\). As in Section~\ref{pen:section}, for a general \(C\in|M|\) we write
\[
 C'=\pi^{-1}C,\qquad N=H_1(C',\Z),\qquad \Gamma\subset N_\Q^- .
\]

\begin{lemma}\label{ell:ordinary}
Outside the hyperplanes of members containing a component of \(R\), the pullback curve over the geometric generic point of each discriminant divisor is integral. Its only singularities are two nodes over a node of \(C\) off \(D\), or one node over a simple tangency of \(C\) to \(D\). The differences \(\delta=\alpha-\iota\alpha\) are nonzero and form one monodromy orbit up to sign. Each vanishing cycle at a tangency satisfies the comparison in Lemma~\ref{com:scale}.
\end{lemma}

\begin{proof}
By Lemma~\ref{ell:cycles} and Corollary~\ref{ell:generated}, \(|M|\) separates length-two subschemes of a fibre away from \(R\) except possibly on a marked \(G\) with \(d+M\cdot D_G\le4\). At smooth points of \(G\) we can prescribe the normal derivative since \(M-F\) is globally generated, and at singular points every tangent direction of \(Q\) lies in the tangent space of \(G\).

If \(G=2B_0\), the exception requires \(d=4\). In the sequence
\[
 0\longrightarrow\mathcal O_{B_0}(M-B_0)\longrightarrow
 \mathcal O_{2B_0}(M)\longrightarrow\mathcal O_{B_0}(M)\longrightarrow0
\]
the two line bundles on \(B_0\) have degree two. The restriction to \(B_0\) gives the complete pencil, immersive away from its four ramification points. The kernel gives a free normal derivative everywhere.

If \(D_G\ne0\), the only exception is \(d=3\), a loop \(G=B_1+2U\) of degrees \((1,1)\). The curves \(B_1\) and \(U\) meet in two distinct points. Otherwise the preimage of \(U\) would have two exchanged positive components, contrary to Lemma~\ref{com:inv}.

Sections on the reduced loop are given by arbitrary common values at these two points, inducing the full linear system on each component. The kernel of restriction to the reduction is \(\mathcal O_U(M-B_1-U)\) of degree zero. It has vanishing \(H^1\) and gives a nonzero normal derivative along \(U\) off the intersection points. Along \(B_1\) off the intersection points one uses the base parameter. At the intersection points the differential has rank at least one.

The morphism of \(|M|\) therefore has rank two off \(R\) except possibly at finitely many points, and rank at least one everywhere off \(R\). Singularity of \(C\) at a variable point on any fixed fibre outside \(R\) imposes at least two conditions. Over the union of the smooth unmarked fibres the incidence of singular points is a projective bundle.

On a smooth unmarked fibre \(G\), Riemann--Roch gives a section with a double zero at a general point and only simple zeros elsewhere. For \(d=3\) we avoid the finitely many \(x\) with \(\mathcal O_G(M)\simeq\mathcal O_G(3x)\). By Lemma~\ref{ell:restriction} the map
\[
 H^0(Q,\mathcal O_Q(M))\longrightarrow H^0(3G,\mathcal O_{3G}(M))
\]
is surjective. We choose the first derivative in the base direction to give a singular point and the second to make the Hessian nondegenerate. The sections vanishing on \(3G\) give the system \(|M-3G|\), which is base point free and has two-dimensional image. Bertini gives smoothness elsewhere on both \(C\) and \(C'\).

The inverse image of a general member with this prescribed singularity is integral. Blow up the chosen point and its two inverse images and consider the system imposing zero first jet at the point. The strict transforms have no fixed curve, since the zero on the fibre can have order exactly two. Their image is two-dimensional by the argument with \(|M-3G|\). The same holds on the blowup of \(Z\), so Bertini gives an integral general member there.

The two vanishing cycles are independent by cutting, and varying the value smooths both transversely. Irreducibility of the incidence variety gives the assertion about the orbit of \(\delta\).

A branch component of degree one maps isomorphically to a line. A double zero there requires vanishing on the whole component, of codimension at least two. On a branch component \(B_1\) of degree at least two the length-two separation above applies off \(R\). The positive components in that fibre map birationally to distinct curves. A general hyperplane tangent to the image of \(B_1\) has one contact of order two, avoids the intersection points and contracted images, and has no other multiple zero on a positive component.

The hyperplanes tangent to the image of \(B_1\) form an irreducible hypersurface in \(|M|\). Differentiating the tangency condition at a general pair gives the equation of the tangent space to this hypersurface, namely vanishing at the point of contact. This recovers the point and distinguishes the dual hypersurfaces of these curves. The contact has order two, since higher order would give a kernel for the differential of the generically finite map from the incidence of tangencies in characteristic zero.

If \(B_1\) has multiplicity one, fix this tangent restriction and vary the first and second normal coefficients at the contact by lifting from repeated fibres. A nonzero first derivative gives simple contact. A zero first derivative and general second derivative give an ordinary node on \(C\) with both branches transverse to \(D\). Bertini off the fibre excludes other singularities.

If \(B_1\) has multiplicity greater than one, it is the centre of a star and \(d\ge9\). We claim that for general \(x\in B_1\),
\[
 H^0(Q,\mathcal O_Q(M))\longrightarrow
 \mathcal O_Q(M)_x/\mathfrak m_x^3\mathcal O_Q(M)_x
 \quad\text{is surjective}.
\]
Let \(x^{(1)}\) be the first infinitesimal neighbourhood of \(x\) in \(Q\), and let \(\xi\subset G\) be any subscheme of length four containing \(x^{(1)}\). For \(0<Y\le G\) of arithmetic genus one, Lemma~\ref{ell:cycles} gives \(2M\cdot Y\ge d+M\cdot D_G\), so \(M\cdot Y\ge5\). If \(p_a(Y)\le0\) and \(B_1\) has multiplicity \(j\) in \(Y\), then
\[
 \operatorname{length}(\xi\cap Y)
 \le 1+\operatorname{length}(x^{(1)}\cap Y)
 \le 1+2j<2+M\cdot Y .
\]
Indeed, \(\mathcal O_\xi\to\mathcal O_{x^{(1)}}\) has kernel of length one, \(x\) is general on \(B_1\) and \(M\cdot B_1\ge2\). Thus \eqref{ell:degree} is impossible, and Lemmas~\ref{ell:cycles} and~\ref{ell:restriction} give surjectivity on \(\xi\).

If the sections with zero first jet at \(x\) did not span the quadratic terms, their images would lie in a hyperplane of \(\mathfrak m_x^2/\mathfrak m_x^3\). The quotient of \(\mathcal O_{Q,x}/\mathfrak m_x^3\) by this hyperplane defines such a \(\xi\), since \(G\ge3B_1\), contradicting surjectivity. Taking \(\xi=x^{(1)}\cup\{y\}\) for \(y\in G\setminus\{x\}\) excludes other base points on \(G\). Bertini applies off \(G\) since \(M-G\) is globally generated.

At a node of \(C\) with both branches transverse to \(D\), the value and first normal derivative vary independently. In coordinates with branch \(y=0\), completion of the square in the tangent direction and preparation in \(y=z^2\) give the following equation on the double cover
\[
 x_1^2=z^4+c z^2+b
\]
with \(b,c\) independent to first order. For the vanishing cycle \(\beta\) at a simple tangency, Lemma~\ref{com:scale} gives \(|(\alpha,\beta)|=1\) for a suitable choice of paths. For each \(B_1\) the incidence of simple tangencies is irreducible on this open set by separation of first jets. The vanishing cycle at a general tangency is therefore nonseparating. The curve with one node is integral, since it is connected by vanishing for big and nef divisors on \(Z\). Variation of the value gives transverse smoothing.
\end{proof}

\subsection{The translation lattice}

\begin{proposition}\label{ell:periods}
Normalize \(\Gamma\) by \(\Gamma\cap\Q\delta=\Z\delta\). Then
\begin{equation}\label{ell:integral}
 (1-\iota)N\subseteq\Gamma\subseteq N^- .
\end{equation}
Every unmarked fibre is integral. The only reducible marked fibres are transverse polygons and stars.
\end{proposition}

\begin{proof}
We check the hypotheses of Proposition~\ref{tr:chains}. By Lemma~\ref{com:red}, \(\pi^{-1}R\) is a disjoint union of chains of \((-2)\)-curves, at most \(19\) curves in all by the index theorem. Away from their hyperplanes, Lemma~\ref{ell:ordinary} gives only nodes smoothed to order one in codimension one. By Lemma~\ref{tr:infinity},
\[
 N/V\simeq H_1(Z^\circ,\Z),
\]
where \(V\) is generated by the individual vanishing cycles, including both lifts at a node off \(D\). Write \(E\) for the intersection form on \(N\). For an ordinary node, \((T-1)\gamma=\pm E(\gamma,\alpha)\delta\) for \(\gamma\in\Gamma\). For the vanishing cycle \(\beta\) at a tangency, Lemma~\ref{com:scale} gives
\[
 \Gamma\cap\Q\beta=s\Z\beta,\qquad s\mid2,\qquad E(\Gamma,\beta)\subseteq s\Z .
\]
Since \((1-\iota)\beta=2\beta\), we have \((1-\iota)V\subseteq\Gamma\) and \(E(\Gamma,V)\subseteq\Z\). On each of these monodromy lines the primitive period in \(\Gamma\) belongs to \(N\).

For each connected component \(B'\) of \(R\) we show that \(M-B'\) is nef on the fibres.

In a reducible unmarked fibre let \(U\) be the unique component of positive degree and \(\mu\) its multiplicity. The fibre lifts to two copies on \(Z\), so \(U^2=-2\). For a chain of length \(h-1\) in the complement of \(U\), let \(A\) be its positive Cartan matrix and \(v\) the column of intersection numbers with \(U\). Its multiplicities form the column \(\mu A^{-1}v\), and the fibre equation at \(U\) gives
\[
 \sum_{\text{chains}}v^{\mathsf t}A^{-1}v=2,\qquad
 (A^{-1})_{kl}=\min(k,l)-kl/h .
\]
If \(U\) meets a chain with total intersection multiplicity two, that chain contributes at least two. Equality holds only when \(U\) meets the two ends once each, counting a single curve twice. In this case there is only one chain, \(A^{-1}v\) has all entries one and \(\mu=1\) by Lemma~\ref{ell:stein}. Then \((M-B')\cdot U=d-2>0\). If \(U\) meets the chain only once, the degree on \(U\) decreases by one.

On a polygon or a star, subtracting one contracted connector decreases the degree on each adjacent branch component by one per incidence. For a loop the sole neighbour has degree \(d\). In a tangent loop the inverse image of the connector has two components, since the connector is rational and its intersection divisor with \(D\) is twice a point. The local equation \(z^2=x^2\) shows that the two lifts meet transversely. They are exchanged by \(\iota\), so the connector is contracted by Lemma~\ref{com:inv}.

In case~(2) of Lemma~\ref{ell:fibres} the \((-2)\)-curve lifts to two exchanged curves and is contracted for the same reason. If the adjacent connector is contracted, subtract both, leaving degrees one on the \((-2)\)-curve and zero on the connector. Otherwise subtract only the \((-2)\)-curve.

Thus an unmarked chain or the \((-2)\)-curve alone in case~(2) lifts to two disjoint chains exchanged by \(\iota\). A connector meeting \(D\) in two distinct points lifts to one invariant rational curve. In case~(2), if the connector is contracted, the two lifts of the \((-2)\)-curve meet this invariant curve at distinct points. Hence \(\iota\) reverses a chain of length three in this case and of length two for the connector in a tangent loop.

By Lemma~\ref{ell:jets} and Corollary~\ref{ell:generated}, \(|M-B'|\) is base point free and defines a morphism with two-dimensional image. A general member has smooth integral inverse image and avoids the other contractions. In particular the hyperplanes of sections vanishing on the different \(B'\) are distinct. On \(Z\) the residual meets each lifted chain transversely at the ends, since it has degree one at either end, or degree two on a single curve. On an invariant chain the general residual avoids the finitely many fixed points by base point freeness, so \(\iota\) exchanges the attachments.

Since \(M\) is globally generated, each node persists along the hyperplane and smooths to order one on a transverse disc. The total space of the family over the disc is regular. Each component is defined over the generic point of the hyperplane, since the exceptional curves are fixed on \(Z\) and the residual curve is geometrically integral.

The incidence over \(Z^\circ\) is a projective bundle there, flat over \(|M|\) as an open subset of the relative Cartier divisor. Its fibres are geometrically integral of multiplicity one over the generic points of all prime divisors by the description of the residual and Lemma~\ref{ell:ordinary}. The surjectivity on Brauer groups follows from Remark~\ref{rem:br-forest}.

Restriction to three distinct general unmarked fibres is simultaneously surjective by Lemma~\ref{ell:restriction}. The locus of sections whose restrictions to all three fibres have no simple zero has codimension at least three, since each complete system of degree \(d\ge3\) has a reduced general member. A simple zero gives a smooth point of the incidence projection over a general point of each codimension-two subvariety. This verifies the hypotheses of Corollary~\ref{com:br}.

Proposition~\ref{tr:chains} gives \eqref{ell:integral} and shows that each contracted curve on \(Z\) is \(\iota\)-invariant and disjoint from the others. This excludes every reducible unmarked fibre, the tangent loop and case~(2) of Lemma~\ref{ell:fibres}.
\end{proof}

\begin{corollary}\label{ell:branch}
Both marked fibres meet \(D\). In particular \(Q\) is rational.
\end{corollary}

\begin{proof}
Otherwise Lemma~\ref{ell:fibres} gives a fibre \(2B_0\) with \(\pi^{-1}B_0\to B_0\) connected and \'etale. Let \(T=M-B_0\). Then \(T\) is nef on the fibres and
\[
 T^2=M^2-d,\qquad T\cdot F=d,\qquad T\cdot B_0=d/2\ge2 .
\]
By Corollary~\ref{ell:generated} and Bertini, a general \(S\in|T|\) and its pullback are smooth and integral. The curve \(S\) meets \(D\) and \(B_0\) transversely.

For \(B_0+S\in|M|\) the Jacobian surjection in Lemma~\ref{prym:saturate} is \(1-\iota\) followed by the Prym isogeny. The general divisorial fibres of \(X\to B\) are reduced by \cite[Corollary~1.2]{KOS}. By \eqref{ell:integral} and Lemma~\ref{lem:two-crossings}, \(B_0\cdot S\le1\), a contradiction.
\end{proof}

\subsection{Degrees on the marked fibres}

To apply Lemma~\ref{lem:two-crossings} again, we seek a member
\begin{equation}\label{ell:split}
 C+S+W\in|M|
\end{equation}
with two smooth horizontal components \(C,S\) and a sum \(W\) of contracted connectors. We choose the degrees of \(C\) so that it can meet \(D\) only in contacts of order two.

Contract the connectors on \(Q\). For each star contract also the image of its central component, now a \((-1)\)-curve. Denote by \(Q_0\) the resulting surface and by \(F_0\) its fibre class. Each marked fibre is now reduced. A polygon becomes a cycle of \(k\) components, nodal irreducible if \(k=1\). A star becomes three rational curves through one point with distinct tangents.

\begin{lemma}\label{ell:degrees}
The pencil on \(Q_0\) has a section, and \(F_0=-K_{Q_0}\). The lattice
\[
 \mathcal E=F_0^\perp/\Z F_0
\]
is even, unimodular and negative definite of rank eight.
\end{lemma}

\begin{proof}
The image of \(D\) as a divisor is the sum of the two marked fibres. Since \(\operatorname{Pic}(Q_0)\) is torsion free, \(D\sim-2K_Q\) gives \(F_0=-K_{Q_0}\). Thus \(K_{Q_0}^2=0\) and \(\rho(Q_0)=10\) by rationality. A \((-1)\)-curve on this nonminimal rational surface has \(F_0\)-degree one, hence is a section. Together with \(F_0\) it spans a unimodular plane. Its orthogonal complement is isometric to \(\mathcal E\), even by Riemann--Roch.
\end{proof}

\begin{lemma}\label{ell:classes}
There are divisor classes \(J_0,T_0\), nef on the fibres, and a reduced sum \(W\) of contracted connectors, possibly empty, such that
\[
 M=J_0+T_0+W,\qquad J_0\cdot F=j\in\{2,4\},\qquad T_0\cdot F=t=d-j\ge1 .
\]
If \(j=4\), then \(d\ge6\). Each component of \(W\) has \(J_0\)-degree one and \(T_0\)-degree zero. On each reducible fibre \(J_0\) has positive degree only on connectors, except that on a polygon with at most three branch components it may have degree four on one branch component and zero elsewhere.
\end{lemma}

\begin{proof}
On \(Q_0\) number the components of each marked fibre cyclically starting at the component met by the section. Write \(k\) for their number, with \(k=3\) for the image of a star. Omitting component zero in each fibre gives a sublattice
\[
 L=A_{k_1-1}\oplus A_{k_2-1}\subseteq\mathcal E,\qquad k_1+k_2\le10 ,
\]
with the negative Cartan form. Write
\[
 A=L^\vee/L=\Z/k_1\oplus\Z/k_2,\qquad
 H=((L\otimes\Q)\cap\mathcal E)/L\subseteq A .
\]
For degrees \(l_a\) of sum \(j\) on each marked fibre the inverse Cartan matrix gives the residues
\[
 r_k(l)=\sum_{a=1}^{k-1}a l_a\pmod k .
\]
The degrees are realized by a divisor on \(Q_0\) precisely when \((r_{k_1},r_{k_2})\in H^\perp\) for the discriminant pairing. Indeed, subtracting \(j\) times the section leaves a functional on \(L\). It extends integrally to the saturation of \(L\) exactly under this condition, and then to \(\mathcal E\) by primitivity. Apply unimodularity and lift to \(F_0^\perp\). The sums determine the omitted degrees.

For the contraction \(\rho\) of a \((-1)\)-curve \(U\), a divisor \(J_0\) of degree \(u\) on \(U\) satisfies
\[
 (\rho_*J_0)\cdot(\rho_*V)=J_0\cdot V+u(U\cdot V),\qquad
 J_0=\rho^*\rho_*J_0-uU
\]
for every other component \(V\). On a polygon one unit of degree on the connector \(U_a\) between vertices \(a,a+1\) contributes \(2a+1\bmod k\). On a star a unit on one connector gives degrees \((2,1,1)\) up to permutation on the three leaves after contraction, so all residues modulo three occur.

For each chosen connector \(U\) contracted by \(|M|\), take \(J_0\cdot U=1\) and include \(U\) in \(W\). Then \(T_0\cdot U=0\) since \(U^2=-1\). Subtracting \(U\) reduces the degree on each adjacent branch component \(V\) by \(U\cdot V\).

Suppose there is no star and no polygon with eight branch components. Take \(j=2\), with both degrees on the branch curve for a smooth fibre and one unit on a connector for a polygon. The possible residues form \(x+2A\), where \(x=(1,1)\). By duality,
\[
 (x+2A)\cap H^\perp\ne\varnothing
 \quad\Longleftrightarrow\quad x\perp H[2].
\]
For \(0\ne h\in H[2]\), each nonzero coordinate is \(k_i/2\). By evenness of \(\mathcal E\),
\[
 0<\sum_{h_i\ne0} k_i/4\in2\Z,\qquad
 \sum_i k_i\le10 .
\]
Here the negative of the first sum is the square of a representative of \(h\) by the inverse Cartan formula. Since \(\sum_{h_i\ne0}k_i=8\), both coordinates occur. Each pairs to \(1/2\) modulo \(\Z\) with the corresponding coordinate of \(x\), so \(x\perp H[2]\). Every branch vertex has positive \(M\)-degree, and the neighbour of a contracted loop connector has degree \(d\), enough for both incidences.

If there is a star or a polygon with eight branch components, take \(j=4\). Positivity on the branch gives \(d\ge6\). On a star use one connector. On a polygon with \(k\ge4\) use two nonadjacent connectors. For a polygon with \(k\le3\), write \(m=\sum_a M\cdot U_a\).
\begin{enumerate}
\item If \(m\ge2\), distribute two units on the connectors within their available degrees. If \(m=1\) and \(k\ge2\), use the positive connector and one other.
\item If \(m=0\) and \(k=3\), take the two connectors incident to a vertex of degree at least two. For \(m=0\) and \(k=2\), take both connectors if each vertex has degree at least two.
\item In the remaining cases one vertex has degree at least four, since \(d\ge6\). Assign it all four degrees.
\end{enumerate}
These choices leave \(T_0\) nef on the fibres. On a smooth branch fibre take all four degrees on that curve.

For \(k_1=8\) take \(U_0,U_3\), of total residue \(1+7\equiv0\bmod8\). Since \(k_2\le2\), the second residue is zero as well. For a star in the first fibre, the projection \(H\to\Z/3\) is injective. A nonzero class supported on the other fibre alone would have a representative of absolute square
\[
 0<a(k_2-a)/k_2\le k_2/4\le7/4 ,
\]
contrary to evenness. Since all residues on the star occur, we can cancel the pairing on \(H\) of the chosen second residue. This gives \(J_0\) by the degree criterion, and \(T_0=M-J_0-W\).
\end{proof}

\subsection{The two horizontal curves}

\begin{lemma}\label{ell:balanced}
We can choose \(J,T\) of the same vertical degrees as \(J_0,T_0\) in Lemma~\ref{ell:classes} such that
\[
 M=J+T+W,\qquad
 J^2=(j/d)^2M^2+O(1),\qquad T^2=(t/d)^2M^2+O(1),
\]
where the constants depend only on \(d_0\).
\end{lemma}

\begin{proof}
Give \(L_f=f^\perp/\Z f\) the negative of the intersection form. Splitting off the plane in Lemma~\ref{pen:alternatives} shows that \(L_f\) is positive definite and unimodular. For a vertical component \(V\) write
\[
 y_V=[V],\qquad x=[J_0-(j/d)M]\in (L_f)_\Q .
\]
Then \(|y_V|\le2\) and \(|(x,y_V)|\le j\le4\) since \(0\le J_0\cdot V\le j\) and \(0\le M\cdot V\le d\).

There are only finitely many possibilities for \(L_f\) up to isometry. Indeed its rank is at most \(18\). By Minkowski's second theorem it has independent vectors spanning a sublattice of full rank whose lengths have bounded product. Each length is at least one. Thus there are finitely many Gram matrices for the sublattice, and each has only finitely many integral overlattices.

For each \(L_f\) there are only finitely many vectors \(y_V\) of norm at most two. Hence the lattice
\[
 K_f=L_f\cap\langle y_V: V\text{ vertical}\rangle^\perp
\]
has bounded covering radius in its real span. The projection of \(x\) to the span of the \(y_V\) is bounded as well, since its pairings with them are bounded. Choose \(z\in K_f\) with \(|x-z|\) bounded by an absolute constant.

Subtract an integral lift of \(z\) from \(J_0\) and then add a multiple of \(F\) to obtain \(J\) with
\[
 \big| M\cdot J-(j/d)M^2\big|\le d/2 .
\]
Since \(M\cdot W=0\), the same estimate holds for \(T=M-J-W\) with \(t\) in place of \(j\). The class of \(W\) in \(L_f\) has bounded norm. For \(P=J,T\) and \(m=P\cdot F\) we have
\[
 P^2=2(m/d)M\cdot P-(m/d)^2M^2-|[P-(m/d)M]|^2
     =(m/d)^2M^2+O(1).\qedhere
\]
\end{proof}

\begin{lemma}\label{ell:curves}
There is a reduced member \eqref{ell:split} with \(C,S\) smooth integral of fibre degrees \(j,t\), respectively, such that
\begin{enumerate}
\item \(S\) meets \(D\) transversely and has smooth connected inverse image.
\item \(C\) meets \(D\) only in ordinary contacts of order two, and its normalized inverse image is a connected \'etale double cover.
\item \(C\cdot S\ge2\), all crossings are transverse double points off \(D\), and each component of \(W\) meets \(C\) once and misses \(S\).
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemmas~\ref{ell:balanced} and~\ref{ell:restriction}, sections of \(J,T\) may be prescribed on both marked fibres, even with repetitions of total multiplicity at most six. We choose \(C\in|J|\) and \(S\in|T|\), allowing a transfer of whole fibres from \(T\) to \(J\) if \(t=1\).

For either class \(P\) of fibre degree at least two, Corollary~\ref{ell:generated} gives generation except possibly in degree two on a marked fibre \(G\) with \(P\cdot D_G=0\). Such a fibre is a polygon since the connectors of a star have multiplicity four.

On a polygon let \(Y=G_{\mathrm{red}}\). The kernel of restriction from \(G\) to \(Y\) is, after twisting by \(P\),
\[
 \bigoplus_a\mathcal O_{U_a}(P-Y),
\]
of degrees \(P\cdot U_a-1\ge-1\). All reduced restrictions lift. In the exception the reduced degrees are one on a single connector and zero elsewhere. On the complementary chain a nonzero section is nowhere vanishing and unique up to scalar. Its two endpoint values determine a linear section on the connector, with one simple zero off the intersection points. This is the only base point on \(G\), including for a loop. A general member is smooth there and transverse to the connector.

If \(J\) and \(T\) both have this exception on the same polygon, their positive connectors are different. Indeed for \(j=2\) the selected connector either belongs to \(W\) and has \(T\)-degree zero, or \(W\) is empty on this fibre and \(T\cdot D_G=M\cdot D_G>0\).

(1) If \(t=1\), then \(d=3\) and \(j=2\). On each marked polygon \(T\) has degree one on a single branch component and zero elsewhere. A nonzero section on the complementary chain extends by linear interpolation and lifts to \(G\) by the kernel calculation. On a smooth marked fibre take a nonzero section. Lift both restrictions to \(Q\).

The resulting divisor contains no component of either marked fibre. Its horizontal part is a section \(S\), since a finite birational map to \(\PP^1\) is an isomorphism. All unmarked fibres are integral by Proposition~\ref{ell:periods}, so we can move the remaining whole fibres to \(J\), increasing \(J^2\). The section meets a multiplicity-one branch component transversely in each marked fibre. Its inverse image is smooth and connected.

Suppose \(t\ge2\). The systems \(|T|\) on \(Q\) and \(\pi^*|T|\) on \(Z\) have no fixed curves. Both have two-dimensional image since we can prescribe the restrictions to two general fibres independently. The base points are simple and lie off \(D\) and its inverse image, respectively. By Bertini a general \(S\in|T|\) meets \(D\) transversely, and both \(S\) and \(\pi^{-1}S\) are smooth and integral. We can also require \(S\) to avoid any given finite set outside the base locus.

(2) On a smooth branch fibre \(G\) choose \(H\in\operatorname{Pic}(G)\) and \(s\in H^0(G,H)\) with
\[
 H^{\otimes2}\simeq\mathcal O_G(J),\qquad C|_G=2\operatorname{div}(s).
\]
Such a line bundle \(H\) exists since \(j\) is even and \(\operatorname{Pic}^0(G)\) is divisible. For \(j=2\) there are four choices of the double zero, so we can avoid the section \(S\) if \(t=1\). For \(j=4\) choose \(s\) with two distinct zeros.

On a polygon or star where the branch degrees of \(J\) vanish, no special restriction is required. A general member avoids the branch and has only transverse intersections with the positive connectors off the intersection points, by generation or the simple zero just proved.

On a polygon where \(J\) has degree four on a branch component, take a square root of \(\mathcal O_Y(J)\) of degree two there and zero elsewhere, choosing square roots of the gluing scalars. Extend nonzero values from the complementary chain by a quadratic on that component. Keeping the endpoint values fixed, a general such quadratic has two simple zeros. Its square lifts from \(Y\) to \(G\) by the kernel calculation.

Each prescribed double zero \(x\) lies on a component of multiplicity one. Let \(u\) be a local parameter on the base at \(p(x)\). For a lift \(\sigma\) of the prescribed sections we have
\[
 \partial_u(\sigma+u\tau)(x)=\partial_u\sigma(x)+\tau(x).
\]
Here \(u\tau\) is the local expression of a section vanishing on both marked fibres. By Lemma~\ref{ell:restriction} we can prescribe its restriction to \(2G\), where \(G\) is the fibre through \(x\). Since \(x\) lies on a branch component of positive \(J\)-degree, Corollary~\ref{ell:generated} allows us to choose \(\tau(x)\ne0\). A general lift has nonzero normal derivative at every prescribed double zero.

For \(t\ge2\) the prescribed restrictions avoid the base points of \(|T|\). On a polygon where \(J\) has degree four on a branch component, its section is nowhere zero on the connectors. In the other cases the only forced zeros of \(J\) and \(T\) on a polygon lie on different connectors if both systems have base points. A general \(S\) avoids the remaining prescribed zeros.

Choose a general lift \(C\) of the prescribed restrictions. Away from the prescribed fibres its variations contain the system obtained by subtracting those fibres. Bertini applies to the span of one lift and this kernel, in the affine chart of coefficient one on the lift. This linear system has two-dimensional image and no fixed curve.

Smoothness at the exceptional base points follows from the simple zeros, and at each double zero from the nonzero normal derivative. This gives a smooth integral \(C\) with just the specified ordinary contacts. Its normalized inverse image is \'etale.

If the cover split, the two components \(C_1,C_2\) of \(\pi^{-1}C\) would meet transversely in \(C\cdot D/2\) points. As \(\iota\) interchanges them,
\[
 (C_1-C_2)\cdot\pi^*C=0,\qquad
 (C_1-C_2)^2=2(C^2-C\cdot D)>0
\]
since \(C^2>2j\ge C\cdot D\). This contradicts the index theorem.

(3) Off the marked fibres we can vary \(C\) in a system without base points, so its intersections with \(S\) are transverse by Bertini on \(S\). For \(t\ge2\) the index theorem gives \(C\cdot S\ge\sqrt{J^2T^2}>2\). For \(t=1\) the estimate in Lemma~\ref{ell:restriction} gives \(C\cdot S\ge J^2/(2j)-2j>2\). Every component of \(W\) has degree one against \(C\) and zero against \(S\), and the intersections with \(C\) are off the branch by construction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ell:main}]
In the member \(C+S+W\) of Lemma~\ref{ell:curves}, each component of \(W\) has connected inverse image since it meets \(D\) in two distinct points. As in Corollary~\ref{ell:branch}, \eqref{ell:integral} and Lemma~\ref{lem:two-crossings} give \(C\cdot S\le1\), contradicting Lemma~\ref{ell:curves}(3).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
By Theorem~\ref{thm:main} we may assume \(5\le b_2\le21\). For \(n\) sufficiently large, Corollary~\ref{arr:nonlinear} gives a component of the discriminant of degree at least two on the projective deformation of Lemma~\ref{lem:projective-model}. Corollary~\ref{prop:curve-selection} and Theorem~\ref{thm:surface-cover} give a cover of degree one or two. For \(n\ge18\) we have \(23-b_2\le n\), so in degree one the conclusion follows from Corollary~\ref{one:classification}.

In degree two, Theorem~\ref{irr:main} gives \(u=0\). By Propositions~\ref{prop:double-k3} and~\ref{com:quot}, the minimal model is a K3 surface with a double cover
\[
 \pi\colon Z\longrightarrow Q,\qquad B=|M|,
\]
and \(A_\eta\) is \(K\)-isogenous to the Prym variety of the double cover of the generic member of \(|M|\). Every anti-invariant rational divisor class on \(Z\) is a linear combination of the classes of curves contracted by \(\pi^*M\).

Apply Lemma~\ref{pen:extract} on \(Q\). If \(g(F)=0\), Theorems~\ref{scr:exclude} and~\ref{pen:main} exclude \(M\cdot F=1\) and \(M\cdot F\ge2\), respectively. If \(g(F)=1\), the pencil contradicts Theorem~\ref{ell:main}.
\end{proof}

\raggedbottom
\renewcommand{\bibliofont}{\small}

\end{document}